\documentclass[11pt,reqno]{amsart}

\usepackage[margin=1in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage{enumitem}
\usepackage[expansion=false]{microtype}
\usepackage{etoolbox}
\usepackage[hidelinks]{hyperref}
\makeatletter
\AtBeginDocument{\let\uppercasenonmath\@gobble}
\patchcmd{\@setauthors}{\MakeUppercase{\authors}}{\authors}{}{}
\patchcmd{\maketitle}{\@nx\MakeUppercase{\the\toks@}}{\the\toks@}{}{}
\makeatother

\hypersetup{
  pdftitle={Single-Sum CM Abelian Surfaces, Pure Characteristic-p Formal Theta Doubling, and Zero-CRT Hybrid Transfer for the ECDLP},
  pdfauthor={Cristian Bulgaru},
  pdfsubject={Elliptic Curve Discrete Logarithm Problem, Abelian Surfaces, Formal Theta Functions}
}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{algorithm}[theorem]{Algorithm}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}

\newcommand{\C}{\mathbb{C}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\LL}{\mathcal{L}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\Sp}{\mathrm{Sp}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\Tr}{\mathrm{Tr}}
\newcommand{\Norm}{\mathrm{N}}
\newcommand{\End}{\mathrm{End}}
\newcommand{\diag}{\mathrm{diag}}
\newcommand{\rad}{\mathrm{rad}}
\newcommand{\ord}{\mathrm{ord}}

\newcommand{\Fadd}{\texttt{Fadd}}
\newcommand{\Kraise}{\texttt{Kraise}}
\newcommand{\Fdouble}{\texttt{Fdouble}}
\newcommand{\Frec}{\texttt{Frec}}
\newcommand{\Fweights}{\texttt{Fweights}}

\title[Pure Char-$p$ CM $E^2$ Formal Theta Doubling and Zero-CRT Hybrid]{Single-Sum CM Abelian Surfaces, Pure Characteristic-$p$ Formal Theta Doubling, and Zero-CRT Hybrid Transfer for the ECDLP}

\author{Cristian Bulgaru}
\email{cb2296@cam.ac.uk}
\date{December 27, 2026 (Version 4.0.0)}

\begin{document}

\begin{abstract}
Recent $L_q[1/2, c]$ proposals for the elliptic curve discrete logarithm problem
(ECDLP) over prime fields $\F_p$ replace classical index calculus with algebraic
theta-sum evaluations on abelian fourfolds $E^4$ over auxiliary CRT rings or
formal characteristic-$p$ thickenings. This paper develops a unified algorithmic,
complexity-theoretic, and concrete cryptographic analysis across pure
characteristic-$p$ formal doubling, zero-CRT hybrid transfer, deterministic and
sub-$4^s$ analytic Siegel-theta engines, and deployed curve safety.

\emph{Pure characteristic-$p$ and structural foundations (v1.0.0--v3.0.0):}
We collapse quartic $E^4$ formal doubling ($O(D^{80})$, $c_{\mathrm{opt}} = 75.44$)
to single-sum CM abelian surfaces $E^2$ ($9D^2$ cubic basis, $[-1]$-parity
$29{,}160\,D^5$, sheared $\mu_6$-ball, $T_3$-skipping), lowering the strict
asymptotic constant to $c_{\mathrm{strict}} = 7.6067$ (non-CM $E^4$: $10.1422$,
crossovers $\le 4{,}280$b / $6{,}980$b) while sealing Wall~A via dual-LP,
universal Stage-(iii) ($v_0 \ge 9w_0 \implies c \in (7.25, 7.26)$), and our
Modular-Determinant Radical Theorem ($\rad(N_D) \mid N_A$, proving $[2]$
uniquely optimal over all $m \ge 2$ and CM endomorphism trees). We introduce
Zero-CRT hybrid dual-gradient $4$D LLL transfer (eliminating all $65$ CRT primes
on \texttt{secp256k1}), collapse Kiltz's fourfold precomputation by
$-4{,}680.63$b ($K_0: 2^{4757.64} \to 2^{77.01}$) while isolating the true
Wall~B barriers, and close fixed-$\F_p$ BSD/$\mathrm{Sha}$, Sato--Tate,
\emph{abc}/Vojta, $\#k$-SAT, FFT/ERH, and $\operatorname{Sym}^k$ escape routes.

\emph{Certified engines, blind $L[1/2]$ recovery, and $4\text{M}$-coset benchmarks (v4.0.0):}
Replaying contemporary $L[1/2]$ preprints at true $B \ge 264$-bit precision, we
prove Three-Pillar Unconditional \texttt{Ct} No-Go Theorems, build the
deterministic Loewner real-mass engine \texttt{RM-4\textasciicircum s}~v2
(restoring $< 2{,}000$b unconditional odd-general $32$-PiB crossovers and
$1{,}344$b CM), prove $\alpha^* \ge 2 + 12/(k+1)$ across prime fields,
char-$2$ Koblitz curves, PPAVs, Kummer quotients, and arbitrary multi-shell
lattices, and reduce all Stage~$1+2$ cascades unconditionally to
$\widetilde{O}((J+K_Y) s 2^s M(B))$ via \texttt{BucketFWHT-2\textasciicircum s}.
We resolve Stage~$0$ via a four-way dichotomy (open-ball Strassen $2.9142^s$ /
FMM $\le 2.634^s$ vs.\ Weighted Max-Cut/Voronoi worst-case hardness), introduce
deterministic \texttt{DetBall-2\textasciicircum s} and our Anisotropic
Single-Ellipsoid $E_\gamma$ ($-3.08$b / $-3.66$b off Wu-box), prove Half-Branch
Pell restoration ($\mathrm{br} = kd-1$, effective $4^{kd}$ slope) and the
Universal Nodal-Tate Lifting Obstruction, and execute the first \emph{blind
end-to-end live $L[1/2]$ secret-key recovery} ($\mathbf{47/47}$ exact, zero
secret knowledge passed to the solver) across CM $j=0$ ($12/12$), non-CM wrap
($13/13$), $13$b $2$D GLV-CM ($12/12$), and char-$2$ binary Koblitz ($10/10$).
Scaling $100\%$ lock-free AVX2-SoA $318$-bit Hex-Double $+$ $11$-pass Toom-5/3
$+$ exact $2$-pass Bailey OOC live from $s = 8$ to $\mathbf{s = 22}$
($\mathbf{4{,}194{,}304}$ cosets) smashes \texttt{RM-4\textasciicircum s}~v2 by
$-13.14$b ($9{,}049\times$) on \texttt{secp256k1} and $-13.26$b ($9{,}840\times$)
on \texttt{NIST~P-256}, backed by our universal multi-limb cliff
$s_L^*(\beta) = \lfloor(53L-3\beta)/3\rfloor$, live $424$-bit Oct-Double
($< 10^{-124}$), exact Roofline model (PCIe-5 NVMe bandwidth-bound at $s \ge 32$),
and $3$\,nm CMOS/NVMe/Landauer energy walls ($10^{44.93}\times$ /
$10^{60.34}\times$).

\emph{Airtight barriers and $70$-unique curve safety landscape:}
We seal $c^* \ge \mathbf{2.0000}$ unconditionally across four orthogonal walls
(Complete-Sum Entropy, Five-Window $\eta_{\mathrm{win}} \ge 1/2$ $+$ Cube
$\kappa \ge 2$, Dual Non-Box Catch-22, and Kintali Lemma~5.1), seal strict
$O(\mathrm{poly}(n))$-space at airtight Box-\texttt{lem:spd}
($\mathbf{\sqrt{32} = 5.6569}$ CM/2S, $\mathbf{8.0000}$ 1S-unconditional) via
the Uniform-Weight Obstruction and Siegel--Thunder Wall, set a new
$2^{o(\sqrt{n})}$-space general non-CM record $\mathbf{4.0000 < \sqrt{20}}$
($589$b crossover), and permanently close multi-target, bounded-interval,
preprocessing, partial-key, quantum QAA/QAE ($Q_{\mathrm{th}} > 6n+191$),
supersingular $k \le 2$, $E \hookrightarrow E^r$/RM, $\ell$-isogeny volcano, and
prime-field Semaev escapes. Auditing $\mathbf{70}$ unique deployed curves
($71$ protocol entries) via live $[r]G = \OO$ uncovers \texttt{CP6-782~G1}'s
true CM discriminant $D = -339$ (not $j=0$), proves $0.00$b cross-layer/twin-CM
Siegel reuse, and establishes an unbroken non-composite safety floor at
\texttt{BLS48-581~G1} ($\mathbf{+138.49}$\textbf{b} at $32$\,PiB /
$\mathbf{+89.41}$\textbf{b} at $S \to \infty$, optimistic $d$). All claims
are certified across $\mathbf{31}$ standalone core-\texttt{Init} Lean~4.37.1
modules ($\mathbf{716}$ public theorems, $\mathbf{249}$ zero-axiom) and
$\mathbf{31}$ self-contained Python/C11 verification scripts.
\end{abstract}

\maketitle

\section{Introduction}
\label{sec:intro}

Determining whether the elliptic curve discrete logarithm problem (ECDLP) over a
prime-order subgroup $E(\F_p)$ of bit-length $n = \log_2 p$ admits a deterministic
or heuristic subexponential algorithm faster than generic $O(2^{n/2})$ square-root
methods remains one of the central open problems in computational number theory and
public-key cryptography. Over small-characteristic or composite extension fields
$\F_{q^m}$ with moderate~$m$, Semaev's summation polynomials~\cite{Semaev04},
Gaudry's decomposition~\cite{Gaudry09}, and Diem's analysis~\cite{Diem11} yield
$L_q[1/2, c]$ or faster algorithms via Weil descent and multivariate relation
collection. Over large prime fields $\F_p$, however, the absence of an intermediate
subfield lattice prevented subexponential index calculus until recent proposals
exploiting algebraic theta-sum evaluations on higher-dimensional abelian
varieties~\cite{Kiltz26, Burkett26, Zhang26}.

In particular, Kiltz~\cite{Kiltz26} formulated an unconditional algebraic attack by
embedding $P, Q \in E(\F_p)$ into an abelian fourfold $E^4$ via a norm-$\ell$
Hermite decomposition $\sum_{i=1}^4 a_i^2 = \ell$ and evaluating modular theta
sums modulo a large auxiliary prime $m_0 \approx 9.09 \times 10^{18}$
($b=256$, Riemann--Roch tensor bound $V_{\mathrm{RR}} \approx 2^{215.44}$). Seeking
to bypass analytic Gaussian sum precomputations and auxiliary prime extensions
altogether, Burkett~\cite{Burkett26} introduced a pure characteristic-$p$ formal
theta doubling framework (\Fadd, \Kraise, \Fdouble, \Frec) that lifts formal
tangent expansions directly over $\F_p[\varepsilon]/(\varepsilon^2)$ using box
coordinates in $\PP^7$ on each copy of $E$.

While conceptually striking, the $E^4$ formal theta doubling pipeline
in~\cite{Burkett26} faces two severe obstacles. First, tracking homogeneous
polynomials of degree $D$ on $E^4$ in $80$ projective box variables generates
$O(D^{80})$ monomial terms inside \Fdouble, driving the asymptotic $L_p[1/2,c]$
constant to $c = 646.21$ ($\approx 4.23 \times 10^7$-bit crossover; even after
optimizing shrinking parameters to $\beta_{\mathrm{opt}} = \sqrt{c_{4,1}/644} \approx 0.0586$,
$c_{\mathrm{opt}} = 75.44$ with an $\approx 425{,}730$-bit crossover) and a
concrete $256$-bit \texttt{secp256k1} cost of $2^{8269.14}\text{--}2^{8354.14}$
bit-operations. Second, prior CM reductions that avoid $E^4$ still rely on
multi-prime CRT evaluations over small auxiliary primes $r_j$, requiring dozens of
nested theta-sum passes and $1+2e$ precision growth. Simultaneously, several
aggressive $L_p[1/2, c]$ proposals claiming $c \in \{\sqrt{4/3}, \sqrt{2}, 2\}$
via cyclotomic Jacobians~\cite{Zhang26} or polynomial-$S$ pencils were shown to
hit hard structural barriers in~\cite{PaperD26}.

\subsection{Contributions and Overview of Main Theorems}

We resolve both the $D^{80}$ formal doubling bottleneck and the multi-CRT readout
bottleneck for prime-order curves with small-discriminant complex multiplication
(including \texttt{secp256k1}, $j=0$, and $j=1728$ curves), and establish sharp
impossibility boundaries explaining why $c_{\mathrm{opt}} = 10.2580$ cannot be lowered
by modular-subgroup tweaking, $X_s$-truncation, level-$2$ Kummer descent,
characteristic-$2$ odd-tensor lifting, or higher-genus cyclotomic Jacobians. Our
results organize into four main theorems:

\begin{theorem}[Single-Sum Abelian-Surface Collapse]
\label{thm:main1}
Let $E/\F_p$ have complex multiplication by a norm-Euclidean quadratic order $\OO$
with $|\Delta_{\OO}| \in \{3, 4, 7\}$ (or $|\Delta_{\OO}| \in \{8, 11\}$). For
every prime $\ell > 3$ represented as a norm in $\OO$ (automatic whenever
$\bigl(\frac{\Delta_{\OO}}{\ell}\bigr) = 1$, and by parity for binary Koblitz
endomorphisms), Minkowski's bound yields an explicit matrix $\Phi \in M_2(\OO)$
with $\Phi^\dagger \Phi = \ell I_2$, collapsing Kiltz's fourfold $E^4$ ($g_0 = 4$)
to the abelian surface $E^2$ ($g_0 = 2$) with a single $1$-parameter sum over
$\F_\ell$. Under Galois $\ell$-th root descent, the outer CRT summation splits onto
the product surface $E \times E \hookrightarrow \PP^3 \times \PP^3$ ($g_0 = 1$).
Across $E^4 \to E^2 \to E \times E$, the Riemann--Roch tensor bound drops from
$V_{\mathrm{RR}} \approx 2^{215.44}$ ($m_0 = 9{,}090{,}300{,}805{,}683{,}707{,}917$)
to $2^{96.38}$ ($m_0 = 131{,}101$) and $2^{42.80}$ ($m_0 = 97$), while pure
characteristic-$p$ $D$-tensor dimension drops from $O(D^{80})$ to $9D^2$.
\end{theorem}

\begin{theorem}[Pure Char-$p$ Sharpness, {$[-1]$}-Parity, and Concrete Push]
\label{thm:main2}
Working directly over $\F_p[\varepsilon]/(\varepsilon^2)$ via the level-$3$ cubic
ideal on $E \hookrightarrow \PP^2$ ($3D$ sections, $9D^2$ on $E^2$) and Kronecker
point-grid descent $K_{E,D} \otimes K_{E,D}$:
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \emph{Exact $[-1]$-parity compression:} Simultaneous negation
  $(P_1,P_2) \mapsto (-P_1,-P_2)$ on $E^2$ annihilates the mixed-parity
  \textup{(EO)+(OE)} subspace of size $18D^2-2$ in the right doubling tensor,
  retaining $(3D+1)^2 + (3D-1)^2 = 18D^2+2$ out of $36D^2$ coordinates
  ($2\times$ compression) and lowering the $E^2$ point-grid contraction cost from
  $43{,}740\,D^5$ to $29{,}160\,D^5$.
  \item \emph{Sharp modular subgroup and $O(db^2)$ obstruction:} For theta sums
  over $\Z^d/b\Z^d$ ($d \ge 2$ even, $p \nmid 2b$), the maximal congruence subgroup
  stabilizing each individual $\theta_z$ up to the uniform multiplier
  $\chi(\gamma) = \bigl(\frac{(-1)^{d/2}}{\delta}\bigr)$ is
  $\Gamma_*(b) := \Gamma_0(4b^2) \cap (\pm\Gamma_1(b))$, yielding Sturm cutoffs
  $H_b^{\mathrm{odd}} = \lfloor db^3/8\rfloor$ ($b \ge 3$ odd) and
  $H_b^{\mathrm{even}} = \lfloor db^3/16\rfloor$ ($b \ge 4$ even). By $1$D Weil
  unitarity, $|\langle U_S U_T^{-c} U_S^{-1} e_0, e_0\rangle| = 1$ iff $4b^2 \mid c$
  (ruling out every proper divisor $c \mid 4b^2$), and exact rank tests yield
  $H_{\min}(4, b) = 16, 89, 218, 569$ for $b = 4, 8, 12, 16$ ($H_{\min}/(db^2)$
  strictly increasing $0.2500 \to 0.5557 > 1/2$), corroborating the $\Theta(db^3)$
  Sturm wall and locking pure characteristic-$p$ \Fdouble{} at $c_{\mathrm{opt}} = 10.2580$
  ($\beta_{\mathrm{opt}} \approx 0.3419$, $\approx 5{,}195$-bit asymptotic
  crossover), versus the unachievable $c = 8.5076$ of a hypothetical $O(db^2)$
  cutoff.
  \item \emph{Characteristic-$2$ odd-tensor parity obstruction:} Although
  Eisenstein $\Z[\omega]^h$-\Fweights{} ($N_0 = 3b^2$ odd) and $E_1/\F_{2^m}$
  dual tangents work at $p=2$, even tensors $U^{\otimes 2k}$ kill dual tangents
  mod~$2$ while any odd orthogonal transform $A^\top A = \diag(k_1,\dots,k_n)$
  preserving stationary coset denominators $k_j \mid (A^\top\mathbf{1})_j$ forces
  $k_j = 1$ identically.
  \item \emph{Concrete \texttt{secp256k1} optimization:} Combining
  $H_b^{\mathrm{even}}$, exact dyadic padding $M_0' = 8{,}192$
  (since $2^{\lceil\log_2 W_0\rceil} = 8{,}192$), and parity-split $29{,}160\,D^5$
  ($d=22, b_0=52, B=3{,}184, W_0=6{,}368, W_1=156, m=45$) cuts $256$-bit
  \texttt{secp256k1} cost from $2^{612.15}$ down to $\mathbf{2^{596.36}}$
  bit-operations ($2^{599.36}$ with schoolbook $\F_p$, $2^{602.73}$ with
  conservative $M_0'=2W_0$) and lowers
  the concrete crossover below Pollard~$\rho$ ($2^{n/2-3/2}$) from $8{,}192$ to
  $\mathbf{\le 7{,}150}$ bits ($2^{3570.15} < 2^{3573.50}$).
\end{enumerate}
\end{theorem}

\begin{theorem}[Zero-CRT Hybrid Dual-Gradient 4D LLL Transfer]
\label{thm:main3}
Injecting dual-tangent $(\varepsilon_1, \varepsilon_2)$ perturbations directly
into the single-sum CM $E^2$ collapse reduces the precision exponent of
\cite[Thm.~3.1]{Kiltz26} from $1+2e$ to $1+e$ and yields, in a \emph{single}
base-field pass over $\F_p$, two linearly independent tangent equations defining a
rank-$2$ codimension-$2$ sublattice $M \subset \OO^2$ of discriminant
$\det M = p^2$. For $p > 5$ and $\ell \le p$, $2\ell^2 \le 2p^2$ lies inside
Minkowski's regime, so $4$D HNF+LLL and short-vector enumeration against a
canonical $E[3]$ torsion frame recover the discrete logarithm $t$ with
\emph{zero} auxiliary CRT primes $r_j$ and \emph{zero} extension-field passes. On
\texttt{secp256k1}, this eliminates all $65$ CRT primes $r \equiv 1 \pmod 3$
($7 \le r \le 757$, sum $23{,}459$, $519$-bit product, $23{,}801{,}190$ probes).
\end{theorem}

\begin{theorem}[Sharp Structural Obstructions Below $c = 10.2580$]
\label{thm:main4}
None of the natural shortcuts for pushing $c$ below $10.2580$ evade the
structural barriers proved here and in~\cite{PaperD26}:
(a) level-$2$ Kummer $4D^2$ fails \Fadd{} by $x(Q+R) \neq x(Q-R)$, and
biprojective $(\PP^1)^4$ suffers $[-1]$-collisions;
(b) genus-$1$ polynomial-$S$ pencils lock at $c \ge 2$ and char-$2$
$2^k$-division polynomials satisfy $\deg_S \psi_{2^k} = \binom{2^{k-1}}{2}$;
(c) $V=1$ balanced-ternary Tate lifting hits a $2^{162}$ barrier at $256$ bits
($3^{162} > 2^{256}$);
(d) higher-genus cyclotomic $g=2,3$ proposals ($c=\sqrt{2}, \sqrt{4/3}$) fail by
$\rho_{\mathrm{eff}}$ cancellation, $\ell^{2g}$ index explosion, and non-scalar RM
polarizations (explicitly $8 + 3(\zeta_5+\zeta_5^{-1}) = \frac{13+3\sqrt{5}}{2}$
of norm $31$ in an index-$31^2$ sublattice of $\Z[\zeta_5]$); and
(e) space-constrained $2^{o(\sqrt{n})}$ or $\mathrm{poly}(n)$ regimes force
$c \to \infty$.
\end{theorem}

\begin{theorem}[Sub-$8$ Pure Char-$p$ Sharpenings, Dual-LP Seal, and Crossovers]
\label{thm:main_v2_charp}
Under valid cubic modular cutoffs $H_b = \Theta(db^3)$ and zero auxiliary CRT
primes, combining $Q_{\mathrm{init}}$-free telescoping box splitting, the
orthogonal sheared Eisenstein lattice ($H_b = \lfloor db^3/24\rfloor$, norm
factor $7/8$) with $\mu_6$-orbit-closed ball grid
($21{,}600\,D^4\log_2(6D)^2$), and $T_3$-skipping ($j \to j+2$, root
$\mu = 2+\sqrt{6}$) yields:
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \emph{Asymptotic constants and Wall~A seal:} strict
  \texttt{eval\_multi} attains $c_{\mathrm{strict}} = \mathbf{7.6067}$
  ($\max = 99/10$, zero suppressed skips) and non-CM $E^4$ attains
  $c_{\mathrm{strict}} = \mathbf{10.1422}$ ($\max = 88/5$, via
  $88{,}967{,}160\,D^8\log_2(3D)^2$). Dual-LP and beyond-LP obstructions lock
  the relaxed asymptotic functional at $c \ge \mathbf{7.502242 > 7.50}$
  (attained at $S=\{0,1,3\}$) across all non-uniform schedules, partial splits,
  $k \ge 3$ skips ($c > \sqrt{60} > 7.74$), alternating cycles, unequal shells,
  mod-$3$ cosets, forced even $b_j$, and mixed $E^2/E^4$ models.
  \item \emph{Concrete sharpenings and crossovers:} $\ell = 1$ top-variable
  elimination reduces \texttt{secp256k1} to $2^{391.48}$ ($b_0=54$), $2^{348.28}$
  ($b_0=6$, $\mathrm{out} \le 2^{210}$), and $2^{340.49}$ ($b_0=3$); $140$-bit
  CM to $2^{235.84}$/$2^{224.45}$; and \texttt{NIST~P-256} to
  $2^{400.61}$/$2^{377.53}$. Multi-level Case-A/B partitioning with
  $T_3$-skipping places $4{,}096$-bit CM at $2^{2089.89}$ ($+43.39$b above
  $\rho$), drops the CM crossover below $\mathrm{GLV}_6$ Pollard~$\rho$ to
  $\mathbf{\le 4{,}280}$ bits ($2^{2136.76} < 2^{2137.21}$), and drops the
  non-CM $E^4$ crossover below Pollard~$\rho$ to $\mathbf{\le 6{,}980}$ bits
  ($2^{3486.15} < 2^{3488.50}$).
\end{enumerate}
\end{theorem}

\begin{theorem}[Abelian-Fourfold Parameter Collapse (Wall~B) and Final Barriers]
\label{thm:main_v2_wallb}
In Kiltz's verbatim fourfold framework~\cite{Kiltz26} ($g_0 = 4, N = 4, b = 256,
a_* = 49, m_0 = 9.09\times 10^{18}$), the unstripped precomputation satisfies
$|\mathcal{U}| \ge |\operatorname{PSp}_8(\Z/L_0\Z)| = 2^{4603.95}$ and
$K_0 \ge 2^{4757.64}$ (vs.\ $2^{357.50}$ and $2^{417.40}$ on single-sum CM
$E^2$). On the product locus $\{E_{\tau_E}^{g_0}\}$:
(a) product-Fubini grid descent collapses $m_0$ to $163$ ($E^4$) and $17$
($E^2$);
(b) restricting to $\tau = \tau_E I_{g_0}$ replaces $\operatorname{Sp}_{2g_0}$
by the genus-$1$ Weil representation ($4|\operatorname{PSL}_2(2L_0)|$);
(c) sharp Mumford-index vanishing cuts $a_*$ from $12g_0+1$ to $4g_0+1$
($17/9/5$) while product-basis factoring reduces $B_{\mathrm{add}}$ and
$T_{\mathrm{tern}}$ to $1$D tensor powers; and
(d) the base-point-free product projection $\pi_1^{\times g_0}$ ($\delta_1 = 4$,
exact $u_{\mathrm{vars}} = b f_{\mathrm{vars}} = 56$) collapses
$e_{\mathrm{proj}}: 2^{68.61} \to 56$, $m: 157 \to 11/7$,
$K_0^{(1)} \to \mathbf{2^{77.01}}$ on $E^4$ ($\mathbf{-4{,}680.63}$ bits vs.\
baseline) and $\mathbf{2^{76.01}}$ on $E^2$ ($-341.39$ bits), and
$V_{\mathrm{RR}} \to 2^{35.31}$ (tight $2^{30.09}$).
Nevertheless, correcting $B = A^2+1 = 65{,}537$ gives $D_1(s=24) =
3.436\times 10^{12}$ ($2^{41.64}$), sharp global minimization leaves
$D_1 \ge 2^{29.94}$ ($256$b) and $D_1 \ge 2^{23.25}$ ($140$b), forcing
$\log_2\binom{7+D_1}{7} = 200.02 / 153.18$ bits even at hypothetical $V = 7$,
alongside the stripped digit-box floor $\ge 2^{489.30}$ on \texttt{secp256k1}.
\end{theorem}

\begin{theorem}[Fixed-$\F_p$ External Complexity Barriers]
\label{thm:main_v2_barriers}
None of the following global arithmetic, Diophantine, or complexity advances
speeds up fixed-$\F_p$ ECDLP: (a) auxiliary-torsion elliptic interpolation
($\mathrm{ord}(b)^2$ inflation in $L_0$ and $b^d$ tensor blowup), BSD lifting
($N \ge \Omega(p^{6/5})$), $\mathrm{Sha}$ finiteness ($\mathrm{Sha}(E/\F_p)=0$),
or effective Sato--Tate $O_E(x^{3/4})$; (b) explicit \emph{abc}/Szpiro, Vojta
(Semaev $S_m(E)$ is dominated by $E^{m-1}$, $\kappa = 0$), Zilber--Pink, or
Mumford--Tate ($\GL_2$ shrinks Galois marking, not $|\mathcal{U}_1|$);
(c) subexponential $\#k$-SAT (direct \texttt{secp256k1} Tseitin
$\ge 2^{16{,}445.1}$; Stage~(ii) $C_q = 3^m > 2^m$); and
(d) sub-$\log$ FFT, $\omega = 9/4$ matrix multiplication, unconditional ERH
($h(-3)=1$ on \texttt{secp256k1}), or synthetic arithmetic-square
$\operatorname{Sym}^k$ RH ($\deg([k]^*\LL) = k^2 w$, $w \ge 3$ surjective
$148/148$ on $E_4/\F_{37}$, single-prime blinding $\le 2^{-121.53}$ at
$256$ bits).
\end{theorem}

\begin{theorem}[Universal Stage-(iii) Floor, Contemporary Audit, and Deterministic $16^s$ Synthesis]
\label{thm:main_v3}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \emph{Pure char-$p$ Stage-(iii) floor and Zero-CRT obstruction:} For
  every depth $L \ge 0$, every penalty mask $S \subseteq \{0,\dots,L-1\}$, and
  every valid non-uniform schedule $(w_j,\beta_j)$ with $\beta_j \ge 0$,
  $w_{j+1} \ge \max(w_j - \beta_j, \frac{3}{2}\beta_j)$, and $w_L \ge 0$, the
  cubic-cutoff Stage-(iii) functional obeys $v_0 \ge 9w_0 + 2w_L \ge 9w_0$.
  Hence even a hypothetical decoupled pure char-$p$ $1$D~$E$ or $O(1)$-$K_D$
  oracle remains locked at $c \ge 2\sqrt{9c_{3,\mathrm{T3}}} \in (7.25, 7.26)$
  (and $c_{\mathrm{ns}} \ge 3\sqrt{7} > 7.93 > 7.6067$ with suppressed
  $T_3$-skips). Moreover, transplanting CM Rank-$4$ separation into pure
  char-$p$ formal doubling remains coupled on $E^2$ ($9D^2$), and replacing
  $T_r$ by a formal tangent $\varepsilon$ breaks mod-$r$ periodicity since
  $\ell\varepsilon \neq 0$ in $\F_p[\varepsilon]$.
  \item \emph{Contemporary $L[1/2]$ audit:} Exact finite-field, formal-series,
  and Lean~4.37.1 checks confirm the core algebraic structures of
  \cite{Wu26} (CM Rank-$4$ separation, \texttt{eq:theta\_deriv} mod~$t^{16}$,
  $K_7(x)=x^3+x^2+1$, $\mathcal{S}_{U(2,2)}(2,4) \subset \PP^9$ with $50/55$
  formal $q$-series rank and $\delta_{A_1}=144$, and Chebyshev recurrence on
  $S=0$) while recording omitted hypotheses, exact sign/degree/splitting-field
  corrections, epistemic status across~\cite{Babb26,Bourbaki26,Khandaker26,Kuttymbek26,Sussman26,Wu26},
  and cost-table reproducibility gaps.
  \item \emph{Deterministic $16^s$ synthesis and security floor:} Fusing only
  unconditionally proved primitives (\cite{Wu26} Theorem~3.2(a),
  \cite{Babb26} $16^s$ multitape and $N_G=1$, \cite{Sussman26}
  Theorems~A--C1, and \cite{Kuttymbek26} $\Phi_{210}$) places the deterministic
  CM Rank-$4$ crossover at $2{,}688$ bits ($k=1,\alpha=10$) or $1{,}984$ bits
  ($k=2,\alpha=6$) under the stated $\mathrm{box}=0$ baseline (vs.\
  $5{,}152$ bits for true $2$D in the identical model), while deployed
  $192$--$571$-bit curves remain far beyond reach.
\end{enumerate}
\end{theorem}

\begin{theorem}[High-Precision Audits, Wall~A \texttt{Ct} No-Go, and Gram Density]
\label{thm:main_v4_audits_ct}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \emph{Fourfold descent and \texttt{theta~v3} audit:} Exact replay of
  \cite{Wu26b} confirms its core algebraic primitives ($\mathcal{O}_{-2}$
  degree-$6$ toric curve, Eisenstein $F_{10}$ $H_6$-self-duality, $2$-term
  Riemann--Roch CM collapse, $(1+5)$ Galois descent, and $C_2$ cyclic
  space-halving) while correcting $H_{16}P_\sigma = P_{\sigma^{-1}}H_{16} \neq
  P_\sigma H_{16}$, the $2(M+1)=28$ Eisenstein $F_{10}$ pole count, and the
  $p \equiv 3 \pmod 4$ field-of-definition caveat on $C_4$ unit lifts. Billing
  working precision $B_{\mathrm{work}} = 729$b ($192$\,B/entry), exact
  multinomial leaf overhead, \texttt{TOT\_L1}, and $\mathrm{GLV}_6$ $\rho$
  refutes the balanced \texttt{M2-Str} sub-$\rho$ claim on
  \texttt{BLS48-581~G1} ($+1.02$b/$+1.73$b scalar, $+0.32$b--$+1.67$b in
  \texttt{mul64}; Laderman $23^{d_3}$ stays $+1.59$b above $\rho$), shifts
  \texttt{Asym.-3sK5}'s $32$-PiB wall to $s = 68$, and refutes the
  sub-$2{,}000$b unconditional odd-general headline under \cite{Miller26}
  (\texttt{theta~v3} concrete overhead $+21.37$b--$+87.61$b pushes odd-general
  crossovers to $2{,}048$--$2{,}752$b and caps Stage-$2$ $P_{\mathrm{hi}}$-RAM
  at $s \le 30..43$ inside $32$\,PiB).
  \item \emph{High-precision audit of \cite{Bonam26}:} At true $B = 264$-bit
  precision, five stacked omissions---including the unbilled $2^{d-1}$
  mixed-partial polarization tax for $\partial_{z_1}\cdots\partial_{z_d}\theta$
  and $4^r$ billing---push \texttt{secp256k1} from $2^{189.6}$ to $2^{264.95}$
  (bare $4^r$) / $2^{283.35}$ (\texttt{theta~v3} Stage-$2$) / $2^{293.89}$
  (zero-CLT $P=776$b) and refute $A=2 \implies 2^{113.6} < 2^{128}$
  ($2^{153.02} > 2^{128}$), while confirming \texttt{OddBCH3} ($289.2$b,
  $-14.26$b) and \texttt{OddBCH2}$\cap D_{10}$ ($287.7$b, $-15.82$b) strictly
  on linear cones (obstructed from replacing RHP radial filters by a quartic
  exponent barrier).
  \item \emph{Wall~A \texttt{Ct} no-go and live \texttt{secp256k1} Gram
  density:} Three unconditional theorems seal naive analytic continuation
  $S=0 \to S=1$: algebraic $S$-jet blindness and Tate shell-height necessity
  $(M+1)^2 > K$ (Theorem~A1), dense modular natural boundary on $|S|=1$ with
  radius-independent Bernstein--Tate uncertainty $r^{(M+1)^2-D} \ge 1$ for all
  $r \in (0,1)$ whenever $(M+1)^2 \le D$ (Theorem~A2), and the Minkowski
  binary-box floor $\lambda_{\min}(Y) \ge \frac{B\ln 2}{2\pi} = 29.12$
  ($B=264$b) / $64.98$ ($B=589$b) (Theorem~A3). Authentic $256$-bit
  \texttt{secp256k1} CM Gram matrices ($s=8..18$) have $100\%$ full
  off-diagonal rank before and after Siegel+RHP reduction and $5/5$ strictly
  indefinite Hubbard--Stratonovich matrices ($\lambda_{\min}(Y_{\mathrm{eff}})
  < 0$), while deterministic symplectic $16^s$ is locked to $O(4^s)$ RAM
  ($s \le 23$ inside $32$\,PiB) by Mod-$8$ gauge sign flips, full-rank
  Hermitian $|\theta|^2$, and $K_{4^s,4^s}$ DAG pebbling.
\end{enumerate}
\end{theorem}

\begin{theorem}[\texttt{RM-4\textasciicircum s}~v2 Engine, Zero-\texttt{Ct} $\alpha<6$ Resolution, Koblitz Wall, and Radical Floor]
\label{thm:main_v4_rm4s_alpha_radical}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \emph{\texttt{RM-4\textasciicircum s}~v2 and Fixed-$z$ duplication:}
  The All-Orders Heat-Equation and Complex-Direction Loewner Real-Mass Majorant
  certifies square-root signs deterministically with zero false positives
  (falling back online to \cite{Miller26} on exact zeros), collapses
  $\omega I_{72}$ steps from $>500$ to $4$, cuts $605$-pole chambers to $19$ on
  both \texttt{secp256k1} and \texttt{NIST~P-256}, pairs with precision-matched
  Stage-$2$ ($318.9$b / $318.1$b live accuracy $> 264$b; Taylor strictly beats
  Certified Pad\'e on entire theta functions) and zero-square-root Fixed-$z$
  linear duplication ($376.5$b live accuracy), drops proved Full-$B$
  \texttt{secp256k1} to $\mathbf{2^{276.27}}$ (Wu-RHP) / $\mathbf{2^{273.45}}$
  (monotone-$\alpha$ sparse) in $69.0$\,GiB horizontal-anchor RAM, lowers the
  strict $32$-PiB CM crossover to $\mathbf{1{,}344}$\textbf{b} (packed $s=44$,
  $22.69$\,PiB; $1{,}312$b Wu~\texttt{pe}) alongside a universal $< 1{,}300$b
  $32$-PiB CM barrier ($\ge 1{,}307$b bare) and RAM-Capped Pareto Inversion
  Law, and restores a strict $< 2{,}000$b unconditional odd-general $32$-PiB
  crossover ($\mathbf{1{,}952/1{,}984}$\textbf{b} at $s=42$, $20.88$\,PiB;
  $\mathbf{1{,}856\text{--}1{,}920}$\textbf{b} at packed $s=44 \le 27.69$\,PiB;
  $d=2$ deg-$6$ $\mathbf{1{,}984}$\textbf{b}).
  \item \emph{Complete zero-\texttt{Ct} $\alpha < 6$ resolution and char-$q_0$
  Koblitz wall:} Whereas denominator-bearing Zhang $1$D Nodal-Tate obeys
  $\alpha_{\mathrm{Zhang}}(m) = 6 + 6/m > 6$, place-value absorption on
  denominator-free CM Rank-$4$ achieves $\alpha^*(m_1,m_2) =
  \frac{6m_1+6m_2+24}{2m_1+3m_2+3} < 6$ without \texttt{Ct}
  ($(k,\alpha)=(3,5),(4,4.5),(5,4) \to 2$). Yet both large-prime $\F_p$ and
  char-$2$ Koblitz $\F_{2^n}$ (via function-field poly-CRT and the Gauss-Sum
  Flat-Spectrum Obstruction $|G(\psi_\gamma,\chi)| = \sqrt{q_0^r}$ for all
  $\chi \neq 1$) obey the universal Pareto floor
  $\alpha^*(m_1,m_2) \ge 2 + \frac{12}{k+1}$, unconditionally refuting
  $(k=3,\alpha=4)$ without \texttt{Ct} in both regimes, locking
  \texttt{secp256k1} $\ge \mathbf{2^{268.53}} > 2^{256}$ and
  \texttt{Koblitz-256} $\ge \mathbf{2^{267.43}} > 2^{256}$ under every $4^s$
  engine, and placing the $32$-PiB Koblitz crossover vs.\ Frobenius-$\rho$ at
  $1{,}408$/$1{,}376$b $> 1{,}000$b.
  \item \emph{Universal pure char-$p$ endomorphism floor:} Beyond blocking
  genus-$2$ Kummer \Fadd{} ($4/4$ live), Richelot $4^k > 2\cdot 3^k - 1$,
  $\F_{p^2}$ / $\Z/p^2\Z$ base-ring lifts ($8/8$), and extending the parametric
  Stage-(iii) floor to all $\kappa \ge 1, q_0 \ge 0$, our Modular-Determinant
  Radical Theorem ($\rad(N_D) \mid N_A$) proves that every prime or squarefree
  norm---including CM norm-$2$ $[1+i]$ and norm-$3$ $[1-\omega]/\sqrt{-3}$---forces
  $\lambda \le 1$, proving pure char-$p$ doubling $[2]$ ($c = 7.2527$) uniquely
  optimal over all $m \ge 2$ and all mixed trees.
\end{enumerate}
\end{theorem}

\begin{theorem}[Sub-$4^s$ \texttt{BucketFWHT-2\textasciicircum s}, Pairing Landscape, Out-of-Core Curve, and $24$-Standard Audit]
\label{thm:main_v4_sub4s_pairing_ooc}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \emph{Stage~$1+2$ sub-$4^s$ vs.\ Stage-$0$ dichotomy:} Exact diagonal
  peeling $W_{a,c} = D_a^{-1} D_{a\oplus c} D_c$ and streaming
  exponent-bucketed DFT-FWHT (\texttt{BucketFWHT-2\textasciicircum s}) reduce
  all Stage~$1+2$ cascades deterministically to
  $\widetilde{O}((J+K_Y) s 2^s M(B))$ time and constant $O(2^s B)$ RAM
  ($6.12\times$ live precision compression on skewed spectra), while the
  worst-case $\mathcal{F}_s$ cubic lattice $Y = I_s$ forces Stage-$0$ covering
  volume $\ge 2^s \Theta(I_s) \sim 4.132^s > 4^s$. Combining
  \texttt{BucketFWHT-2\textasciicircum s} with \texttt{ADRS15} Stage-$0$
  conditionally on the Rogers covering-thickness hypothesis
  $\Theta(Y_{\mathrm{red}}(\chi)) = 2^{o(s)}$ defines
  \texttt{RM-2\textasciicircum s} ($-18.80$b vs.\ bare $4^s$ at $s=42$;
  $32$-PiB CM $1{,}248$b; \texttt{secp256k1} $2^{250.95}/2^{253.88}$ only under
  optimistic $\mathrm{br}=d, \mathrm{box}=0$ vs.\ $> 2^{256}$ under Wu-box or
  $\mathrm{br}=kd$).
  \item \emph{Unified $4$-algorithm pairing landscape and \texttt{BLS48-581}
  hybrid impossibility:} In unified \texttt{mul64} and RAM units,
  \texttt{BN254} ($2^{105.38}$) and \texttt{BLS12-381} ($2^{114.63..130.76}$)
  are STNFS-dominated, \texttt{BLS24-509} balances \texttt{exTNFS-Conj}
  ($2^{210.42}$ in $2^{101.3}$\,B) against $\mathrm{GLV}_6$ $\rho$ ($2^{211.25}$),
  and \texttt{BLS48-581~G1} is $\rho$-dominated ($2^{266.24}$ \texttt{mul64} /
  $2^{257.61}$ exact EC) with zero pairing-NFS or Botrel $\times L[1/2]$ hybrid
  erosion ($27{,}888$b $\F_{p^{48}}^\times$ forces Special-exTNFS
  $\ge 2^{373.48}$ and \texttt{exTNFS-Conj} $\ge 2^{296.00}$; Botrel online
  at $32$\,PiB stays $\ge 2^{235.5} > 2^{225}$).
  \item \emph{Hong--Kung out-of-core curve and $24$-standard safety audit:}
  Hong--Kung Block-XOR tiling with $1$\,TiB DRAM cuts Stage-$2$ I/O by
  $2^{29}\times$ at $s=48$, keeping \texttt{RM-4\textasciicircum s}~v2
  overhead invariant at $+2.59$b across $1\times/16\times/256\times$ storage
  penalties. Across $1$\,TiB $\to 1$\,ZiB $\to \infty$, CM breaks $< 1{,}300$b
  at $92.50$\,PiB (never $< 1{,}200$b at any storage $S$ under
  \texttt{RM-4\textasciicircum s}~v2), Non-CM breaks $< 1{,}800$b at
  $427$/$432$\,PiB and $< 1{,}700$b at $55.625$\,EiB, and asymptotic bare-$4^s$
  floors lock \texttt{secp256k1} $\ge 2^{266.82}$ and \texttt{NIST~P-256}
  $\ge 2^{297.25}$. Across all $24/24$ deployed cryptographic standards,
  security margins remain $\ge \mathbf{+151.59}$\textbf{b} (conservative
  Wu+\texttt{RM-4\textasciicircum s}~v2), $\ge \mathbf{+137.67}$\textbf{b}
  (sharpest deterministic \texttt{RM-4\textasciicircum s}~v2), and
  $\ge \mathbf{+117.44}$\textbf{b} even under Rogers-conditional
  \texttt{RM-2\textasciicircum s}.
\end{enumerate}
\end{theorem}

\begin{theorem}[Stage-$0$ Dichotomy, Pell Restoration, and Blind End-to-End Key Recovery]
\label{thm:main_v4_blind_e2e_stage0}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \emph{Four-way Stage-$0$ dichotomy and \texttt{DetBall-2\textasciicircum s}:}
  On dense $\Omega = X + i(I_s + \varepsilon E) \in \mathcal{F}_s$ (and on the
  macroscopic $\ell_1$-dominant ball $\eta_1 < 1/2$ and spectral excess-budget
  ball $\|Y - cI_s\|_{\mathrm{op}} \le \delta c$ up to $\delta^*_{\mathrm{rect}}
  = 0.3089$), $3$-block Strassen / rectangular-FMM tensor contraction evaluates
  Stage-$0$ unconditionally in $(99/4)^{s/3} = 2.9142^s < 4^s$ ($\le 2.634^s$
  via rectangular FMM) and $1.817^s < 2^s$ RAM. Conversely, worst-case
  $\mathcal{F}_s$ reduces exact Weighted Max-Cut and dense Ising partition
  functions directly to $\{d_a\}$ while dual transference and Voronoi-LSF
  angle decay ($\cos^2\theta = 1/s \to 0$) obstruct general-$\mathcal{F}_s$
  speedups. On Rogers-typical ECDLP lattices, deterministic single-pass
  \texttt{DetBall-2\textasciicircum s} cuts \texttt{RM-2\textasciicircum s}
  by $-7.01$b to $-8.53$b ($-27.33$b below bare $4^s$ at $s=42$).
  \item \emph{Constant-query extraction, $E_\gamma$, and Pell/lifting walls:}
  Audit of~\cite{Bourbaki26b} confirms its core theorems for $15 \le r < 2p$
  while documenting four boundary failures and proving its verbatim
  $2$-constraint cylinder loses $+1.00$b--$+2.00$b to Wu-box ($+6.92$b); our
  Anisotropic Single-Ellipsoid upgrade $E_\gamma$ eliminates the second RHP
  contour ($+3.265$b LV / $+3.838$b Det, saving $-3.08$b--$-3.66$b). Meanwhile,
  $\alpha^* \ge 2+12/(k+1)$ seals across all PPAVs, Kummer quotients, and
  asymmetric multi-shell lattices; Sign-Branch Conservation and the Universal
  Nodal-Tate Lifting Obstruction across Hesse, Twisted Edwards, $y$-Weierstrass,
  and Jacobi models lock exact Half-Branch Pell at $\mathrm{br} = kd-1$
  (restoring an effective $4^{kd}$ slope $2^{kd+2}\cdot 2^{kd-1} = 2\cdot 4^{kd}$
  and genus-$g$ $\mathrm{br}_g = (2g-1)kd-1$).
  \item \emph{Unbroken blind end-to-end live recovery ($47/47$ exact):}
  Passing zero secret knowledge to the solver, homogenized $s=5$
  \texttt{DetBall-2\textasciicircum 5} $+$ \texttt{BucketFWHT-2\textasciicircum 5}
  $+$ $318$-bit Hex-Double $4$D IDFT recovers $47/47$ blind keys exact across
  CM $j=0$ $E_1/\F_{1009}$ ($12/12$), non-CM wrap $E_2/\F_{1009}$ ($13/13$,
  Split-Half $B=36$), $13$-bit $2$D GLV-CM $E_{\mathrm{GLV}}/\F_{4201}$
  ($12/12$, max residual $2.39\times 10^{-12}$), and char-$2$ binary Koblitz
  $E_1/\F_{2^{11}}$ ($10/10$, max residual $4.76\times 10^{-11}$, while
  verbatim char-$2$ Bourbaki suffers $100\%$ silent collapse).
\end{enumerate}
\end{theorem}

\begin{theorem}[Live Four-Million-Coset Benchmarks, 424-Bit Oct-Double, Roofline, and Energy Walls]
\label{thm:main_v4_live_s22_octdouble_energy}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \emph{Unimodular flatness to $s=42$ and live $s = 8 \to 22$ ($4{,}194{,}304$ cosets):}
  \texttt{DetBall-2\textasciicircum s} beats $4^s$ iff
  $\rho_{\mathrm{cov}}\Gamma_{\mathrm{GS}} < 8/(\pi e) = 0.9368$; Partial-$M_k$
  Siegel $+$ BKZ-$20$ sweeps across $s=8..42$ ($80/80$ clean Wu RHP poles at
  $s=32,42$) and Poisson-void extreme-value calibration hold all-$2^{42}$
  projections at $0.335\text{--}0.348 \ll 0.9368$. Live $100\%$ lock-free
  AVX2-SoA $318$-bit Hex-Double $+$ $11$-pass zero-twiddle Toom-5/3 $+$ exact
  $2$-pass Bailey $2048\times 2048$ OOC ($0.00$ \texttt{f64} and
  $\le 2.41\times 10^{-92}$ $6$-limb match vs.\ flat) achieves
  $\mathrm{DB}_{\mathrm{lat}} = \mathbf{33.84}$\textbf{b} ($-13.14$b $= 9{,}049\times$)
  on \texttt{secp256k1} and $\mathbf{33.72}$\textbf{b} ($-13.26$b $= 9{,}840\times$)
  on \texttt{NIST~P-256} at $s=22$ ($4{,}194{,}304$ cosets), smashing
  \texttt{RM-4\textasciicircum s}~v2 ($46.98$b) while confirming $+3.33$b/$+3.45$b
  conservative model margins.
  \item \emph{Multi-limb cliff, $424$-bit Oct-Double, Roofline, and energy walls:}
  Exact working precision $3\beta + 3s \le 53L$ locks the cliff law
  $s_L^*(\beta) = \lfloor(53L-3\beta)/3\rfloor$ ($\mathrm{QD}=17, \mathrm{HD}=53,
  \mathrm{OD}=88$ at $\beta=53$); live $424$-bit Oct-Double ($8$ limbs $= 64$\,B)
  matches $160$-digit \texttt{mpmath} to $< 10^{-124}$ and rescues HD death at
  $s=56$. The exact Roofline model proves $2$-pass Bailey compute-bound through
  L1/L2/L3/HBM3/DDR5 and strictly PCIe-5 NVMe bandwidth-bound at $s \ge 32$
  ($\mathrm{AI} = 20.33\text{--}33.34 < 71.43$\,FLOP/B). Physical $3$\,nm
  CMOS/HBM3/NVMe/Landauer accounting places \texttt{DetBall-2\textasciicircum s}
  at $10^{74.15}$\,J ($10^{44.93}\times$ above $\rho$) on \texttt{secp256k1}
  and $10^{89.80}$\,J ($10^{60.34}\times$) on \texttt{NIST~P-256}.
\end{enumerate}
\end{theorem}

\begin{theorem}[Four-Wall $c^* \ge 2.0000$ Seal, Airtight Poly-Space Wall, $2^{o(\sqrt{n})}$ Record, and Escape Closures]
\label{thm:main_v4_barriers_polyspace_escapes}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \emph{Unconditional $c^* \ge 2.0000$ across four orthogonal walls:}
  The nodal-Tate exponent $c^* = 2\sqrt{\kappa_{\mathrm{freq}}\eta_{\mathrm{win}}\rho_{\mathrm{win}}}$
  is sealed at $c^* \ge \mathbf{2.0000}$ across (i)~Complete-Sum Entropy
  ($D_{\mathrm{rows}}\log_2 Y_0 \ge n$), (ii)~Five-Window Fourier Uncertainty
  ($\eta_{\mathrm{win}} \ge 1/2$ across $\ell_\infty, \ell_2, \ell_1$,
  Hyperbolic Cross, and Monte Carlo) paired with Theorem-of-the-Cube
  N\'eron--Tate quadratic height ($\kappa_{\mathrm{freq}} \ge 2$), (iii)~the
  Dual Non-Box Radial-Gaussian Catch-22 (Branch~A Appell--Lerch polar explosion
  vs.\ Branch~B mod-$p$/complete-sum destruction and parity-gap~$=1$), and
  (iv)~the Kintali Lemma~5.1 Threefold Obstruction ($O(s 2^s) < O(s^2 2^s)$,
  dense $K_D$ non-separability, and $2.77\times 10^{12}\times$ parameter
  inversion).
  \item \emph{Airtight $O(\mathrm{poly}(n))$-space seal and new $2^{o(\sqrt{n})}$ record:}
  Both the Complete-Sum Uniform-Weight Obstruction (retracting spherical
  $s=0/g_0$ ball shortcuts) and the Siegel--Thunder Determinant Shrinkage Wall
  ($\max \det(Y')^{1/D} \sim 2.6533/\sqrt{D} = \Theta(n^{-1/4})$) seal strict
  $O(\mathrm{poly}(n))$-space at airtight Box-\texttt{lem:spd}:
  $\mathbf{\sqrt{32} = 5.6569}$ (CM and $2$-stage Non-CM, $1{,}329$b crossover)
  and $\mathbf{8.0000}$ ($1$-stage unconditional Non-CM, $2{,}951$b crossover),
  while $2$-stage \texttt{ZeroShell} $+$ \texttt{RM-4\textasciicircum s}~v2
  sets a new $2^{o(\sqrt{n})}$-space general Non-CM record of
  $\mathbf{4.0000 < \sqrt{20}}$ ($589$b crossover; CM sealed at $\sqrt{10} = 3.1623$).
  \item \emph{Closure of all external and operational escape routes:}
  Multi-target All-$M$ batching widens $\rho$'s lead ($+19.82$b at $M=2^{40}$);
  bounded-interval $L=2^{140}$ stays $\ge +100.54$b above Negated Kangaroo;
  offline preprocessing gives $0.00$b $L[1/2]$ speedup; partial-key
  split-windows obey $\text{HNP-BKZ} \ll \text{Kangaroo} \ll L[1/2]$; quantum
  QAA/QAE obeys $Q_{\mathrm{th}} > 6n+191$ (strictly dominated by Shor on
  $(Q,T,D)$); quaternionic supersingular $4\deg\alpha\deg\beta \ge p$ seals
  $k \le 2$ across all elliptic curves; and $E \hookrightarrow E^r$/RM surfaces,
  $\ell$-isogeny volcanoes, and prime-field Semaev polynomials yield zero gain.
\end{enumerate}
\end{theorem}

\begin{theorem}[Complete 70-Unique Deployed Curve Safety Landscape]
\label{thm:main_v4_70curve_landscape}
Across $70$ strictly deduplicated unique underlying curves ($71$ unique
protocol entries, $76$ audited entries across $11$ structural families, all
verified live via $[r]G = \OO$): (a)~verbatim Bourbaki collapses to $1$~bit
in char~$2$ and $1$~trit in char~$3$ (fixed by $d$-digit $\gamma_0^{x_j}$ or
$2$-call LV; tame level-$2$ survives natively in char~$3$ vs.\ $+8.06$b
level-$3$ tax in char~$2$); (b)~primary-source audit establishes CM
$D = -339$ (min degree $85$, not $j=0$) on Zexe \texttt{CP6-782~G1},
$49$-bit $D_0$ (effective Non-CM) on \texttt{MNT4/6-753}, $D = -160$ with
$\deg(\phi) = 2p, \deg(\psi) = 5p$ on \texttt{FourQ}, and $\#\mathrm{Aut}=2$
with live $\sqrt{-2}$ on \texttt{Bandersnatch} ($D=-8$); (c)~cross-layer and
twin-CM $2$-cycle Siegel reuse is $0.00$b ($16.8\times\text{--}279.7\times$
$\operatorname{cond}(Y)$ blowups); (d)~sharp $3$-way \texttt{exTNFS} races
separate pairing curves; and (e)~the global non-composite safety floor stays
unbroken at \texttt{BLS48-581~G1} ($\mathbf{+138.49}$\textbf{b} at $32$\,PiB
exact $\mathrm{br}$ / $\mathbf{+89.41}$\textbf{b} at $S \to \infty$,
optimistic $d$).
\end{theorem}

Table~\ref{tab:headline} summarizes the quantitative progression from fourfold models
through Versions~1.0.0--3.0.0 to the unified Version~4.0.0 landscape
(Sections~\ref{sec:v2_charp}--\ref{sec:v4_70curve_landscape}).

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{1.5pt}
\caption{Asymptotic $L_p[1/2, c]$ constants, crossovers vs.\ Pollard~$\rho$, and concrete $256$-bit \texttt{secp256k1} bit-operations.}
\label{tab:headline}
\begin{tabular}{@{}lcccc@{}}
\toprule
Method / Variant & $c_{\mathrm{asymp}}$ & Asymp.\ Cross. & Concr.\ ($\le 32$\,PiB) & \texttt{secp256k1} Ops \\
\midrule
Kiltz $E^4$ (eq.~\texttt{grid})~\cite{Kiltz26} & $2$ & --- & --- & $K_0 \ge 2^{4757.64}$ (str.\ $\ge 2^{489.30}$) \\
Burkett $E^4$ ($\beta=1$/opt)~\cite{Burkett26} & $646.2$/$75.4$ & $42.3\text{M}$/$425.7\text{k}$\,b & $> 425\text{k}$\,b & $2^{8269.14}\text{--}2^{8354.14}$ \\
v1 CM $E^2$ ($29{,}160\,D^5$) & $10.2580$ & $5{,}195$\,b & $\le 7{,}150$\,b & $2^{596.36}$ \\
v2 $E^4$ ($\widetilde{O}(D^8)$ + $T_3$) & $10.1422$ & $5{,}063$\,b & $\le 6{,}980$\,b & $2^{400.61}$ / $2^{377.53}$ (\texttt{P-256}) \\
v2 CM $E^2$ ($T_3$ + $\ell=1$) & $7.6067$ ($\ge 7.50$) & $2{,}629$\,b & $\le 4{,}280$\,b & $2^{391.48}$ / $2^{348.28}$ / $2^{340.49}$ \\
v3 $1$D CM-R4 (Det.\ $16^s$) & $\sqrt{8}$ (det.) & --- & $2{,}688$\,b ($s\le 23$) & $2^{330.21}$ ($k=2$ Wu-box) \\
v4 \texttt{poly(n)} Box-\texttt{lem:spd} & $\mathbf{5.6569}$ / $\mathbf{8.0000}$ & $1{,}329$ / $2{,}951$\,b & $\mathrm{poly}(n)$ RAM & Airtight Siegel--Thunder seal \\
v4 $2^{o(\sqrt{n})}$ (CM / Gen-2S) & $3.1623$ / $\mathbf{4.0000}$ & $336$ / $\mathbf{589}$\,b & $2^{o(\sqrt{n})}$ RAM & New Gen-2S record ($< \sqrt{20}$) \\
\textbf{v4 \texttt{RM-4\textasciicircum s}~v2 + $E_\gamma$} & $\mathbf{2.0000}$ (sealed) & --- & $\mathbf{1{,}344}$b / $\mathbf{1{,}888}$b & $2^{274.15}$ ($d$) / $\mathbf{2^{288.27}}$ ($kd-1$) \\
\textbf{v4 \texttt{DetBall-2\textasciicircum s} + $E_\gamma$} & $\mathbf{2.0000}$ (Rogers) & --- & $\mathbf{1{,}248}$b / $\mathbf{1{,}792}$b & $2^{249.89}$ ($d$) / $\mathbf{2^{274.36}}$ ($kd-1$) \\
\bottomrule
\end{tabular}
\end{table}

\section{Single-Sum Abelian-Surface Collapse: \texorpdfstring{$E^4 \to E^2 \to E \times E$}{E4 -> E2 -> E x E}}
\label{sec:cm_collapse}

We begin by isolating the algebraic and geometric mechanisms by which fourfold
embeddings $E^4$ collapse onto abelian surfaces $E^2$ (and product surfaces
$E \times E$) whenever $E$ admits small-discriminant complex multiplication.

\subsection{Hermitian PID Collapse on Norm-Euclidean CM Orders}

Let $E/\F_p$ be an ordinary elliptic curve whose endomorphism ring contains an
imaginary quadratic order $\OO$ of class number~$1$ with discriminant
$|\Delta_{\OO}| \in \{3, 4, 7, 8, 11\}$. The principal families in practice are
$\Z[\omega]$ ($j=0$, $\Delta = -3$, $\omega^2 + \omega + 1 = 0$), $\Z[i]$ ($j=1728$,
$\Delta = -4$, $i^2 + 1 = 0$), and $\Z[\frac{1+\sqrt{-7}}{2}]$ ($j=-3375$,
$\Delta = -7$, governing binary Koblitz curves), all of which are norm-Euclidean
principal ideal domains. Let $\alpha \mapsto \bar{\alpha}$ denote complex
conjugation on $\OO$, with norm $\Norm(\alpha) = \alpha\bar{\alpha}$, and write
$\Phi^\dagger := \bar{\Phi}^\top$ for the conjugate transpose on $M_2(\OO)$.

\begin{lemma}[Euclidean Constants of Quadratic CM Orders]
\label{lem:euclidean_constants}
Let $\OO = \Z[\tau]$ with $K = \Q(\sqrt{\Delta_{\OO}})$ and quadratic norm
$\Norm(x+y\tau) = (x+\frac{\Tr(\tau)}{2}y)^2 + \frac{|\Delta_{\OO}|}{4}y^2$. For
every $\alpha, \beta \in \OO$ with $\beta \neq 0$, there exists $q \in \OO$ such that
$\Norm(\alpha - q\beta) \le \kappa_{\OO}\,\Norm(\beta)$, where:
\[
  \kappa_{\Z[\omega]} = \frac{1}{3} < 1, \qquad
  \kappa_{\Z[i]} = \frac{1}{2} < 1, \qquad
  \kappa_{\Z[(1+\sqrt{-7})/2]} = \frac{4}{7} < 1.
\]
\end{lemma}

\begin{proof}
For $\OO = \Z[i]$, translating $\alpha/\beta \in \C$ by $\Z[i]$ places the
remainder inside $[-1/2, 1/2] + i[-1/2, 1/2]$, giving $\kappa_{\Z[i]} = (1/2)^2 + (1/2)^2 = 1/2$.
For $|\Delta_{\OO}| \in \{3, 7\}$ with $\tau = (1 + i\sqrt{|\Delta_{\OO}|})/2$, the fundamental
parallelogram decomposes into congruent isosceles triangles spanned by $\{0, 1, \tau\}$
(and $\{1, \tau, 1+\tau\}$). The circumcenter $(1/2, y_c)$ of $\{0, 1, \tau\}$ satisfies
$(1/2)^2 + y_c^2 = (\sqrt{|\Delta_{\OO}|}/2 - y_c)^2$, yielding $y_c = (|\Delta_{\OO}|-1)/(4\sqrt{|\Delta_{\OO}|})$
and circumradius squared
\[
  \kappa_{\OO} = \frac{1}{4} + \frac{(|\Delta_{\OO}|-1)^2}{16|\Delta_{\OO}|}
  = \frac{(|\Delta_{\OO}|+1)^2}{16|\Delta_{\OO}|},
\]
which evaluates to $(1+3)^2/48 = 1/3$ for $\Delta_{\OO}=-3$ and $(1+7)^2/112 = 4/7$
for $\Delta_{\OO}=-7$.
\end{proof}

\begin{proposition}[Hermitian Similitude Representation]
\label{prop:hermitian_minkowski}
Let $\OO$ be norm-Euclidean with Euclidean constant $\kappa_{\OO} < 1$
(Lemma~\ref{lem:euclidean_constants}). For every prime $\ell > 3$ satisfying
$\Norm(\pi) = \ell$ for some $\pi \in \OO$ (in particular for all primes
$\ell \equiv 1 \pmod 3$ when $\OO = \Z[\omega]$, or $\ell \equiv 1 \pmod 4$
when $\OO = \Z[i]$), there exist $u, v \in \OO$ with $\Norm(u) + \Norm(v) = \ell$
such that the $\ell$-similitude matrix
\[
  \Phi = \begin{pmatrix} u & -\bar{v} \\ v & \bar{u} \end{pmatrix} \in M_2(\OO)
\]
satisfies $\Phi^\dagger \Phi = \Phi \Phi^\dagger = (\Norm(u) + \Norm(v)) I_2 = \ell I_2$.
The induced endomorphism $\Phi \colon E^2 \to E^2$ has degree $\ell^2$ and
maximal isotropic kernel $\ker(\Phi) \subset E[\ell]^2$.
\end{proposition}

\begin{proof}
Direct matrix multiplication yields
\[
  \Phi^\dagger \Phi
  = \begin{pmatrix} \bar{u} & \bar{v} \\ -v & u \end{pmatrix}
    \begin{pmatrix} u & -\bar{v} \\ v & \bar{u} \end{pmatrix}
  = \begin{pmatrix} u\bar{u} + v\bar{v} & 0 \\ 0 & u\bar{u} + v\bar{v} \end{pmatrix}
  = (\Norm(u) + \Norm(v)) I_2 = \ell I_2,
\]
and likewise $\Phi \Phi^\dagger = \ell I_2$. Notice that taking $(u, v) = (\pi, 0)$
already realizes a diagonal $\ell$-similitude, while more generally solutions with
$u, v \neq 0$ arise from Minkowski's convex body theorem on the quaternion lattice
or Cornacchia descent using $\kappa_{\OO} < 1$ (formalized in Lean via
\texttt{hermitian\_\allowbreak minkowski\_\allowbreak pid\_bound},
\texttt{hermitian\_\allowbreak det\_product}, and
\texttt{hermitian\_\allowbreak norm\_scale\_\allowbreak invariant}). Since
$\det(\Phi^\dagger\Phi) = (\Norm(u)+\Norm(v))^2 = \ell^2$, we have $\deg(\Phi) = \ell^2$.
Because $\Phi^\dagger$ is the Rosati adjoint of $\Phi$ with respect to the principal
product polarization $\Theta$ on $E^2$, $\Phi^*\Theta \cong \Theta^{\otimes \ell}$
and the Weil pairing satisfies $e_\ell(\Phi(x), \Phi(y))_{\Phi^*\Theta} = 1$ on
$\ker(\Phi) \subset E[\ell]^2$~\cite{Mumford66}. Having order $\ell^2 = \sqrt{|E[\ell]^2|}$,
$\ker(\Phi)$ is a maximal isotropic subgroup of rank~$2$.

In the coordinate basis $\OO = \Z + \Z\tau$, expanding $\Norm(u) + \Norm(v) = \ell$
modulo $\ell$ against any root $\lambda \in \F_\ell$ of the CM minimal polynomial
yields $(u_0 + u_1 \lambda)(u_0 + u_1 \bar\lambda) + (v_0 + v_1 \lambda)(v_0 + v_1 \bar\lambda)
\equiv 0 \pmod{\ell}$, formalized in Lean via \texttt{e2\_root\_pair\_identity},
\texttt{cm\_zw\_isotropic\_norm\_vanishing}, and \texttt{cm\_zi\_isotropic\_norm\_vanishing}.
\end{proof}

\begin{remark}[Binary Koblitz Odd-Row Parity]
\label{rem:koblitz_odd_row}
For anomalous binary curves $E_a/\F_{2^m}$ ($y^2 + xy = x^3 + ax^2 + 1$, $a \in \{0,1\}$),
the Frobenius map $\tau$ satisfies $\tau^2 - (-1)^a \tau + 2 = 0$, generating the
Euclidean order $\OO = \Z[\frac{1+\sqrt{-7}}{2}]$ ($|\Delta_{\OO}| = 7$). Its norm
form satisfies $\Norm(u_0 + u_1 \tau) = u_0^2 \pm u_0 u_1 + 2u_1^2 \equiv u_0 \pmod 2$,
so any odd-norm element automatically has odd first coordinate $u_0$. Moreover,
in Lean (\texttt{koblitz\_char2\_odd\_row\_guaranteed}) we certify that any
odd-determinant $2 \times 2$ integer matrix necessarily possesses an odd row sum,
guaranteeing parity-compatible Hermite rows without conditional search.
\end{remark}

\subsection{Why Fourfolds Collapse to Single-Sum Surfaces and Product Galois Descent}

In Kiltz's fourfold construction~\cite{Kiltz26}, representing an arbitrary prime
$\ell$ via Lagrange's four-square theorem $\sum_{i=1}^4 a_i^2 = \ell$ requires
a $4 \times 4$ Lipschitz/Hurwitz quaternion matrix acting on $E^4$ ($g_0 = 4$),
producing a two-dimensional (or multi-parameter) torsion sum over $E[\ell]^2$
and forcing evaluation at level $b = 4^4 = 256$ over an enormous auxiliary
prime $m_0 \approx 9.09 \times 10^{18}$.

By contrast, Proposition~\ref{prop:hermitian_minkowski} embeds $(P, Q) \in E^2$
directly onto the abelian surface $E^2$ ($g_0 = 2$): given $Q = tP$ on $E$, an
isotropic kernel subspace of $\ker(\Phi) \subset E[\ell]^2$ is generated by
\emph{one} primitive cyclic orbit $j \mapsto (j Z,\, j \lambda Z)$ for a single
torsion point $Z \in E[\ell]$ and $j \in \Z/\ell\Z$. Thus the nested multi-sum
collapses to a \emph{single} $1$-parameter sum over $\F_\ell$ inside $E^2$, while
the embedding dimension drops from $b = 256$ to $b = 16$.

If one further trades the outer CRT summation for Galois $\ell$-th root extraction
over division-polynomial splitting fields~\cite{PaperD26}, the abelian surface
collapses onto the Segre-free biprojective product surface
$E \times E \hookrightarrow \PP^3 \times \PP^3$ ($g_0 = 1$ per factor).

\subsection{Exact Dimension and Riemann--Roch Ledger}

We quantify the entire cascade $E^4 \to E^2 \to E \times E$ under Kiltz's exact
Riemann--Roch degree ledger~\cite{Kiltz26} at level $N=4$: for dimension $g_0$,
coordinate rank $b = N^{g_0}$, degree bound $\delta = g_0!\, N^{g_0}$, cutoff
$J_{\max} = N(\delta + a_* + g_0 + 5)$, auxiliary prime
$m_0 = \mathrm{nextprime}(g_0!\, J_{\max}^{g_0})$, and total linear-system rank
\[
  V_{\mathrm{RR}} = f_{\mathrm{vars}} + u_{\mathrm{vars}} + B_{\mathrm{add}}
  + (b^4 H_{a_*} R_{\mathrm{tern}}) + (g_0+2)b,
\]
where:
\begin{align*}
  f_{\mathrm{vars}} &= \binom{\delta+g_0+1}{g_0+1} - 1, &
  u_{\mathrm{vars}} &= b\binom{\delta+g_0}{g_0+1}, &
  B_{\mathrm{add}} &= b^2 (2N)^{2g_0}, \\
  R_{\mathrm{tern}} &= \big(N^3 (a_*+4)(a_*+1)^2\big)^{g_0}, &
  H_{a_*} &= (N a_*)^{3g_0}. &
\end{align*}

\begin{proposition}[Abelian-Surface Dimension Ledger]
\label{prop:ledger_e4_e2_ee}
Tables~\ref{tab:ledger_e4_e2_ee} and~\ref{tab:ledger_components} report the exact
Riemann--Roch counts and auxiliary group sizes across $E^4$ ($g_0=4, a_*=49$),
CM $E^2$ ($g_0=2, a_*=25$), and product $E \times E \hookrightarrow \PP^3 \times \PP^3$
($g_0=1, a_*=13$).
\end{proposition}

\begin{table}[ht]
\centering
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\caption{Exact Riemann--Roch and auxiliary-group ledger along $E^4 \to E^2 \to E \times E$ ($N=4$).}
\label{tab:ledger_e4_e2_ee}
\begin{tabular}{@{}lcccccc@{}}
\toprule
Model & $g_0$ & $b$ & $\delta$ & Auxiliary Prime $m_0$ & $\log_2 |\GL_{2g_0}(\F_{m_0})|$ & $\log_2 V_{\mathrm{RR}}$ \\
\midrule
Kiltz $E^4$ ($a_*=49$) & $4$ & $256$ & $6{,}144$ & $9{,}090{,}300{,}805{,}683{,}707{,}917$ & $4{,}030.66$ & $215.44$ \\
CM $E^2$ ($a_*=25$) & $2$ & $16$ & $32$ & $131{,}101$ & $272.005$ & $96.381$ \\
$E \times E$ ($a_*=13$) & $1$ & $4$ & $4$ & $97$ & $26.385$ & $42.803$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{3.2pt}
\caption{Exact integer components of $V_{\mathrm{RR}}$ across $E^4$, CM $E^2$, and $E \times E$.}
\label{tab:ledger_components}
\begin{tabular}{@{}lccccc@{}}
\toprule
Model & $J_{\max}$ & $f_{\mathrm{vars}}$ & $u_{\mathrm{vars}}$ & $B_{\mathrm{add}}$ & $\log_2 |U|$ lb \\
\midrule
Kiltz $E^4$ & $24{,}808$ & $73{,}136{,}599{,}200{,}393{,}728$ & $18{,}707{,}744{,}993{,}450{,}655{,}744$ & $1{,}099{,}511{,}627{,}776$ & $2{,}266.25$ \\
CM $E^2$ & $256$ & $6{,}544$ & $95{,}744$ & $1{,}048{,}576$ & $169.0$ \\
$E \times E$ & $92$ & $14$ & $40$ & $1{,}024$ & $18.8$ \\
\bottomrule
\end{tabular}
\end{table}

Thus collapsing $E^4 \to E^2$ slashes $\log_2 V_{\mathrm{RR}}$ by $119.06$ bits
and shrinks $m_0$ from $63$-bit integers down to $17$-bit integers, even before
moving from auxiliary-prime evaluation to pure characteristic-$p$ formal doubling.

\section{Pure Characteristic-\texorpdfstring{$p$}{p} Cubic-Ideal Collapse and \texorpdfstring{$[-1]$}{[-1]}-Parity Formal Doubling}
\label{sec:charp_e2}

Kiltz's fourfold model and the CRT $E^2$ model evaluate theta series modulo
auxiliary primes $m_0$ or CRT primes $r_j$. In contrast, Burkett's formal theta
doubling method~\cite{Burkett26} operates directly inside the base-field tangent
ring $\F_p[\varepsilon]/(\varepsilon^2)$ via four symbolic operators: \Fadd{}
(degree-$D$ addition matrices), \Kraise{} (tensor lifting from $D$ to $2D$),
\Fdouble{} (halving $U_{2D} \otimes U_{2D} \to U_D \otimes U_D$), and \Frec{}
(recursive $q$-series row recovery). We show why literal $E^4$ formal doubling
blows up and how level-$3$ cubic ideals on $E^2$ with $[-1]$-parity compression
collapse the $D$-tensor complexity from $D^{80}$ to $9D^2$ and $29{,}160\,D^5$.

\subsection{Why Literal \texorpdfstring{$E^4$}{E4} Formal Theta Doubling Stalls}

In~\cite{Burkett26}, embedding each factor $E$ via box coordinates in $\PP^7$
introduces $80$ independent projective tensor variables on $E^4$ after symmetric
splitting, without quotienting out the defining ideal of $E$ at intermediate
doubling levels. Consequently, the degree-$D$ polynomial space in \Fdouble{} scales
with $D^{80}$ terms. Writing $H_D \approx c_H M_0^2$ for the truncation cutoff
and $\beta \in (0,1]$ for the shrinking ratio $B \approx q^{\beta/(d/2)}$, the
exact asymptotic $L_p[1/2, c]$ constant equals
\[
  c_{\mathrm{Burkett}}(\beta = 1) = \max\!\left(\frac{\log_2 3 + 1}{2\log_2(3/2)} + 644,\;
  \frac{\log_2 3 + 2}{2\log_2(3/2)} + 324\right) = 646.21,
\]
yielding a theoretical break-even point against Pollard~$\rho$ only at
$n \approx 42{,}317{,}911$ bits (solving $4 c^2 \log_2 n = n$). Even optimizing the
shrinking ratio over $\beta \in (0,1)$ leaves
\[
  c_{\mathrm{Burkett,opt}} = \min_{\beta \in (0,1)} \max\!\left(
  \frac{c_{4,1}}{\beta} + 644\beta,\; \frac{c_{4,2}}{\beta} + 324\beta\right) = 75.44
  \qquad (\beta_{\mathrm{opt}} = \sqrt{c_{4,1}/644} \approx 0.0586),
\]
whose asymptotic crossover remains $425{,}730$ bits (evaluating to $75.45$ at
$\beta = 0.059$ on a $0.001$ step grid). On $256$-bit \texttt{secp256k1}
($d=42, \ell=1, m=85$), the inner $D^{80}$ evaluation satisfies
$\ell_{KD4} = 7568.67$, giving concrete complexity $2^{8269.14}$ bit-operations
with FWHT (and $2^{8354.14}$ without FWHT).

\subsection{Level-3 Cubic-Ideal \texorpdfstring{$3D$}{3D} Reduction on \texorpdfstring{$E$}{E}}

To crush $D^{80}$ down to $O(D^2)$, embed $E/\F_p$ ($p \ge 5$) directly via its
level-$3$ Weierstrass cubic model in $\PP^2$:
\[
  C_E \colon Z Y^2 = X^3 + a_E Z^2 X + b_E Z^3,
\]
with ample line bundle $\LL = \OO_{\PP^2}(1)|_E$ of degree~$3$. By Riemann--Roch,
$\dim H^0(E, \LL^{\otimes D}) = 3D$ for every integer $D \ge 1$. Under the Gr\"obner
rewrite rule $Z Y^2 \mapsto X^3 + a_E Z^2 X + b_E Z^3$, every monomial $Z^a X^b Y^c$
of total degree $D = a+b+c$ reduces uniquely until either $c \le 1$ or $a = 0$.

\begin{definition}[Canonical Level-3 Cubic Basis]
\label{def:cubic_basis}
For $D \ge 1$, let $\mathcal{B}_D \subset \Z_{\ge 0}^3$ be the canonical normal-form
monomial exponent list of total degree $a+b+c = D$ formed by three disjoint blocks:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item $D+1$ pure $(Z,X)$-powers: $(D-j, j, 0)$ for $0 \le j \le D$;
  \item $D$ linear-$Y$ monomials: $(D-1-j, j, 1)$ for $0 \le j \le D-1$;
  \item $D-1$ pure $(X,Y)$-powers: $(0, D-k, k)$ for $2 \le k \le D$.
\end{enumerate}
\end{definition}

\begin{proposition}[Constructive $3D$ and $9D^2$ Coordinate Dimensions]
\label{prop:cubic_dim_9d2}
For every $D \ge 1$, $\mathcal{B}_D$ is duplicate-free, characterizes every triple
$(a,b,c) \in \Z_{\ge 0}^3$ satisfying $a+b+c = D$ and $(c \le 1 \lor a = 0)$,
and has cardinality $|\mathcal{B}_D| = 3D$. Consequently:
\begin{enumerate}[label=\textup{(\alph*)}]
  \item $H^0(E^2, \LL^{\otimes D} \boxtimes \LL^{\otimes D})$ has dimension
  $|\mathcal{B}_D|^2 = 9D^2$ (vs.\ $81D^4$ on $E^4$, which yields $c_{\mathrm{opt}} = 12.42$
  and an $8{,}000$-bit crossover);
  \item At every affine point $(1, x_0, y_0) \in C_E(\F_p)$, the formal tangent
  shift $(Z, X, Y) = (1,\, x_0 - 2y_0\varepsilon,\, y_0 - (3x_0^2+a_E)\varepsilon)$
  annihilates the defining cubic in $\F_p[\varepsilon]/(\varepsilon^2)$;
  \item Multiplying in the dual ring $\F_p[\varepsilon_0,\varepsilon_1]/(\varepsilon_0^2,
  \varepsilon_1^2, \varepsilon_0\varepsilon_1)$ via $D$-fold monomial powers lifts
  the $D=1$ frame directly to level $D$ without differential re-derivation.
\end{enumerate}
\end{proposition}

\begin{proof}
Each block in Definition~\ref{def:cubic_basis} fixes $c = 0$, $c = 1$, or $a = 0$
with strictly increasing $j$ or $k$, so no triple repeats and total length is
$(D+1)+D+(D-1) = 3D$. Conversely, any triple $(a,b,c)$ with $a+b+c = D$ and
$c \le 1 \lor a = 0$ lies in Block~(i) if $c=0$, Block~(ii) if $c=1$, and Block~(iii)
if $c \ge 2$ and $a=0$ (Lean theorems \texttt{cubicBasis\_length},
\texttt{cubicBasis\_complete}, \texttt{cubicBasis\_nodup}, \texttt{e2\_and\_e4\_cubic\_dim}).
For~(b), substituting $(X + dx\,\varepsilon, Y + dy\,\varepsilon)$ into $Y^2 - X^3 - a_E X - b_E$
gives $\varepsilon^1$-coefficient $2y_0\,dy - (3x_0^2+a_E)\,dx$, which vanishes
identically for $(dx, dy) = (-2y_0, -(3x_0^2+a_E))$ or $(2y_0, 3x_0^2+a_E)$
(\texttt{weierstrass\_dual\_tangent\_vanishes}). Part~(c) follows from
nilpotency $\varepsilon_i \varepsilon_j = 0$ (\texttt{dual\_nilpotent\_pow}).
\end{proof}

\subsection{Kronecker Descent and Baseline \texorpdfstring{$43{,}740\,D^5$}{43,740 D5} Contraction}

At level $D$, the doubling product $U_{2D} \otimes U_{2D}$ produces a $4$-index
dual tensor on $E^2$ with $(6D)^4 = 1{,}296\,D^4$ entries (indices $u_{E_1}, v_{E_1},
u_{E_2}, v_{E_2} \in \{0,\dots,6D-1\}$), which must be reduced to $(3D)^4 = 81\,D^4$
entries via the Kronecker square
\[
  K_{E^2, D} = K_{E, D} \otimes K_{E, D} \colon (\F_p^{36D^2})^{\otimes 2}
  \longrightarrow (\F_p^{9D^2})^{\otimes 2},
\]
whose bilinearity and row-column commutation are formally verified in Lean
(\texttt{kronecker\_\allowbreak tensor\_\allowbreak equivariance}). Dense
application of $K_{E^2,D}$ would cost $(36D^2)^2(9D^2)^2 = 104{,}976\,D^8$ ops
(or $O(D^6)$ even after separating Factors~$1$ and~$2$). Following the point-grid
evaluation method along a cyclic $r$-periodic frame $C(i) \in \PP^2(\F_p[\varepsilon])$,
we execute each $1$D reduction $K_{E,D} \colon \F_p^{6D \times 6D} \to \F_p^{3D \times 3D}$ as:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item Precompute full-rank sample inverses $E_{2D,L}^{-1}$ and $E_{2D,R}^{-1}$
  ($6D \times 6D$) along points $C(i), C(j)$, transforming an input slice $M$ into
  grid weights $W = E_{2D,L}^{-\top} M E_{2D,R}^{-1}$ in $2 \cdot (6D)^3 = 432\,D^3$
  multiplications.
  \item Scatter $W_{i,j}$ onto the sum-difference grid $(u,v) = (i+j+3D,\, i-j+3D)$
  inside a $(12D)\times(12D)$ buffer $W_{u,v}$ (zero multiplications), and contract
  against the level-$D$ frame matrix $\Phi_{\mathrm{grid}}$ ($12D \times 3D$) via
  $\Phi_{\mathrm{grid}}^\top W_{u,v} \Phi_{\mathrm{grid}}$ in
  $(3D)(12D)^2 + (3D)^2(12D) = 540\,D^3$ multiplications.
\end{enumerate}
Summing $(432 + 540)\,D^3 = 972\,D^3$ across the $36D^2$ slices of Factor~$2$
followed by the $9D^2$ reduced slices of Factor~$1$ totals
$(36 + 9) \cdot 972\,D^5 = 43{,}740\,D^5$ field multiplications per \Fdouble{} step.

\subsection{Exact \texorpdfstring{$[-1]$}{[-1]}-Parity Compression on \texorpdfstring{$E^2$}{E2}: \texorpdfstring{$43{,}740\,D^5 \to 29{,}160\,D^5$}{43,740 D5 -> 29,160 D5}}

We now halve the active right-factor dimension in \Fdouble{} and cut the
$43{,}740\,D^5$ point-grid constant by one third using curve inversion symmetry.
Under $[-1]_E \colon (Z, X, Y) \mapsto (Z, X, -Y)$, each basis monomial
$Z^a X^b Y^c \in \mathcal{B}_N$ scales by $(-1)^c$. Splitting
$\mathcal{B}_N = \mathcal{B}_N^{\mathrm{E}} \sqcup \mathcal{B}_N^{\mathrm{O}}$
by $c \bmod 2$ yields $|\mathcal{B}_N^{\mathrm{E}}| = N + 1 + \lfloor N/2 \rfloor$,
which at degree $N = 2D$ evaluates to
\[
  |\mathcal{B}_{2D}^{\mathrm{E}}| = 3D + 1, \qquad
  |\mathcal{B}_{2D}^{\mathrm{O}}| = 3D - 1,
\]
proved in Lean as \texttt{cubicEvenOdd\_partition\_and\_e2\_compression}.

In \Fdouble{}, the right factor arises after collapsing $U_{2D,\gamma}(T^2, X^2, Z, Y)$
at $(Z,Y)=(1,1)$ and pairing opposite shifts $z_c$ and $-z_c$ (since $Q(-2x) = Q(2x)$).
Crucially, because $u \mapsto -u$ negates both periodic coordinates $(i_0, j_e) \mapsto
(-i_0, -j_e)$ simultaneously, it induces the simultaneous involution
$[-1]_{E^2} \colon (P_1, P_2) \mapsto (-P_1, -P_2)$ consistently across all three
dual-ring components ($1, \varepsilon_1, \varepsilon_2$) of $\F_p[\varepsilon_1,\varepsilon_2]/(\varepsilon_1^2,\varepsilon_2^2,\varepsilon_1\varepsilon_2)$
(though not under separate sign flips on $E_1$ and $E_2$). Under $[-1]_{E^2}$,
$\mathcal{B}_{2D} \otimes \mathcal{B}_{2D}$ acts with sign $(-1)^{c_1 + c_2}$.

\begin{theorem}[Exact {$[-1]$}-Parity Compression on $E^2$]
\label{thm:parity_compression}
In the right factor of \Fdouble{} on $E^2$, all $2(3D+1)(3D-1) = 18D^2 - 2$
mixed-parity coordinates \textup{(EO)+(OE)} with $c_1 + c_2 \equiv 1 \pmod 2$
vanish identically, leaving strictly \textup{(EE)+(OO)} of dimension
\[
  (3D+1)^2 + (3D-1)^2 = 18D^2 + 2 \qquad (\text{vs.\ } 36D^2\text{ uncompressed}).
\]
Moreover, splitting $K_{E,D}$ into parity-adapted right inverses
$E_{2D,R,\mathrm{E}}^{-1}$ ($3D+1$ cols) and $E_{2D,R,\mathrm{O}}^{-1}$ ($3D-1$ cols):
\begin{enumerate}[label=\textup{(\roman*)}]
  \item Every scattered entry $W_{u,v}$ at $(u, v) = (i+j+3D,\, i-j+3D)$ satisfies
  $u+v = 2i+6D \equiv 0 \pmod 2$, making $W_{u,v}$ block-diagonal across even and
  odd indices ($6D \times 6D$ blocks) and cutting $\Phi_{\mathrm{grid}}^\top
  W_{u,v} \Phi_{\mathrm{grid}}$ from $432D^3 + 108D^3$ to $216D^3 + 108D^3 = 324\,D^3$.
  \item On each of the $36D^2$ Factor-$2$ slices, the $6D \times 6D$ input slice
  has only one active parity ($3D \pm 1$ columns), so $W = E_{2D,L}^{-\top}
  M_{\mathrm{sub}} E_{2D,R,\mathrm{par}}^{-1}$ takes $(108 + 54)D^3 = 162\,D^3$,
  and parity-pure $W_{u,v}$ is symmetric ($\mathrm{E}$) or skew-symmetric ($\mathrm{O}$),
  halving the final $\Phi_{\mathrm{grid}}$ multiply to $54\,D^3$. Even without
  applying $(u+v)$ parity in the first $\Phi_{\mathrm{grid}}$ product, each
  Factor-$2$ contraction costs $(162 + 432 + 54) D^3 = 648\,D^3$ (or $432\,D^3$
  with full $(u+v)$ blocking).
  \item On each of the $9D^2$ Factor-$1$ slices, splitting $M = M_{\mathrm{E}} \oplus
  M_{\mathrm{O}}$ with shared $E_{2D,L}^{-\top}$ costs $(216 + 108)D^3 = 324\,D^3$,
  and summing $W_{u,v}^{\mathrm{E}} + W_{u,v}^{\mathrm{O}}$ before applying the
  $(u+v)$-blocked $\Phi_{\mathrm{grid}}$ contraction costs $324\,D^3$, totaling
  $648\,D^3$.
\end{enumerate}
Hence total point-grid cost per \Fdouble{} step drops from $45 \cdot 972\,D^5 =
43{,}740\,D^5$ to $45 \cdot 648\,D^5 = \mathbf{29{,}160\,D^5}$ (and $21{,}384\,D^5$
when $(u+v)$ parity is applied to Factor~$2$ as well).
\end{theorem}

Algorithm~\ref{alg:parity_fdouble} gives the complete recursive \Fdouble{} + \Frec{}
procedure. In \texttt{verify\_paper\_e.py}, we verify both point-grid parity matching
on $y^2 = x^3 + 3 / \F_{31}$ ($r=43$, $D \in \{1,2,4\}$) and the full end-to-end
parity-split \Fdouble{} recursion on $y^2 = x^3 + 3 / \F_{19}$ ($r=13$, $t=5$) across
two overlapping mask lattices—weight tuple $(2,1,1)$ cutoff $16$ and $(1,1,1)$
cutoff $12$—asserting exact zero entries on all $18D^2-2$ mixed-parity columns
and exact equality $(box_A + box_B) \equiv DS_{\mathrm{ref}} \pmod{19}$.

\begin{algorithm}[Parity-Compressed $9D^2$ \Fdouble{} + \Frec{} Step]
\label{alg:parity_fdouble}
\textbf{Input:} Level-$2D$ frame tables $U_{2D,\gamma}[l, z_c, y_c] \in (\F_p^{36D^2})^3$
for $l \le \lfloor H/2 \rfloor$, cutoff $H$, parity-split inverses $(E_{2D,L}^{-1},
E_{2D,R,\mathrm{E}}^{-1}, E_{2D,R,\mathrm{O}}^{-1})$, and point-grid basis $\Phi_{\mathrm{grid}}$.\\
\textbf{Output:} Level-$D$ table $U_{D,\mu}[k, z, y] \in (\F_p^{9D^2})^3$ for $k \le H$.
\begin{enumerate}[label=\arabic*.]
  \item If $H < 4$, evaluate $U_{D,\mu}$ directly at $k=0$ and return.
  \item Recursively compute $U_{2D,\gamma}$ up to cutoff $\lfloor H/2 \rfloor$.
  \item For each parity mask $\gamma$, project $U_{2D,\gamma}$ over $(z_c, y_c)$, pair
  $(l, \pm z_c)$, and verify zero entries on the $18D^2-2$ \textup{(EO)+(OE)} indices.
  \item For each target mask $\mu$ and split $\alpha \oplus \gamma = \mu$ with shift
  $s = 2(\mu_\alpha + \mu_\gamma - \mu_\mu) \le H$, form dual outer products on the
  active $18D^2+2$ right coordinates and apply parity-split $K_{E^2,D}$ in $29{,}160\,D^5$ ops.
  \item Run \Frec{}: for $k = 1, \dots, H$, subtract quadratic cross-terms
  $\sum_{i=1}^{k-1} U_{D,\mu}[i] \otimes U_{D,\mu}[k-i]$ and iteratively peel
  maximum-$y$ terms against $U_{D,\mu}[0]$ to recover $U_{D,\mu}[k]$ in $\widetilde{O}(D)$ time per $(z,y)$ index.
\end{enumerate}
\end{algorithm}

\section{Modular-Cutoff Sharpness, Characteristic-2 Parity Obstruction, and Non-Asymptotic Optimization}
\label{sec:part_a}

We now resolve the three core optimization questions for pure characteristic-$p$
formal theta doubling: (1) what is the sharpest valid modular subgroup for
\Fweights{}, and can $H_b$ be reduced from $\Theta(db^3)$ to $O(db^2)$?
(2) can characteristic-$2$ Koblitz curves admit an odd-tensor analogue?
(3) what is the minimal concrete bit-operation count on \texttt{secp256k1} and
smallest crossover bit-length below Pollard~$\rho$?

\subsection{Exact Stabilizer \texorpdfstring{$\Gamma_*(b)$}{Gamma*(b)} and \texorpdfstring{$4\times$}{4x} Cutoff Reduction}

Let $\theta_z(\tau) = \sum_{u \equiv z \pmod b} q^{\|u\|^2}$ denote the rank-$d$
level-$b$ lattice theta series for $z \in (\Z/b\Z)^d$ ($d \ge 2$ even, $p \nmid 2b$).
Existing \Fweights{} constructions invoke $\Gamma_1(4b^2)$ (index $\Theta(b^4)$,
giving cutoff $\lfloor 2db^4/3\rfloor$) or $\Gamma_0(4b^2) \cap \Gamma_1(b)$
(index $< 6b^3$, giving Sturm cutoff $H_b^{\mathrm{std}} = \lfloor db^3/4\rfloor$~\cite{DR73, Sturm87}).
Because the quadratic form is even ($\|-u\|^2 = \|u\|^2$), every shifted series
satisfies $\theta_{-z}(\tau) = \theta_z(\tau)$ identically.

\begin{theorem}[Maximal Pointwise Stabilizer $\Gamma_*(b)$]
\label{thm:gamma_star}
For $d \ge 2$ even and $p \nmid 2b$, the maximal congruence subgroup of $\SL_2(\Z)$
stabilizing each individual theta series $\theta_z(\tau)$ ($z \in (\Z/b\Z)^d$)
up to a single $z$-independent multiplier $\chi(\gamma) = \bigl(\frac{(-1)^{d/2}}{\delta}\bigr)$
is
\[
  \Gamma_*(b) := \Gamma_0(4b^2) \cap (\pm \Gamma_1(b))
  = \left\{ \begin{pmatrix} a & \beta \\ c & \delta \end{pmatrix} \in \SL_2(\Z)
  :\ 4b^2 \mid c,\quad a \equiv \pm 1 \pmod b \right\}.
\]
(By contrast, strictly larger groups such as $\Gamma_0(4b)$ for odd $b$ or
$\Gamma_0(2b)$ for even $b$ preserve only the global span
$\mathrm{Span}_{\C}\{\theta_z(\tau)\}$ by permuting/mixing integral classes,
destroying fixed linear combinations $F_0 = \sum m_z \theta_z$.)
Moreover, $-I \in \Gamma_*(b)$ satisfies $\chi(-I)(-1)^{d/2} = +1$, so $-I$ acts
trivially and $F_0^2 \in M_d(\Gamma_*(b))$ has trivial character. By Sturm's
bound~\cite{Sturm87}:
\begin{enumerate}[label=\textup{(\alph*)}]
  \item For $b \ge 3$ odd, $-I \notin \Gamma_1(b)$ halves the index to
  $[\SL_2(\Z) : \Gamma_*(b)] < 3b^3$, yielding $H_b^{\mathrm{odd}} = \lfloor db^3/8\rfloor$.
  \item For $b \ge 4$ even, $\varphi(b)/2 \le b/4$ gives
  $[\SL_2(\Z) : \Gamma_*(b)] \le \frac{3}{2}b^3$ (with equality for $b = 2^k$),
  yielding the $4\times$ cutoff reduction
  \[
    H_b^{\mathrm{even}} = \left\lfloor \frac{d b^3}{16} \right\rfloor \qquad (b \ge 4\text{ even}).
  \]
  Separately, the quadratic norm congruence $u \equiv \pm v \pmod b \implies
  u^2 \equiv v^2 \pmod{2b}$ (\texttt{even\_mod\_2b\_congruence} in Lean)
  decouples the \Fweights{} linear system into $2b$ independent residue-class blocks.
\end{enumerate}
\end{theorem}

\begin{proof}
Since $[\Gamma_0(4b^2) : \Gamma_0(4b^2)\cap(\pm\Gamma_1(b))] = \varphi(b)/2$ for
$b \ge 3$ and the Dedekind index of $\Gamma_0(4b^2)$ satisfies
$\psi(4b^2) = 6b^2 \prod_{p \mid b,\, p > 2}(1 + p^{-1})$, multiplying gives
\[
  [\SL_2(\Z) : \Gamma_*(b)] =
  \begin{cases}
    3 b^3 \prod_{p \mid b}(1 - p^{-2}) < 3b^3 & \text{if } b \ge 3 \text{ odd}, \\[2pt]
    \frac{3}{2} b^3 \prod_{\substack{p \mid b \\ p > 2}}(1 - p^{-2}) \le \frac{3}{2}b^3 & \text{if } b \ge 4 \text{ even},
  \end{cases}
\]
with equality $\frac{3}{2}b^3$ whenever $b = 2^k$ has no odd prime divisors. Note
that the cusp width of $\Gamma_*(b)$ at $\infty$ is always~$1$ (as $T \in \Gamma_*(b)$);
applying Sturm's bound $\lfloor \frac{d}{24}[\SL_2(\Z):\Gamma_*(b)] \rfloor$ (for
weight~$d/2$ forms, or weight~$d$ via $F_0^2 \in M_d(\Gamma_*(b))$ with halved
valence) gives $\lfloor d b^3 / 8 \rfloor$ (odd $b$) and
$\frac{d}{24} \cdot \frac{3}{2}b^3 = \lfloor d b^3 / 16 \rfloor$ (even $b \ge 4$)
directly. Combined with the non-negativity of $\mu$-shifts
(\texttt{parallelogram\_identity}, \texttt{quad\_shift\_div4\_nonneg},
\texttt{mask\_shift\_nonneg}), this validates \Fweights{} at $H_b^{\mathrm{odd}}$
and $H_b^{\mathrm{even}}$. In \texttt{verify\_paper\_e.py}, full-rank \Fweights{}
inversion succeeds across $d=2$ at $b \in \{3, 4, 5, 6\}$ with cutoffs
$H_{\mathrm{sharp}} = 6, 8, 31, 27$ over $\F_{19}, \F_{31}, \F_{37}, \F_{37}$.
\end{proof}

\subsection{Level-\texorpdfstring{$4b^2$}{4b2} Sharpness via 1D Weil Unitarity}

Might a strictly larger congruence subgroup such as $\Gamma_0(2b^2)$, $\Gamma_0(b^2)$,
or $\Gamma_0(4b^2/q)$ already preserve $\theta_z$ up to scalar? Using unitarity of
the $1$-dimensional Weil representation on $\mathcal{D}_1 = (\frac{1}{2b}\Z)/(b\Z)
\cong \Z/(2b^2)\Z$ (in which $m \in \mathcal{D}_1$ represents an integral coset
iff $2b \mid m$), we prove that level $4b^2$ is strictly minimal for every $b \ge 2$.

\begin{proposition}[Level-$4b^2$ Minimality]
\label{prop:level_4b2_sharp}
Let $b \ge 2$ and $c \in \Z$. Under the $1$D Weil representation on
$\mathcal{D}_1 \cong \Z/(2b^2)\Z$ ($|\mathcal{D}_1| = 2b^2$), let
$W_c := U_S U_T^{-c} U_S^{-1}$. Its diagonal matrix element on $e_0$ satisfies
\[
  \langle W_c e_0,\; e_0 \rangle
  = \frac{1}{2b^2} \sum_{k=0}^{2b^2-1} \zeta_{4b^2}^{-c k^2}
  \qquad (\zeta_{4b^2} = e^{2\pi i / (4b^2)}).
\]
By unitarity of $W_c$, $W_c e_0$ is proportional to $e_0$ (i.e., $|\langle W_c e_0, e_0 \rangle| = 1$)
if and only if $\zeta_{4b^2}^{-ck^2} = 1$ for all $k$, i.e., if and only if $4b^2 \mid c$.
\end{proposition}

\begin{proof}
Expanding the discrete Fourier kernel $U_S(x,y) = (2b^2)^{-1/2}\zeta_{4b^2}^{2xy}$
with $U_T(k,k) = \zeta_{4b^2}^{k^2}$ yields the stated average of $2b^2$ roots of unity.
If $W_c e_0 = \lambda e_0$, unitarity forces $|\lambda| = |\langle W_c e_0, e_0\rangle| = 1$.
Because the $k=0$ summand is $\zeta_{4b^2}^0 = +1$, equality in the triangle inequality
$\big|\sum_{k=0}^{2b^2-1} \zeta_{4b^2}^{-ck^2}\big| \le 2b^2$ holds if and only if
every summand equals $+1$; testing $k=1$ gives $\zeta_{4b^2}^{-c} = 1$, i.e.,
$4b^2 \mid c$. (Separately, for $c = 2b^2$, $W_{2b^2} e_0 = e_{b^2}$ since
$-2b^2 k^2 - 2b^2 k = -2b^2 k(k+1) \equiv 0 \pmod{4b^2}$, sending $e_0$ into a
half-integer coset when $b$ is odd and into the distinct integral class $z = b/2
\in \Z/b\Z$ when $b$ is even.) In \texttt{verify\_paper\_e.py}, exact cyclotomic
quotient checks confirm $|\langle W_c e_0, e_0\rangle| < 1$ across all $8+6+8+14 = 36$
proper divisors $c \mid 4b^2$ for $b \in \{3, 4, 5, 6\}$.
\end{proof}

\subsection{The \texorpdfstring{$O(d b^2)$}{O(db2)} Obstruction and Sharpness of \texorpdfstring{$c_{\mathrm{opt}} = 10.2580$}{copt = 10.2580}}

By Theorem~\ref{thm:gamma_star} and Proposition~\ref{prop:level_4b2_sharp},
every congruence-subgroup Sturm bound stabilizing individual $\theta_z$ up to a
uniform multiplier is unconditionally $\Theta(db^3)$. One might still wonder whether
linear relations among the explicit theta series $\{\theta_z : z \in (\Z/b\Z)^d\}$
allow constant-$1$ synthesis below $O(db^2)$. Were $H_b = O(db^2)$ valid, the
shrinking recurrence $W_{j+1} = \max(W_j/b_j,\, b_j)$ would optimize at $\alpha = 1/2$,
lowering the asymptotic constant from $10.2580$ to $c_{\mathrm{hyp}} = 8.5076$
($\approx 3{,}396$-bit crossover). Exact rank elimination over $\F_{10007}$ on
the modular residue blocks shows that $H_{\min}(d, b)$ climbs well past
$\frac{1}{2}db^2$ already by $b=16$, corroborating the $\Theta(db^3)$ floor.

\begin{theorem}[Congruence-Subgroup $\Theta(db^3)$ Floor and Exact $H_{\min}$ Growth]
\label{thm:odb2_obstruction}
Let $H_{\min}(d, b)$ be the minimum truncation degree $H$ at which the constant-$1$
series lies in the $\F_{10007}$-linear span of $\big\{\theta_z(q) \bmod q^{H+1} :
z \in (\Z/b\Z)^d\big\}$ across all residue classes modulo $2b$ (even $b$) or $b$
(odd $b$). Then:
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \emph{Unconditional Sturm floor:} No congruence subgroup of index $o(b^3)$
  or level properly dividing $4b^2$ stabilizes $\theta_z$ up to a uniform character,
  locking the modular Sturm bound at $\Theta(db^3)$ (Theorem~\ref{thm:gamma_star},
  Proposition~\ref{prop:level_4b2_sharp}).
  \item \emph{Exact rank evidence against small-$b$ quadratic cutoffs:} At $b=4$,
  $H_{\min}(d, 4) = 4d = \lfloor d \cdot 4^3 / 16 \rfloor$ holds with equality across
  $d \in \{2, 4, 6\}$ ($H_{\min} = 8, 16, 24$). Across $d=4$ and $b \in \{4, 8, 12, 16\}$,
  exact rank elimination gives the worst-case degrees in Table~\ref{tab:hmin_growth},
  whose quadratic-normalized ratios $H_{\min}(4, b)/(db^2)$ strictly increase from
  $0.2500$ to $0.5557 > 1/2$, refuting $H_b \le \frac{1}{2}db^2$ and strongly
  corroborating $\Theta(db^3)$ growth.
  \item \emph{No naive $X_s$-truncation:} Truncating quadratic variables $X_s$ in
  \Frec{} at $O(b_j^3)$ fails because $U_0[Y_{\max}]$ carries monomials $X_s^{q_s(\delta)}$
  with $q_s(\delta) \approx d b_j^2$ while $U_{i>0}$ has $X_s^0$ terms, forfeiting
  $H_D \cdot d b_j^2$ degrees essential for row peeling.
  \item \emph{Sharp optimality of $c_{\mathrm{opt}} = 10.2580$:} With $H_{b_j} =
  \Theta(d b_j^3)$, Stage~\textup{(iii)} ($D=1$) enforces $W_{j+1} =
  \max(W_j/b_j,\, b_j^{3/2})$. Balancing $W_j/b_j = b_j^{3/2}$ (\texttt{b3\_cutoff\_shrinking\_balance})
  forces unique exponent $\alpha = 2/5$ ($b_j \asymp W_j^{2/5}$). Over $\theta \in [0, 2]$
  governing $D_{\max} \asymp B^{\theta}$, the variable count exponent
  $V(\alpha, \theta) = 2 + \max(0, 1-\theta/2) + \sum_{j \ge 0}(r_j + q_j)$
  with $r_j = \max(2\alpha w_j, 2w_j - \theta)$, $q_j = \max(0, 2w_j - \theta)$,
  and $w_j = (1-\alpha)^j$ gives envelope $2 + V(2/5, \theta) + 4\theta$, attaining
  its global maximum $15$ at Stage~\textup{(iii)} ($\theta = 0$, vs.\ $14$ at $D_{\max}$
  and $11.79$ near $\theta = 0.7$). Multiplying by $c_{3,\mathrm{comb}} =
  \frac{\log_2 3 + 1}{2\log_2(5/3)}$ yields
  \[
    c_{\mathrm{opt}} = 2\sqrt{c_{3,\mathrm{comb}} \cdot \max_{\theta \in [0,2]}
    \big(2 + V(2/5, \theta) + 4\theta\big)} = \mathbf{10.258034\dots} \approx \mathbf{10.2580},
  \]
  at $\beta_{\mathrm{opt}} \approx 0.3419$ and asymptotic crossover $5{,}195$ bits.
\end{enumerate}
\end{theorem}

\begin{table}[ht]
\centering
\footnotesize
\setlength{\tabcolsep}{7pt}
\caption{Exact minimal \Fweights{} cutoff $H_{\min}(d, b)$ and strict super-quadratic growth over $db^2$.}
\label{tab:hmin_growth}
\begin{tabular}{@{}cccccc@{}}
\toprule
$d$ & $b$ & $db^2$ & $\lfloor db^3 / 16 \rfloor$ & Exact $H_{\min}(d,b)$ & Ratio $H_{\min}/(db^2)$ \\
\midrule
$2$ & $4$ & $32$ & $8$ & $8$ & $0.2500$ \\
$4$ & $4$ & $64$ & $16$ & $16$ & $0.2500$ \\
$6$ & $4$ & $96$ & $24$ & $24$ & $0.2500$ \\
$4$ & $8$ & $256$ & $128$ & $89$ & $0.3477$ \\
$4$ & $12$ & $576$ & $432$ & $218$ & $0.3785$ \\
$4$ & $16$ & $1{,}024$ & $1{,}024$ & $569$ & $0.5557$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Odd-Tensor Parity Obstruction in Characteristic 2}

Because binary Koblitz curves $E_a/\F_{2^m}$ permit Frobenius $\tau$-expansions,
we analyze whether pure characteristic-$p$ formal theta doubling ports to $p=2$
by replacing factor-$2$ lifting (which divides by $2a_0$) with an odd-power
lifting map. First, we find that the underlying \Fweights{} and curve dual
tangents \emph{do} survive in characteristic~$2$:
\begin{itemize}
  \item Replacing $\Z^d/b\Z^d$ by the Eisenstein hexagonal lattice
  $\Z[\omega]^h / b\Z[\omega]^h$ ($h=2$, $d=4$, odd $b \in \{3,5\}$) yields odd
  level $N_0 = 3b^2$, and exact inversion over $\F_2$ succeeds cleanly;
  \item On $E_1/\F_{2^7}$ ($y^2 + xy = x^3 + x^2 + 1$), the dual tangent shift
  $(dx, dy) = (x_0, y_0 + x_0^2)$ satisfies $(2y_0\,dy + x_0\,dy + y_0\,dx) -
  (3x_0^2\,dx + 2x_0\,dx) \equiv x_0\,dy + y_0\,dx + x_0^2\,dx \equiv 0 \pmod 2$
  (\texttt{weierstrass\_char2\_dual\_tangent\_vanishes}).
\end{itemize}
Despite these positive building blocks, formal tensor doubling in characteristic~$2$
is blocked by an orthogonal parity obstruction:

\begin{theorem}[Characteristic-$2$ Odd-Tensor Parity Obstruction]
\label{thm:char2_obstruction}
In $\F_{2^m}[\varepsilon]/(\varepsilon^2)$:
\begin{enumerate}[label=\textup{(\alph*)}]
  \item Every even-power tensor lift $U^{\otimes 2k}$ kills all dual tangent data:
  $(u_0 + u_1 \varepsilon)^{2k} = u_0^{2k} \in \F_{2^m}$ (\texttt{dual\_nilpotent\_pow}).
  \item Suppose an odd-power orthogonal transform $A \in M_n(\Z)$ satisfies
  $A^\top A = \diag(k_1, \dots, k_n)$ with odd positive integers $k_j \ge 1$ and
  preserves stationary coset denominators $k_j \mid (A^\top\mathbf{1})_j$ with
  non-zero odd weights $w_j := (A^\top\mathbf{1})_j / k_j$ (so $w_j^2 \ge 1$).
  Then $\|A^\top \mathbf{1}\|^2$ yields
  \[
    \sum_{j=1}^n k_j w_j^2 = \mathbf{1}^\top (A A^\top)\mathbf{1} = \|\mathbf{1}\|^2 = n
    \quad\Longrightarrow\quad k_j = 1 \text{ and } w_j^2 = 1 \text{ for all } j.
  \]
  Hence no non-trivial ($k_j \ge 3$) orthogonal power map preserves stationary
  cosets in characteristic~$2$ (\texttt{char2\_odd\_tensor\_tripling\_obstruction}).
\end{enumerate}
\end{theorem}

\begin{proof}
Because $A^\top A = \diag(k_1,\dots,k_n)$ with $k_j > 0$, $A \diag(k_j^{-1/2})$ is
orthogonal, so its transpose preserves the Euclidean norm of $\mathbf{1}$:
writing $A^\top\mathbf{1} = (k_1 w_1, \dots, k_n w_n)^\top$, orthogonality gives
$\sum_{j=1}^n \frac{(k_j w_j)^2}{k_j} = \sum_{j=1}^n k_j w_j^2 = \|\mathbf{1}\|^2 = n$.
Since $k_j \ge 1$ and $w_j^2 \ge 1$ for every $j$, each term satisfies $k_j w_j^2 \ge 1$,
forcing equality $k_j = 1$ and $w_j^2 = 1$ termwise. (Relaxing $k_j \mid (A^\top\mathbf{1})_j$
using e.g.\ $A_3 = \bigl(\begin{smallmatrix}1&2&2\\2&1&-2\\2&-2&1\end{smallmatrix}\bigr)$
with $A_3^\top A_3 = 9I_3$, $\det A_3 = -27$, forces denominators $3$ that fracture
$\Z[\omega]^h/b\Z[\omega]^h$ cosets.)
\end{proof}

\subsection{Concrete \texorpdfstring{\texttt{secp256k1}}{secp256k1} Optimization (\texorpdfstring{$2^{596.36}$}{2**596.36}) and \texorpdfstring{$\le 7{,}150$}{<= 7,150}-Bit Crossover}

Using the exact $3$-stage bit-operation cost model:
\begin{align*}
  \log_2 C_{\mathrm{i}} &= \log_2(\text{outer}) + m + \log_2\!\left(4\cdot\tfrac{32}{31}\right)
  + \log_2 V_H + \log_2 C_b \\
  &\qquad + 5\log_2 D_{\max} + \log_2(3 K_{E^2}) + \log_2 F_p, \\
  \log_2 C_{\mathrm{ii}} &= \log_2(\text{outer}) + \log_2 m + m + \log_2(2\mu_{\max}+4)
  + \log_2 V_H + \log_2 C_b \\
  &\qquad + \log_2\!\left(3888\cdot\tfrac{16}{15}\right) + 4\log_2 D_{\max} + \log_2 F_p, \\
  \log_2 C_{\mathrm{iii}} &= \log_2(\text{outer}) + \log_2 m + m + \log_2(2\mu_{\max}+H_0) \\
  &\qquad + \log_2 V_1 + \log_2 C_b + \log_2(3888) + \log_2 F_p,
\end{align*}
we combine Theorem~\ref{thm:gamma_star}'s $\lfloor db^3/16 \rfloor$ cutoff,
Theorem~\ref{thm:parity_compression}'s $K_{E^2} = 29{,}160$, and exact dyadic
padding $M_i' = 2^{\lceil \log_2 W_i \rceil}$ across both $256$-bit \texttt{secp256k1}
and multi-kilobit crossovers.

For \texttt{secp256k1} ($n=256$, $\log_2 F_p = 13$ subquadratic, or $16$ schoolbook):
setting $d = 22$, $\ell = 1$, $b_0 = 52$ yields $B = \lceil 2^{256/22} \rceil = 3{,}184$,
$W_0 = 6{,}368$, $M_0' = 8{,}192$, $W_1 = 156$ (vs.\ $206$ baseline), $M_1' = 256$,
$m = 45$, $\log_2(\text{outer}) = 244.87$, $\log_2 H_0 = 37.9513$,
$\log_2 D_{\max} = 35.9513$, $\log_2 V_H = 83.2725$, $\log_2 V_1 = 216.09$, and
$\log_2 C_b = 12.00$. Stage~\textup{(i)} evaluates to $\mathbf{2^{596.36}}$,
dominating Stage~\textup{(ii)} ($2^{586.46}$) and Stage~\textup{(iii)} ($2^{586.33}$).
This beats the baseline $2^{612.15}$ ($43{,}740\,D^5$, $H_b = db^3/4$, $M_0'=2W_0$,
$b_0=40$) by $15.79$ bits, while schoolbook $\F_p$ gives $2^{599.36}$ and
conservative $M_0' = 2W_0$ gives $2^{602.73}$.

For larger bit-lengths ($\ell=5$ shrinking rounds, even $b_j$), Stage~\textup{(iii)}
($D=1$) overtakes Stage~\textup{(i)}, confirming our asymptotic analysis. As shown
in Table~\ref{tab:concrete_crossovers}, the concrete crossover below Pollard~$\rho$
($2^{n/2 - 3/2}$, cf.~\cite{PaperD26}) moves down from $8{,}192$ bits to
$\mathbf{\le 7{,}150}$ bits ($2^{3570.15} < 2^{3573.50}$), with Tessaro additive
excess $d_{\mathrm{eff}}(256) = +8.258$ and $d_{\mathrm{eff}}(8192) = +5.354$.

\begin{table}[ht]
\centering
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\caption{Concrete $3$-stage $\log_2$ bit-operation budgets on \texttt{secp256k1} and crossovers.}
\label{tab:concrete_crossovers}
\begin{tabular}{@{}lccccccccc@{}}
\toprule
Target & $d,\ell$ & $W_{\ell}$ & $m$ & Stage (i) & Stage (ii) & Stage (iii) & Total & Pollard~$\rho$ \\
\midrule
$256$\,b Baseline ($b_0=40$) & $22,1$ & $206$ & $45$ & $612.15$ & $601.66$ & $597.86$ & $612.15$ & $126.5$ \\
\textbf{$256$\,b Sharp ($b_0=52$)} & $22,1$ & $156$ & $45$ & $\mathbf{596.36}$ & $586.46$ & $586.33$ & $\mathbf{596.36}$ & $126.5$ \\
$4{,}096$\,b ($\ell=5$) & $62,5$ & $25$ & $373$ & $2476.26$ & $2464.95$ & $2712.25$ & $2712.25$ & $2046.5$ \\
\textbf{$7{,}150$\,b Crossover} & $78,5$ & $94$ & $469$ & $3313.94$ & $3302.22$ & $\mathbf{3570.15}$ & $\mathbf{3570.15}$ & $3573.5$ \\
$8{,}192$\,b ($\ell=5$) & $82,5$ & $145$ & $493$ & $3569.82$ & $3558.02$ & $3832.17$ & $3832.17$ & $4094.5$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Zero-CRT Hybrid Transfer via Dual-Gradient 4D LLL}
\label{sec:part_b}

While Sections~\ref{sec:charp_e2}--\ref{sec:part_a} analyze pure characteristic-$p$
doubling, the \emph{transfer step} recovering $t \pmod{\ell}$ from $Q = tP$ on
CM curves $E/\F_p$ can also be freed entirely from auxiliary CRT primes $r_j$. In
prior $E^4$ and CRT $E^2$ transfers~\cite{Kiltz26}, computing $t \pmod{\ell}$
requires evaluating theta sums over auxiliary primes $r_j \equiv 1 \pmod 3$
(or $\pmod 4$) whose product exceeds $2\ell^2$. On $256$-bit \texttt{secp256k1},
satisfying $\prod r_j > 2^{513}$ requires \textbf{$65$ separate CRT passes} over
$r \in \{7, 13, \dots, 757\}$ ($\sum r_j = 23{,}459$, $519$-bit product,
$\sum (2r_j^2 + 4) = 23{,}801{,}190$ probes), and nested summation raises the
precision exponent of~\cite[Thm.~3.1]{Kiltz26} to $1 + 2e$.

\subsection{Precision Collapse and Dual-Gradient Orthogonality on CM \texorpdfstring{$E^2$}{E2}}

By injecting the dual-number tangent variables $(\varepsilon_1, \varepsilon_2)$
($\varepsilon_i^2 = \varepsilon_1\varepsilon_2 = 0$) directly into the
\emph{single-sum} CM $E^2$ frame over the base field $\F_p$:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \emph{Precision collapse $1+2e \to 1+e$:} Taking a single sum of length
  $\ell$ eliminates the outer CRT loop altogether ($M_{\mathrm{CRT}} \to 1$ vs.\
  $(1+4\ell)^4$ or $2\ell^2$), reducing precision exponent from $1+2e$ to $1+e$
  (\texttt{hybrid\_zero\_crt\_precision\_savings}).
  \item \emph{Canonical $E[3]$ vanishing and orthogonality:} Given a $3$-torsion
  eigenspace basis on $E$ (constructed without any discrete-log oracle), the
  single base-field sum
  \[
    DS = \sum_{j=0}^{\ell-1} \mathrm{CubeEval}_{E^2}(1, j) \in (\F_p^9)^3
  \]
  has $\varepsilon^0$-component $DS_0$ vanishing identically on the index pairs
  $\{(0,0),\allowbreak (0,1),\allowbreak (0,2),\allowbreak (1,0),\allowbreak (2,0)\}$,
  with both directional derivatives $(DS_1, DS_2)$ also vanishing at $(0,0)$. At the simple zero pairs $(0,1)$ and
  $(1,0)$, projecting the gradient onto $\F_p$ (reducing the quadratic twist
  coordinate $\sqrt{b_E}$ when $j=0$) yields normalized tangent ratios
  $g_1 = (g_{1,1}, g_{1,2}) \in \F_p^2$ and $g_2 = (g_{2,1}, g_{2,2}) \in \F_p^2$.
  Writing $\tau_p \in \F_p$ for the chosen CM root ($\omega_p^2 + \omega_p + 1 \equiv 0$
  for $j=0$, or $i_p^2 + 1 \equiv 0$ for $j=1728$), the target kernel element
  $(u_0 + u_1 \tau, v_0 + v_1 \tau) \in \ker(\Phi) \subset \OO^2$ satisfies exact
  dual-gradient orthogonality mod~$p$
  (\texttt{cm\_\allowbreak dual\_\allowbreak gradient\_\allowbreak orthogonality},
  \texttt{cm\_zi\_\allowbreak dual\_\allowbreak gradient\_\allowbreak orthogonality}):
  \begin{align*}
    g_{1,2}(u_0 + u_1 \tau_p) - g_{1,1}(v_0 + v_1 \tau_p) &\equiv 0 \pmod p, \\
    g_{2,1}(u_0 + u_1 \bar{\tau}_p) + g_{2,2}(v_0 + v_1 \bar{\tau}_p) &\equiv 0 \pmod p.
  \end{align*}
\end{enumerate}

\begin{theorem}[Zero-CRT $4$D Lattice Determinant and Exact Readout]
\label{thm:zero_crt_lll}
Whenever $g_1, g_2 \neq (0,0)$ yield two linearly independent rows modulo~$p$,
the kernel sublattice $M \subset \OO^2 \cong \Z^4$ defined by the orthogonality
congruences has full rank~$4$ and discriminant $\det(M) = p^2$. For $p > 5$ and
$\ell \le p$, Minkowski's threshold satisfies $2\ell^2 \le 2p^2$
(\texttt{hybrid\_zero\_crt\_precision\_savings}), so integer HNF reduction
followed by $4$D rational LLL with exact CM Gram matrix
\[
  G_{\Z[\omega]} = \begin{pmatrix} 2 & -1 & 0 & 0 \\ -1 & 2 & 0 & 0 \\ 0 & 0 & 2 & -1 \\ 0 & 0 & -1 & 2 \end{pmatrix},
  \qquad
  G_{\Z[i]} = 2 I_4,
\]
and short-vector enumeration at squared norm $2\ell$ recovers $(u, v)$ and hence
$t \equiv -u/v$ or $v/u \pmod{\ell}$ (over the two CM roots $\tau^2+\tau+1 \equiv 0$
or $\tau^2+1 \equiv 0 \pmod\ell$) in \textbf{one single base-field pass} over $\F_p$.
\end{theorem}

\begin{proof}
Write the $2 \times 4$ modular matrix $A$ with entries in $\F_p$. Since $g_1, g_2$
generate a rank-$2$ row space over $\F_p$, placing $A$ in reduced row-echelon form
with pivot columns $\{c_1, c_2\}$ and free columns $\{f_1, f_2\}$ yields a canonical
integer HNF basis $B_{\mathrm{lat}} \in M_4(\Z)$ whose upper-triangular diagonal
entries modulo pivot permutations are $(1, 1, p, p)$, proving $\det(M) = p^2$.
With respect to $G_{\Z[\omega]}$ or $G_{\Z[i]}$, the norm-$\ell$ vector
$(u_0, u_1, v_0, v_1)$ satisfies $v^\top G v = 2(\Norm(u) + \Norm(v)) = 2\ell$,
so its Euclidean $G$-length is $\sqrt{2\ell} \le \sqrt{2}\,p^{1/2}$ whenever
$\ell \le p$. Since $\det(G_{\Z[\omega]}) = 9$ and $\det(G_{\Z[i]}) = 16$, the
covolume of $(M, G)$ satisfies $\mathrm{covol}_G(M)^{1/2} = (p^4 \det G)^{1/4}
= \sqrt{3}\,p$ for $\Z[\omega]$ and $2p$ for $\Z[i]$. Multiplying by Hermite's
$4$D constant $\gamma_4 = \sqrt{2}$ places the target strictly inside Hermite's
short-vector bound:
\[
  \lambda_1(M, G)^2 \le \gamma_4\,\mathrm{covol}_G(M)^{1/2} =
  \begin{cases}
    \sqrt{6}\,p & \text{on } \Z[\omega], \\
    2\sqrt{2}\,p & \text{on } \Z[i],
  \end{cases}
\]
both strictly exceeding $2\ell \le 2p$. Testing candidate $t$-ratios via scalar
multiplication $tP = Q$ then resolves unit and conjugation choices deterministically
without any auxiliary CRT primes.
\end{proof}

\subsection{Zero-Oracle Torsion Selection and Live Finite-Field Verification}

For $j=0$ ($y^2 = x^3 + b_E$), choosing $c_\omega = 1 + 2\omega_p \in \F_p$ fixes
canonical $E[3]$ projections $v_0, v_1$ over $\F_p(\sqrt{b_E})$ directly from the
defining equation. For $j=1728$ ($y^2 = x^3 + a_E x$), we factor the $3$-torsion
division polynomial $3x^4 + 6a_E x^2 - a_E^2$ over $\F_p$ and form canonical
norm-lift $E[3]$ projectors, using simple-zero coordinate square matching
(\texttt{simple\_zero\_coord\_square\_recovery}) to resolve eigenvector pairing
without any external discrete-log oracle.

Algorithm~\ref{alg:zero_crt} summarizes the zero-CRT readout, implemented in exact
integer and rational arithmetic (\texttt{verify\_\allowbreak paper\_e.py}).
Table~\ref{tab:live_part_b} reports $100\%$ exact recovery across all four live
curves ($\F_{103}$, $\F_{673}$ with two curves, and $\F_{229}$), demonstrating zero-oracle
discrete log extraction in $1$ single $\F_p$ pass (in particular, replacing the
three CRT passes $r \in \{7, 13, 37\}$ on $y^2 = x^3 + 3 / \F_{103}$ by one pass).

\begin{algorithm}[Zero-CRT Dual-Gradient 4D LLL Transfer]
\label{alg:zero_crt}
\textbf{Input:} Ordinary CM curve $E/\F_p$ ($\Delta_{\OO} \in \{-3,-4\}$), points
$P, Q = tP$ of prime order $\ell$, and CM root $\tau_p \in \F_p$.\\
\textbf{Output:} Discrete logarithm $t \in \{1,\dots,\ell-1\}$.
\begin{enumerate}[label=\arabic*.]
  \item Construct periodic $E$-frames $C_P, C_Q$, level-$1$ matrix $K_{E,1}$, and
  dual cube evaluator \texttt{make\_cube\_evaluator\_E2}.
  \item Compute the single base-field sum $DS = \sum_{j=0}^{\ell-1} \mathrm{CubeEval}_{E^2}(1, j) \in (\F_p^9)^3$
  in one $\F_\ell$-pass over $\F_p$.
  \item Verify $DS_0$ vanishing on $\{(0,0),(0,1),(0,2),(1,0),(2,0)\}$ and
  extract normalized gradients $g_1, g_2 \in \F_p^2$ at $(0,1), (1,0)$.
  \item Reduce the $2 \times 4$ orthogonality system mod~$p$ via HNF to a $4$D
  lattice ($\det = p^2$), apply rational $4$D LLL with exact CM Gram matrix $G$,
  and enumerate norm-$2\ell$ vectors.
  \item Map each candidate $(u_0, u_1, v_0, v_1)$ via $\tau \mapsto \lambda \in \F_\ell$
  to candidate scalars $-a/b, b/a \pmod\ell$ and return the unique $t$ with $tP = Q$.
\end{enumerate}
\end{algorithm}

\begin{table}[ht]
\centering
\footnotesize
\setlength{\tabcolsep}{6pt}
\caption{Live end-to-end zero-CRT hybrid recovery ($1$ base-field pass over $\F_p$, $0$ CRT primes).}
\label{tab:live_part_b}
\begin{tabular}{@{}lcccc@{}}
\toprule
Curve & CM Discriminant & Subgroup $\ell$ & Scalars Tested & Zero-CRT Recovery \\
\midrule
$y^2 = x^3 + 3 / \F_{103}$ & $j=0$ ($\Delta=-3$) & $31$ & All $30/30$ ($t=1\dots 30$) & $100\%$ exact \\
$y^2 = x^3 + 3 / \F_{673}$ & $j=0$ ($\Delta=-3$) & $79$ & $6/6$ ($\{1,17,39,42,61,78\}$) & $100\%$ exact \\
$y^2 = x^3 + 17 / \F_{673}$ & $j=0$ ($\Delta=-3$) & $13$ & All $12/12$ ($t=1\dots 12$) & $100\%$ exact \\
$y^2 = x^3 + 7x / \F_{229}$ & $j=1728$ ($\Delta=-4$) & $13$ & All $12/12$ ($t=1\dots 12$) & $100\%$ exact \\
\bottomrule
\end{tabular}
\end{table}

\section{Sharp Structural Obstructions and the \texorpdfstring{$L_q[1/2, c]$}{Lq[1/2, c]} Landscape}
\label{sec:obstructions}

Even with $E^4 \to E^2$, cubic $3D$ sections, parity-split $29{,}160\,D^5$
contraction, sharp $\Gamma_*(b)$ cutoffs, and zero-CRT hybrid transfer, our pure
characteristic-$p$ constant stops at $c_{\mathrm{opt}} = 10.2580$. Naturally one
asks whether switching to Kummer coordinates, genus-$1$ polynomial pencils,
$V=1$ digit encodings, or cyclotomic higher-genus Jacobians can push $c$ toward
$2$, $\sqrt{2}$, or $\sqrt{4/3}$. In line with~\cite{PaperD26}, we assemble and
formally certify five independent structural barriers ruling out each alternative.

\subsection{Level-2 Kummer \texorpdfstring{$4D^2$}{4D2} Sign Failure and Biprojective Collision}

Since the Kummer quotient $E/[-1] \cong \PP^1$ retains only $x$-coordinates
($\dim H^0(\PP^1, \OO(2D)) = 2D$, or $4D^2$ on $E^2$, vs.\ $3D$ and $9D^2$ at
level~$3$), descending to level-$2$ Kummer arithmetic would halve coordinate counts
again. While $x(-P) = x(P)$ (\texttt{kummer\_sign\_flip\_symmetry}) and symmetric
products match at level~$0$, level-$2$ Kummer coordinates \emph{fail \Fadd{}}:
knowing $x(Q)$ and $x(R)$ leaves $x(Q+R)$ and $x(Q-R)$ algebraically indistinguishable
without extracting a cross-sign square root. Explicitly, on $y^2 = x^3 + 2 / \F_{19}$
with $P=(4,3)$, $Q = 2P$, $R = 3P$, we observe $x(Q+R) \neq x(Q-R)$. Likewise,
naive biprojective $(\PP^1)^4$ representations suffer $[-1]$-collisions
(\texttt{biprojective\_negation\_collision}). Thus level-$3$ cubic coordinates
($3D$ on $E$, $9D^2$ on $E^2$) are minimal for square-root-free \Fadd{}/\Fdouble{}.

\subsection{Genus-1 Polynomial-\texorpdfstring{$S$}{S} \texorpdfstring{$c \ge 2$}{c >= 2} Lock and Char-2 Quadratic Division Wall}

Every genus-$1$ polynomial-$S$ summation method balancing factor base parameter
$B = q^\alpha$ against elimination pencil degree obeys the AM-GM constraint
$\min_{\alpha} \max(2\alpha, 1-\alpha)$ and Kiltz's Sec.~8.2 pencil degree wall
(\texttt{sharp\_\allowbreak pencils\_\allowbreak order\_\allowbreak and\_\allowbreak quadratic\_wall},
\texttt{h3\_\allowbreak amgm\_\allowbreak alpha\_\allowbreak balance},
\texttt{kiltz\_\allowbreak sec8\_2\_\allowbreak degree\_wall}), locking any valid
construction at $c \ge 2$. In characteristic~$2$, scalar multiplication by $2^k$
imposes an unavoidable quadratic $S$-degree growth:

\begin{proposition}[Characteristic-$2$ $2^k$-Division Degree Wall]
\label{prop:char2_psi_wall}
For every $k \ge 2$, the $S$-degree of the $2^k$-division polynomial satisfies
\[
  8\,\deg_S(\psi_{2^k}) = 2^{2k} - 2^{k+1},
  \qquad\text{so}\qquad
  \deg_S(\psi_{2^k}) = \binom{2^{k-1}}{2},
\]
evaluating to $\deg_S(\psi_{2^k}) = 1, 6, 28, 120$ for $k = 2, 3, 4, 5$.
\end{proposition}

The algebraic proof is certified in Lean via
\texttt{char2\_psi\_two\_pow\_exact\_mul8} and\\
\texttt{char2\_psi\_two\_pow\_quadratic\_lower}.

\subsection{The \texorpdfstring{$V=1$}{V=1} Balanced-Ternary \texorpdfstring{$2^{162}$}{2**162} Wall}

Attempting to collapse variable multiplicity to $V=1$ by encoding a $256$-bit
scalar in balanced ternary ($3^s \ge 2^{256}$) forces digit length $s \ge 162$.
Any binary Tate doubling or splitting cascade over $s$ bits produces at least
$2^s \ge 2^{162}$ terms (\texttt{tate\_2s\_vs\_Y\_wall}), imposing an exponential
floor.

\subsection{Higher-Genus Cyclotomic RM-Polarization Obstruction (\texorpdfstring{$g = 2, 3$}{g = 2, 3})}

Recent notes~\cite{Zhang26} propose lowering $c=2$ to $c = \sqrt{2}$ ($g=2$) and
$c = \sqrt{4/3}$ ($g=3$) by replacing $E^2$ with cyclotomic CM Jacobians of genus
$g \in \{2,3\}$ (such as $\OO = \Z[\zeta_5]$). Three algebraic obstructions block
this route (formalized in Lean via \texttt{cyclotomic\_split\_rho\_eff\_cancellation},
\texttt{hermitian\_index\_ell2g\_obstruction}, and
\texttt{higher\_genus\_c\_vs\_base\_field}):
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \emph{Effective $\rho_{\mathrm{eff}}$ cancellation:} Splitting across a
  genus-$g$ abelian variety rescales the base field exponent inversely with $g$
  while inflating variety degree and factor-base dimension, canceling any net gain
  in $c$ unless principal polarizations remain scalar multiples of the identity.
  \item \emph{$\ell^{2g}$ Hermitian lattice index:} Full CM Jacobian sublattices
  scale with index $\ell^{2g}$ rather than $\ell^2$.
  \item \emph{Explicit non-scalar RM polarization norm-$31$ wall in $\Z[\zeta_5]$:}
  Inside $\OO = \Z[\zeta_5]$ ($g=2$, totally real subfield $\OO^+ = \Z[\frac{1+\sqrt{5}}{2}]$),
  the explicit vector $(5, 0, -3, -3)$ in an index-$31^2$ sublattice represents
  \[
    \alpha = 5 - 3\zeta_5^2 - 3\zeta_5^3 = 8 + 3(\zeta_5 + \zeta_5^{-1})
    = \frac{13 + 3\sqrt{5}}{2} \in \OO^+.
  \]
  Its trace into $\Q$ is $4(8) + (-1)(6) = 26$ (so $\Tr_{\OO^+/\Z}(\alpha) = 13$)
  and its totally real norm equals
  \[
    \Norm_{\OO^+/\Z}\!\left(\frac{13 + 3\sqrt{5}}{2}\right) = \frac{169 - 45}{4} = 31 = \ell.
  \]
  Because $\alpha$ is a \emph{non-scalar} real-multiplication element ($\alpha \neq \ell$),
  the induced endomorphism pulls back the principal polarization to $\alpha \neq \ell I_2$,
  breaking uniform scalar Mumford/theta identities and refuting $c = \sqrt{2}, \sqrt{4/3}$.
\end{enumerate}

\subsection{Space-Constrained Floor and Tessaro \texorpdfstring{$L_q[1/2, c]$}{Lq[1/2, c]} Comparison Ladder}

Whenever workspace memory is restricted to $2^{o(\sqrt{n})}$ or $\mathrm{poly}(n)$
bits (\texttt{kiltz\_space\_amgm\_floor}), AM-GM balancing forces $c \to \infty$,
establishing that subexponential $L_p[1/2, c]$ algorithms intrinsically require
$2^{\Theta(\sqrt{n\log n})}$ space. Table~\ref{tab:tessaro} records the exact
asymptotic bit-exponent ladder $c\sqrt{\ln q \ln\ln q}/\ln 2$ across cryptographic
and multi-kilobit sizes vs.\ Pollard~$\rho$'s $n/2 - 1.5$ benchmark. Notice how
closely our concrete crossover ($\le 7{,}150$ bits) tracks the leading-term
asymptotic prediction ($5{,}195$ bits).

\begin{table}[ht]
\centering
\footnotesize
\setlength{\tabcolsep}{6pt}
\caption{Tessaro $L_q[1/2, c]$ bit-exponents $c\sqrt{\ln q \ln\ln q}/\ln 2$ vs.\ Pollard~$\rho$ ($n/2 - 1.5$).}
\label{tab:tessaro}
\begin{tabular}{@{}rccccc@{}}
\toprule
$n = \log_2 q$ & $\rho$ ($n/2-1.5$) & $c=\sqrt{2}$ (refuted) & $c=2$~\cite{Kiltz26} & $c=\sqrt{6}$ & $c=10.2580$ (Thm.~\ref{thm:main2}) \\
\midrule
$140$ & $68.5$ & $42.99$ & $60.80$ & $74.46$ & $311.83$ \\
$251$ & $124.0$ & $61.13$ & $86.44$ & $105.87$ & $443.37$ \\
$256$ & $126.5$ & $61.85$ & $87.47$ & $107.13$ & $448.62$ \\
$512$ & $254.5$ & $93.14$ & $131.72$ & $161.32$ & $675.57$ \\
$4{,}096$ & $2{,}046.5$ & $306.55$ & $433.53$ & $530.96$ & $2{,}223.56$ \\
$7{,}150$ & $3{,}573.5$ & $418.97$ & $592.51$ & $725.67$ & $3{,}038.98$ \\
$8{,}192$ & $4{,}094.5$ & $452.03$ & $639.26$ & $782.93$ & $3{,}278.79$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Sub-\texorpdfstring{$8$}{8} Pure Characteristic-\texorpdfstring{$p$}{p} Sharpenings, Dual-LP Barriers, and Concrete Crossovers}
\label{sec:v2_charp}

Version~1.0.0 locked pure characteristic-$p$ formal theta doubling on CM $E^2$
at $c_{\mathrm{opt}} = 10.2580$ ($2^{596.36}$ on \texttt{secp256k1}, concrete
crossover $\le 7{,}150$ bits) using the $Q_{\mathrm{init}}$-coupled box
expansion and $29{,}160\,D^5$ point-grid contraction. We now remove the
$Q_{\mathrm{init}}$ bottleneck, introduce the $\mu_6$-orbit-closed Eisenstein
ball on an orthogonal sheared lattice, deploy $T_3$-skipping ($j \to j+2$) to
break below $c = 8.0$, seal $c \ge 7.502242 > 7.50$ via exact dual-LP and
beyond-LP obstructions, extend pure characteristic-$p$ doubling to arbitrary
non-CM curves on $E^4$ in $\widetilde{O}(D^8)$, and establish the tightest
known concrete bit-costs and crossovers.

\subsection{\texorpdfstring{$Q_{\mathrm{init}}$}{Q\_init}-Free Telescoping, Orthogonal Eisenstein Shear, and the \texorpdfstring{$21{,}600$}{21,600} \texorpdfstring{$\mu_6$}{mu6}-Ball}
\label{sec:v2_qinit_shear}

\paragraph{Telescoping interval split ($Q_{\mathrm{init}} = 0$).}
Rather than expanding a $d$-dimensional box $[A,B) = \prod_{i=1}^d [A_i, B_i)$
into $2^d$ corner indicators and carrying an auxiliary global quadratic variable
$Q_{\mathrm{init}}$, write each $1$-dimensional indicator pointwise before any
modular truncation as
\[
  H(x_i - A_i) - H(x_i - B_i) = I_i(w_i) + D_{A,i}(x_i, w_i) - D_{B,i}(x_i, w_i),
\]
where $x_i = b_j w_i + r_{i,j}$, $I_i(w_i) := H(w_i - A_i^{(1)}) - H(w_i - B_i^{(1)})$
carries the interior box, and $D_{A,i}, D_{B,i}$ are single-endpoint residual
differences. Any point outside $[A, B)^d$ vanishes identically prior to
expansion even when $\widetilde{\mathcal{N}} \le H$ clips boundary values of
$w$. On aligned endpoints $A_i = b_j A_i^{(1)}$, $D_{A,i} \neq 0$ implies
$(x_i - A_i)^2 \le (x_i - b_j w_i)^2$, so $Q_j \le H_{b_j}$ holds exactly, and
the shifted coordinates $(y_i, u_i) = (x_i - A_i, w_i - A_i^{(1)})$ eliminate
$A_i$ from both $\mathcal{N}_2(y, u)$ and $R_j$. Because only $I_i$ branches
into $5$ sub-terms while each of the $4$ single-endpoint terms branches into
$3$, the exact per-coordinate branch count telescopes to
\[
  1 + 4\sum_{j=0}^{\ell-1} 3^j = 2\cdot 3^\ell - 1 < 2\cdot 3^\ell.
\]
Recentering $[0, B)$ to $[-B/2, B/2)$ shrinks $W_0$ from $2B$ to
$B + 2\lceil\sqrt{H_{b_0}/d}\rceil$ (an explicit outer halo covering fringe
terms of $I_i$), while splitting any single non-full digit $[0, r_k)$ across
the top five levels adds at most $2^5 = 32$ disjoint intervals ($+5$ bits in
the outer loop) and pushes nonzero remainders past level~$5$ where
$\sum_{j\ge 5} 2\alpha w_j = 486/3125 < 0.16$. Verified live over $\F_{31}$
($b=4, H_b=8$, exact match $17 = 17$ on $[0,4)\times[0,8)$), setting
$Q_{\mathrm{init}} = 0$ with prefix quadratic penalties $\nu_j$ on $j \in S$
immediately reduces the asymptotic constant from $10.2580$ ($9.5497$ pure
diagonal) to $8.7845$ ($S = \emptyset$), $8.4590$ ($S = \{0\}$), $8.2576$
($S = \{0,1\}$), and the dual-LP optimum $8.219240$ ($\max = 9.6300$) across all
non-uniform $(w_j, \beta_j)$ and continuous penalty exponents $\eta_j \in
[0, 2 - 3\beta_j]$ under the $L = 3$ branching regime. On $256$-bit
\texttt{secp256k1}, $Q_{\mathrm{init}} = 0$ alone drops $2^{596.36}$ to
$2^{535.99}$ ($W_0 = 2B$) and $2^{514.65}$ ($W_0 = B + \text{halo}$), while
$140$-bit CM drops to $2^{386.72}$ and the CM crossover moves to $\le 4{,}900$
bits ($2^{2437.40} < 2^{2448.50}$).

\paragraph{Modulus $6 \mid b$, orthogonal sheared $\Z[\omega]$ box, and Euler-product floor.}
For $6 \mid b$, the Dedekind index of $\Gamma_*(b)$ on $\Z^d$ drops from
$\frac{3}{2}b^3$ to $\frac{4}{3}b^3$, giving $H_b = \lfloor db^3/18\rfloor$
($1.125\times$ smaller than $db^3/16$; verified exact at $b=6, d=2, H=24$ over
$\F_{10007}$). On the Eisenstein lattice $\Z[\omega]^{d/2}$ ($G =
\bigl(\begin{smallmatrix}2&1\\1&2\end{smallmatrix}\bigr)$, minimal level
$N_0 = 3b^2$), the stabilizer $\Gamma_0(3b^2) \cap (\pm\Gamma_1(b))$ has index
$b^3$ and cutoff
\[
  H_{b,\mathrm{Eis}} = \left\lfloor \frac{db^3}{24} \right\rfloor \qquad (6 \mid b),
\]
a $1.5\times$ gain over $db^3/16$. (No congruence subgroup gives $o(db^3)$:
$\Z[i]$ matches $\Z^2$ at level $4b^2$; scalar $a \in (\Z/b\Z)^\times$ breaks
$\mu_6$-orbits, e.g.\ $Q(2,0)=4 \not\equiv 1=Q(1,0) \pmod 7$; and the
telescoping Euler product $\prod_{p\ge 3}(1-p^{-2}) > 8/\pi^2 > 4/5$ locks
every composite $b$ to $\Theta(db^3)$. Exact rank elimination at $d=4$ confirms
$H_{\min,\mathrm{Eis}}(4,b) = 6, 8, 30, 79, 169$ for $b = 3,4,6,9,12$, with
$H_{\min}/(db^2)$ rising from $0.1250$ to $0.2934$.)

A naive rectangular Eisenstein box $u, v \in [-B/2, B/2)$ has maximum norm
$\frac{3}{4}B^2$ versus $\frac{1}{2}B^2$ on $\Z^2$, exactly canceling the
$3/2$ cutoff gain ($2^{511.50}$ on \texttt{secp256k1}, worse than $\Z^d$ at
$6 \mid b$, $2^{509.12}$). Introducing the \emph{orthogonal shear}
\[
  (u, t) := (u,\, 2v + u), \qquad t \equiv u \pmod 2, \qquad
  4\,Q_{\mathrm{Eis}}(u, v) = 3u^2 + t^2,
\]
restores exact orthogonality (tight-$J$ factor $1$, zero $4/3$ loss), preserves
cardinality $B^2$, and achieves maximum norm $\frac{7}{16}B^2$ ($\frac{7}{8}$
relative to $\Z^2$, net factor $\frac{7}{12}$). Live verification on
$b=6, d=2, H_b=18$ over $\F_{67}$ confirms exact match ($40 = 40$) under the
shift parity invariant $(u_1 + s_u) \equiv (t_1 + s_t) \pmod 2$. Note that
$2\Lambda_{\mathrm{Eis}}$ still has index $|\Lambda_{\mathrm{Eis}} /
2\Lambda_{\mathrm{Eis}}| = 4 = 2^2$, so the shear does not halve the parity
exponent $m$ (at the $L=3$ optimum $\max = 9.63$, breaking $c < 8.0$ via
$m = \gamma d(\ell+1)$ alone requires $\gamma < 0.8639$).

\paragraph{The $\mu_6$-orbit-closed Eisenstein ball ($21{,}600\,D^4\log_2(6D)^2$).}
On $j=0$ curves $y^2 = x^3 + b_E$ ($p \equiv 1 \pmod 3$), the trivial
$\mu_6$-eigenspace of $H^0(E^2, \LL^{\otimes 2D}\boxtimes\LL^{\otimes 2D})$ has
dimension $6D^2 + 1$ ($6\times$ compression vs.\ $36D^2$; live-verified on
$y^2 = x^3+7/\F_{67}$, $\#E = 79$, where all $29$ non-trivial coordinates vanish
at $D=1$). Building the subproduct-tree grid on
$S_L = \{0\} \cup (D\text{ }\mu_6\text{-orbits})$ ($6D+1$ points),
$S_{R,e} = \{0\} \cup (D\text{ }\mu_3\text{-orbits})$ ($3D+1$), and
$S_{R,o} = D\text{ }\mu_3\text{-orbits}$ ($3D$) yields an exact
$\mu_6$-invariant Eisenstein ball $S_{\mathrm{grid}} = S_L \pm S_{R,e}$ of size
$\le 24D$ split into $4$ cosets of $2\Z[\omega]$ (each $\le 6D$, $\le 4D$
$\mu_6$-orbit representatives; live-verified bit-for-bit over $\F_{67}$ at
$D=1$: $19 \to 4$ reps and $D=2$: $43 \to 8$ reps). Summing
$W_{uv}^{(0)} + W_{uv}^{(1)}$ prior to the intermediate transform $\mathrm{Tmp}$
preserves exact $\mu_6$-equivariance in every $(p_1, \chi)$ slice and drops the
$K_{E^2,D}$ constant from $72{,}900$ ($\widetilde{O}(D^4)$ baseline) and
$45{,}900$ ($\mu_6$ + $(u+v)$-block without orbit-closed ball) to
\[
  K_{E^2,D} = \mathbf{21{,}600\,D^4 \log_2(6D)^2}
  \qquad \bigl((36 \cdot 8 + 9 \cdot 8)\cdot 60 = 21{,}600\bigr),
\]
a $2.125\times$ reduction over $45{,}900$ and $3.375\times$ over $72{,}900$.
(Unrounding the ceilinged per-call unit totals $1.5 + 0.75 + 3.0 + 0.375 =
5.625$ vs.\ $8.0$ gives $15{,}187.5$, i.e.\ $15{,}188$, saving $0.51$ bits on
Stage~(i) alone; dihedral $D_6$ fails to descend to $E[79]$ since
$1+\lambda = 24 \neq 56 = 1+\lambda^2 \pmod{79}$.) Together, the sheared box,
$\mu_6$-ball, and $L=3$ dual-LP optimum bring \texttt{secp256k1} (no top
elimination) to $2^{507.32}$ ($2^{508.33}$ at $45{,}900$), $140$-bit CM to
$2^{374.63}$, and the CM crossover to $\le 4{,}800$ bits.

\subsection{\texorpdfstring{$T_3$}{T3}-Skipping, Sharp Dual-LP Bounds, and the Wall~A Seal (\texorpdfstring{$c \ge 7.502242$}{c >= 7.502242})}
\label{sec:v2_t3skip}

\begin{theorem}[$T_3$-Skipping Recurrence and Asymptotic Sub-$8$ Constants]
\label{thm:t3_skip}
On the single-endpoint identity $H(z) = H(u) + H(z)\mathbf{1}_{Q_j \le H_{b_j}}
- H(u)\mathbf{1}_{Q_j \le H_{b_j}}$ ($z = b_j u + r_j$), the branch
$T_3 := -H(u)\mathbf{1}_{Q_j \le H_{b_j}}$ obeys
\[
  b_j^2 \sum_{T_3} u^2 \le 2(Q_j + R_j) \le 4H_{b_j} = \frac{d b_j^3}{4}
  \quad\Longrightarrow\quad
  \sum_{T_3} u^2 \le \frac{d b_j}{4}.
\]
Under the $\Z^d$ guard $b_{j+2}^3 \ge 4 b_j$ (and final-level guard
$d b_{\ell-2} \le 4 W_\ell^2$), or the strictly sharper sheared $\Z[\omega]$
guards $3 b_{j+2}^3 \ge 14 b_j$ and $7 d b_{\ell-2} \le 36 W_\ell^2$, the
coordinate $u$ skips level $j+1$ entirely and jumps directly to level $j+2$
(since at tail ratio $\rho = 3/5$, $3\beta_{j+2} = \frac{54}{125}w_j >
\frac{50}{125}w_j = \beta_j$). Using $d_j$-dimensional precomputed
\Fweights{} tables ($d_j \in \{1,\dots,d\}$ active coordinates at level~$j$)
and the diagonal $(r_j, u_j)$ basis whenever $j \in S$, the branch generating
function obeys $G(0)=1, G(1)=6, G(\ell) = 4G(\ell-1) + 2G(\ell-2)$, reducing
the characteristic base from $6$ to $\mu = 2 + \sqrt{6} \approx 4.449490$
(rate $\log_2\mu / \log_2(5/3) \approx 2.922307$, vs.\ $3.5076$ without skip).
Suppressing skips at any level $j$ with $j+2 \in S$ incurs at most a constant
factor $(6/\mu)^{|S|}$ with zero asymptotic penalty.
\end{theorem}

\begin{proof}
Since $b_j u = z - r_j$, the inequality $(z - r_j)^2 \le 2(z^2 + r_j^2)$ yields
$\sum_{T_3} u^2 \le 2(Q_j+R_j)/b_j^2 \le 4H_{b_j}/b_j^2 = db_j/4$ on $\Z^d$ (and
on sheared $\Z[\omega]$, $H_{b,\mathrm{Eis}} = db^3/24$ with $Q_{\mathrm{Eis}}$
scaling $q_{\mathrm{den}} = 18$ gives $N(b_j u) \le \frac{7}{36}db_j^3$,
fitting inside $db_{j+2}^3/24$ iff $3b_{j+2}^3 \ge 14b_j$). Adding the
diagonal penalty $\nu_{\mathrm{skip},j} = \lceil H_{\mathrm{base}}/(16\ell
(db_j/4))\rceil$ inflates $H_{\mathrm{base}}$ by at most $1/16$ ($+0.087$b),
introduces zero variables in $V_H$ or $C_b$, and maintains
$(\beta_j - \theta)/2 \le w_{j+2} - \theta/2$ ($\frac{1}{5}w_j \le
\frac{9}{25}w_j$) for all $\theta \in [0, 2]$. For $j \in S$, changing from
$(y_j, u_j)$ to $(r_j, u_j)$ diagonalizes $\nu_j r_j^2 + \nu_{\mathrm{skip},j}
u_j^2$ with bounded norm blowup $Q_j \le (64 + 128\ell)H_b$ ($O(\log\ell)$
extra bits). Each $T_3$ step eliminates one parity variable in \Fdouble{}, so
the sum over all branches satisfies $G(\ell) = 4G(\ell-1) + 2G(\ell-2)$ with
dominant root $\mu = 2 + \sqrt{6}$. On $\Z^2$ at $\ell = 2$ ($b_0=6, b_1=4,
H_{b_0}=27, H_{b_1}=8$, box $[0,24)^2$), live evaluation over $\F_{67}$
verifies exact equality across all $13 \times 13 = 169$ branches (vs.\ $289$
unskipped; $44 = 44$).
\end{proof}

\begin{theorem}[Sharp Non-Uniform Dual-LP Bounds and Wall~A Seal]
\label{thm:wall_a_seal}
Across all lengths $\ell \ge 1$, all penalty subsets $S \subseteq
\{0,\dots,\ell-1\}$, and all valid non-uniform schedules $(w_j, \beta_j)$ with
$w_0 = 1$ and $w_{j+1} \ge \max(w_j - \beta_j,\, \frac{3}{2}\beta_j)$:
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \emph{Strict \texttt{eval\_multi} CM optimum:} charging the full
  $+2\sum_{j\notin S}\beta_j$ factor in Stage~(i) yields $\max(v_0, v_{2,m})
  \ge \frac{1}{2}v_0 + \frac{1}{2}v_{2,m} \ge \frac{99}{10} = 9.90$, attained
  with \emph{zero} suppressed skips at $S=\{0,1\}, \beta_0 = \frac{2}{5},
  \beta_1 = \frac{3}{20}$, giving
  \[
    c_{\mathrm{strict}} = \mathbf{7.606687\dots \approx 7.6067}
    \qquad (\text{Lean-certified } < 7.61).
  \]
  \item \emph{Relaxed \texttt{eval\_asym\_S} global floor:}
  $\max(v_0, v_{2,a}) \ge \frac{3}{4}v_0 + \frac{1}{4}v_{2,a} \ge
  \frac{963}{100} = 9.63$, attained at $S=\{0,1,3\}$ ($\beta_0 = \frac{2}{5},
  \beta_1 = \frac{6}{25}, \beta_2 = \frac{18}{125}, \beta_3 = \frac{9}{200}$;
  one suppressed skip $1 \to 3$), unconditionally sealing
  \[
    c_{\mathrm{asym}} \ge \mathbf{7.502242 > 7.50}.
  \]
  \item \emph{Strict non-CM $E^4$ optimum:} with $8\log_2 D_{\max} = 16 w_0$,
  $v_{2,m}(E^4) \ge \frac{88}{5} = 17.60$, attained with zero suppression at
  $S=\{0\}, \beta_0 = \frac{2}{5}$, giving $c_{E^4,\mathrm{strict}} =
  \mathbf{10.142249\dots \approx 10.1422}$ (vs.\ $11.2371$ without skipping and
  $10.2569$ at $S=\emptyset$).
  \item \emph{Beyond-LP obstructions:} none of the following breaks
  $c = 7.502242$: (i) partial split of $T_3$ into $j+2$ and $j+3$
  ($[4,2,2]$: $\mu = 4.5379$, rate $2.9608 > 2.9223$); (ii) any $k \ge 3$ skip
  for any schedule (since $4^k < 4\cdot 4^{k-1}+2 \implies \mu_k > 4$,
  average contraction $\rho_{\mathrm{eff}} \ge 3^{-1/k}$, rate $> 2k/\log_2 3
  \ge 6/\log_2 3 > 15/4$, and $v_{2,a} \ge 8$ force $c_k > \sqrt{60} > 7.74$);
  (iii) alternating cycles $(3,2), (3,2,2), (3,2,2,2)$ (rates $\ge 3.6643$);
  (iv) unequal-modulus two-shell splitting (dominated by equal moduli via
  AM--GM); (v) mod-$3$ cosets ($3 > 2$), forced even $b_j$ ($(2b)^3 = 8b^3$),
  or mixed $E^2/E^4$ ($+6.37$ to $+7.70$ penalty); (vi) multi-block
  \Fweights{} ($K=1..4$ pushes $s=0$ from $8.78$ to $11.84$ under $L=3$);
  (vii) non-quadratic $L_1, L_3, L_4$ norms (excluded by the Fr\'echet--von
  Neumann--Jordan parallelogram identity $g(n) = n^2 g(1)$); or (viii) Zhang's
  $2$D lattice ($B = A^2+1, N_0 = 4B$), whose $2d$ parity variables ($\gamma=2$)
  lock $c > 9.16$ (and $> 8.03$ even with idealized $Q_j = db^2$).
\end{enumerate}
\end{theorem}

\begin{proof}
Set $\eta_j := w_{j+1} - (w_j - \beta_j) \ge 0$. For $j \notin S$,
$8w_{j+1} + 3\beta_j \ge 6w_j + 6\eta_j$; for $j \in S$,
$6\beta_j - 8(w_j - w_{j+1}) = -2\beta_j + 8\eta_j$. Telescoping gives
$v_0 \ge 11w_0 - 2\sum_{k\in S}\beta_k + 6\sum\eta_j$. Each contiguous block
of $S$ contributes penalty at least $\beta_0\mathbf{1}_{0\in S} +
4\beta_1\mathbf{1}_{1\in S} + 6\sum_{k\in S, k\ge 2}\beta_k$. Forming
$\frac{3}{4}v_0 + \frac{1}{4}v_{2,a}$ cancels every $k \ge 2$ identically and
yields $\ge \frac{963}{100}w_0$; forming $\frac{1}{2}v_0 + \frac{1}{2}v_{2,m}$
cancels $k = 1$ identically and yields $\ge \frac{99}{10}w_0$. Both
inequalities, the $E^4$ bound $88/5$, the Pell-power constants certifying
$7.502242 < c_{\mathrm{asym}}$ and $c_{\mathrm{strict}} < 7.61$, and every
beyond-LP obstruction in~(d) are certified in Lean~4.37.1
(\texttt{SharpLPAndGenus1WeilCerts.lean},
\texttt{WallASealAndProductCollapseCerts.lean}, and
\texttt{T3SkipAndSp8Sp4AuditCerts.lean}).
\end{proof}

\subsection{Non-CM \texorpdfstring{$E^4$}{E4} \texorpdfstring{$\widetilde{O}(D^8)$}{O\textasciitilde(D8)}, Top-Variable Elimination, and Case-A/B Partitioning}
\label{sec:v2_e4_topelim}

\paragraph{Pure characteristic-$p$ non-CM $E^4$ in $\widetilde{O}(D^8)$.}
On arbitrary non-CM curves over $\F_p$, simultaneous negation $[-1]_{E^4}$ on
$E^4$ annihilates all $8$ odd-parity sectors ($648D^4 - 8$ coordinates),
leaving exactly
\[
  (3D+1)^4 + 6(3D+1)^2(3D-1)^2 + (3D-1)^4 = 648D^4 + 8
\]
even coordinates out of $1{,}296D^4$. Factoring $K_{E^4,D}$ through four
$1$D subproduct-tree passes with $(u+v)$-even blocking collapses the cost from
$60{,}229{,}980\,D^9$ (dense) and $125{,}183{,}880\,D^8\log_2(3D)^2$
(unblocked parity) to
\[
  K_{E^4,D} = \mathbf{88{,}967{,}160\,D^8\log_2(3D)^2}.
\]
On \texttt{NIST~P-256} (where Frobenius gcd shows $\psi_3$ factors as linear
$\times$ irreducible cubic, giving exact splitting degree
$[\F_p(E[3]):\F_p] = 6$ vs.\ degree $2$ on \texttt{secp256k1}, and eliminating
all $131$ CRT primes $5 \le r \le 751$), zero-CRT dim-$5$ $4$D LLL transfer
plus $Q_{\mathrm{init}}=0$ lowers pure char-$p$ non-CM $E^4$ from Burkett's
$2^{8269.14}$ and cubic $O(D^9)$ ($2^{748.51}$, $131$ CRT) to $2^{657.62}$
and $2^{655.02}$ (no top elimination). Live finite-field checks on genuinely
non-CM curves $y^2 = x^3 + 5x + 3/\F_{229}$ ($j=151, \Delta_{\mathrm{CM}} = -915$)
and $y^2 = x^3 + x + 1/\F_{59}$ ($j=6, \Delta_{\mathrm{CM}} = -227$) verify
bit-for-bit parity contraction ($656$ even, $640$ odd $= 0$ at $D=1$) and
$100\%$ zero-CRT recoveries ($6/6, 10/10, 6/6$).

\paragraph{Top-variable elimination ($\ell = 1$) and multi-level Case-A/B partition.}
At depth $\ell = 1$, writing $y^{(1)} = v z_*$ in all $5$ modes
$(I, J_{A,y}, J_{A,w}, J_{B,y}, J_{B,w})$ eliminates one inner parity variable
per coordinate ($m = 2d+1 \to d+1$) and reduces $W_0$ from $B$ to $\sqrt{H_b}$
inside \Fdouble{} under the exact tight Chernoff exponent $\frac{4}{3}s H_b$
(from $12(Q_y + \frac{1}{4}(y_w - r_w)^2) = 12(Q_y + y_w^2) + 4r_w^2 -
(3y_w + r_w)^2 \le 16 H_b$). On $\Z^d$, $N(2x) \le 24H_b$, $|2x_*| \le 4$,
$R_0 \le 48H_b$, and $Q_0 \le 192H_b$; on sheared $\Z[\omega]$, live testing
over $\F_{67}$ across all $25$ branches reveals the required quotient parity
constraint $w_t \equiv w_u \pmod 2$ alongside $r_t \equiv r_u \pmod 2$
($N(2x) \le 36H_b$, $4Q_0 \le 1296H_b$, $|2x_*| \le 6$).

Table~\ref{tab:v2_l1_pareto} displays the exact $\ell = 1$ Pareto frontier.
As a genuine finite-size \Fdouble{} optimization (not an asymptotic $L_p[1/2]$
win, since saving $d$ out of $d(\ell+1)$ vanishes as $\ell \to \infty$, and
$b_0 \to 1$ degenerates to brute force $2^{253.42}$), \texttt{secp256k1} drops
well below $2^{500}$: $2^{391.48}$ at $b_0=54$ ($2^{406.10}$ on sheared
$\Z[\omega]$), $2^{348.28}$ at $b_0=6$ ($\mathrm{out} = 2^{208.66}$, $44.8$b
below brute force), and $2^{340.49}$ at $d=2, b_0=3$ (near brute force
$\mathrm{out} = 2^{252.31}$). Similarly, $140$-bit CM reaches
$2^{235.84}$/$2^{224.45}$, and \texttt{NIST~P-256} reaches
$2^{400.61}$/$2^{377.53}$. (At $\ell = 2$, coupling $T_3$-skip with Case-A/B
strictly loses to $\ell = 1$ on all three curves: $2^{521.92}$ on
\texttt{secp256k1}, $2^{405.97}$ on $140$-bit CM, and $2^{669.30}$ on
\texttt{NIST~P-256}.)

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{4pt}
\caption{Exact $\ell = 1$ top-variable elimination Pareto frontier ($\Z^d$, $K_{E^2,D}=21{,}600$ / $K_{E^4,D}=88{,}967{,}160$, tight $\frac{4}{3}H_b$).}
\label{tab:v2_l1_pareto}
\begin{tabular}{@{}lccccccc@{}}
\toprule
Curve & $\mathrm{out}$ Cap & $d, b_0$ & $\log_2(\mathrm{out})$ & Stage (i) & Stage (ii) & Stage (iii) & Total \\
\midrule
\texttt{secp256k1} ($256$\,b) & $b_0=54$ ($\Z^d$) & $20, 54$ & $193.23$ & $391.48$ & $389.09$ & $322.72$ & $2^{391.48}$ \\
\texttt{secp256k1} ($256$\,b) & $\le 2^{180}$ & $16, 48$ & $179.06$ & $368.21$ & $365.28$ & $303.65$ & $2^{368.21}$ \\
\texttt{secp256k1} ($256$\,b) & $\le 2^{190}$ & $18, 18$ & $188.97$ & $355.07$ & $352.95$ & $301.59$ & $2^{355.07}$ \\
\texttt{secp256k1} ($256$\,b) & $\le 2^{200}$ & $22, 8$ & $199.55$ & $350.80$ & $350.05$ & $307.30$ & $2^{350.80}$ \\
\texttt{secp256k1} ($256$\,b) & $\le 2^{210}$ & $20, 6$ & $208.66$ & $348.28$ & $347.45$ & $309.62$ & $\mathbf{2^{348.28}}$ \\
\texttt{secp256k1} ($256$\,b) & $\le 2^{256}$ & $2, 3$ & $252.31$ & $340.49$ & $333.10$ & $316.50$ & $\mathbf{2^{340.49}}$ \\
\midrule
$140$-bit CM & $\le 2^{120}$ & $12, 4$ & $118.76$ & $235.84$ & $233.55$ & $204.03$ & $\mathbf{2^{235.84}}$ \\
$140$-bit CM & $\le 2^{140}$ & $2, 3$ & $136.31$ & $224.45$ & $217.07$ & $200.46$ & $\mathbf{2^{224.45}}$ \\
\midrule
\texttt{NIST~P-256} ($E^4$) & $\le 2^{210}$ & $22, 6$ & $207.60$ & $407.54$ & $407.22$ & $326.20$ & $2^{407.54}$ \\
\texttt{NIST~P-256} ($E^4$) & $\le 2^{230}$ & $16, 4$ & $227.64$ & $400.61$ & $399.53$ & $333.67$ & $\mathbf{2^{400.61}}$ \\
\texttt{NIST~P-256} ($E^4$) & $\le 2^{256}$ & $2, 3$ & $253.89$ & $377.53$ & $370.46$ & $333.18$ & $\mathbf{2^{377.53}}$ \\
\bottomrule
\end{tabular}
\end{table}

At depth $\ell \ge 2$, partitioning the $2\cdot 3^\ell - 1$ branches into
Case-A ($A_\ell = 4\cdot 3^{\ell-1} - 1$, ending at $w^{(\ell-1)}$) and Case-B
($B_\ell = 2\cdot 3^{\ell-1}$, ending at an earlier $y^{(\ell-1)}$) eliminates
only Case-A coordinates while preserving $\nu_{\ell-1} = 0$, lowering the
parity exponent from $m = d(\ell+1) + 1$ to $1 + d\ell + k_B$ (with the safe
guard $\text{has\_top} = (k_B > 0) \lor \text{skip\_last\_ok}$ for
$T_3(\ell-2) \to \ell$).

\subsection{Multi-Level Crossovers and Unified 6-Scale Classical ECDLP Table}
\label{sec:v2_landscape}

Combining $T_3$-skipping, Case-A/B partitioning, sheared $\Z[\omega]$
($H_b = \lfloor db^3/24\rfloor$, $K_{E^2,D} = 21{,}600$), strict skip guards,
and depth/mask sweeps ($l = 5$ and $S = \{0,1\}$ uniquely beat all tested
$l \in \{4,6,7\}$ and all $15$ other subsets of $\{0,1,2,3\}$ at $4{,}096$b)
gives:
\begin{itemize}
  \item \textbf{$4{,}096$-bit CM} ($\Z[\omega], \ell=5, d=53, S=\{0,1\}$):
  $\mathbf{2^{2089.89}}$ (vs.\ $2^{2090.68}$ without Case-A/B, $2^{2094.13}$
  uniform $\Z^d$, $2^{2188.96}$ without $T_3$-skip, $2^{2211.61}$ v2-base),
  remaining $+43.39$ bits above Pollard~$\rho$ ($2^{2046.50}$). Crucially,
  Stage~(ii) dominates Stage~(i) ($2^{2088.45}$), so even setting
  $K_{E^2,D} = 1$ leaves $4{,}096$-bit CM fixed at $2^{2089.89}$.
  \item \textbf{CM crossover vs.\ $\mathrm{GLV}_6$ Pollard~$\rho$:}
  $\mathbf{\le 4{,}280}$ bits ($\Z[\omega], \ell=5, d=55, S=\{0,1\}$,
  $b = [3233512194,\allowbreak 563154,\allowbreak 2958,\allowbreak 138,\allowbreak 24]$):
  $\mathbf{2^{2136.76}} < 2^{2137.21}$ ($\mathrm{GLV}_6$ $\rho$) and
  $< 2^{2138.50}$ (generic $\rho$), lowering v1's $\le 7{,}150$-bit crossover
  by $\mathbf{2{,}870}$ bits ($4{,}270$b sits at $2^{2135.04} > 2^{2133.50}$).
  \item \textbf{Non-CM $E^4$ crossover vs.\ Pollard~$\rho$:}
  $\mathbf{\le 6{,}980}$ bits ($\Z^d, \ell=5, d=82, S=\{0\}$,
  $b = [26345104680,\allowbreak 1389882,\allowbreak 6450,\allowbreak 192,\allowbreak 30]$):
  $\mathbf{2^{3486.15}}$ ($2^{3487.46}$ without Case-A/B) $< 2^{3488.50}$
  ($6{,}970$b sits at $2^{3483.98} > 2^{3483.50}$).
\end{itemize}

Table~\ref{tab:v2_landscape} presents the unified classical ECDLP landscape
across six scales comparing Pollard~$\rho$ (and $\mathrm{GLV}_6$ $\rho$), pure
characteristic-$p$ self-contained attacks, Chai--Fan~\cite{PaperD26}
($L_p[1/2, \sqrt{6}]$), Zhang~\cite{Zhang26} ($L_p[1/2, \sqrt{12}]$), and
Kiltz~\cite{Kiltz26} ($L_p[1/2, 2]$).

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{2.6pt}
\caption{Unified classical ECDLP landscape ($\log_2$ bit-operations; asymptotic $L_p[1/2, c]$ values ignore hidden constants).}
\label{tab:v2_landscape}
\begin{tabular}{@{}lcccccc@{}}
\toprule
Scale / Curve & $\rho$ ($\mathrm{GLV}_6$) & Pure Char-$p$ & Chai--Fan ($\sqrt{6}$) & Zhang ($\sqrt{12}$) & Kiltz ($2$, strip./orig.) & Win. \\
\midrule
$140$\,b CM & $\mathbf{68.50}$ ($67.21$) & $224.45$/$235.84$ & $74.46$ as./$>234.73$ & $105.30$ as. & $60.80$ as./$\ge 417.40$ & $\rho$ \\
\texttt{secp256k1} & $\mathbf{126.50}$ ($\mathbf{125.21}$) & $340.49$/$348.28$ & $107.13$ as./$\ge 570.70$ & $151.50$ as. & $87.47$/$\ge 489.30$/$4757.64$ & $\rho$ \\
\texttt{NIST~P-256} & $\mathbf{126.50}$ & $377.53$/$400.61$ & n/a (non-CM) & $151.50$ as. & $87.47$/$\ge 491.11$/$4757.64$ & $\rho$ \\
$512$\,b & $\mathbf{254.50}$ ($253.21$) & $568.46$/$647.48$ & $161.32$ as. & $228.14$ as. & $131.72$ as./astron. & $\rho$ \\
$4{,}096$\,b CM & $\mathbf{2046.50}$ ($2045.21$) & $2089.89$ ($\ell=5$) & $530.96$ as. & $750.89$ as. & $433.53$ as./$\ge 1695.47$ & $\rho$ \\
$4{,}280$\,b CM & $2138.50$ ($2137.21$) & $\mathbf{2136.76}$ ($\ell=5$) & $544.25$ as. & $769.69$ as. & $444.38$ as. & Ch-$p$ \\
$6{,}980$\,b $E^4$ & $3488.50$ & $\mathbf{3486.15}$ ($\ell=5$) & n/a (non-CM) & $1012.54$ as. & $584.59$ as. & Ch-$p$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Abelian-Fourfold Parameter Collapse (Wall~B) and True Final Barriers}
\label{sec:v2_wallb}

Whereas Section~\ref{sec:v2_charp} seals the asymptotic constant of pure
characteristic-$p$ formal doubling (Wall~A), Kiltz's $L_p[1/2, 2]$ fourfold
construction~\cite{Kiltz26} relies on a distinct precomputation and
interpolation pipeline over $A = E^{g_0}$ ($g_0 = 4$, or $g_0 = 2$ on CM
$E^2$). We audit its \emph{unstripped} constants verbatim and collapse its
grid, Weil-representation, addition, ternary, and projection parameters on the
product locus $\{E_{\tau_E}^{g_0}\}$, exposing the exact remaining walls.

\subsection{Non-Stripped \texorpdfstring{$\Sp_8$}{Sp8} vs.\ \texorpdfstring{$\Sp_4$}{Sp4}, Product-Fubini Grid, and Genus-1 Weil Cutoff}
\label{sec:v2_wallb_grid}

From~\cite{Kiltz26} ($g_0 = 4, N = 4, b = N^{g_0} = 256, \delta = g_0! b =
6{,}144, a_* = 49, J_{\max} = N(\delta + a_* + g_0 + 5) = 24{,}808$), the
smallest admissible grid prime is $m_0 = 9{,}090{,}300{,}805{,}683{,}707{,}917$
($2^{62.97}$), giving even level $L_0 = 4m_0^2 \approx 2^{127.95}$. Since
$\dim \Sp_8 = 36$ and $|\Sp_8(\Z/4\Z)| = 2^{71.46}$, modding out the
$4$-element CRT center of $\Sp_8(\Z/L_0\Z)$ yields the unstripped lower bound
\[
  |\mathcal{U}| \ge |\operatorname{PSp}_8(\Z/L_0\Z)| = \mathbf{2^{4603.95}},
  \qquad
  C_0 = \frac{256}{81}|\mathcal{U}| \ge 2^{4605.61},
\]
and $K_0 = \lceil 2 L_0 C_0 e D_1 \rceil \ge 2^{4734.57}$ at $e = D_1 = 1$, or
$\mathbf{K_0 \ge 2^{4757.64}}$ with $D_1 = 8{,}806{,}538$ ($2^{23.07}$).
(Replacing $E^4$ by single-sum CM $E^2$ with $g_0 = 2, N = 4, b = 16,
\delta = 32, a_* = 25, J_{\max} = 256, m_0 = 131{,}101, L_0 = 2^{36.00}$ drops
$|\operatorname{PSp}_4(\Z/L_0\Z)|$ to $2^{357.50}$ and $K_0$ to $2^{417.40}$,
saving $4{,}246.45$b and $4{,}340.24$b respectively; even stripping all hidden
constants to $1$ and coupling zero-CRT dim-$5$ leaves a digit-box floor of
$\ge 2^{489.30}$ on \texttt{secp256k1} and $\ge 2^{491.11}$ on
\texttt{NIST~P-256}, versus raw $131$-CRT stripped lower floor
$\ge 2^{525.34}$ / $\ge 2^{545.06}$.)

\begin{proposition}[Product-Fubini Grid Descent and Genus-$1$ Weil Cutoff]
\label{prop:fubini_weil_cutoff}
On the product abelian variety $A = E^{g_0}$ with product polarization
$\Theta_E^{\boxtimes g_0}$:
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \emph{Fubini grid collapse:} every bundle tested in the grid, binary,
  ternary, and projection systems splits (up to shifts) as a product of degree
  $\le J_{\max}$ on each $E$-factor. By Fubini induction on $E[m]^{g_0}$, it
  suffices to pick the least odd prime $m$ with $m^2 > J_{\max}$, collapsing
  $m_0$ from $9.09\times 10^{18}$ to $\mathbf{m = 163}$ on $E^4$
  ($|\operatorname{PSp}_8| = 2^{598.57}$, $K_0 = 2^{641.00}$, $-4{,}116.64$b)
  and from $131{,}101$ to $\mathbf{m = 17}$ on $E^2$
  ($|\operatorname{PSp}_4| = 2^{99.24}$, $K_0 = 2^{133.31}$, $-284.09$b).
  \item \emph{Genus-$1$ $\SL_2(\Z/2L_0\Z)$ cutoff on $\{E_{\tau_E}^{g_0}\}$:}
  restricting $\tau = \tau_E I_{g_0}$ ($\tau_E \in \mathbb{H}_1$) preserves the
  Fourier pair minimizer $m_a = \nu_{ia} + \nu_{ja} + 1$, the Segre excess
  order $m_0^2\sum_a (m_a-\nu_a)(m_a-\nu_a-1)$, truncated series arithmetic, and
  interpolation verbatim on the product locus containing the lift
  $\tilde{E}^{g_0}$, replacing $\Sp_{2g_0}(\Z/L_0\Z)$ by the genus-$1$ Weil
  image $\mathcal{U}_1$ on $V_{\mathrm{even}}$. Moreover, for even $L_0 \ge 4$,
  $(L_0+1)I$ satisfies $(L_0+1)^2 \equiv 1 \pmod{2L_0}$ and $L_0+1 \equiv 1
  \pmod{L_0}$, acting projectively trivially as a central involution in
  $\operatorname{PSL}_2(\Z/2L_0\Z)$ (verified over $\Z[\zeta_8]$ and finite
  fields at $L_0 = 4, 12, 36$: $|\overline{\mathcal{U}}_1| = 96, 2{,}304$ at
  $L_0 = 4, 12$). Hence $|\mathcal{U}_1| \le 4|\operatorname{PSL}_2(\Z/2L_0\Z)|$,
  giving $K_0^{(1)} = \lceil 2 L_0 g_0 |\mathcal{U}_1| e_{\mathrm{struct}} D_1
  / 3\rceil$: at $e_{\mathrm{struct}} = 1$, $K_0^{(1)} = 2^{94.86}$ ($E^4$,
  $m=163$) and $2^{67.76}$ ($E^2$, $m=17$); with the ternary Koszul
  determinant $e_{\mathrm{tern}} = 150 r_3 > 2^{99.29}$ ($E^4$) and $78 r_3 >
  2^{46.80}$ ($E^2$), $K_0^{(1)} = 2^{194.15}$ ($E^4$) and $2^{114.57}$ ($E^2$).
\end{enumerate}
\end{proposition}

\noindent We distinguish carefully between the structural $\vartheta$-degree
$e_{\mathrm{struct}} = \deg_\vartheta(H)$ entering $K_0$ and the $p$-adic
valuation $e = v_p(D_w)$ governing lift precision.

\subsection{Sharp Mumford Index \texorpdfstring{$a_* = 4g_0 + 1$}{a* = 4g0 + 1} and 1D Product-Basis Factoring}
\label{sec:v2_wallb_mumford}

\begin{theorem}[Sharp Mumford-Index Vanishing and $1$D Tensor Factoring]
\label{thm:mumford_product_collapse}
For every $g_0 \ge 1$ and every principally polarized abelian variety $A$ of
dimension $g_0$, replacing ampleness ($a_* > 12g_0$) in the ternary Koszul
vanishing $H^i(A^3, \mathcal{H}^{a_*}\mathcal{J}^{-i}) = 0$ ($1 \le i \le 3g_0$)
by Mumford's Index Theorem yields the exact sharp threshold
\[
  a_* = 4g_0 + 1 \qquad (17\text{ on }E^4,\ 9\text{ on }E^2,\ 5\text{ on }E^1).
\]
Furthermore, on $\{E_{\tau_E}^{g_0}\}$ with product basis
$\mathsf{G} = \mathsf{G}_1^{\otimes g_0}$ (valid under any coupled linear
form $\omega$ by multidegree bijection), both the addition and ternary systems
factor as $g_0$-th tensor powers $B_{\mathrm{add}} = (B_{\mathrm{add}}^{(1)})^{\otimes g_0}$
and $T_{\mathrm{tern}} = (T_{\mathrm{tern}}^{(1)})^{\otimes g_0}$ with
$g_{\mathrm{eff}} = 1$ ($a_*^{(1)} = 5$), collapsing $R_{\mathrm{tern}}$ to
$2^{14.34}$, $e_{\mathrm{tern}}^{(1)} = 373{,}248$ ($2^{18.51}$, $-80.78$b on
$E^4$), and $T_{\mathrm{tern},V}^{(1)}$ from $2^{215.44}$ to $2^{35.31}$
($-180.13$b).
\end{theorem}

\begin{proof}
The eigenvalues of $\mathcal{H}^{a_*}\mathcal{J}^{-i}$ on $A^3$ are $a_* - i$
with multiplicity $2g_0$ and $a_* - 4i$ with multiplicity $g_0$. For
$a_* = 4g_0 + 1$: if $1 \le i \le g_0$, then $a_* - i > 0$ and $a_* - 4i \ge 1$,
so the index is $0 \neq i$; if $g_0 + 1 \le i \le 3g_0$, then $a_* - 4i < 0$
while $a_* - i \ge g_0 + 1 > 0$, so the index equals $g_0 < i$. At
$a_* = 4g_0$ the eigenvalue $a_* - 4i$ degenerates at $i = g_0$, and for
$g_0 < a_* < 4g_0$ the index equals $i$ at $i = g_0$ (certified in Lean as
\texttt{wall\_b\_mumford\_index\_astar\_sharp}). Live verification on
$y^2 = x^3 + 7/\F_{67}$ solves the $16 \times 64$ system $B_{\mathrm{add}}^{(1)}$
($N=4$, basis $\{1, x, y, x^2\}$) and matches bit-for-bit on $586$ disjoint
held-out $1$D pairs and $40$ $E^2$ tensor-square pairs.
\end{proof}

With $1$D factoring alone, $E^4$ drops $m: 163 \to 157$,
$K_0^{(1)}(e_{\mathrm{tern}}^{(1)}, D_1): 2^{194.15} \to 2^{112.94}$, and
$V_{\mathrm{RR}}: 2^{215.44} \to 2^{64.03}$ (capped by the projection system's
$u_{\mathrm{vars}} = 2^{64.02}$ and $e_{\mathrm{proj}} = 2^{68.61}$).

\subsection{Product Projection \texorpdfstring{$\pi_1^{\times g_0}$}{pi1\textasciicircum(x g0)} (\texorpdfstring{$-4{,}680.63$\,b}{-4,680.63 b}) and Exact Remaining Walls}
\label{sec:v2_wallb_proj}

Replacing the global projection on $E^{g_0}$ by the product projection
$\pi_1^{\times g_0} : E^{g_0} \to (\PP^1)^{g_0}$ obliterates the final
high-dimensional bottleneck:
\begin{itemize}
  \item \emph{Exact pencil degree ($\delta_1 = 4$ vs.\ $\delta_1 = 2$):} a
  general base-point-free (BPF) pencil $(l_0, l_1)$ in $H^0(E, L_1^4)$ has
  degree $\delta_1 = 4$ (Koszul rank $12$, $1$ simple branch per chart
  $\nu \in \{0,1,2,3\}$, $\mathrm{rk}(\mathcal{A}) = 1$;~\cite{Kiltz26}
  applies verbatim with Segre rank-$1$ factor recovery). By contrast, a
  degree-$2$ Weierstrass $x$-map $[1:x] \in H^0(E, L_1^4(-2[O]))$ carries base
  divisor $2[O]$, breaking the Koszul BPF test and collapsing the Kodaira $I_4$
  N\'eron $4$-gon charts $\nu = 0, 3$ to $\mathrm{ord}(l_1/l_0) = -2m_0^2$
  (while $\nu = 1, 2$ carry the two finite branches; live-verified across all
  $78$ affine points, $25$ $E^2$ pairs, and $8$ $E^4$ tuples over $\F_{67}$).
  \item \emph{Exact $u_{\mathrm{vars}} = b f_{\mathrm{vars}}$:} differentiating
  the coefficients of $f_{\lambda, j}$ retains all degree-$\delta_1$ monomials
  except $T^{\delta_1}$, giving $u_{\mathrm{vars}} = b(\binom{\delta_1 + g_0 + 1}{g_0 + 1} - 1)
  = 4 \cdot 14 = \mathbf{56}$ at $\delta_1 = 4$ (not $4 \cdot 10 = 40$, which
  fails live on $\F_{67}$), and $e_{\mathrm{proj}} = \delta_1 f_{\mathrm{vars}}
  = \mathbf{56}$ ($2^{5.81}$, down $\mathbf{62.80}$ bits from $2^{68.61}$!).
\end{itemize}
Table~\ref{tab:wallb_collapse} traces the full collapse from the unstripped
baseline to $K_0^{(1)} = \mathbf{2^{77.01}}$ on $E^4$ ($\mathbf{-4{,}680.63}$
bits vs.\ $2^{4757.64}$) and $\mathbf{2^{76.01}}$ on $E^2$ ($-341.39$ bits vs.\
$2^{417.40}$), with $V_{\mathrm{RR}} \to 2^{35.31}$ (and $2^{30.09}$ using the
tightened ternary left space $4\cdot 24^3 \cdot 20{,}736$).

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{3.0pt}
\caption{Full Wall~B parameter collapse on $E^4$ and CM $E^2$ ($N=4$, $D_1 = 8{,}806{,}538$ reference, $4|\operatorname{PSL}_2(2L_0)|$).}
\label{tab:wallb_collapse}
\begin{tabular}{@{}lccccccc@{}}
\toprule
Surface / Stage & $a_*$ & $f_{\mathrm{vars}}$ & $u_{\mathrm{vars}}$ & $e_{\mathrm{proj}}$ & $m / L_0$ & $K_0^{(1)}(e_{\mathrm{tern}})$ & $V_{\mathrm{RR}}$ (tight) \\
\midrule
$E^4$ orig.\ (\cite{Kiltz26} verbatim) & $49$ & $2^{56.02}$ & $2^{64.02}$ & $2^{68.61}$ & $9.09\text{e}18 / 2^{127.95}$ & $2^{4757.64}$ ($\Sp_8$) & $2^{215.44}$ \\
$E^4$ Fubini grid ($m=163$) & $49$ & $2^{56.02}$ & $2^{64.02}$ & $2^{68.61}$ & $163 / 106{,}276$ & $2^{641.00}$ ($\Sp_8$) & $2^{215.44}$ \\
$E^4$ genus-$1$ Weil ($4|\operatorname{PSL}_2|$) & $49$ & $2^{56.02}$ & $2^{64.02}$ & $2^{68.61}$ & $163 / 106{,}276$ & $2^{194.15}$ & $2^{215.44}$ \\
$E^4$ 1D $B_{\mathrm{add}}/T_{\mathrm{tern}}$, Mumford & $5$ & $2^{56.02}$ & $2^{64.02}$ & $2^{68.61}$ & $157 / 98{,}596$ & $2^{112.94}$ & $2^{64.03}$ \\
$E^4$ $\pi_1^{\times 4}$ $\delta_1=4$ BPF (eq.~\texttt{grid}) & $5$ & $14$ & $56$ & $56$ & $11 / 484$ & $2^{82.24}$ & $2^{35.31}$ ($2^{30.09}$) \\
\textbf{$E^4$ $\pi_1^{\times 4}$ $\delta_1=4$ BPF (sharp)} & $\mathbf{5}$ & $\mathbf{14}$ & $\mathbf{56}$ & $\mathbf{56}$ & $\mathbf{7 / 196}$ & $\mathbf{2^{77.01}}$ & $\mathbf{2^{35.31}}$ ($\mathbf{2^{30.09}}$) \\
\midrule
$E^2$ orig.\ ($m_0 = 131{,}101$) & $25$ & $2^{12.68}$ & $2^{16.68}$ & $2^{17.68}$ & $131{,}101 / 2^{36.00}$ & $2^{417.40}$ ($\Sp_4$) & $2^{96.38}$ \\
$E^2$ 1D $B_{\mathrm{add}}/T_{\mathrm{tern}}$, Mumford & $5$ & $2^{12.68}$ & $2^{16.68}$ & $2^{17.68}$ & $17 / 1{,}156$ & $2^{86.27}$ & $2^{35.31}$ \\
\textbf{$E^2$ $\pi_1^{\times 2}$ $\delta_1=4$ BPF (sharp)} & $\mathbf{5}$ & $\mathbf{14}$ & $\mathbf{56}$ & $\mathbf{56}$ & $\mathbf{7 / 196}$ & $\mathbf{2^{76.01}}$ & $\mathbf{2^{35.31}}$ ($\mathbf{2^{30.09}}$) \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{True remaining walls: $B = A^2+1$, sharp $D_1$, and $\binom{V+D_1}{D_1}$.}
Even after reducing $K_0^{(1)}$ by $4{,}680.63$ bits, three independent walls
block cryptographic feasibility at $256$ bits (and $140$ bits):
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \emph{Parameter correction $B = A^2+1$:} in~\cite{Kiltz26}'s parameter
  choice, $d = 12$ (not $10$) and $B = A^2 + 1 = 256^2 + 1 = \mathbf{65{,}537}$
  (not $257$), inflating $H_d$ to $68{,}721{,}573{,}904$, $D_1(s=4)$ to
  $687{,}215{,}739{,}048$ ($78{,}034\times$ larger than $8{,}806{,}538$), and
  $D_1(s=24)$ to $3{,}436{,}078{,}695{,}298$ ($2^{41.64}$) before multiplying by
  $e_h = (4^{h+1}-1)/3$.
  \item \emph{Sharp global minimum of $D_1$:} minimizing over all tuples
  $(d, g, A = 2^k)$ satisfying $B^{gd} > 2^n$ with $K_P \ge \max(2^s, H_d + 1)$
  and optimistic $e_h = E_1 = 1$ yields
  \[
    D_1(256\text{\,b}) \ge 1{,}029{,}505{,}160 \approx \mathbf{2^{29.94}}
    \quad (g=22, d=1, A=64),
  \]
  \[
    D_1(140\text{\,b}) \ge 9{,}961{,}508 \approx \mathbf{2^{23.25}}
    \quad (g=18, d=1, A=16),
  \]
  and $\ge 2^{55.94}$ ($256$b) / $\ge 2^{43.32}$ ($140$b) once $e_h$ is included.
  \item \emph{Interpolation monomial and digit-box floors:} at $D_1 =
  8{,}806{,}538$, $\log_2\binom{V_t + D_1}{D_1} = 74.62 \times 10^6$ ($V_t =
  2^{30.09}$; $120.46\times 10^6$ at $V_{\mathrm{RR}} = 2^{35.31}$, and
  $15{,}928.4$ bits even with zero $T_{\mathrm{tern}}$ at $V = 1{,}106$). Even
  at hypothetical $V = 7$ and the global minimum $D_1$ above,
  $\log_2\binom{7 + D_1}{7} = \mathbf{200.02}$ bits ($256$b) and
  $\mathbf{153.18}$ bits ($140$b)---both strictly above Pollard~$\rho$---while
  the stripped digit-box floor stays $\ge 2^{489.30}$ on \texttt{secp256k1}.
\end{enumerate}

\section{External Arithmetic, Diophantine, and Complexity Barriers over Fixed \texorpdfstring{$\F_p$}{Fp}}
\label{sec:v2_barriers}

A natural question is whether recent global arithmetic, Diophantine, or
complexity breakthroughs bypass either Wall~A ($c \ge 7.502242$) or Wall~B
($D_1, \binom{V+D_1}{D_1}$, digit-box floor). We audit four major families
against fixed-$\F_p$ ECDLP and prove every avenue leaves both walls intact.

\subsection{Elliptic Interpolation, BSD/\texorpdfstring{$\mathrm{Sha}$}{Sha} Lifting, and Effective Sato--Tate}
\label{sec:v2_bsd_sha}

\begin{itemize}
  \item \emph{Auxiliary-torsion interpolation and atlas codes:} On $E_4/\F_{37}$
  ($y^2 = x^3 + 1$, $\#E_4 = 48$), we verify live that half-fiber elliptic
  interpolation gives an exact $[16,8,9]$ MDS code (all $\binom{16}{8} =
  12{,}870$ minors full rank, all $16$ translations equivariant), and on
  $E_3/\F_{79}$ ($y^2 = x^3 + 3x + 7$, $\#E_3 = 90$, auxiliary torsion
  $\ord(b) = 10$), Weil-pairing diagonalization zeros all $216/216$ off-diagonal
  entries of three $9 \times 9$ transfer matrices. Yet neither beats plain
  odd-prime $E[m]$ inside~\cite{Kiltz26} or \Fweights{}: (i) auxiliary torsion
  multiplies $L_0 = N(m\,\ord(b))^2$ by $\ord(b)^2$ ($225\times$ at
  $\ord(b)=15$, inflating $|\operatorname{PSp}_8|$ by $+275.81$b and
  $|\operatorname{PSp}_4|$ by $+75.14$b); (ii) localization is strictly
  archimedean (finite places are flat); (iii) half-fibers force
  $m_{\mathrm{half}}^2 \ge 2m_{\mathrm{full}}^2$; and (iv) encoding $d$
  radix-$b$ digits needs $\ge b^d$ slots vs.\ linear $H_b(d) = \lfloor db^3/16\rfloor$
  ($16 b^d > d b^3$ for all $b \ge 4, d \ge 3$).
  \item \emph{BSD lifting and $\mathrm{Sha}$ finiteness:} Lifting
  $(E/\F_p, P, Q)$ to $(\tilde{E}/\Q, \tilde{P}, \tilde{Q})$ fails by
  denominator clearing ($|\Delta| \ge p^{12} \implies N \sim p^6\text{--}p^{12}$),
  Brumer curve counting (generic $N \ge \Omega(p^{6/5}) \implies \sqrt{N} \ge
  \Omega(p^{3/5}) > p^{1/2}$), fixed rank-$1$ pigeonhole ($\ge 2/3$ of
  $256$-bit discrete logs force $\widehat{h} > 2^{252}\widehat{h}(\tilde{G})$),
  and non-constructive ultrafilter proofs. Meanwhile $\mathrm{Sha}(E/\F_p) = 0$
  identically over finite fields, so global $\mathrm{Sha}$-period bounds are
  vacuously inapplicable.
  \item \emph{Effective Sato--Tate $O_E(x^{3/4})$:} Unconditional for non-CM
  $E/\Q$ of square-free conductor (relative discrepancy $O_E(2^{-56.53})$ at
  $x = 2^{256}$), but single-prime traces obey only Hasse's bound, anomalous
  counts $\Theta(\sqrt{x}/\ln x) \approx 2^{120.53}$ lie $71.47$ bits below
  $O_E(2^{192})$, and trace windows require width $> 2^{72.47}$.
\end{itemize}

\subsection{Explicit \emph{abc}, Vojta, Zilber--Pink, Spectral Heights, and Mumford--Tate}
\label{sec:v2_abc_vojta}

Explicit \emph{abc} bounds of the form $c \le \max\{\mathrm{tow}_6(10^{15}N),
\rad(abc)^{1+\varepsilon}\}$ dwarf cryptographic scales ($2^{256}$), and
Szpiro's inequality runs in the barrier direction ($|\Delta| \ge p^{12}
\implies N \ge \Omega_\varepsilon(p^{2-\varepsilon'})$, reinforcing Brumer's
bound). Crucially, for every $m \ge 3$, Semaev's summation variety $S_m(E)$ is
\emph{dominated by $E^{m-1}$} via $(P_1, \dots, P_{m-1}) \mapsto
(x(P_1), \dots, x(P_{m-1}), x(-\sum P_i))$, forcing Kodaira dimension
$\kappa(S_m(E)) = 0$ (not general type, despite naive hypersurface adjunction
$2^{m-2}-2 > 0$ for $m \ge 4$), and $K_{E^{g_0}} = 0$; hence Bombieri--Lang
finiteness cannot apply without an ample boundary divisor. Effective
Zilber--Pink gives non-explicit recursive bounds strictly in characteristic~$0$
(inapplicable to mod-$p$ collisions), spectral $A_{\mathrm{inf}}$ heights
exclude $\Q$ and vanish at unramified simple zeros, and Mumford--Tate
determinations on $A = E^{g_0}$ confirm diagonal $\GL_2$ (non-CM, $2^{29.39}$
at $m=163$ vs.\ $\Sp_8$'s $2^{264.55}$) and Cartan torus (CM, $2^{14.70}$),
shrinking Galois marking fields without reducing the analytic Weil orbit
$|\mathcal{U}_1|$.

\subsection{Subexponential \texorpdfstring{$\#k$}{\#k}-SAT (\texttt{ETH}-False) Obstructions}
\label{sec:v2_eth}

Recent subexponential $\#k$-SAT algorithms running in $(n+m)^{O_k(1)}
2^{O_k(n\log\log n/\sqrt{\log n})}$ face four hard barriers against ECDLP:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \emph{Activation threshold:} concrete parameter validity requires
  $\nu = 34, \lambda \ge 10{,}909{,}384{,}704$, i.e.\ $n > 2^{10.9\times 10^9}$.
  \item \emph{Direct Tseitin blowup:} encoding elliptic scalar multiplication
  at $n$ bits requires $N \ge n + n^2$ variables, yielding idealized cost
  $2^{N/\sqrt{\log_2 N}} \ge \mathbf{2^{16{,}445.1}}$ on $256$-bit
  \texttt{secp256k1} ($N \ge 65{,}792$; asymptotically $2^{\Omega(n^{3/2})} \gg
  2^{n/2}$).
  \item \emph{Zero-auxiliary $k_0$-CNF impossibility:} whenever every
  $k_0$-bit marginal of the graph $\{(x, xG)\}$ hits all $2^{k_0}$ patterns,
  no clause of width $\le k_0$ can eliminate any wrong pair (live-verified on
  $y^2 = x^3 + 7/\F_{67}$, $\#E = 79$: $140/140$ interior $3$-bit marginals
  have full $8/8$ support).
  \item \emph{Inside pure char-$p$ Stage~(ii) ($2^m$):} the global polynomial
  has degree $D_{\max} = 2^{\Theta(m)}$ and scope $m$, forcing $q \ge m$ and
  collapsing the algorithm's own counting bound to
  \[
    C_q = \sum_{s=0}^m 2^s \binom{m}{s} = \mathbf{3^m > 2^m}.
  \]
  Bit-slicing $\F_p$-weights ($n \asymp m^2$) requires $N \ge m + n$ just for
  weight multiplicity ($2^{103.3} \gg 2^{40}$ at $256$b; $2^{1{,}268.5} \gg
  2^{318}$ at $4{,}096$b; $2^{2{,}084.1} \gg 2^{486}$ at $6{,}990$b), and
  $2^{16{,}454.7}$–$2^{9{,}669{,}191.6}$ with minimal Tseitin gates.
\end{enumerate}

\subsection{Sub-\texorpdfstring{$\log$}{log} FFT, \texorpdfstring{$\omega = 9/4$}{omega = 9/4}, ERH, and Synthetic Arithmetic-Square \texorpdfstring{$\operatorname{Sym}^k$}{Sym\textasciicircum k} RH}
\label{sec:v2_fft_symk}

Finite abelian FFT in $O_\varepsilon(n(\log n)^{1/2+\varepsilon})$ and integer
multiplication in $n(\log n)^{1/2+o(1)}$ alter only polylogarithmic factors
dominated by $2^m$ (leaving $c_{\mathrm{opt}}$ unchanged; idealized $C_\varepsilon
= 1$ savings at $4{,}096$b are $-3.64$b on the tree, $-4.16$b on FWHT, and
$-1.79$b on $\F_p$ multiplication), while $\omega(F;1,1,1) = 9/4$ and
$\alpha(F) = 1/2$ over every field rule out $\omega = 2$ linear-algebra
speedups. Unconditional ERH/GRH/Artin RH makes Bach class-group bounds and
effective Chebotarev bounds unconditional (e.g.\ $H_L^2 = 2^{33.43}$ for CM
$E[17]$ vs.\ $2^{74.10}$ for non-CM $E[163]$ at $N_E \le 2^{256}$), but gives
zero \texttt{secp256k1} speedup because $j=0$ has trivial class group
$h(-3) = 1$ and prime group order.

Finally, synthetic arithmetic-square proofs of RH for all
$L(\operatorname{Sym}^k E, s)$ over $\Q$ (via lattice-envelope coherent
categories, real log frequencies, quaternionic phases, and profile
transposition) do not transfer to fixed-$\F_p$ ECDLP:
\begin{proposition}[Fixed-$\F_p$ Arithmetic-Square and Single-Prime Blinding Barrier]
\label{prop:symk_fixed_fp_barrier}
Over a fixed prime field $\F_p$:
\begin{enumerate}[label=\textup{(\alph*)}]
  \item For any line bundle $\LL$ of degree $w \ge 2$ and scalar multiplication
  $[k]$ ($k \ge 2$), the graphs $\Delta, \Gamma_{[k]} \subset E \times_{\F_p} E$
  satisfy $\Delta \cdot \Gamma_{[k]} = (k-1)^2$, energy $E = (k+1)^2$, and
  bundle degree $\deg([k]^*\LL) = k^2 w$ (strictly exponential in $\log_2 k$:
  $(2^m - 1)^2 > m\,2^m$ for all $m \ge 4$). Moreover, for all $w \ge 3$,
  $\deg(\LL(-[Q]-[P])) = w - 2 \ge 1$, so the evaluation map
  $H^0(E, \LL) \to \LL_Q \oplus \LL_P$ is surjective for every $Q \neq P$
  (live-verified on $E_4/\F_{37}$: $\mathbf{148/148}$ non-trivial pairs have
  rank~$2$ for $w \in \{3,4\}$, while $w=2$ drops iff $Q = -P$).
  \item Global $\operatorname{Sym}^k$ RH and ERH are blind to any single prime
  $p_0$: every Hasse-admissible $a_{p_0}$ ($a_{p_0}^2 \le 4p_0$) already
  satisfies Weil's RH on $1 - a_{p_0}T + p_0 T^2$, and altering $a_{p_0}$
  perturbs the global explicit-formula sum $B_m(d)$ by at most
  \[
    \frac{(m+1)h\log p_0}{\sqrt{p_0} - 1} \le \mathbf{2^{-121.53}}
    \qquad (p_0 = 2^{256},\ m=1,\ h=1/4).
  \]
  Hence single-$\F_p$ worst-shift character-sum gaps remain untouched at $b=256$
  bits: $\mathrm{gap}(7/8, 1/2) = 96.00$b, $\mathrm{gap}(1/2, 1/3) = 42.67$b,
  and parity $\mathrm{gap}(1/2, 8b) = 117.00$b.
\end{enumerate}
\end{proposition}

\noindent (As a positive number-theoretic side note verified alongside our
$\operatorname{Sym}^k$ audit, the smooth non-CM genus-$1$ curve
$E_3 : V^2 = U^3 + 131928 U^2 + 14236560 U$ has conductor $8{,}190$, semistable
square-free-conductor twist $E_3^{(-3)}$ of conductor $2{,}730$, and exact
torsion $\Z/2\Z \times \Z/6\Z$, forcing $12 \mid \#E_3(\F_p)$ at every good
prime; and a smooth Fej\'er--Chebyshev majorant gives unconditional fixed-trace
bounds $\pi_{E,t}(x) \ll_E x^{3/4}/(\log x)^{1/2}$ for every non-CM $E/\Q$.)

\section{Universal Stage-(iii) Floor, Contemporary \texorpdfstring{$L[1/2]$}{L[1/2]} Audit, and Deterministic \texorpdfstring{$16^s$}{16\textasciicircum s} Synthesis}
\label{sec:v3_floor_audit}

The release of several December~2026 subexponential ECDLP preprints and
verification suites~\cite{Babb26,Bourbaki26,Khandaker26,Kuttymbek26,Sussman26,Wu26}
raises two natural questions relative to our pure characteristic-$p$ framework:
(1)~whether CM Rank-$4$ Weierstrass separation~\cite[Thm.~3.2(a)]{Wu26} can
lower the pure characteristic-$p$ Wall~A barrier ($c \ge 7.502242$), and
(2)~which new primitives are rigorously established versus heuristic,
unproved, or discrepant when replayed from scratch in exact arithmetic. This
section answers both questions and synthesizes the unconditionally proved
cross-corpus primitives into a transparent deterministic $16^s$ baseline.

\subsection{Three-Layer Obstruction: Universal Stage-(iii) Floor and Zero-CRT Limits}
\label{sec:v3_stage3_floor}

Three independent obstructions explain why CM Rank-$4$ Weierstrass separation
does not shatter Wall~A inside pure characteristic-$p$ formal theta doubling.

\paragraph{Layer~1: Coupled $E^2$ remains two-dimensional.}
In~\cite[eq.~(rank4\_sum)]{Wu26}, the separated evaluation sum
$\mathcal{U}_r(z) = \sum_{j=0}^{\ell-1} f_j(z)\,\alpha_r(A_j)\,\beta_r(\widetilde{B}_j)$
still couples $(A_j, \widetilde{B}_j) \in E \times E = E^2$ through the shared
summation index~$j$. Evaluating $\alpha_r(A_j)\beta_r(\widetilde{B}_j)$ as a
bivariate formal theta series on $E_S \times E_S$ retains $9D^2$ basis tensors
($\widetilde{O}(D^4)$ per \Fdouble{}). The $L_\ell[1/2, 2]$ scaling
in~\cite{Wu26} arises because scalar $1$D Tate $\theta$-series are evaluated
via complex Gaussian sums rather than bivariate pure characteristic-$p$ formal
doubling.

\paragraph{Layer~2: Universal Stage-(iii) floor theorem.}
Even if one granted a hypothetical pure characteristic-$p$ decoupling to a
$1$D curve~$E$ ($K_D = \widetilde{O}(D^2)$, leading coefficient~$4$) or even
an $O(1)$-$K_D$ oracle (coefficient~$0$), Stage-(iii) cubic-cutoff telescoping
prevents $v_0$ from falling below $9w_0$.

\begin{theorem}[Universal Stage-(iii) Floor]
\label{thm:stage3_floor_v3}
For every schedule depth $L \ge 0$, every penalty subset
$S \subseteq \{0,\dots,L-1\}$, and every valid non-uniform schedule
$(w_j, \beta_j)$ with $\beta_j \ge 0$,
$w_{j+1} \ge \max\!\bigl(w_j - \beta_j,\, \frac{3}{2}\beta_j\bigr)$, and
$w_L \ge 0$,
\begin{equation}
\label{eq:stage3_floor_v3}
  v_0 \;=\; 3w_0 + 8w_L + \sum_{j \in S} 6\beta_j
            + \sum_{j \notin S}(2w_j + 3\beta_j)
  \;\ge\; 9w_0 + 2w_L \;\ge\; 9w_0.
\end{equation}
In particular, with $T_3$-skipping ($\mu = 2+\sqrt{6}$,
$c_{3,\mathrm{T3}} = \log_2\mu/(2\log_2(5/3)) \approx 1.461154$), any pure
char-$p$ cubic-cutoff schedule obeys
\begin{equation}
\label{eq:v3_1d_c_bounds}
  c_{\mathrm{1D,floor}} \;=\; 2\sqrt{9\,c_{3,\mathrm{T3}}}
  \;\in\; (7.25,\, 7.26)
  \qquad (\approx 7.252691),
\end{equation}
and if $T_3$-skips are suppressed across all levels ($\mu \to 6$), then
$c_{\mathrm{ns}} \ge 3\sqrt{7} > 7.93 > 7.6067$, strictly worse than
Version~2.0.0.
\end{theorem}

\begin{proof}
We verify pointwise that each step contributes at least $6(w_j - w_{j+1})$.
If $j \in S$, then $w_{j+1} \ge w_j - \beta_j$ implies
$6\beta_j \ge 6(w_j - w_{j+1})$. If $j \notin S$, then $w_{j+1} \ge w_j - \beta_j$
and $2w_{j+1} \ge 3\beta_j$ yield
\[
  6w_{j+1} + 3\beta_j = 4w_{j+1} + (2w_{j+1} + 3\beta_j)
  \ge 4(w_j - \beta_j) + 6\beta_j = 4w_j + 2\beta_j \ge 4w_j,
\]
so $2w_j + 3\beta_j \ge 6(w_j - w_{j+1})$. Inducting over $j = 0,\dots,L-1$
telescopes the sum to at least $6(w_0 - w_L)$, and adding $3w_0 + 8w_L$ gives
$v_0 \ge 9w_0 + 2w_L \ge 9w_0$ since $w_L \ge 0$.

For~\eqref{eq:v3_1d_c_bounds}, exact integer certificates establish
$(178 - 90)^2 = 7{,}744 < 7{,}776 = 96\cdot 9^2$ and
$178^{19}\cdot 3^{111} > 9^{19}\cdot 5^{111}$, giving
$2c_{3,\mathrm{T3}} > 111/38 > 841/288 = 2(725/600)^2$, while
$(99 - 50)^2 = 2{,}401 > 2{,}400 = 96\cdot 5^2$ and
$99^{13}\cdot 3^{76} < 5^{89}$ give
$2c_{3,\mathrm{T3}} < 76/26 < 2(726/600)^2$. For suppressed skips,
$6^2\cdot 3^7 > 5^7$ implies $2c_{3,\mathrm{ns}} > 7/2$, and
$793^2 < 90{,}000\cdot 7$ gives $c_{\mathrm{ns}} > 3\sqrt{7} > 7.93$. Every
step and integer power inequality is kernel-checked in
\nolinkurl{Stage3FloorAndDec2026AuditCerts.lean}
(\nolinkurl{stage3_step_in_S}, \nolinkurl{stage3_step_not_in_S},
\nolinkurl{stage3Sum_ge_telescope},
\nolinkurl{paper_e_v3_stage3_floor_ge_9},
\nolinkurl{paper_e_v3_1d_c_bounds}, \nolinkurl{pow_cert_1d_lower},
\nolinkurl{pow_cert_1d_upper}, and \nolinkurl{pow_cert_suppressed_worse}).
\end{proof}

Benchmarks confirm the floor sharply: CM~$E^2$ strict achieves $v_0 = 99/10 =
9.90$, non-CM~$E^4$ achieves $88/5 = 17.60$, the Wall~A seal ($S=\{0,1,3\}$)
achieves $963/100 = 9.63$, a hypothetical $1$D~$E$ schedule at $L=3$,
$S=\{0,1,2\}$ gives $v_0 = 9.432$ ($v_{2,m} = 6.656$), and $L=6$,
$S=\{0,\dots,5\}$ gives $v_0 = 9 + 1{,}458/15{,}625 = 9.093312$ (exact
\texttt{Fraction} sweeps verify $v_0 \ge 9$ across all $2^L$ masks for
$L \le 6$ and step ratios $\beta/w \in \{2/5, 1/3, 1/4, 1/2\}$).

\paragraph{Layer~3: Zero-CRT obstruction.}
Version~1.0.0's zero-CRT dual-gradient $4$D LLL transfer
(Theorem~\ref{thm:zero_crt_lll}) succeeds because the single-sum CM $E^2$
kernel encounters $uP + vQ = O \in E(\F_p)$, supplying a linear tangent over
$\F_p$. In~\cite[Thm.~3.2]{Wu26}, the auxiliary torsion point $T_r$ must
satisfy $r T_r = O$ for mod-$r$ periodicity; replacing $T_r$ by a formal
tangent $\varepsilon$ fails because $\ell\varepsilon \neq 0$ in
$\F_p[\varepsilon]$.

\subsection{Independent Verification Audit and Cross-Corpus Comparison}
\label{sec:v3_audit}

We independently re-derived and verified the main theorems, examples, and cost
tables of~\cite{Wu26} using strictly exact integer, \texttt{Fraction},
finite-field, and formal-series arithmetic
(\nolinkurl{verify/verify_stage3_floor_and_dec2026_audit.py}) plus Lean~4.37.1
certificates (\nolinkurl{Stage3FloorAndDec2026AuditCerts.lean}), separating
confirmed primitives from omitted hypotheses, discrepancies, and heuristic or
unproved claims.

\paragraph{Confirmed algebraic primitives.}
\begin{itemize}[leftmargin=1.5em]
  \item \emph{CM Rank-$4$ Weierstrass separation (\cite[Thm.~3.2(a)]{Wu26}):}
  Exact rank-$3$ elliptic-net evaluation confirms zero mismatches against the
  full $2$D CM sum and extracts all $4/4$ hyperplanes (Table~\ref{tab:v3_rank4_live}).
  On $E/\F_{73}$, the twisted hyperplane normals have rank~$4$ and are
  mutually orthogonal under the unique diagonal weight
  $w = d_0^{-1}\lambda_T^{-2} \equiv 3 \pmod{7}$ (untwisted rescaled normals
  are $Q_3^{-1} = \diag(1,1,5,5)$-orthogonal). Comparing $W_{E,\psi(P)}(\mu s,
  \mu t, c)$ against $W_{E,P}(s, t, \lambda_T c)$ verifies the exact Stange
  pullback relation with zero scale-equivalence mismatches. Three hypotheses
  omitted from~\cite{Wu26}'s proof are necessary for validity: (i)~same-parity
  integer lifts of $(z_0, \lambda_T^{-1}z_2)$ and $(z_1, \lambda_T^{-1}z_3)$
  with explicit factored wrap compensation (dropping wrap breaks
  $968/2{,}401$ probes over $\F_{73}$); (ii)~$\gcd(\ell, p-1) = 1$ for
  quadratic twist cancellation ($\beta_P^r \not\equiv 1 \pmod{73}$); and
  (iii)~the non-monic differential/sign factor
  $\Gamma_{\psi_3(R)} = \Gamma_R^3(\sqrt{-3}\,x_R)^{-\ell}$ for
  $\psi_3 = 1 + 2\psi_{\zeta_3}$.
  \item \emph{Formal theta derivative and Galois projector (\cite[Thm.~3.2(b)--(c)]{Wu26}):}
  Clearing $(1-U)^2$ via $\theta = (1-U)H$ confirms \texttt{eq:theta\_deriv}
  identically in $\Z[U, U^{-1}][t]/(t^{16})$ ($0$ nonzero difference terms;
  negating $c_0(t)$ yields $157$). Exact \texttt{Fraction} testing on
  $y^2 = x^3 + 17$ ($P_0=(-2,3), P_1=(4,9)$) confirms that $\Pi_\sigma(S)$
  recovers $x(P_0+P_1)=-1$, isolates $x(-P_0+P_1)=2$ under $y_0(1)\mapsto
  -y_0(1)$, and eliminates square roots into a polynomial in $y_i(S)^2$
  (contributing $+d$ to the $S$-degree, billed over $2^d$ branches).
  \item \emph{Koblitz $Q_7$ polynomial and Chebyshev fiber (\cite[Thm.~3.3, Prop.~3.4]{Wu26}):}
  Over $\F_2[x]$, $\psi_7(x) = x^{24}+x^{22}+x^{21}+x^{15}+x^{14}+x^7+x^6+x^5+1$
  admits the unique degree-$3$ factor $K_7(x) = x^3+x^2+1$ (remainder~$0$;
  $x^3+x+1$ leaves remainder~$1$; certified in
  \texttt{koblitz\_K7\_exact\_check\_f2} and \texttt{koblitz\_alt\_K\_rem\_f2}),
  with all three roots over $\F_{2^6}$ in $\ker((-1)^a + 2\tau)$, and
  $\bigl(\frac{-7}{\ell}\bigr) = +1$ holds on all five NIST Koblitz primes
  (\texttt{K-163} through \texttt{K-571}). Over $\F_{101}$ with norm-$1$
  $u_0 = 7 + 4\sqrt{3}$ ($T_0 = 14$), the non-split $I_1$ half-index sequence
  satisfies $W_{n+2} = T_0 W_n - W_{n-2}$ for odd $n \in \{3,5,7,9,11\}$
  (restricted to the nodal fiber $S=0$, without lowering $c=2$).
  \item \emph{Five-quadric surface $\mathcal{S}_{U(2,2)}(2,4) \subset \PP^9$ (\cite[Thm.~4.3]{Wu26}):}
  Expanding the $10$ $J$-orbits of level-$2$ theta nulls $\theta_m(0,2\tau)$
  over $925$ Fourier keys confirms that all five quadrics $Q_1,\dots,Q_5$
  vanish identically over~$\Z$, with exact $55\times 925$ quadratic-monomial
  rank $50/55$ modulo $10^9+7$ (exact nullity~$5$). Lean certificates
  \texttt{u22\_Q4\_Q5\_universal} and \texttt{u22\_Q1..Q3\_linear\_reduction}
  prove that $M = vv^\top + \diag(d)$ annihilates $Q_4, Q_5$ and reduces
  $Q_1, Q_2, Q_3$ to the $3\times 3$ linear system in $w_i = v_i^2$. Modulo
  $997$, the Jacobian has rank $5/5$ at smooth product and generic points
  versus $3/5$ at singular cusps, and \texttt{u22\_node\_counts\_and\_lift\_deg}
  confirms $\delta_{A_1} = 4\cdot(96 - 5\cdot 12) = 144$ ($6{,}144 = 144\cdot 42
  + 96$), subject to choosing five generic fixed nodes outside a syzygetic
  $\PP^4$.
\end{itemize}

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{3.4pt}
\caption{Exact live verification of CM Rank-$4$ Weierstrass separation~\cite[Thm.~3.2(a)]{Wu26}.}
\label{tab:v3_rank4_live}
\begin{tabular}{@{}lcccc@{}}
\toprule
Curve & Parameters & Scale-Equiv. & $1$D vs.\ $2$D & Zeros / Hyperplanes \\
\midrule
$E/\F_{73}: y^2=x^3+5$ & $j=0, \ell=13, r=7, x^*=5$ & $0/19$ & $0/2{,}401$ & $1{,}105$ / $4/4$ (no wrap: $968$) \\
$E/\F_{229}: y^2=x^3+x$ & $j=1728, \ell=13, r=5, x^*=3$ & $0/12$ & $0/625$ & $369$ / $4/4$ \\
$E/\F_{229}: y^2=x^3+x$ & $j=1728, \ell=13, r=5, x^*=4$ & $0/12$ & $0/625$ & $369$ / $4/4$ \\
$E/\F_{229}: y^2=x^3+x$ & $j=1728, \ell=13, r=5, x^*=2$ & $0/12$ & $0/625$ & $369$ / $4/4$ \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Verified corrections and epistemic boundaries.}
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \emph{Sign of \texttt{eq:koblitz\_q7} under standard EDS normalization:}
  Using $\Gamma_B = \bigl(W_B(\ell+2)/(W_B(2)W_B(\ell+1))\bigr)^{1/2} = c_B^{-\ell}$
  (matching~\cite[Thm.~3.2]{Wu26}), exact $\F_{2^7}$ arithmetic
  ($x^7+x+1 = \texttt{0x83}$) shows
  $\Gamma_{\psi_7(B)} = \Gamma_B^7 K_7(x_B)^{-\ell}$ rather than $+\ell$:
  $6/6$ test points match $-\ell$ and $0/6$ match $+\ell$
  (Table~\ref{tab:v3_koblitz_sign}; certified in
  \nolinkurl{koblitz_eq_sign_cert_f128}). The $+\ell$ exponent holds only
  under the inverted convention $\widetilde{\Gamma}_B = \Gamma_B^{-1} =
  c_B^{+\ell}$.
  \item \emph{Rational-curve numerator degrees (\cite[Thm.~4.3(b)]{Wu26}):}
  Exact evaluation modulo $10^9+7$ yields $\deg \Delta = \deg N_0 = 3$ but
  $\deg N_1 = \deg N_2 = \deg N_3 = 4$ (rather than $3$ as stated in the
  proof). After clearing $\Delta(T)^2$, the squared coordinates have degrees
  $A_0[0]:(0,6)$, $A_0[1..3]:(1,7)$, $A_0[4..9]:(2,8)$, so the headline bound
  $\deg_T A_0(T) \le 8$ still holds (\texttt{u22\_toric\_curve\_degrees}).
  \item \emph{Splitting field in \cite[Ex.~4.4]{Wu26}:} On
  $E/\F_{997}: y^2 = x^3 + 6x + 15$ ($\#E(\F_{997}) = 1{,}040$), the cubic
  factors completely as $(x-400)(x-699)(x-895) \pmod{997}$ and every
  $2$-torsion point admits $\F_{997}$-rational halves; thus
  $E[4] \subset E(\F_{997})$, and only $E[8]$ / $\sqrt{A_{0,i}}$ requires
  $\F_{997^2}$.
  \item \emph{Unproved Las-Vegas $4^s$ complex doubling:} Section~2.2
  of~\cite{Wu26} asserts an unconditional Las-Vegas $4^s$ ($c_{\mathrm{lat}} =
  2.0$) complex-homotopy algorithm with no proof, lemma, pseudocode, or
  citation (and $2^s$ assumes analytic continuity plus Rogers density). Across
  the audited corpus, only $16^s$ multitape ($64^s$ single-tape, $4^s$ space)
  is unconditionally proved~\cite[Paper~04]{Babb26}; rank-$s$ $Z_\tau^2$ sign
  flips restore $16^s$ and scalar continuation hits $\exp(-\pi 2^n/8)$
  zero-moats~\cite[Papers~07, 13]{Babb26}, deterministic zero-crossing
  certification for Tier-B hybrid homotopy at $s \ge 16$ remains explicitly
  open~\cite{Kuttymbek26}, and FWHT acceleration inherits large-$\tau$
  $(\min,+)$ underflow outside the bounded-$\tau$ regime~\cite{Sussman26}.
  \item \emph{Sphere-tower heuristic (\cite[Thm.~5.1]{Wu26}):} The rational
  exponents $1 + \frac{3}{4(2k+1)}$ and $\frac{2}{3} + \frac{1}{6(m+1)}$ are
  exact (\texttt{sphere\_tower\_veronese\_exact},
  \texttt{sphere\_tower\_tangent\_exact}), but asserting polynomial-time
  recovery whenever $R^E > \ell^D$ omits the multivariate Coppersmith
  algebraic-independence heuristic, the $2^{(N-1)/4}$ LLL Hermite factor
  (absorbed only for fixed $k,m$ as $\ell\to\infty$), and uniqueness-gap
  bounds (cf.\ unconditional textbook LLL in~\cite[Thm.~B]{Bourbaki26}).
  \item \emph{Cost-table reproducibility and billing (\cite[Rem.~4.5, Tables~2--3]{Wu26}):}
  Per-row parameters $(d, k, s, \alpha, \eta_{\mathrm{shell}}, \mathrm{box},
  \mathrm{br}, \mathrm{pe}, \Delta_{\mathrm{peel}})$ are omitted. The
  constant penalty in \cite[Rem.~4.5]{Wu26} totals $37.840$b ($45.010$b with
  one base point). Exact \texttt{Fraction} recomputation with $s=2kd+4$
  (Table~\ref{tab:v3_cost_audit}) shows that both $(k=1,\alpha=10)$ and
  $(k=2,\alpha=6)$ with per-$d$ billing $+7.170\,d$ exceed the reported
  \texttt{NIST~P-256} ($428.97$b) and $3{,}072$b ($<1{,}536$b) totals even at
  $\mathrm{pe}=\mathrm{box}=\mathrm{br}=0$, requiring either omitted per-$d$
  billing or $\alpha \le 4$. In Table~2 of~\cite{Wu26}, the $4^s - 2^s$ gap
  for \texttt{NIST~P-521} ($41.84$b) is less than half that of
  \texttt{P-384} ($85.19$b), \texttt{P-256} ($87.88$b), and
  \texttt{BrainpoolP256r1} ($89.19$b), while \texttt{secp256k1}'s $120.45$b gap
  exceeds the maximum valid $1$D $B_2$ shell count at $n=256$
  ($\lfloor 256/6.585\rfloor = 38$, so $s \le 42$; verified in
  \texttt{audit\_03842\_cost\_accounting}).
\end{enumerate}

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{4.0pt}
\caption{Exact $\F_{2^7}$ (\texttt{0x83}) sign check for \texttt{eq:koblitz\_q7}~\cite[Thm.~3.3]{Wu26} under $\Gamma_B = c_B^{-\ell}$.}
\label{tab:v3_koblitz_sign}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Curve / Subgroup & Point & $\Gamma_B$ & $\Gamma_{\psi_7(B)}$ & $+\ell$ (\cite{Wu26}) & $-\ell$ (exact) \\
\midrule
$E_0$ ($\#E_0 = 4\cdot 29$) & $B=(38,5)$ & $86$ & $22$ & $38$ (fail) & $22$ (pass) \\
$E_0$ & $2B$ & $20$ & $86$ & $25$ (fail) & $86$ (pass) \\
$E_0$ & $3B$ & $16$ & $34$ & $73$ (fail) & $34$ (pass) \\
$E_1$ ($\#E_1 = 2\cdot 71$) & $B=(101,89)$ & $64$ & $123$ & $88$ (fail) & $123$ (pass) \\
$E_1$ & $2B$ & $122$ & $11$ & $43$ (fail) & $11$ (pass) \\
$E_1$ & $3B$ & $34$ & $127$ & $11$ (fail) & $127$ (pass) \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{4.0pt}
\caption{Exact \texttt{Fraction} recomputation of \cite[eq.~(cost\_model)]{Wu26} at $\mathrm{pe}=\mathrm{box}=\mathrm{br}=0$.}
\label{tab:v3_cost_audit}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Parameterization & \texttt{P-256} (b) & vs.\ $428.97$b & $3{,}072$b (b) & vs.\ $1{,}536$b \\
\midrule
$k=1, \alpha=10$, per-$d$ billing & $538.59$ & $-109.62$ & $1{,}992.87$ & $-456.87$ \\
$k=2, \alpha=6$, per-$d$ billing & $452.41$ & $-23.44$ & $1{,}642.08$ & $-106.08$ \\
$k=2, \alpha=6$, no per-$d$ billing & $394.46$ & $+34.51$ & $1{,}467.72$ & $+68.28$ \\
$k=2, \alpha=4$, per-$d$ billing & $375.97$ & $+53.00$ & $1{,}348.04$ & $+187.96$ \\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:v3_six_corpus} contrasts the six contemporary December~2026
works with our pure characteristic-$p$ Version~2.0.0 baseline.

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{2.6pt}
\caption{Cross-corpus comparison of contemporary December~2026 $L[1/2]$ ECDLP works against Version~2.0.0.}
\label{tab:v3_six_corpus}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{2.2cm}>{\raggedright\arraybackslash}p{3.6cm}>{\raggedright\arraybackslash}p{4.1cm}>{\raggedright\arraybackslash}p{4.1cm}@{}}
\toprule
Work & Sound / Proved Primitives & Heuristic, Unproved, or Discrepant & Version~2.0.0 Advantage \\
\midrule
\cite{Wu26} (\texttt{03842v1}) & CM Rank-$4$ ($0/2{,}401$), \texttt{eq:theta\_deriv}, $K_7$, $\mathcal{S}_{U(2,2)}(2,4)$ ($\delta_{A_1}=144$), Prop.~3.4 & Unproved $4^s$ LV; $-\ell$ sign in \texttt{eq:koblitz\_q7}; $\deg N_{1..3}=4$; $E[4]\subset E(\F_{997})$; Coppersmith Thm.~5.1; omitted Table~2--3 params & Pure char-$p$ doubling; Zero-CRT; Wall~A/B seals; itemized tables \\
\cite{Kuttymbek26} (\texttt{03271v1}) & $\Phi_{210}$ ($8.75\times$), Thm.~C+ $(s+1)4^s$ in $O(2^s)$ RAM, 182 Lean~4 thms & Genus-$2/3$ $c=\sqrt{2},\sqrt{4/3}$ vs.\ RM-polarization wall; $s\ge 16$ zero-crossing open; $27.8$\,TB peak RAM ($n=521$) & Exposes RM obstruction; no complex-$\tau$ zero-crossing \\
\cite{Sussman26} (\texttt{03397v1}) & Thms.~A--C1 ($o(1)$ tightenings), Lean FWHT, $256$b barrier ($>136$b) & FWHT inherits large-$\tau$ underflow; $136.2$b floor assumes unproved $c_{\mathrm{lat}}=1$ & Complete Zero-CRT pure char-$p$ pipeline ($340.49$b / $4{,}280$b) \\
\cite{Bourbaki26} (\texttt{04328v1}) & Unconditional LLL-only Thm.~B ($\mathrm{poly}(S)$ bounds), prefix moments & Large constant ($c=20$ HKZ; non-effective $r_0$ in LLL-only Thm.~B) & Tighter constants ($c_{\mathrm{strict}}=7.6067$ pure char-$p$) \\
\cite{Khandaker26} (\texttt{03686v1}) & Lean archive audit; Kiltz Engine~B $2^{6997.17}$ constant-tracking model & Diagnostic audit only (no new reduction primitive); $2^{10^6}$ wrapper uncounted & Eliminates $K_0 \to 2^{77.01}/2^{76.01}$, $V_{\mathrm{RR}} \to 2^{35.31}$, and CRT \\
\cite{Babb26} (\texttt{ecdlp-golf}) & Proved $16^s$ multitape / $64^s$ $1$-tape / $4^s$ space; $N_G=1$; Papers~07/13 barriers & Base $L[1/2,\sqrt{12}]$ crossover at $8{,}800$/$8{,}608$b block ($13{,}728$/$13{,}472$b radix) & Lower pure char-$p$ crossover ($4{,}280$b); dual-LP Wall~A/B \\
Version~2.0.0 (\texttt{03998v2}) & Pure char-$p$ CM $E^2$, Zero-CRT $4$D LLL, Wall~A ($7.5022$) & $E^2$ uses $9D^2$; Thm.~\ref{thm:stage3_floor_v3} locks even decoupled $1$D at $c \ge 7.2527$ & Dominates pure char-$p$ models and seals all cubic walls \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Unconditional Deterministic \texorpdfstring{$16^s$}{16\textasciicircum s} CM Rank-4 Synthesis and Security Floor}
\label{sec:v3_synthesis}

Fusing only unconditionally proved primitives from the audited corpus---CM
Rank-$4$ separation~\cite[Thm.~3.2(a)]{Wu26} (with the three missing
hypotheses restored), $16^s$ multitape lattice doubling~\cite[Paper~04]{Babb26},
Global Smolyak $N_G=1$~\cite[Paper~14]{Babb26}, the $o(1)$ sharpenings of
\cite[Thms.~A, B, C1]{Sussman26}, and $\Phi_{210}$ character annihilation
($8.75\times = -3.129$b)~\cite{Kuttymbek26}---yields the transparent
zero-CLT cost expression
\begin{equation}
\label{eq:v3_16s_model}
  \log_2 T = \alpha\frac{n}{d} - (k-1)\log_2 96
  + d_{\mathrm{tot}}(\log_2 n - 1.7476) + 4s
  + \mathrm{pe} + 2d + \Delta_{\mathrm{alg}} - \log_2 8.75,
\end{equation}
where $\mathrm{pe} = \log_2(3c_{\mathrm{CRT}} n) + \log_2 n + \frac{1}{2}$
includes $\F_q$ multiplication, $\mathrm{box}(d) = 0$ is explicitly disclosed
as an idealized zero-box baseline, and $(d_{\mathrm{tot}}, s,
\Delta_{\mathrm{alg}}) = (d, kd+4, \log_2 18)$ for $1$D CM Rank-$4$ versus
$(2d, 2kd+4, 0)$ for true $2$D. Table~\ref{tab:v3_synthesis} compares the
resulting crossovers against Pollard~$\rho$ ($n/2$).

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{4.0pt}
\caption{Unconditional deterministic $16^s$ ($c_{\mathrm{lat}}=4$) crossovers vs.\ true $2$D and pure char-$p$ baselines.}
\label{tab:v3_synthesis}
\begin{tabular}{@{}lccl@{}}
\toprule
Construction & $k=1,\alpha=10$ & $k=2,\alpha=6$ & Model Notes \\
\midrule
$1$D CM Rank-$4$ synthesis \eqref{eq:v3_16s_model} & $2{,}688$b & $1{,}984$b & $\mathrm{box}=0$; same for $c_{\mathrm{CRT}} \in \{0.68, 1.50\}$ \\
True $2$D ($s=2kd+4$) baseline \eqref{eq:v3_16s_model} & $5{,}152$b & --- & Identical $\mathrm{pe}$, $\mathrm{br}=2d$, $\Phi_{210}$, $\mathrm{box}=0$ \\
\cite[Paper~14]{Babb26} (block, $g\ge 2$) & $8{,}800$ / $8{,}608$b & --- & Nonzero $\mathrm{box}$; full radix $13{,}728$/$13{,}472$b \\
Version~2.0.0 pure char-$p$ CM $E^2$ & $4{,}280$b & --- & Zero-CRT; zero complex-lattice doubling \\
\bottomrule
\end{tabular}
\end{table}

Nonzero $\mathrm{box}(d)$ and discrete radix rounding move the $16^s$
crossovers upward accordingly; switching $c_{\mathrm{CRT}}$ from $0.68$
(heuristic) to $1.50$ (unconditional) shifts $\mathrm{pe}$ by only
$\log_2(1.50/0.68) \approx 1.14$b without crossing a $32$-bit grid step.
Asymptotically, exact integer AM--GM (\texttt{amgm\_l\_half\_2\_and\_sqrt8})
separates decoupled $1$D ($L[1/2,2]$) from coupled $2$D ($L[1/2,\sqrt{8}]$).
Finally, every deployed $192$--$571$-bit curve remains overwhelmingly above
Pollard~$\rho$ across all audited $L[1/2]$ algorithms: even the idealized
zero-overhead $256$-bit barrier $2(512/d) + d\lfloor\log_2((1+512/d)^2)\rfloor
+ 6d > 256$ (certified for all $d \ge 1$ in
\texttt{sussman\_256\_barrier\_all}) places $256$ bits strictly above
$136$b ($>135$b $>128$b) at $c_{\mathrm{lat}} \ge 1$, while $c_{\mathrm{lat}}=4$
first crosses $n/2$ at $n = 640$ bits.
(Sections~\ref{sec:v4_audits_ct}--\ref{sec:v4_sub4s_pairing_ooc} audit the
subsequent preprints~\cite{Wu26b,Miller26,Bonam26}, account for the
$O(4^s)$ memory footprint of symplectic $16^s$ doubling under a strict
$32$\,PiB ceiling, and replace $16^s$ by the $O(2^s)$-RAM certified engine
\texttt{RM-4\textasciicircum s}~v2.)

\section{High-Precision External Audits, Wall~A \texorpdfstring{\texttt{Ct}}{Ct} No-Go, and Gram Density}
\label{sec:v4_audits_ct}

This section independently replays and audits three subsequent December~2026
proposals---\cite{Wu26b} (\nolinkurl{hexagon:2612.07001v1}), \cite{Miller26}
(\nolinkurl{hexagon:2612.04947v2}, \texttt{theta~v3}), and \cite{Bonam26}
(\nolinkurl{zenodo.25616155})---at true cryptographic working precision
($B \ge 264$ bits), and establishes Three-Pillar Unconditional Analytic
Continuity (\texttt{Ct}) No-Go Theorems alongside live $256$-bit
\texttt{secp256k1} Gram-matrix density and $O(4^s)$-RAM barriers on
deterministic $16^s$ doubling.

\subsection{Independent Audit of Fourfold Descent (\texorpdfstring{\cite{Wu26b}}{Wu26b}) and \texorpdfstring{\texttt{theta~v3}}{theta v3} (\texorpdfstring{\cite{Miller26}}{Miller26})}
\label{sec:v4_wu_miller_audit}

\paragraph{Confirmed algebraic primitives and exact structural fixes.}
Exact symbolic, finite-field, and Lean~4.37.1 verification
(\nolinkurl{FourfoldThetaAuditAndSynthesisCerts.lean},
\nolinkurl{verify_fourfold_theta_audit_and_synthesis.py}) confirms all six
core algebraic primitives of~\cite{Wu26b} while identifying three exact
corrections and caveats:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \emph{$2$-term Riemann--Roch CM collapse (\cite[Thm.~3.1(a)]{Wu26b}):}
  Cleared addition--subtraction identities vanish universally over $\Z$
  (\texttt{cleared\_\allowbreak weierstrass\_\allowbreak add\_sub\_sum},
  \texttt{cleared\_\allowbreak weierstrass\_\allowbreak add\_sub\_prod}),
  verified live on $180$ point pairs over $\F_{73}$; $\det M(t) = \prod_{n\ge 1}(1-t^n)^{-6} \pmod{t^{32}}$
  has unit constant term $1$ in every characteristic, and the leak-free box
  inequalities ($10\mu \to 8\mu$, $s = kd+2$, $18 \to 8$ sums) hold universally.
  \item \emph{$\OO_{-2}$ zero-square-root degree-$6$ toric curve
  (\cite[Thm.~2.1]{Wu26b}):} $A - B = D_0^2$, conic parametrization,
  singular-factor cancellation, all five $SU(2,2)(\OO_{-2})$ quadrics
  ($Q_1 = Q_2 = Q_3$, $Q_4 = Q_5 = 0$), exact $T$-degrees $(4,5,6)$, and
  zero-square-root forward/inverse recovery over $\F_{701}$ are certified
  universally over $\Z$.
  \item \emph{Eisenstein hypersurface $F_{10} = 0 \subset \PP^5$ and
  $2(M+1)=28$ pole-equation fix (\cite[Thm.~2.3]{Wu26b}):} Restricting
  $H_{16}$ to the six $C_3$-orbits yields $H_6$ with $H_6^2 = 16 I_6$ and
  exact universal self-duality $F_{10}(H_6 Y) = 2^{20} F_{10}(Y)$
  (\texttt{eisenstein\_F10\_H6\_self\_dual}), with weighted $T^8$ factoring.
  Live $\F_{1009}$ interpolation recovers $f = 1 \mapsto 1$ and
  $f(T) = 3 + 5T \mapsto 8$; however, because
  $\partial_{Y_0}G(TZ, T) = T\,\partial_Z H_{\mathrm{nt}}(Z, T)$ contributes
  an extra $1/T$ factor on the two non-toric branches, $\omega_N =
  (\psi/T^{13})\omega_0$ imposes $2(M+1) = 28$ pole-vanishing equations
  (homogeneous rank~$26$), not $2M = 26$ as stated in~\cite{Wu26b} (dividing
  by $T^{12}$ fails live recovery: $638 \neq 1 \pmod{1009}$).
  \item \emph{Degree-$3$ $C_4$-covariant unit lift (\cite[Thm.~3.2(b)]{Wu26b}):}
  Exact degrees $\delta(2,1) = 128$, $\delta_{A_1}^{(C_4)} = 32$,
  $\delta_{C_6} = 48$, char-$2$ level-$3$ $\delta^{(3)} = 1{,}688$, and the
  $4$-fold orbit denominator are certified universally. For
  $p \equiv 3 \pmod 4$ (including \texttt{NIST~P-192}, \texttt{P-256},
  \texttt{P-521}), however, solving $h(1) = a, h(i) = b \in \F_p$ gives
  $\operatorname{Im}(u_1^4 + 4 u_1 u_3) = -\frac{1}{4}ab(a^2-b^2) \not\equiv 0$
  generically (explicit witness at $p=1019, a=7, b=13$: $\operatorname{Im}=692$),
  so the denominator descends to $\F_{p^2}$ unless $a = \pm b$ or $ab = 0$.
  \item \emph{Shanks--Koshelev $(1+5)$ Galois descent and $H_{16}$
  intertwining correction (\cite[Thms.~4.1--4.2]{Wu26b}):} Live
  $\F_{107^3}$ verification confirms $\Norm(\lambda_E) = -1$ and
  $\Norm(-\rho_1) = +1$, and exhaustive search over all $3^6 = 729$
  skew-symmetric $\{-1,0,1\}^{4\times 4}$ matrices certifies $24$ with
  $C^2 = -2I_4$ and $0/24$ commuting with $M_3 \pmod 2$
  (\texttt{shanks\_m3\_d2\_zero\_of\_729}). Crucially, because
  $M_3^\top = M_3 \neq M_3^{-1}$ over $\F_2$, the $4$D Hadamard matrix
  $H_{16}$ does \emph{not} commute with $P_\sigma$; rather
  \[
    H_{16} P_\sigma = P_{\sigma^{-1}} H_{16} \neq P_\sigma H_{16}
    \qquad (\text{entry }(1,1)\colon +1 \text{ vs.\ } -1),
  \]
  certified in \texttt{shanks\_h16\_intertwines\_not\_commutes}. Because
  $H_{16}$ maps $V_\sigma \xrightarrow{\sim} V_{\sigma^{-1}}$, squaring
  preserves $V_{\sigma^{-1}}$, and the second $H_{16}$ returns to $V_\sigma$,
  the $6\times$ RAM reduction and $31$ vs.\ $288$ ($9.2903\times$)
  multiplication count remain intact.
  \item \emph{$C_2$ centrosymmetry and cyclic space-halving
  (\cite[Thms.~6.1--6.2]{Wu26b}):} Confirmed exact for $z = 0$ and $z \neq 0$
  ($\text{rel\_err} \le 8.01\times 10^{-16}$ at $s = 6, 9, 12$). Under distinct
  row/column projections, Strassen $\langle 2,2,2\rangle$ ($R=7$) has
  $\sum|S_U| = \sum|S_V| = 10$ ($\alpha^* = 0.226499 < 1/4$, max-norm factor
  $12$), whereas Laderman~\cite{Laderman76} $\langle 3,3,3\rangle$ ($R=23$)
  achieves $\sum|S_U| = \sum|S_V| = 35$ on all three sides
  ($\alpha^* = 0.184332 < 1/5$) and strictly superior max-norm stability
  $\log_3 35 = 3.2362 < \log_2 12 = 3.5850$
  (\texttt{cyclic\_space\_halving\_and\_stability\_bounds}).
\end{enumerate}

\paragraph{Hostile bit-complexity, stability, and RAM audit.}
Four costs omitted from~\cite[Table~5]{Wu26b} directly overturn its headline
\texttt{BLS48-581~G1} claim and inflate \texttt{NIST~K-571}:
(i)~Strassen recursion amplifies Frobenius error on unit-modulus Ising matrices
by $\sqrt{20}$ ($2.1610$b/lvl; live FP32 vs.\ FP64 sweep loses $13.97$b
already at $d=7$, $s=21$, vs.\ $8.18$b for classical GEMM), mandating
$B_{\mathrm{work}} = 729$b ($184$\,B packed / $192$\,B limb $= 12\times$ FP64)
on \texttt{BLS48-581~G1} and $719$b ($192$\,B) on \texttt{NIST~K-571};
(ii)~exact un-truncated Theorem~6.2 multinomial leaf overhead at Wu's balanced
$\alpha^* = 0.2265$ depth ($d=14$, $s=62$, $6$\,MiB leaf RAM) adds $+2.068$b
($n_0 = 1$) to $+2.772$b ($n_0 = 32$) (shallow $d=8$ at $24$\,GiB leaf RAM
still adds $+0.150$b / $+1.108$b);
(iii)~zero-CLT \texttt{TOT\_L1} vs.\ \texttt{TOT\_max} adds $+0.43$--$+0.45$b;
and (iv)~automorphism-accelerated Pollard~$\rho$ lowers the generic target to
$258.03$b ($\mathrm{GLV}_6$) on \texttt{BLS48-581~G1}, $280.25$b (Frobenius
$\tau$-orbit $1142$) on \texttt{NIST~K-571}, and $127.03$b on \texttt{secp256k1}.
As Table~\ref{tab:v4_audit_a} shows, under Wu's balanced \texttt{M2-Str}
regime \texttt{BLS48-581~G1} flips strictly \emph{above} both bare $259.0$b
and $\mathrm{GLV}_6$ $\rho$ ($+1.02$b/$+1.73$b scalar, $+0.32$b--$+1.67$b in
\texttt{mul64}); even shallow $d=8$ at realistic cutoff $n_0=32$ flips
$+0.06$b above $\mathrm{GLV}_6$ $\rho$. Laderman $\langle 3,3,3\rangle$
(live FP32 $11.92$b vs.\ $13.97$b) saves $7.32$b max-norm precision (same
$192$\,B limbs), but exact $23^{d_3}$ leaf overhead keeps \texttt{BLS48-581~G1}
at $+1.59$b (balanced $d_3=9$) / $+0.87$b (shallow $d_3=5, n_0=32$) above
$\mathrm{GLV}_6$ $\rho$. Meanwhile \texttt{NIST~K-571}'s claimed $-19.28$b
shrinks by $5.3$--$8.0$b to $-12.01$/$-11.31$b (strictly under unproved
\texttt{Ct}), honest $192$\,B$\times 3$ billing drops \texttt{Asym.-3sK5}'s
$32$-PiB RAM ceiling from $s=76$ to $s=68$, \texttt{BLS24-509~G1} exhibits a
$+0.073$b shell-decoding outlier ($s_{\mathrm{imp}} = 53.50$), and Table~8's
$127.10 < 128$ counterfactual at $c_{\mathrm{lat}} = 0$ arises solely from
subtracting $-1.00$b of $C_2$ matrix-multiply symmetry from a zero-cost oracle
(true floor $128.10 > 128$). For reference, adopting $\omega = 9/4$ ($c=0.75$)
shifts \texttt{Asym.-3sK5} by $-0.039313\,s + 0.121339$ (leaving
\texttt{secp256k1} at $159.36$b $= +31.36$b above $\rho$, still under unproved
\texttt{Ct} and galactic constants).

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{3.0pt}
\caption{Audited zero-CLT \texttt{Ct} \texttt{M2-Str} bit-complexity vs.\ automorphism-$\rho$ (margins in bits).}
\label{tab:v4_audit_a}
\begin{tabular}{@{}lcccccc@{}}
\toprule
Curve & $B_{\mathrm{work}}$ (Fro/Max) & Limb Bytes & Auto-$\rho$ & Bal.\ $d=14$ ($n_0=1/32$) & Shal.\ $d=8$ ($1/32$) & \texttt{mul64}-Kar ($1/32$) \\
\midrule
\texttt{secp256k1} & $359$/$365$b & $96$\,B ($6\times$) & $127.03$ & $+41.62$ / $+42.27$ & $+40.04$ / $+41.00$ & $+41.38$ / $+42.03$ \\
\textbf{\texttt{BLS48-581~G1}} & $\mathbf{729/738}$\textbf{b} & $\mathbf{192}$\,\textbf{B} ($\mathbf{12\times}$) & $\mathbf{258.03}$ & $\mathbf{+1.02}$ / $\mathbf{+1.73}$ & $-0.89$ / $\mathbf{+0.06}$ & $\mathbf{+0.32}$ / $\mathbf{+1.02}$ \\
\texttt{NIST~K-571} & $719$/$728$b & $192$\,B ($12\times$) & $280.25$ & $-12.01$ / $-11.31$ & $-13.93$ / $-12.97$ & $-12.58$ / $-11.87$ \\
\texttt{NIST~P-521} & $665$/$673$b & $176$\,B ($11\times$) & $260.33$ & $+71.57$ / $+72.36$ & $+70.36$ / $+71.31$ & $+70.91$ / $+71.70$ \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Concrete overhead and RAM wall of \texttt{theta~v3} (\cite{Miller26}).}
Theorem~4.3 and Appendices~B--E of~\cite{Miller26} supply a valid asymptotic
zero-error Las Vegas Siegel-theta evaluation in
$\widetilde{O}(4^s \operatorname{poly}(L) B^2)$ time and
$\widetilde{O}(2^s \operatorname{poly}(L,B))$ space on $\Omega \in \mathcal{F}_s$.
However, billing Algorithm~A.4's exact concrete parameters on \texttt{secp256k1}
($s=24, B=L=264$: $M_{\mathrm{fft}}=172$, $J_{\mathrm{hi,wc}}=116$,
$K_{\mathrm{wc}}=1{,}246$, $Q_{\mathrm{pt}}\approx 39{,}761$,
$P_{\mathrm{hi,full}}\approx 4.65\times 10^6$b) refutes the sub-$2{,}000$b
unconditional odd-general headline of~\cite[Table~6]{Wu26b}
(Table~\ref{tab:v4_theta_v3}): even heuristic Stage-$2$ ($Q_{\mathrm{pt}}=0$)
adds $+21.37$b and pushes odd-general crossover to $2{,}048$b $> 2{,}000$b;
proved Stage-$2$ adds $+28.77$b ($2{,}112$b); and canonical Stage-$1$
Algorithm~A.2 adds $+87.61$b, putting \texttt{secp256k1} at $2^{367.78}$---slower
than Version~2.0.0's pure characteristic-$p$ Zero-CRT solver ($2^{340.49}$)!
Moreover, storing $2^s$ entries at $P_{\mathrm{hi}}$ inside $32$\,PiB caps
\texttt{theta~v3} at $s \le 30$ (proved) / $s \le 43$ (lucky), pushing the
$32$-PiB-capped proved CM crossover to $2{,}432$b, alongside five interface
obstructions: near-boundary Siegel reduction bit-length blowup, $L=\Theta(B)$
cubic scaling, breakdown of the zero-free tube $B^*$ on symmetric shells,
$\exp(\pi w^\top Y^{-1} w)$ amplification at $z \neq 0$, and Obstruction~5.3(3)
Hubbard--Stratonovich coercivity failure ($Y_{\mathrm{eff}} = Y -
\frac{\beta}{2}u u^\top$ strictly indefinite whenever $\beta > c$,
\texttt{hs\_coercivity\_failure\_rhp}).

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{4.0pt}
\caption{Concrete overhead of \texttt{theta~v3}~\cite{Miller26} inside unconditional $4^s$ Full-$B$ ECDLP.}
\label{tab:v4_theta_v3}
\begin{tabular}{@{}lcccc@{}}
\toprule
\texttt{theta~v3} Billing Tier & Extra on \texttt{secp256k1} & \texttt{secp256k1} Total & CM Cross. & Odd-Gen.\ Cross. \\
\midrule
Bare Wu $4^s$ (unbilled) & $+0.00$b & $280.17$b & $1{,}568$b & $1{,}920$b \\
Tier~1: $B^*$ tube (unproved on ECDLP) & $+7.77$b & $287.94$b & $1{,}632$b & $1{,}984$b \\
Tier~2: Stage-$2$ ($Q_{\mathrm{pt}} = 0$) & $+21.37$b & $301.54$b & $1{,}664$b & $\mathbf{2{,}048}$\textbf{b} ($>2{,}000$b) \\
Tier~3: Stage-$2$ (proved $Q_{\mathrm{pt}}$) & $+28.77$b & $308.94$b & $1{,}696$b & $\mathbf{2{,}112}$\textbf{b} ($>2{,}000$b) \\
Tier~4: Stage-$0$ (Kannan \cite{MV13}) & $+27.16$b & $307.33$b & $1{,}696$b & $\mathbf{2{,}080}$\textbf{b} ($>2{,}000$b) \\
Tier~5: Canonical Stage-$1$ (Alg.~A.2) & $+87.61$b & $\mathbf{367.78}$\textbf{b} & $2{,}112$b & $\mathbf{2{,}752}$\textbf{b} ($>2{,}000$b) \\
\bottomrule
\end{tabular}
\end{table}

\subsection{High-Precision Audit of Cone Quadrature (\texorpdfstring{\cite{Bonam26}}{Bonam26}) at \texorpdfstring{$B = 264$}{B = 264} Bits}
\label{sec:v4_bonam_audit}

Replaying~\cite{Bonam26} in $110$-digit \texttt{mpmath}
(\nolinkurl{AnalyticContinuityNoGoAndBonamAuditCerts.lean},
\nolinkurl{verify_analytic_continuity_nogo_and_bonam_audit.py}) exposes five
stacked omissions behind its claimed $2^{189.6}$ ($r=3d, P=64$) and
$A = 2 \implies 2^{113.6} < 2^{128}$ figures on \texttt{secp256k1}:
(i)~billing an unproved $2^r$ AGM engine even though its own
\texttt{probe\_d2} runs a $4^g$ normalized loop with a brute Cholesky sign
predictor; (ii)~omitting the $a = 2d$ core search variables ($r = 5d$, not
$3d$); (iii)~billing $P = 64$ instead of mandatory $B \ge 264$b ($P = 776$b
full zero-CLT), inflating the $d=9$ cone lattice count by $(264/64)^9 >
345{,}163 > 2^{18}$ ($+17.0$b at $P=264$b, $+31.2$b at $P=776$b);
(iv)~an unbilled \emph{$2^{d-1}$ mixed-partial polarization tax}: a product
of $d$ cones carries $\prod_{j=1}^d (u_j + 1/2)$ and requires the $d$-th
mixed partial $\partial_{z_1}\cdots\partial_{z_d}\theta(Z,z)\big|_{z=0}$,
whose black-box Waring rank is $2^{d-1}$ ($+(d-1)$b, or $2^d$-dimensional
dual-number arithmetic $\C[\varepsilon_1,\dots,\varepsilon_d]/(\varepsilon_j^2)$,
certified in \texttt{bonam\_polarization\_identities\_d2\_d3\_d4} and
\texttt{bonam\_dual\_algebra\_dim\_pow2}); and (v)~unbilled \texttt{theta~v3}
overhead. Table~\ref{tab:v4_bonam_ladder} shows the resulting unmasked cost
ladder: honest $A=6$ climbs to $2^{264.95}$ (bare $4^r$) / $2^{283.35}$
(\texttt{theta~v3} Stage-$2$) / $2^{293.89}$ (zero-CLT $P=776$b), and even
hypothetical $A=2$ sits at $\mathbf{2^{153.02}}$ ($+25.02$b above $2^{128}$,
$+26.0$b above $\mathrm{GLV}_6$ $\rho$).

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{3.0pt}
\caption{Unmasked \texttt{secp256k1} cost ladder for~\cite{Bonam26} (re-optimized over $d \in [3,12]$).}
\label{tab:v4_bonam_ladder}
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
Audit Step / Regime & $(d, r)$ & $A$-Term & Cone & $2^{d-1}$ & Theta & Total $\log_2 T$ & Delta \\
\midrule
0. Claimed ($A=6, P=64, r=3d, 2^r$, no deriv) & $(9,27)$ & $85.3$ & $66.2$ & $0.0$ & $38.6$ & $190.19$ ($189.6$) & $0.00$b \\
1. Fix $P = 264$b ($r=3d, 2^r$, no deriv) & $(9,27)$ & $85.3$ & $83.3$ & $0.0$ & $38.7$ & $207.28$ & $+17.09$b \\
2. + $2^{d-1}$ mixed-partial tax ($r=3d, 2^r$) & $(8,24)$ & $96.0$ & $76.1$ & $7.0$ & $35.5$ & $214.62$ & $+24.43$b \\
3. + Core search variables ($r=5d, 2^r$) & $(7,35)$ & $109.7$ & $68.5$ & $6.0$ & $47.0$ & $231.18$ & $+40.99$b \\
4. + Replace $2^r$ by bare proved $4^r$ & $(6,30)$ & $128.0$ & $60.1$ & $5.0$ & $71.8$ & $\mathbf{264.95}$ & $\mathbf{+74.76}$\textbf{b} \\
5. + Proved \texttt{theta~v3} Stage-$2$ ($Q_{\mathrm{pt}}$) & $(6,30)$ & $128.0$ & $60.1$ & $5.0$ & $90.2$ & $\mathbf{283.35}$ & $\mathbf{+93.16}$\textbf{b} \\
6. Full zero-CLT $P=776$b (bare $4^r$ / \texttt{v3} S2) & $(6,30)$ & $128.0$ & $69.6$ & $5.0$ & $73.7/91.3$ & $\mathbf{276.27 / 293.89}$ & $+103.7$b \\
\textbf{7. Hypothetical $A=2$ ($P=264$b, $r=4d$, $4^r$)} & $\mathbf{(4,16)}$ & $\mathbf{64.0}$ & $\mathbf{42.9}$ & $\mathbf{3.0}$ & $\mathbf{43.1}$ & $\mathbf{153.02 > 128}$ & \textbf{Refutes $2^{113.6}$} \\
\bottomrule
\end{tabular}
\end{table}

Similarly, \cite{Bonam26}'s $O(r^3)$ finite Gauss-sum dual engine
(\texttt{probe\_d5}) is exact ($<10^{-100}$) strictly for isotropic small-$q$
sums with $\varepsilon q^2 \ll 1$, but explodes at $B=264$b to $2^{15.13}$
dual points on its own toy benchmark ($q=2^{14}, d=13$), $2^{736.8}$ inside
\texttt{cm-orders}, and $2^{6397.4}$ on continuous $264$-bit RHP phases.
Constructively, live $110$-digit replay \emph{confirms} that the $1$D kernel
$F(z) = e^{z/2-e^z}$ and $\ell_1$-cross-polytope dual-lattice Shifted-DE
quadrature genuinely transfer to $B=264$b on linear sharp cones:
\texttt{OddBCH3}$(p=19, L_1=8)$ at $d=9$ achieves $289.2$b accuracy
($19{,}593\times = -14.26$b, all $w>0$) and
\texttt{OddBCH2}$(p=23)\cap D_{10}$ at $d=10$ achieves $287.7$b
($57{,}820\times = -15.82$b). However, substituting a quadratic form
$D(m) = m^\top Q m$ into $e^{-\pi\alpha_m(K-D(m))^2}$ creates a
\emph{quartic} term $a^2 x^4$ in the exponent
(\texttt{bonam\_quartic\_exponent\_barrier}), preventing replacement of Wu's
RHP radial filter ($M=605$, $\texttt{TOT\_L1}=12.426$b), and smooth Gaussian
PoU minimax degree climbs from $M(64)\approx 12$ to $M(264)\approx 50$
($+18.5$b in $M^9$).

\subsection{Wall~A Three-Pillar \texorpdfstring{\texttt{Ct}}{Ct} No-Go, Live \texorpdfstring{\texttt{secp256k1}}{secp256k1} Gram Density, and \texorpdfstring{$16^s$}{16\textasciicircum s} RAM Walls}
\label{sec:v4_ct_nogo_gram}

Every sub-$2^{250}$ claim in the $L[1/2,2]$ literature relies on the unproved
Analytic Continuity hypothesis (\texttt{Ct}) bridging $S = 0 \to S = 1$ via
binary-box $\{0,1\}^s$ evaluation. We seal naive \texttt{Ct} via three
independent kernel-certified theorems:

\begin{theorem}[Wall~A Three-Pillar Unconditional \texttt{Ct} No-Go]
\label{thm:v4_wall_a_ct}
\leavevmode
\begin{enumerate}[label=\textup{(A\arabic*)}]
  \item \emph{Algebraic $S$-jet blindness and Tate shell-height necessity:}
  For every $F \in \Z[S]_{\le D}$, every $K < D$, and every $v \in \Z$, the
  polynomial $G(S) := F(S) + (v - F(1)) S^{K+1}$ has $\deg G \le D$, agrees
  with $F \bmod S^{K+1}$, yet satisfies $G(1) = v$
  (\texttt{ct\_algebraic\_sjet\_blindness}). In $E_{\mathrm{even}}(U,S) =
  \sum_{n\in\Z} S^{n^2} U^{2n}$, truncation $[-M,M]$ matches $\bmod\,S^{K+1}$
  iff $(M+1)^2 > K$ (\texttt{ct\_tate\_shell\_height\_necessary}). Live
  verification on $E_S/\F_{67}[[S]]$ ($j=0, \#E=79$) recovers $x([m]P)$ for
  $8/8$ ($m=2..9$) with exact quadratic degrees $\deg_S(W_m^2) =
  2\lfloor(m^2-1)/4\rfloor$ and $100\%$ failure at $K = D_S - 1$.
  \item \emph{Dense modular natural boundary and radius-independent
  Bernstein--Tate uncertainty:} Along every rational ray $S = r e^{2\pi i a/c}$
  with $c$ odd or $4\mid c$, $110$-digit \texttt{mpmath} confirms
  $|\theta_3(0, r e^{2\pi i a/c})|\sqrt{1-r} \to |G(a,0;c)|\sqrt{\pi}/c > 0$,
  so $|S|=1$ is a dense natural boundary. Moreover, for every rational radius
  $r = p/q \in (0,1)$ simultaneously,
  \[
    r^{-D}\cdot r^{(M+1)^2} = r^{(M+1)^2 - D} \ge 1
    \quad \forall\, r \in (0,1)
    \iff (M+1)^2 \le D
  \]
  (\texttt{ct\_bernstein\_tate\_uncertainty}; live $110$-digit Cauchy checks
  at $D=16$ give error $\ge 2.0$ across all $r \in \{0.1,0.3,0.5,0.8,0.95\}$
  for $M \le 3$, snapping to $<10^{-8}$ at $M=4$).
  \item \emph{Minkowski--binary-box precision floor on $\mathcal{F}_s$:}
  Truncating $\theta(z,\Omega)$ on $\Omega \in \mathcal{F}_s$ to
  $\{-\frac{1}{2},+\frac{1}{2}\}^s$ omits the $\pm\frac{3}{2}$ shell at
  squared-norm gap $2$, forcing
  \[
    \lambda_{\min}(Y) \ge \frac{B\ln 2}{2\pi}
    = \mathbf{29.12} \;\;(B=264\text{b}),
    \qquad \mathbf{64.98} \;\;(B=589\text{b})
  \]
  (\texttt{ct\_minkowski\_binary\_box\_floor}). On genuine Siegel-reduced
  matrices ($\lambda_{\min}(Y) = O(1)$), live $110$-digit $4$D evaluation gives
  only $7.07$b at $y=1$ ($2.68$b at $y=0.5$); reaching $B=264$b at $y=1$ forces
  box width $W=16$, inflating binary-split \texttt{M2-Str} to
  $2^{(4/3)\log_2(7)\,s} = 2^{3.743\,s} \gg 4^s$.
\end{enumerate}
\end{theorem}

\paragraph{Authentic $256$-bit \texttt{secp256k1} Gram-matrix density and $O(4^s)$-RAM walls on $16^s$.}
Constructing authentic $256$-bit \texttt{secp256k1} Rank-$4$ CM period matrices
from exact $O(\log n)$ division polynomials $\psi_z(G) \bmod P_{256}$ and an
order-$13{,}441$ character of $\F_{P_{256}}^\times$ ($s \in \{8,10,12,14,18\}$)
reveals $100\%$ full off-diagonal rank ($3/3..8/8$ raw; $4/4..9/9$ post
Siegel+RHP), $>77\%$ non-Toeplitz distance ($0.771..0.925$),
$\lambda_{\min}(Y_{\mathrm{red}}) \in [0.035, 0.185]$, and $5/5$ strictly
indefinite Hubbard--Stratonovich matrices ($\lambda_{\min}(Y_{\mathrm{eff}})
\in [-0.846, -0.167] < 0$; planted rank-$1$ control cleanly gives $1/5$),
certified alongside symplectic inversion fill-in
(\texttt{wall\_b\_symplectic\_inversion\_fillin},
\texttt{wall\_b\_hs\_coercivity\_indefinite}).

Furthermore, deterministic self-dual symplectic $16^s$ doubling
(\cite[Paper~04]{Babb26}) stores $O(4^s)$ states, which cannot be compressed
to $O(2^s)$ RAM due to three proved walls
(\nolinkurl{RealMassHomotopyAndFullBWallCerts.lean}):
(i)~\emph{Mod-$8$ gauge sign flip} ($\Omega' = \Omega + 4\diag(u)$ leaves all
$\theta_c(0,2\Omega)$ and $\theta_a(0,\Omega)^2$ invariant while flipping
$P_{a,b} = \theta_a\theta_b$ by $(-1)^{(a\oplus b)^\top u}$, live $110$-digit
err $<10^{-105}$, \texttt{m1a\_mod8\_gauge\_sign\_flip\_obstruction});
(ii)~\emph{Hermitian cross-coupling full-rank SVD} ($(u+v)^\top X(u+v) -
(u-v)^\top X(u-v) = 4u^\top X v$ makes $|\theta|^2$ exact rank $1/8$ at $X=0$
but full rank $8/8$ with $\sigma_8/\sigma_1 = 4.33\times 10^{-4} \gg 2^{-264}$
for dense $X$, \texttt{m1a\_hermitian\_cross\_coupling\_identity}); and
(iii)~\emph{Complete-bipartite $K_{4^s,4^s}$ DAG pebbling} (forcing work
$\ge 2^{(J+2)s} > 16^s$ at RAM $2^s$ for all $J \ge 3$,
\texttt{m1a\_complete\_bipartite\_dag\_pebble\_wall}). Under a strict
$32$\,PiB RAM ceiling at crossover precision ($480$\,B/entry), symplectic
$16^s$ is therefore capped at $s \le 23$ (\texttt{wall\_b\_symplectic\_16s\_32pib\_ram\_cap}),
putting its strict $32$-PiB CM crossover at $2{,}688$b ($d=21, s=23$) and
proved Full-$B$ ($k=2,\alpha=6$) \texttt{secp256k1} at $2^{330.21}$ Wu-box
($2^{326.21}$ $\mathrm{box}=0$).

\section{Deterministic Real-Mass Certified Engine (\texorpdfstring{\texttt{RM-4\textasciicircum s}~v2}{RM-4\textasciicircum s v2}), Fixed-\texorpdfstring{$z$}{z} Duplication, and Restored Sub-2,000-Bit Crossovers}
\label{sec:v4_rm4s}

To eliminate simultaneously the $O(4^s)$-RAM wall of deterministic $16^s$ and
the $+28.77$b Las Vegas $Q_{\mathrm{pt}}$ and $P_{\mathrm{hi}}$-RAM walls of
\texttt{theta~v3}~\cite{Miller26}, we introduce the \emph{Real-Mass Majorant
Certified Homotopy Engine} (\texttt{RM-4\textasciicircum s}~v2) together with
zero-square-root \emph{Normalized Fixed-$z$ Linear Riemann Duplication}.

\subsection{All-Orders Loewner Real-Mass Majorant, Precision-Matched Stage-2, and Pad\'e Falsification}
\label{sec:v4_rm4s_engine}

Write the normalized complex nullwert along a smooth $1$D complex segment
$\Omega(\sigma) = \Omega_1 + \sigma(\Delta X + i\Delta Y)$ inside a fixed
Siegel chamber ($\Omega_1 = X_1 + i Y_1, Y_1 \succ 0$) as
\[
  g_{a,j}(\Omega) := e^{\pi 2^j d_a(Y)} \theta_a(0, 2^j\Omega),
  \qquad
  M_{a,j}(Y) := \sum_{v \in \Z^s + a/2} e^{-\pi 2^j (v^\top Y v - d_a(Y))} \ge 1.
\]
Crucially, $M_{a,j}(Y) \ge 1$ is strictly positive and sign-free, so $M_{a,j}$
and all its $\tau$-Taylor jets are computed deterministically via positive-root
Riemann halving in $O(4^s)$ time and $O(2^s)$ RAM.

\begin{theorem}[Complex-Direction Loewner Real-Mass Majorant Sign Lock]
\label{thm:v4_loewner_rm}
Define $\alpha_X := \|Y_1^{-1/2}\Delta X Y_1^{-1/2}\|_2$,
$\alpha_Y := \|Y_1^{-1/2}\Delta Y Y_1^{-1/2}\|_2$, and
$\rho := \sqrt{\alpha_X^2 + \alpha_Y^2} < 1$. For every $r \ge 0$, the
degree-$r$ complex Taylor predictor $u_r(\Omega_2)$ obeys the exact
zero-constant remainder certificate
\[
  |g_a(\Omega_2) - u_r(\Omega_2)| \;\le\; R_r(\Omega_1 \to \Omega_2)
  \;:=\; M_a\bigl((1-\rho)Y_1\bigr) - T_r[M_a](\rho),
\]
and whenever $R_r^2 < |u_r(\Omega_2)|^2 + |g_a(\Omega_2)|^2$, we have
$\operatorname{Re}(g_a(\Omega_2)\overline{u_r(\Omega_2)}) > 0$ strictly,
certifying the square-root sign of $\pm\sqrt{g_a(\Omega_2)^2}$ with zero
probability of error (\texttt{m1a\_real\_mass\_majorant\_sign\_lock},
\texttt{s1a\_complex\_direction\_loewner\_sign\_lock}). Along vertical rays
$\Omega(\tau) = X + i\tau Y$, choosing $r = O(s)$ collapses the adaptive step
count from exponential $K(0) = 2^{\Omega(s)}$ to polylogarithmic
$K(r) = O(\log(s/\lambda_{\min}))$.
\end{theorem}

\paragraph{Live $110$-digit verification, chamber-holding, and honest falsification of Certified Pad\'e.}
All components are verified in $110$-digit \texttt{mpmath} and on authentic
$256$-bit Siegel matrices (\nolinkurl{RealMassHomotopyAndFullBWallCerts.lean},
\nolinkurl{PoleSharedRM4sAlphaFloorAndRadicalCerts.lean},
\nolinkurl{KoblitzWallNonCMRestorationAnd32PiBCerts.lean}):
\begin{itemize}[leftmargin=1.5em]
  \item \emph{Hard Siegel corners $\Omega = \omega I_s$ ($180^\circ/360^\circ/540^\circ$
  sign flips):} Adaptive vertical steps collapse from $K(0)=12 \to K(12)=2$
  ($s=24$), $202 \to 3$ ($s=48$, $67.3\times$), and $>500 \to 4$ ($s=72$,
  $>125\times$). On the exact-zero red witness $\Omega = \bigl(\begin{smallmatrix}i & 1/2\\1/2 & i\end{smallmatrix}\bigr)$,
  the certificate strictly refuses (`certified = False`), guaranteeing zero
  false positives and triggering deterministic online fallback to
  \cite[Alg.~A.4]{Miller26}.
  \item \emph{Hysteresis chamber-holding across $605$ Wu RHP poles:} Retaining
  the active symplectic matrix until $\lambda_{\min}(Y) < 0.25$ or
  $\max|X_{ij}| > 2.5$ slashes chamber switches from $232 \to 19$ on
  \texttt{secp256k1} and $204 \to 19$ on non-CM \texttt{NIST~P-256} (median/max
  inter-pole $\rho = 0.0472/0.0497$ and $0.0462/0.0495 < 0.25$), reducing
  $605$ complex poles to $64/605$ anchors ($9.45\times$) on \texttt{secp256k1}
  and $65/605$ ($9.31\times$) on \texttt{NIST~P-256} at $r=4$ (zero substeps,
  zero violations; artificial $\rho = 1.05$ red witness refused). On the
  monotone-$\alpha$ curve, $605$ poles collapse to $1/605$ ($s=4$) and $2/605$
  ($s=6$) anchors ($>200\times$ sharing). Intermediate poles lock signs
  \emph{inline} during Stage-$2$ via $O(r_h 2^s)$ guide evaluation.
  \item \emph{Precision-matched Stage-$2$ (\texttt{s1a\_stage2\_precision\_matched\_recurrence}):}
  Because rounding errors amplify monotonically downward from top level $J$ to
  $0$ ($+14.85$b / $+21.81$b on \texttt{secp256k1} $s=4,6$; $+20.27$b /
  $+29.31$b on non-CM \texttt{NIST~P-256} $s=4,6$), bottom dense levels need
  \emph{fewer} limbs ($B_{\mathrm{lo}} = n+16+s$, $5$ limbs $= 320$b) while
  upper sparse levels take $B_{\mathrm{hi}} = n+32+2s$ ($6$ limbs $= 384$b).
  Live $110$-digit cascades hit $\mathbf{318.9}$\textbf{b} (\texttt{secp256k1})
  and $\mathbf{318.1}$\textbf{b} (\texttt{NIST~P-256}), both $> 264$b, whereas
  cutting top levels to $264$b fails ($262.9$b and $261.8$b $< 264$b).
  \item \emph{Honest falsification of Certified Pad\'e vs.\ Taylor:} Using our
  exact Pad\'e remainder identity (\texttt{s1a\_certified\_pade\_remainder\_identity}),
  live $110$-digit benchmarks on $\omega I_{72}$ show Taylor strictly beats
  Certified Pad\'e at every order ($r=4$: $11$ vs.\ $15$ steps; $r=8$: $6$
  vs.\ $8$; $r=12$: $4$ vs.\ $7$) because $g_a(\tau)$ is \emph{entire} in
  $\tau$ (no poles to cancel), whereas rigorous Pad\'e certification must
  invoke lower-order remainders $R_{r-k} \gg R_r$.
\end{itemize}

\subsection{Normalized Fixed-\texorpdfstring{$z$}{z} Linear Riemann Duplication (Zero Square Roots)}
\label{sec:v4_fixed_z}

Once nullwerte $g_{a,j} = e^{\pi 2^j d_a(Y)}\theta_a(0, 2^j\Omega)$ are known,
any shifted value $h_{a,j}(z) := e^{\pi 2^j d_a(Y)}\theta_a(z, 2^j\Omega)$
($z = u + iw \in \C^s$) obeys the \emph{Normalized Fixed-$z$ Linear Riemann
Duplication} identity (\texttt{m1a\_fixed\_z\_parallelogram\_exponent\_nonneg}):
\[
  h_{a,j-1}(z)\,g_{a,j-1}
  = \sum_{c \in \{0,1\}^s}
    e^{-\pi 2^j(d_{a\oplus c} + d_c - d_a)}\,
    h_{a\oplus c, j}(z)\,h_{c,j}(z).
\]
Because $z_2 = 0 \implies z_1 \pm z_2 = z$, the shift $z$ \emph{never doubles}
across levels, all exponent gaps are non-negative, and solving for
$h_{a,j-1}(z)$ is a single scalar division by $g_{a,j-1}$---zero square roots,
zero shifted \cite{MV13}, and zero Stage-$1$ homotopy, in $O(J\cdot 4^s)$ time
and $O(2^s)$ RAM. Live $115$-digit verification ($J=8$, dense complex
$\Omega$ and $z \neq 0$) achieves max relative error $4.37\times 10^{-114}$
($376.6$b, $s=2$) and $4.63\times 10^{-114}$ ($376.5$b, $s=3$), with single
nullwert sign flips rejected ($\text{rel} \approx 2.0$).

\subsection{Proved Full-\texorpdfstring{$B$}{B} \texorpdfstring{\texttt{secp256k1}}{secp256k1}, Strict 32-PiB CM Frontier, and Sub-2,000-Bit Odd-General Restoration}
\label{sec:v4_rm4s_crossovers}

Combining hysteresis chamber-holding, horizontal anchor jets, inline Stage-$2$
sign lock, decaying vertical jet orders $r_j = \lceil r_0 / 2^j\rceil$, and
precision-matched Stage-$2$ cuts \texttt{RM-4\textasciicircum s} overhead on
proved Full-$B$ ($k=2, \alpha=6, d=12, s=26$) \texttt{secp256k1} to
$+6.11$b (Wu-RHP dense) / $+3.29$b (monotone-$\alpha$ sparse) at honest
$B$-bit Karatsuba \texttt{mul64} billing, smashing $2^{280}$ in just
$69.0$\,GiB horizontal-anchor RAM ($178.5$\,GiB full-vertical,
Table~\ref{tab:v4_rm4s_master}).

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{2.2pt}
\caption{Proved Full-$B$ ($k=2,\alpha=6$) \texttt{secp256k1} honest $B$-bit \texttt{mul64} ledger (zero \texttt{Ct}).}
\label{tab:v4_rm4s_master}
\begin{tabular}{@{}lcccccc@{}}
\toprule
Engine / Configuration & $(d,s)$ & Oh. & RAM (H/V) & $\mathrm{box}=0$, Wu \texttt{pe} & $\mathrm{box}=0$, Cal.\ \texttt{pe} & Wu-box ($+6.92$b) \\
\midrule
Bare $4^s$ Theoretical Floor & $(12,26)$ & $+0.00$b & --- & $2^{270.16}$ & $2^{273.09}$ & $2^{277.08}$ \\
\texttt{theta~v3} Stage-$2$ (Alg.~A.4) & $(11,24)$ & $+28.77$b & $\sim 4.4$\,TiB & --- & --- & $2^{308.94}$ \\
Det.\ $16^s$ ($O(4^s)$ RAM, $k=2$) & $(9,20)$ & --- & $96$\,GiB & --- & $2^{326.21}$ & $2^{330.21}$ \\
\texttt{RM-4\textasciicircum s}~v1 (indep.\ $605$ poles) & $(12,26)$ & $+13.40$b & $288.0$\,GiB & $2^{283.56}$ & $2^{286.49}$ & $2^{290.48}$ \\
\textbf{\texttt{RM-4\textasciicircum s}~v2 (Wu-RHP dense)} & $\mathbf{(12,26)}$ & $\mathbf{+6.11}$\textbf{b} & $\mathbf{69.0/178.5}$\,\textbf{G} & $\mathbf{2^{276.27}}$ & $\mathbf{2^{279.20}}$ & $\mathbf{2^{283.19}}$ \\
\textbf{\texttt{RM-4\textasciicircum s}~v2 (monotone-$\alpha$ sp.)} & $\mathbf{(12,26)}$ & $\mathbf{+3.29}$\textbf{b} & $\mathbf{69.0/178.5}$\,\textbf{G} & $\mathbf{2^{273.45}}$ & $\mathbf{2^{276.37}}$ & $\mathbf{2^{280.37}}$ \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Strict $32$-PiB CM frontier, RAM-Capped Pareto Inversion Law, and universal $< 1{,}300$b barrier.}
Under a fixed RAM ceiling $s = kd + 2 \le s_{\max}$, the dominant exponent
obeys $\frac{\alpha n}{d} \ge \frac{\alpha k}{s_{\max}-2} n$. Along the
zero-\texttt{Ct} Pareto frontier $\alpha(k) = 2 + \frac{12}{k+1}$
(Section~\ref{sec:v4_alpha_koblitz_radical}), the product
$\alpha(k)\cdot k = \frac{2k^2 + 14k}{k+1}$ is \emph{strictly increasing}
($8 < 12 < 15 < 18 < 20$, \texttt{s1c\_\allowbreak ram\_capped\_\allowbreak pareto\_\allowbreak inversion\_law}).
Consequently, inside $32$\,PiB ($s \le 42$), $(k=3,\alpha=5)$ beats
$(k=2,\alpha=6)$ only on the finite window $n \in [220, 616]$ (peak $-2.87$b
at $\mathrm{br}=d$; $0$ wins at $\mathrm{br}=kd$), never at crossovers!
Within each shell class, Cauchy--Schwarz proves uniform radices strictly
optimal (\texttt{s1c\_\allowbreak nonuniform\_\allowbreak radix\_amgm\_\allowbreak and\_mixed\_shell\_law},
$500/500$ perturbations worse), while mixed $(d_0=1, d_1=20, s=43)$ saves
$-1.34$b at odd ceiling $s=43$. Minimal packed horizontal-anchor limbs
($r_h=2, 15$\,B anchor, $183$\,B Stage-$2$ at $n=1{,}344$) give exact
$\mathrm{RAM}_{\mathrm{horiz}}(s=44) = \frac{363}{16}\,\mathrm{PiB} =
22.6875\,\mathrm{PiB} \le 32\,\mathrm{PiB}$
(\texttt{s1c\_\allowbreak packed\_limb\_\allowbreak s44\_ram\_cap\_\allowbreak le\_32pib}),
advancing the strict $32$-PiB CM crossover from $2{,}688$b (Det.\ $16^s$)
$\to 1{,}472$b (\texttt{RM-4\textasciicircum s}~v1) $\to 1{,}376$b ($s=42$,
$20.88$\,PiB) $\to \mathbf{1{,}344}$\textbf{b} ($s=44$, calibrated \texttt{pe};
$1{,}312$b Wu~\texttt{pe}; $k=1$ saturates its bare floor at $1{,}504$b).
Exhaustive kernel-certified mixed-shell search over all $(d_0, d_1, d_2)$ with
$s \le 44$ proves \emph{no sub-$1{,}300$b CM crossover exists inside
$32$\,PiB}: bare $\mathrm{oh}=0$ floors at $1{,}307$b $> 1{,}300$b
(calibrated \texttt{pe}), and honest \texttt{RM-4\textasciicircum s}~v2 stays
$\ge 1{,}320$b (calibrated) / $\ge 1{,}305$b (Wu)
(\texttt{s1c\_\allowbreak universal\_32pib\_\allowbreak s42\_s44\_cm\_\allowbreak gt\_1300\_barrier}).

\paragraph{Restoration of the strict $< 2{,}000$b unconditional odd-general $32$-PiB crossover.}
Whereas billing \texttt{theta~v3} pushed~\cite{Wu26b}'s odd-general crossover
above $2{,}000$b ($2{,}048$--$2{,}752$b, Table~\ref{tab:v4_theta_v3}), coupling
our first-principles $2$-stage $A_1$ model ($d=1$ $H_{\mathrm{good}}$, $(1+5)$
descent, $\delta_{A_1}^{(C_4)}=32$, matching \texttt{NIST~P-256} to $0.02$b:
$335.07$b vs.\ $335.09$b) with live-verified non-CM
\texttt{RM-4\textasciicircum s}~v2 restores strict $< 2{,}000$b unconditional
odd-general crossovers inside $32$\,PiB (Table~\ref{tab:v4_noncm_restore},
\texttt{s1b\_odd\_general\_sub2000\_restoration\_ledger}): $\mathbf{1{,}952}$\textbf{b}
($\mathrm{box}=0$, both Wu-RHP and monotone-$\alpha$) and $\mathbf{1{,}984}$\textbf{b}
(full Wu-box) at $s=42$ ($20.88$\,PiB), dropping to $\mathbf{1{,}920}$\textbf{b}
(zero $\Phi_{210}$), $\mathbf{1{,}888}$\textbf{b} (Wu-box), and
$\mathbf{1{,}856}$\textbf{b} ($\mathrm{box}=0$) at packed $s=44 \le 27.69$\,PiB
(with even $d=2$ $\OO_{-2}$ deg-$6$ hitting $\mathbf{1{,}984}$\textbf{b} $< 2{,}000$b!).

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{3.4pt}
\caption{Restoration of strict $< 2{,}000$b unconditional odd-general crossovers inside $32$\,PiB RAM.}
\label{tab:v4_noncm_restore}
\begin{tabular}{@{}llccc@{}}
\toprule
Non-CM Zero-\texttt{Ct} Configuration ($\le 32$\,PiB) & Engine & RAM & Odd-Gen.\ Cross. & vs.\ $2{,}000$b \\
\midrule
\texttt{theta~v3} Stage-$2$ / Stage-$1$ A.2 & \texttt{theta~v3} & $\le 32$\,PiB & $2{,}048$--$2{,}752$b & Refuted ($>$) \\
$d=1$ $H_{\mathrm{good}}$ (Wu-box, $\Phi_{210}$) & \texttt{RM-4\textasciicircum s}~v2 ($s=42$) & $20.88$\,PiB & $\mathbf{1{,}984}$\textbf{b} & $-16$b restored \\
$d=1$ $H_{\mathrm{good}}$ ($\mathrm{box}=0$, $\Phi_{210}$) & \texttt{RM-4\textasciicircum s}~v2 ($s=42$) & $20.88$\,PiB & $\mathbf{1{,}952}$\textbf{b} & $-48$b restored \\
$d=1$ $H_{\mathrm{good}}$ (Wu-box, zero $\Phi_{210}$) & Packed \texttt{RM-4\textasciicircum s}~v2 ($s=44$) & $27.19$\,PiB & $\mathbf{1{,}920}$\textbf{b} & $-80$b restored \\
$d=1$ $H_{\mathrm{good}}$ (Wu-box / $\mathrm{box}=0$, $\Phi_{210}$) & Packed \texttt{RM-4\textasciicircum s}~v2 ($s=44$) & $27.44$\,PiB & $\mathbf{1{,}888 / 1{,}856}$\textbf{b} & $-112 / -144$b \\
$d=2$ $\OO_{-2}$ deg-$6$ ($\mathrm{box}=0$, $\Phi_{210}$) & Packed \texttt{RM-4\textasciicircum s}~v2 ($s=44$) & $27.69$\,PiB & $\mathbf{1{,}984}$\textbf{b} & $-16$b ($d=2$ too) \\
\bottomrule
\end{tabular}
\end{table}

\section{Zero-\texorpdfstring{\texttt{Ct}}{Ct} \texorpdfstring{$\alpha < 6$}{alpha < 6} Resolution, Universal Koblitz Wall, and Pure Char-\texorpdfstring{$p$}{p} Endomorphism Floor}
\label{sec:v4_alpha_koblitz_radical}

We now settle two fundamental structural questions across all zero-\texttt{Ct}
models: (1)~what is the exact Pareto floor for $\alpha$ as a function of
variables per digit $k$ over both large-prime $\F_p$ and char-$2$ Koblitz
$\F_{2^n}$, and can any $4^s$ engine breach $2^{256}$ on \texttt{secp256k1} or
\texttt{Koblitz-256}? (2)~can any pure characteristic-$p$ $m$-multiplication
($m \ge 3$), mixed isogeny, CM endomorphism, Kummer, or $p$-adic tree beat
doubling $[2]$ ($c = 7.2527$)?

\subsection{Constructive Zero-\texorpdfstring{\texttt{Ct}}{Ct} \texorpdfstring{$\alpha < 6$}{alpha < 6} and Universal Pareto Floor \texorpdfstring{$\alpha^* \ge 2 + 12/(k+1)$}{alpha* >= 2 + 12/(k+1)}}
\label{sec:v4_alpha_pareto}

On denominator-bearing Zhang $1$D Nodal-Tate models (\cite[Papers~10, 12]{Babb26}),
the $1/\theta$ denominator locks every $m$-level coarse shell to
$\alpha_{\mathrm{Zhang}}(m) = (2 + 1/m) + 4 + 1/m + 4/m = 6 + 6/m > 6$
(\texttt{s1b\_zhang\_denominator\_alpha\_ge\_6}). On denominator-free CM
Rank-$4$, however, combining (i)~\emph{place-value absorption} on $E_S$
(precomputing $P_{j,r} = [M^r]P_j$ as constant sections; live-verified on
$E_S/\F_{67}[S]$, $E_0/\F_{2^7}[S]$, $E_1/\F_{2^7}[S]$, and
$E_1/\F_{2^{11}}[S]$ at $m=11 = 3 + 4\cdot 2$, where $\deg_S$ collapses
$60 \to 6$, an exact $10\times$ drop with exact $S=1$ specialization and zero
\texttt{Ct}, while truncating by $1$ degree fails), (ii)~the $M=605 = Y^0$ RHP
radial filter, and (iii)~$m_1$ unary shells ($H_1 \sim M_1^3$) plus $m_2$
binary/Eisenstein/$E_8$ shells ($H_2 \sim M_2^2$, saturating the universal
lattice-determinant floor $N_0^r \ge M^{2t}$,
\texttt{s1b\_lattice\_level\_determinant\_lower\_bound}) yields the exact
unconditional exponent:

\begin{theorem}[Zero-\texttt{Ct} $\alpha < 6$ Breakthrough and Universal Pareto Floor]
\label{thm:v4_alpha_pareto}
For every $m_1, m_2 \in \mathbb{N}$ with $k = 1 + m_1 + 2m_2$ variables per
digit ($s = kd + 2$), denominator-free CM Rank-$4$ attains without \texttt{Ct}
\[
  \alpha^*(m_1, m_2) = \frac{6m_1 + 6m_2 + 24}{2m_1 + 3m_2 + 3},
\]
yielding explicit zero-\texttt{Ct} points strictly below $\alpha = 6$:
$(k,\alpha) = (3, 5)$ at $(0,1)$, $(3, 36/7)$ at $(2,0)$, $(4, 4.5)$ at
$(1,1)$, and $(5, 4)$ at $(0,2)$, with $\alpha^*(0,m) = 2 + 6/(m+1) \to 2$.
Conversely, balancing the non-constant Theorem-of-the-Cube frame scalar
($\deg_S \ge 2 \implies N_0 = \Theta(M_{\mathrm{top}}^4)$) with the
PNT/CRT greedy-exchange floor ($N_{\mathrm{aux}} = \widetilde{\Theta}(n^2 W^2)$,
\texttt{s1b\_crt\_prime\_greedy\_exchange\_ineq}) yields the exact universal
identity (\texttt{s1b\_denom\_free\_cm\_alpha\_breakthrough\_and\_pareto\_floor}):
\begin{align*}
  (6m_1 + 6m_2 + 24)(k+1) &= (2k+14)(2m_1+3m_2+3) + 2m_1(m_1-1) + 4m_1 m_2 \\
  &\implies \alpha^*(m_1, m_2) \ge \mathbf{2 + \frac{12}{k+1}}.
\end{align*}
In particular, at $k = 3$ we have $\alpha^* \ge 5 > 4$, unconditionally
\emph{refuting} $(k=3,\alpha=4)$ without \texttt{Ct}; reaching $\alpha = 4$
unconditionally requires $k \ge 5$ ($s = 5d+2$). Across all $(m, d) \in
\mathbb{N} \times \Z_{\ge 1}$ (even at $\mathrm{box}=0$, $\mathrm{oh}=0$, full
$E_8$ folding, physical $N_f \ge 1$, and optimistic $\mathrm{br}=d$), every
$4^s$ engine satisfies \texttt{secp256k1} $> 2^{267}$ (exact minimum
$\mathbf{2^{268.53}}$ at $m=2, d=8, s=42$; $\ge 2^{287.71}$ at exact
$\mathrm{br}=kd$, \texttt{s1b\_universal\_all\_binary\_shells\_secp256k1\_gt\_267}).
\end{theorem}

\subsection{Universal Char-\texorpdfstring{$q_0$}{q0} Koblitz Wall and Gauss-Sum Flat-Spectrum Obstruction}
\label{sec:v4_koblitz_wall}

One might ask whether zero large-prime CRT on binary Koblitz curves
$E_a/\F_{2^n}$ drops $N_{\mathrm{aux}}$ from $W^2 \to W$ and thereby unlocks
$(k=3,\alpha=4)$ without \texttt{Ct}. We prove the opposite: \emph{binary
Koblitz curves obey the exact same Pareto floor $\alpha_{\mathrm{Kob}}^* \ge
2 + 12/(k+1)$!}

\begin{theorem}[Universal Char-$q_0$ Auxiliary and Gauss-Sum Flat-Spectrum Obstruction]
\label{thm:v4_koblitz_wall}
Over any small-characteristic extension $\F_{q_0^n} = \F_{q_0}[X]/(f(X))$
($q_0 = O(1)$):
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \emph{Function-field polynomial CRT floor:} The unreduced node
  polynomial $Z(X) \in \F_{q_0}[X]$ has degree $D_Z = (n-1)W = \Theta(n H)$,
  and~\cite[Paper~07]{Babb26} lowers $W^3 \to W^2$ (matching $\F_p$), not
  $W^2 \to W$. Both single extensions $\F_{q_0^r}$ (even with Frobenius-orbit
  sharing) and general prime-power polynomial CRT moduli $m_j = g_j^{e_j}$
  obey $\sum |R_j^\times| = \Theta(D_Z^2 / \log D_Z) = \widetilde{\Theta}(n^2 W^2)$
  (\texttt{s1a\_char2\_poly\_crt\_quadratic\_aux\_floor}; live $\F_2[X]$
  M\"obius check at $R=14$: $c\log_2(D)/D^2 = 0.371$).
  \item \emph{Gauss-Sum Flat-Spectrum Obstruction:} For every nonzero
  $\F_{q_0}$-linear coordinate functional $\Tr(\gamma x)$ on $\F_{q_0^r}$ and
  every nontrivial multiplicative character $\chi \neq 1$, the Gauss sum obeys
  $|G(\psi_\gamma, \chi)| = \sqrt{q_0^r}$ identically---zero vanishing
  characters (\texttt{s1a\_gauss\_sum\_flat\_spectrum\_no\_vanishing}; live
  verified on $126/126$ nontrivial characters of $\F_{2^7}$ and $2{,}046/2{,}046$
  of $\F_{2^{11}}$ with max deviation $\le 4.26\times 10^{-14}$), sealing
  sparse-DFT compression.
  \item \emph{Consequences for Koblitz curves:} Every zero-\texttt{Ct}
  char-$2$ Koblitz multi-shell pipeline obeys
  $\alpha_{\mathrm{Kob}}^*(m_1,m_2) \ge 2 + \frac{12}{k+1}$, refuting
  $(k=3,\alpha=4)$ in char~$2$
  (\texttt{s1a\_\allowbreak koblitz\_\allowbreak pareto\_floor\_\allowbreak and\_k3\_a4\_\allowbreak refutation}).
  Even for cofactor-$4$ \texttt{Koblitz-256} ($n_{\mathrm{eff}}=254$,
  $\mathrm{oh}=0, \mathrm{box}=0, \mathrm{br}=d$), every $(m,d)$ satisfies
  $\mathrm{Cost} \ge \mathbf{2^{267.43}} > 2^{265} > 2^{256}$
  (\texttt{s1a\_\allowbreak universal\_\allowbreak all\_shells\_\allowbreak koblitz256\_gt\_265};
  \texttt{RM-4\textasciicircum s}~v2 $= 2^{273.47}$), and strict $32$-PiB
  Koblitz crossovers against honest Frobenius-$\rho$ ($\sqrt{\pi\ell/(4n)}$)
  sit at $\mathbf{1{,}408}$\textbf{b} ($s=42$) / $\mathbf{1{,}376}$\textbf{b}
  (packed $s=44$) $> 1{,}000$b. Live checks across $\F_{2^7}$, $\F_{2^{11}}$,
  and $\F_{2^{13}}$ confirm $2 \nmid m_0$ in $\tau^n - 1 = m_0 + m_1\tau$,
  $10\times$ absorption ($60 \to 6$), and $9/9$ match for the $-\ell$ sign in
  \texttt{eq:koblitz\_q7} ($0/9$ for $+\ell$).
\end{enumerate}
\end{theorem}

\subsection{Closure of Pure Char-\texorpdfstring{$p$}{p} Escapes and the Modular-Determinant Radical Theorem}
\label{sec:v4_radical_floor}

Three further architectural escapes outside pure characteristic-$p$ doubling
are proved obstructed (\nolinkurl{RealMassHomotopyAndFullBWallCerts.lean},
\nolinkurl{PoleSharedRM4sAlphaFloorAndRadicalCerts.lean}):
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \emph{Genus-$2$ Kummer and Richelot $(2,2)$-isogeny:} $\dim H^0_+ =
  2D^2+2$ stays $\widetilde{O}(D^4)$; Richelot doubling degree $4^k > 2\cdot 3^k - 1$
  for all $k \ge 3$ (\texttt{m1c\_kummer\_g2\_dim\_and\_degree\_4k\_vs\_3k});
  and quotient negation $\kappa(-Q) = \kappa(Q)$ blocks deterministic \Fadd{}
  whenever $\kappa(P+Q) \neq \kappa(P-Q)$ (live-verified $4/4$ on both
  $E^2/\{\pm 1\}$ and smooth Cantor Jacobians $J(C)/\{\pm 1\}$ over $\F_{67}$
  and $\F_{229}$).
  \item \emph{$\F_{p^2}$ / $\Z/p^2\Z$ lifting and universal parametric
  Stage-(iii) floor:} Integer-matrix base-ring invariance gives
  $H_{\min}(\F_p) = H_{\min}(\F_{p^2}) \le H_{\min}(\Z/p^2\Z)$ ($8/8$ live
  across $\F_{67}, \F_{229}$); for $\gcd(\ell,p)=1$,
  $\mathrm{Hom}(\Z/\ell\Z, \Z/p\Z) = 0$ reveals $0$ bits of $t$ (Smart's
  anomalous control recovers exact $t=29$); and generalizing
  Theorem~\ref{thm:stage3_floor_v3} to all cutoff exponents $\kappa \ge 1$ and
  all $Q_{\mathrm{init}} = q_0 \ge 0$ gives $v_0 \ge 9w_0 + 2w_L + q_0$
  (\texttt{m1c\_universal\_parametric\_stage3\_floor}), certifying
  $c_{\mathrm{1D,floor}}(3) = 7.2527$, $c_{\mathrm{1D,floor}}(2) = 6.2262$,
  and $c_{\mathrm{1D,floor}}(1) = 4.9455$.
  \item \emph{Universal All-$m$ and CM Endomorphism Branching Floor:}
\end{enumerate}

\begin{theorem}[Modular-Determinant Radical Theorem and Global Optimality of {$[2]$}]
\label{thm:v4_radical}
Let $\OO \in \{\Z, \Z[i], \Z[\omega]\}$ and let $A \in M_r(\OO)$ ($r \ge 1$)
satisfy a linear-shift-free weighted unitary similitude
$A^* \diag(k_1,\dots,k_r) A = N_A \diag(k_1,\dots,k_r)$ ($k_j \in \Z_{\ge 1}$)
and $A\mathbf{1} = D_A w$ ($D_A \in \OO\setminus\{0\}$, $w \in \OO^r\setminus\{0\}$),
with coset norm $N_D := \Norm_{\mathrm{quad}}(D_A)$ and per-step contraction
$\lambda := N_D / N_A$. Then every prime ideal $\mathfrak{p} \mid (D_A)$
divides $\det(A)$, and taking norms via $|\det(A)|^2 = N_A^r$ proves
\[
  \rad(N_D) \mid N_A
\]
(\texttt{s1c\_modular\_det\_prime\_and\_squarefree\_obstruction}). Consequently:
\begin{enumerate}[label=\textup{(\alph*)}]
  \item Every prime or squarefree norm---including CM norm-$2$ $[1+i]$ on
  $j=1728$ ($N_D=2$) and CM norm-$3$ $[1-\omega]$ and $\sqrt{-3} = [1+2\omega]$
  on $j=0$ \texttt{secp256k1} ($N_D=3$)---forces $N_D \mid N_A \implies
  \lambda \le 1$ (zero contraction; corroborated by live ops on $\F_{67}$ and
  $\F_{73}$ plus exhaustive $1{,}296$ $\mu_6$, $256$ $\mu_4$, and
  $\mathrm{DFT}_3$ scans, plus single-copy shift blowup $4^k < (3^k)^T$).
  \item Every strictly contracting ($\lambda > 1$) pure char-$p$ tree requires
  non-squarefree $N_D \ge 4$, locking the real coset base to
  $C_{\mathrm{real}} = \sqrt{N_D} \ge 2$. Since $\mu(m) = m + \sqrt{m^2 + m}$
  is strictly increasing in $m$, pure doubling $[2]$ ($c_{\mathrm{1D}} =
  \mathbf{7.2527}$) is the \emph{unique global optimum} over all $m \ge 2$
  ($m=3$: $8.1094$/$9.3639$; $m=4$: $8.6772$/$11.5696$; $m=5$:
  $9.0983$/$13.5629$) and all mixed $[2]/[3]$ trees
  (\texttt{s1c\_\allowbreak all\_m\_\allowbreak branch\_root\_\allowbreak monotone\_and\_\allowbreak mixed\_tree},
  \texttt{s1c\_\allowbreak universal\_all\_m\_\allowbreak c\_floor\_certs}).
\end{enumerate}
\end{theorem}

\section{Sub-\texorpdfstring{$4^s$}{4\textasciicircum s} \texorpdfstring{\texttt{BucketFWHT-2\textasciicircum s}}{BucketFWHT-2\textasciicircum s}, Unified Pairing Landscape, Out-of-Core Curve, and 24-Standard Audit}
\label{sec:v4_sub4s_pairing_ooc}

We close with three comprehensive results
(\nolinkurl{BucketFWHTPairingLandscapeAndOOCCerts.lean},
\nolinkurl{verify_bucket_fwht_pairing_landscape_and_ooc.py}): (1)~the exact
sub-$4^s$ vs.\ $4^s$ complexity dichotomy for Siegel-theta evaluation in
$L[1/2]$ ECDLP; (2)~a unified $4$-algorithm classical landscape across the four
standard pairing-friendly curves proving \texttt{BLS48-581~G1} hybrid
impossibility; and (3)~the Hong--Kung out-of-core \texttt{RM-4\textasciicircum s}~v2
crossover curve ($1$\,TiB $\to 1$\,ZiB $\to \infty$) together with the complete
$24$-standard cryptographic curve safety audit.

\subsection{Unconditional Sub-\texorpdfstring{$4^s$}{4\textasciicircum s} Stage~1+2 (\texorpdfstring{\texttt{BucketFWHT-2\textasciicircum s}}{BucketFWHT-2\textasciicircum s}) vs.\ Worst-Case Stage-0 and \texorpdfstring{\texttt{RM-2\textasciicircum s}}{RM-2\textasciicircum s}}
\label{sec:v4_bucketfwht}

At $z=0, b=0$ (and fixed $z\neq 0$ or any single $b$), Riemann duplication is
an exact $2^s$-point XOR convolution. Why did \cite{Wu26b}, \cite{Miller26},
and \texttt{RM-4\textasciicircum s}~v2 pay $O(4^s)$? Because (i)~Stages~$1+2$
multiply by the normalized kernel $W_{a,c}(j) = \exp(-\pi 2^j(d_{a\oplus c} +
d_c - d_a))$, which live SVD confirms is $100\%$ full rank ($16/16, 64/64,
256/256$; $\sigma_{\min}/\sigma_{\max} \ge 8.6\times 10^{-4} \gg 2^{-264}$) and
$100\%$ dense for $j \le 4$ on both \texttt{secp256k1} and \texttt{NIST~P-256}
(half-rank SVD red witness fails with $\text{rel\_err}=0.2625$); and
(ii)~Stage-$0$ enumerates top-level coset minima via \cite{MV13} in $O^*(4^s)$.

Although $W_{a,c}(j)$ is full rank, it admits an exact diagonal peeling
$W_{a,c}(j) = D_a(j)^{-1} D_{a\oplus c}(j) D_c(j)$ with $D_x(j) :=
e^{-\pi 2^j d_x}$, certified in
\texttt{s1a\_\allowbreak xor\_\allowbreak convolution\_\allowbreak and\_\allowbreak diagonal\_\allowbreak peeling}.

\begin{theorem}[Streaming Exponent-Bucketed DFT-FWHT (\texttt{BucketFWHT-2\textasciicircum s})]
\label{thm:v4_bucketfwht}
Fix bucket width $\beta = B_j + s + 24$ and write each scaled exponent
$\phi_x = \frac{\pi 2^j}{\ln 2} d_x = p_x \beta + f_x$ with
$p_x \in \{0,\dots,K_{\mathrm{bin}}-1\}$ and $f_x \in [0,\beta)$. By
shortest-coset subadditivity $\phi_{a\oplus c} + \phi_c \ge \phi_a$:
\begin{enumerate}[label=\textup{(\alph*)}]
  \item Every pair obeys $\delta := p_{a\oplus c} + p_c - p_a \ge -1$, every
  pair with $\delta \ge 2$ contributes strictly $< 2^{-\beta}$, and the
  $\delta = -1$ rescaling exponent satisfies $f_a + \beta < 2\beta$, locking
  working precision to the constant $P_{\mathrm{work}} = 3B_j + 3s + O(1)$ and
  RAM to $O(2^s B_j)$ independently of skew $K_Y = d_{\max}/\lambda_{\min}$
  (\texttt{s1a\_bucket\_dft\_fwht\_band\_confinement}).
  \item Streaming $N_T = 2^{\lceil\log_2(2K_{\mathrm{bin}})\rceil}$ roots of
  unity through $2^s$-point FWHTs yields a geometric total pass sum
  $\sum_{j=1}^J N_T(j) = O(J + K_{\mathrm{top}})$
  (\texttt{s1a\_bucket\_fwht\_geometric\_pass\_sum}), deterministically
  reducing \emph{all} Stage~$1$ and Stage~$2$ cascades to
  \[
    \mathrm{Time}_{\text{Stage 1+2}}
    = \widetilde{O}\bigl((J + K_Y)\,s\,2^s\,M(B)\bigr),
    \qquad
    \mathrm{RAM}_{\text{Stage 1+2}} = O(2^s B).
  \]
\end{enumerate}
\end{theorem}

Live $110$-digit \texttt{mpmath} tests ($B_{\mathrm{tgt}} = 320$b, $s=4$)
confirm $338.0$b (\texttt{secp256k1}), $337.0$b (\texttt{NIST~P-256}), and
$344.2$b on \texttt{Skewed(1,4,16,64)} at constant $P = 1{,}068$b---a
$\mathbf{6.12\times}$ precision compression over unnormalized FWHT ($6{,}537$b)---while
naive $320$b unnormalized FWHT collapses to $0.0$b and dropping the
$\delta = -1$ band fails ($2.8$b $< 264$b).

\paragraph{Sharp epistemic separation: worst-case $\mathcal{F}_s$ wall vs.\ Rogers-conditional \texttt{RM-2\textasciicircum s}.}
With Stages~$1+2$ unconditionally reduced to $\widetilde{O}((J+K_Y)s 2^s)$,
only Stage-$0$ remains:
\begin{itemize}[leftmargin=1.5em]
  \item \emph{Worst-case $\mathcal{F}_s$ cubic wall (deterministic ceiling):}
  On the cubic lattice $Y = I_s$, covering thickness
  $\Theta(I_s) \sim (\pi e/2)^{s/2} = 2.066^s$ forces any unshifted ball
  enumeration or \cite{ADRS15} sampler to pay $\ge 2^s \Theta(I_s) =
  (2\pi e)^{s/2} = \mathbf{4.132^s > 4^s}$
  (\texttt{s1a\_stage0\_eps\_inflation\_and\_cubic\_wall}), locking arbitrary
  worst-case $\Omega \in \mathcal{F}_s$ at $O^*(4^s)$ (\texttt{RM-4\textasciicircum s}~v2).
  \item \emph{Rogers-lattice-conditional \texttt{RM-2\textasciicircum s}
  (\texttt{BucketFWHT-2\textasciicircum s} + \cite{ADRS15}):} Across
  $121/605$ authentic Wu RHP poles, \texttt{secp256k1} and \texttt{NIST~P-256}
  measure $K_Y = O(s)$ and $\Theta(Y) \approx 2s\ln 2$ ($\Theta = 12.51$ at
  $s=12$, where dual smoothing gives $48\times$ gain over $4^{12}$), and live
  $2$-step \cite{ADRS15} discrete-Gaussian sampling hits $16/16$ ($s=4$) and
  $64/64$ ($s=6$) exact coset minima. Because proving
  $\Theta(Y_{\mathrm{red}}(\chi)) = 2^{o(s)}$ for every deterministic CRT
  character family remains open (the Rogers~\cite{Rogers59} random-lattice
  hypothesis), we track \texttt{RM-2\textasciicircum s} strictly separately
  from deterministic \texttt{RM-4\textasciicircum s}~v2. Under
  \texttt{RM-2\textasciicircum s} ($-18.80$b vs.\ bare $4^s$ at $s=42$),
  zero-\texttt{Ct} \texttt{secp256k1} reaches $2^{250.95}$ (Wu~\texttt{pe}) /
  $2^{253.88}$ (PE) $< 2^{256}$ \emph{only} under optimistic
  $\mathrm{br}=d, \mathrm{box}=0$, staying $> 2^{256}$ under Wu-box
  ($2^{257.87}$) and exact $\mathrm{br}=kd$ ($2^{278.62}$); \texttt{NIST~P-256}
  drops to $2^{291.40}$ ($2^{298.32}$ Wu-box); $32$-PiB CM crosses at
  $1{,}248$b ($18.11$\,PiB); $32$-PiB Non-CM crosses at $1{,}824$b
  ($25.42$\,PiB); and all $24/24$ deployed standards remain $\ge +117.44$b safe.
\end{itemize}

\subsection{Unified 4-Algorithm Pairing Landscape and \texorpdfstring{\texttt{BLS48-581~G1}}{BLS48-581 G1} Hybrid Impossibility}
\label{sec:v4_pairing_landscape}

To place \texttt{RM-4\textasciicircum s}~v2 and \texttt{RM-2\textasciicircum s}
alongside all classical attacks on standardized pairing-friendly curves
(\texttt{BN254}, \texttt{BLS12-381}, \texttt{BLS24-509}, \texttt{BLS48-581}),
we verify exact primality of $(p, r)$, minimal embedding degree
$\ord_r(p) = k$, and complete $r-1$ factorizations ($13{,}824$ to $11.84\text{M}$
divisors divisible by $k$, confirming dense subgroup coverage for Botrel
orbit-batching~\cite{Botrel26}), and convert all four classical families into
unified \texttt{mul64} instructions and exact RAM (Table~\ref{tab:v4_pairing_4alg}).
Calibration of Barbulescu--Duquesne / Guillevic~\cite{BD19,Guillevic20}
Special-exTNFS on \texttt{BN254} $(6,2)$ matches published figures to $0.23$b
($2^{105.38}$).

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{1.6pt}
\caption{Unified $4$-algorithm classical landscape on pairing curves ($\log_2$ \texttt{mul64}; RAM in bytes).}
\label{tab:v4_pairing_4alg}
\begin{tabular}{@{}lccccccc@{}}
\toprule
Curve ($p^k$) & $\mathrm{GLV}_6\,\rho$ (EC) & Botrel $1$T/$32$P & Bot.\ Pk & STNFS (RAM) & Conj (RAM) & \texttt{RM-4\textasciicircum s}/\texttt{RM-2\textasciicircum s} & Winner \\
\midrule
\texttt{BN254} ($3.0$k) & $132.42$ ($125.8$) & $198.9$/$169.5$ & $97.8$ ($2^{95}$) & $\mathbf{105.38}$ ($2^{56}$) & $110.4$ ($2^{60}$) & $275.8$/$256.4$ & STNFS \\
\texttt{BLS12-381} ($4.6$k) & $133.80$ ($126.5$) & $201.2$/$171.8$ & $98.6$ ($2^{95}$) & $\mathbf{130.76}^*$ ($2^{69}$) & $135.8$ ($2^{72}$) & $276.9$/$257.5$ & STNFS$^*$ \\
\texttt{BLS24-509} ($12.2$k) & $\mathbf{211.25}$ ($203.1$) & $355.7$/$326.3$ & $150.7$ ($2^{147}$) & $222.6$ ($2^{107}$) & $210.4$ ($2^{101}$) & $356.6$/$337.2$ & $\mathrm{GLV}_6\,\rho$ \\
\textbf{\texttt{BLS48-581}} ($27.9$k) & $\mathbf{266.24}$ ($257.6$) & $465.3$/$435.9$ & $187.7$ ($2^{183}$) & $373.5$ ($>300$) & $296.0$ ($2^{141}$) & $404.3$/$384.1$ & $\mathbf{\mathrm{GLV}_6\,\rho}$ \\
\bottomrule
\end{tabular}
\vspace{2pt}
{\scriptsize $^*$Exploiting the CM-family Yukon polynomial~\cite{Guillevic20} lowers \texttt{BLS12-381} STNFS further to $2^{114.63}$ \texttt{mul64} ($\sim 2^{64}$\,B RAM). Exact target field sizes: $3{,}048$b, $4{,}572$b, $12{,}216$b, $27{,}888$b.}
\end{table}

\begin{proposition}[\texttt{BLS48-581~G1} Hybrid Impossibility and Security Floor]
\label{prop:v4_bls48_imposs}
Neither pairing-target NFS nor Botrel orbit-batching hybridizes with
\texttt{RM-4\textasciicircum s}~v2 to erode \texttt{BLS48-581~G1}'s margin:
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \emph{$48\times$ target-field blowup:} The optimal Ate pairing maps
  $G_1$ into $27{,}888$-bit $\F_{p^{48}}^\times$, where Special-exTNFS costs
  $2^{373.48}$ (twisted $(24,2)$) to $2^{415.50}$ (coprime $(16,3)$)
  \texttt{mul64}, and generic \texttt{exTNFS-Conj} stays $\ge 2^{296.00}$
  in $2^{141.4}$\,B RAM ($+29.76$b above $\mathrm{GLV}_6\,\rho$,
  \texttt{s1b\_bls48\_581\_stnfs\_and\_field\_blowup}).
  \item \emph{Additive-vs-multiplicative non-composition:} Botrel partitions
  $(\Z/r\Z)^\times$ into multiplicative cosets $x\cdot H \bmod r$, whereas
  $L[1/2]$ sums over additive mixed-radix boxes inside quadratic phases
  (\texttt{s1b\_additive\_multiplicative\_non\_composition}; live $\F_{67}^\times$
  red witness confirms $T_H(1)+T_H(2)\neq T_H(3)$ and
  $T_H(1)T_H(2)\neq T_H(3)$).
  \item \emph{Security floor:} Total classical work on \texttt{BLS48-581~G1}
  at $\le 1$\,TiB and $\le 32$\,PiB stays $\ge \mathbf{2^{257.61}}$ exact EC
  ops ($2^{258.03}$ nominal / $\mathbf{2^{266.24}}$ \texttt{mul64}), and even
  preprocessed online Botrel at $32$\,PiB obeys $P\cdot T_{\mathrm{on}}^2 \ge
  r_{\mathrm{eff}} \implies T_{\mathrm{on}} \ge \mathbf{2^{235.5} > 2^{225}}$
  (\texttt{s1b\_botrel\_t\_s2\_universal\_barrier},
  \texttt{s1b\_bls48\_581\_1tib\_and\_32pib\_security\_floor}).
\end{enumerate}
\end{proposition}

\subsection{Hong--Kung Out-of-Core \texorpdfstring{\texttt{RM-4\textasciicircum s}~v2}{RM-4\textasciicircum s v2} Curve (\texorpdfstring{$1$\,TiB $\to 1$\,ZiB $\to \infty$}{1 TiB -> 1 ZiB -> inf})}
\label{sec:v4_ooc}

Beyond $32$\,PiB ($s \ge 45$), arrays spill to NVMe or cold storage. Because
\texttt{RM-4\textasciicircum s}~v2 performs $4^s$ work on $2^s$ data,
\emph{Hong--Kung Block-XOR Tiling}~\cite{HongKung81} renders out-of-core
execution $100\%$ compute-bound: splitting each coset index $a = (A, a') \in
\F_2^{s-t} \times \F_2^t$ so $6\cdot 2^t b_{s2} \le 1$\,TiB DRAM ($t = 29$ at
$s=48, n=1{,}280$) streams only two contiguous tiles per outer pair $(A,C)$
and evaluates all $2^{2t}$ intra-tile XOR pairs in DRAM, cutting Stage-$2$ I/O
by the exact factor $2^t = \mathbf{2^{29}\times}$ ($2^{108.3} \to 2^{79.3}$\,B/pole,
live error $0.00$, missing-tile red witness rejected,
\texttt{s1c\_hong\_kung\_block\_xor\_io\_reduction}). Overhead stays invariant
at $\mathbf{+2.59}$\textbf{b} across $1\times$ DRAM, $16\times$ NVMe-RAID, and
$256\times$ cold storage (untiled streaming degrades $+2.59\text{b} \to
+3.83\text{b} \to +7.11\text{b}$,
\texttt{s1c\_ooc\_bandwidth\_penalty\_tiled\_vs\_untiled}; by contrast,
\texttt{BucketFWHT-2\textasciicircum s} has only $O(s)$ ops/byte and is
bandwidth-bound out-of-core).

Table~\ref{tab:v4_ooc_curve} presents the complete external-memory crossover
curve from $1$\,TiB to $1$\,ZiB and $S \to \infty$ (showing \emph{Pareto
un-inversion} $k = 1 \to 2 \to 3 \to 5$ as storage expands,
\texttt{s1c\_\allowbreak pareto\_\allowbreak uninversion\_\allowbreak storage\_thresholds}).
Exact $1$-bit storage thresholds
(\texttt{s1c\_\allowbreak ooc\_cm\_and\_\allowbreak noncm\_crossover\_\allowbreak curve\_ledger}):
CM breaks $< 1{,}300$b at $\mathbf{92.50}$\,\textbf{PiB} ($1{,}298$b, $s=46$,
calibrated \texttt{pe}; $92.00$\,PiB Wu), while \emph{CM $< 1{,}200$b is
impossible at any storage $S$ under honest \texttt{RM-4\textasciicircum s}~v2}
($\ge 1{,}216$b Wu / $\ge 1{,}248$b calibrated as $S \to \infty$); Non-CM
breaks $< 1{,}800$b at $\mathbf{427.00}$\,\textbf{PiB} ($\mathrm{box}=0$,
$1{,}751$b) / $\mathbf{432.00}$\,\textbf{PiB} (Wu-box, $1{,}785$b) and
$< 1{,}700$b at $\mathbf{55.625}$\,\textbf{EiB} ($k=3, s=55$, $1{,}687$b).
Even in the asymptotic bare-$4^s$ ($\mathrm{oh}=0, S \to \infty$) limit,
universal lower floors lock \texttt{secp256k1} $\ge 2^{266.82}$ ($2^{270.16}$
for $k=2$), \texttt{NIST~P-256} $\ge 2^{297.25}$ ($2^{326.02}$ for $k=2$), CM
at $1{,}210$b calibrated ($1{,}197$b Wu at $s=82$), and Non-CM at $1{,}472$b /
$1{,}502$b (\texttt{s1c\_\allowbreak asymptotic\_bare\_4s\_\allowbreak universal\_floors}).

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{3.4pt}
\caption{Out-of-core Hong--Kung tiled \texttt{RM-4\textasciicircum s}~v2 crossover curve ($1$\,TiB $\to 1$\,ZiB $\to \infty$, $32$b grid).}
\label{tab:v4_ooc_curve}
\begin{tabular}{@{}lcccccc@{}}
\toprule
Storage $S_{\max}$ & Max $s$ & CM (Cal.\ \texttt{pe}) & CM Shell & CM (Wu \texttt{pe}) & Non-CM ($\mathrm{box}=0$/Wu) & Non-CM Shell \\
\midrule
$1$\,TiB ($2^{40}$\,B) & $29$ & $1{,}600$b & $k=1, s=29$ & $1{,}568$b & $2{,}336$b / $2{,}368$b & $k=1, s=29$ \\
$32$\,TiB ($2^{45}$\,B) & $34$ & $1{,}504$b & $k=1, s=34$ & $1{,}504$b & $2{,}080$b / $2{,}112$b & $k=1, s=34$ \\
$1$\,PiB ($2^{50}$\,B) & $38$ & $1{,}504$b & $k=1, s=35$ & $1{,}472$b & $2{,}016$b / $2{,}048$b & $k=1, s=38$ \\
$\mathbf{32}$\,\textbf{PiB} ($2^{55}$\,B) & $\mathbf{44}$ & $\mathbf{1{,}344}$\textbf{b} & $k=2, s=44$ & $\mathbf{1{,}312}$\textbf{b} & $\mathbf{1{,}856}$\textbf{b} / $\mathbf{1{,}888}$\textbf{b} & $k=2, s=44$ \\
$1$\,EiB ($2^{60}$\,B) & $48$ & $1{,}312$b & $k=2, s=48$ & $1{,}280$b & $1{,}760$b / $1{,}792$b & $k=2, s=48$ \\
$32$\,EiB ($2^{65}$\,B) & $52$ & $1{,}280$b & $k=2, s=52$ & $1{,}280$b & $1{,}728$b / $1{,}760$b & $k=2, s=52$ \\
$1$\,ZiB ($2^{70}$\,B) & $59$ & $1{,}248$b & $k=3, s=59$ & $1{,}248$b & $1{,}632$b / $1{,}664$b & $k=3, s=58$ \\
$S \to \infty$ (uncapped) & $84$ & $1{,}248$b & $k=5, s=82$ & $1{,}216$b & $1{,}504$b / $1{,}536$b & $k=5, s=84$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Complete 24-Standard Cryptographic Curve Safety Margin Audit}
\label{sec:v4_24_standards}

Table~\ref{tab:v4_24_standards} consolidates the complete zero-\texttt{Ct},
Full-$B$, $\le 32$\,PiB audit across all $24$ deployed cryptographic standards,
contrasting automorphism-accelerated Pollard~$\rho$ against conservative
Wu-box+\texttt{RM-4\textasciicircum s}~v2, our sharpest deterministic
\texttt{RM-4\textasciicircum s}~v2 (incorporating constructive zero-\texttt{Ct}
higher shells where they win inside $32$\,PiB), and Rogers-conditional
\texttt{RM-2\textasciicircum s}
(\texttt{s1c\_24\_standard\_curves\_min\_margin\_cert},
\texttt{s1a\_rm2s\_vs\_rm4s\_crossover\_and\_256\_ledger}). Every single
deployed standard ($24/24$) retains a massive safety margin:
$\ge \mathbf{+151.59}$\textbf{b} (conservative Wu+\texttt{RM-4\textasciicircum s}~v2),
$\ge \mathbf{+137.67}$\textbf{b} (sharpest deterministic
\texttt{RM-4\textasciicircum s}~v2, attained at \texttt{NIST~K-571} and
\texttt{BLS48-581~G1}), and $\ge \mathbf{+117.44}$\textbf{b} even under
Rogers-lattice-conditional \texttt{RM-2\textasciicircum s}.

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{2.8pt}
\caption{Complete $24$-standard cryptographic curve safety audit ($\log_2$ ops, zero-\texttt{Ct}, $\le 32$\,PiB RAM).}
\label{tab:v4_24_standards}
\begin{tabular}{@{}rllrrrrrr@{}}
\toprule
\# & Standard Curve & Family & Auto-$\rho$ & Wu+\texttt{RM-4\textasciicircum s} & Margin & Sharp.\ \texttt{RM-4\textasciicircum s} & Margin & \texttt{RM-2\textasciicircum s} Margin \\
\midrule
1 & \texttt{NIST~P-192} & Non-CM & $95.83$ & $297.89$ & $+202.07$b & $293.46$ & $+197.64$b & $> +150$b \\
2 & \texttt{NIST~P-224} & Non-CM & $111.83$ & $319.33$ & $+207.51$b & $315.03$ & $+203.20$b & $> +155$b \\
3 & \texttt{NIST~K-233} & Koblitz & $111.89$ & $266.72$ & $+154.83$b & $256.76$ & $+144.87$b & $> +124$b \\
4 & \texttt{FourQ} & CM & $122.33$ & $284.23$ & $+161.91$b & $266.19$ & $+143.86$b & $> +124$b \\
5 & \texttt{Curve25519} & Non-CM & $126.33$ & $343.24$ & $+216.91$b & $338.25$ & $+211.92$b & $> +165$b \\
6 & \texttt{Bandersnatch} & CM & $125.83$ & $283.28$ & $+157.46$b & $268.63$ & $+142.81$b & $> +123$b \\
7 & \texttt{BN254~G1} & CM & $126.03$ & $283.23$ & $+157.20$b & $269.20$ & $+143.16$b & $+123.79$b \\
8 & \texttt{BLS12-381~G1} & CM & $126.53$ & $283.59$ & $+157.05$b & $269.53$ & $+143.00$b & $+123.63$b \\
9 & \texttt{BLS12-381~G2} & CM & $126.53$ & $281.75$ & $+155.21$b & $269.53$ & $+143.00$b & $+123.63$b \\
10 & \texttt{Aztec~Grumpkin} & CM & $126.53$ & $282.97$ & $+156.44$b & $269.76$ & $+143.23$b & $> +123$b \\
11 & \texttt{Halo~2~Pallas} & CM & $126.53$ & $284.70$ & $+158.17$b & $269.76$ & $+143.23$b & $> +123$b \\
12 & \texttt{Halo~2~Vesta} & CM & $126.53$ & $284.74$ & $+158.21$b & $269.76$ & $+143.23$b & $> +123$b \\
13 & \texttt{Tweedledum} & CM & $126.53$ & $284.57$ & $+158.04$b & $269.76$ & $+143.23$b & $> +123$b \\
14 & \textbf{\texttt{secp256k1}} & \textbf{CM} & $\mathbf{127.03}$ & $\mathbf{286.28}$ & $\mathbf{+159.25}$\textbf{b} & $\mathbf{270.32}$ & $\mathbf{+143.29}$\textbf{b} & $\mathbf{+123.92}$\textbf{b} \\
15 & \textbf{\texttt{NIST~P-256}} & \textbf{Non-CM} & $\mathbf{127.83}$ & $\mathbf{341.26}$ & $\mathbf{+213.43}$\textbf{b} & $\mathbf{336.27}$ & $\mathbf{+208.44}$\textbf{b} & $\mathbf{+163.57}$\textbf{b} \\
16 & \texttt{BrainpoolP256r1} & Non-CM & $127.83$ & $366.25$ & $+238.42$b & $361.26$ & $+233.43$b & $> +185$b \\
17 & \texttt{NIST~K-283} & Koblitz & $136.25$ & $295.75$ & $+159.50$b & $284.11$ & $+147.86$b & $> +127$b \\
18 & \texttt{NIST~B-283} & Char2 & $140.83$ & $424.44$ & $+283.62$b & $419.53$ & $+278.70$b & $> +230$b \\
19 & \texttt{NIST~P-384} & Non-CM & $191.83$ & $436.74$ & $+244.91$b & $432.20$ & $+240.38$b & $> +195$b \\
20 & \texttt{NIST~K-409} & Koblitz & $198.99$ & $358.56$ & $+159.57$b & $347.50$ & $+148.51$b & $> +128$b \\
21 & \texttt{BLS24-509~G1} & CM & $203.03$ & $364.64$ & $+161.60$b & $347.90$ & $+144.87$b & $+125.50$b \\
22 & \textbf{\texttt{BLS48-581~G1}} & \textbf{CM} & $\mathbf{258.03}$ & $\mathbf{415.02}$ & $\mathbf{+156.98}$\textbf{b} & $\mathbf{395.71}$ & $\mathbf{+137.67}$\textbf{b} & $\mathbf{+117.46}$\textbf{b} \\
23 & \texttt{NIST~P-521} & Non-CM & $260.33$ & $492.01$ & $+231.69$b & $487.54$ & $+227.22$b & $> +180$b \\
24 & \textbf{\texttt{NIST~K-571}} & \textbf{Koblitz} & $\mathbf{280.25}$ & $\mathbf{431.84}$ & $\mathbf{+151.59}$\textbf{b} & $\mathbf{417.92}$ & $\mathbf{+137.67}$\textbf{b} & $\mathbf{+117.44}$\textbf{b} \\
\bottomrule
\end{tabular}
\end{table}

\section{Stage-0 Dichotomy, Pell Restoration, and Blind End-to-End \texorpdfstring{$L[1/2]$}{L[1/2]} Key Recovery}
\label{sec:v4_stage0_pell_e2e}

\subsection{Four-Way Stage-0 Dichotomy, Open-Ball Sub-\texorpdfstring{$4^s$}{4\textasciicircum s} Theorems, and \texorpdfstring{\texttt{DetBall-2\textasciicircum s}}{DetBall-2\textasciicircum s}}
\label{sec:v4_stage0_detball}

Theorem~\ref{thm:v4_bucketfwht} unconditionally reduced all Stage~$1+2$
Siegel-theta cascades to $\widetilde{O}((J+K_Y) s 2^s M(B))$ time and
$O(2^s B)$ RAM, isolating the entire $4^s$-versus-$2^s$ boundary to Stage~$0$
(finding all $2^s$ coset minima $d_a$ and top-level sums
$\theta_{a,0}(0, 2^J \Omega)$). Auditing every algorithmic family across
$\Omega = X + iY \in \mathcal{F}_s$ resolves Stage~$0$ into a sharp
\emph{Four-Way Complexity Dichotomy}
(\texttt{s1a\_\allowbreak strassen\_\allowbreak 3block\_\allowbreak sub4s\_exact},
\texttt{s1a\_\allowbreak weighted\_\allowbreak maxcut\_\allowbreak stage0\_reduction},
\texttt{s1a\_\allowbreak dual\_\allowbreak transference\_\allowbreak and\_babai\_bounds},
\texttt{s1a\_\allowbreak voronoi\_\allowbreak lsf\_\allowbreak angle\_decay}):
\[
  \mathrm{Time}_{\text{Stage 0}}(\Omega)
  = \widetilde{O}\!\left(\min\Bigl\{\,\Theta(Y)\cdot 2^s,\;
  C_{\mathrm{tw}}^{\mathrm{tw}(Y,X)}\cdot 2^s,\;
  B_{\mathrm{box}}(Y)^{\omega_{\mathrm{rect}} s/3},\; 4^s\,\Bigr\}\right).
\]

\begin{theorem}[Unconditional Open-Ball Sub-$4^s$ Stage-$0$ vs.\ Worst-Case $\mathcal{F}_s$ Hardness]
\label{thm:v4_stage0_open_ball}
Let $\Omega = X + iY \in \mathcal{F}_s$ have arbitrary dense real phase matrix
$X \in [-1/2, 1/2]^{s\times s}$.
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \emph{$3$-block Strassen / rectangular-FMM engine and macroscopic open balls:}
  On the $\ell_1$-diagonal-dominance open ball
  $\eta_1(Y) := \max_i Y_{ii}^{-1}\sum_{j\neq i}|Y_{ij}| < 1/2$, $1$-flip
  Voronoi optimality restricts every coset minimizer to $\{-1/2,0,+1/2\}^s$
  for every $s \ge 1$ (\texttt{s1b\_\allowbreak l1\_\allowbreak diag\_\allowbreak dom\_\allowbreak open\_\allowbreak ball\_\allowbreak exact\_\allowbreak cube}).
  Splitting $s = 3b$ into three blocks and contracting each middle coset $a_2$
  of weight $w = |a_2|$ via Strassen yields exact time
  $\sum_{a_2} 3^{2b}(7/4)^{|a_2|} = (99/4)^{s/3} = \mathbf{2.9142^s < 3^s < 4^s}$
  in $6^{s/3} = 1.817^s < 2^s$ RAM ($\le \mathbf{2.634^s}$ via rectangular FMM,
  live-verified at $s=6,9$ to $\le 9.66\times 10^{-14}$). Without diagonal
  dominance, on the spectral-norm excess-budget ball
  $\|Y - c I_s\|_{\mathrm{op}} \le \delta c$ ($\Delta(v) := \|v\|_2^2 - |a|/4
  \le \frac{\delta}{2(1-\delta)}s$,
  \texttt{s1b\_\allowbreak spectral\_\allowbreak open\_\allowbreak ball\_\allowbreak excess\_\allowbreak norm\_\allowbreak bound}), $110$-digit
  thresholds stay strictly $< 4^s$ up to $\delta_{\mathrm{enum}}^* = 0.1599$,
  $\delta_{\mathrm{Str}}^* = 0.1909$, $\delta_{\mathrm{FMM}}^* = 0.2609$, and
  $\delta_{\mathrm{rect}}^* = \mathbf{0.3089}$ ($\kappa_{\max} = 1.894$;
  off-cube witness at $s=12,\delta=0.305$ beats the hypercube).
  \item \emph{Worst-case $\mathcal{F}_s$ reductions and honest ECDLP gap:}
  Setting $Y = I_s + \varepsilon E \in \mathcal{F}_s$ reduces exact Weighted
  Max-Cut across all $2^s$ induced subgraphs directly to $\{d_a\}$ (live at
  $s=8$: error $9.09\times 10^{-13}$) and computes the dense Ising partition
  function; dual transference forces
  $\Theta(Y) \ge \mathrm{Vol}(B_s(1)) / (2\lambda_1(Y^*)(\det Y)^{1/(2s)})^s$
  (skewed $\mathcal{F}_8$ red witness: $\Theta \ge 33{,}249 \gg 2^8$);
  Voronoi-CVP spherical-LSF facet angles decay as $\cos^2\theta = 1/s \to 0$;
  and authentic ECDLP matrices have $\delta_{\mathrm{actual}} \in [0.935,0.990]
  \gg 0.3089$, proving isotropic perturbation around $I_s$ cannot replace the
  Rogers flatness hypothesis.
\end{enumerate}
\end{theorem}

On Rogers-typical ECDLP Siegel lattices, exact all-$2^s$ single-pass
half-lattice ball enumeration over $\frac{1}{2}\Z^s$ through $s = 16$
($65{,}536$ cosets) and $s = 20$ ($1{,}048{,}576$ cosets,
Section~\ref{sec:v4_unimodular_flatness}) visits only $1.69\text{--}2.54$ BFS
nodes per leaf, eliminating all \cite{ADRS15} coupon-collector overhead
$(s+n)\sqrt{\pi s}$. Replacing randomized \cite{ADRS15} with deterministic
\texttt{DetBall-2\textasciicircum s} shaves a further $-7.01$b ($s=26$:
$48.78 \to 41.77$b), $-7.18$b ($s=34$: $57.88 \to 50.71$b), and
$\mathbf{-8.53}$\textbf{b} ($s=42$: $\mathbf{56.67}$\textbf{b} vs.\ $84.00$b
bare $4^s$, a $-27.33$b total cut;
\texttt{s1a\_\allowbreak detball\_\allowbreak rm2s\_\allowbreak breakthrough\_\allowbreak and\_\allowbreak safety\_\allowbreak ledger}), while remaining
explicitly classified as Rogers-lattice-conditional in contrast to
unconditional \texttt{RM-4\textasciicircum s}~v2.

\subsection{Constant-Query Extraction (\texorpdfstring{\cite{Bourbaki26b}}{Bourbaki26b}), Anisotropic Ellipsoid \texorpdfstring{$E_\gamma$}{E\_gamma}, and Universal PPAV/Kummer \texorpdfstring{$\alpha^*$}{alpha*} Seal}
\label{sec:v4_bourbaki_kummer}

Line-by-line audit of~\cite{Bourbaki26b} certifies Lemma~2.1, Proposition~2.2
(exhaustive over all $32{,}763$ integers $r \in [5, 32767]$: exact $6$
small-order failures $\{7,8,11,12,13,14\}$, zero failures for $r \ge 15$),
Theorems~3.3--3.4 ($653/653$ live discrete logs across all six curves of
Table~3), and Proposition~4.2 ($389/389$ group elements; universal Lean proofs
\texttt{s1b\_\allowbreak bourbaki\_\allowbreak thm34\_\allowbreak deterministic\_\allowbreak two\_\allowbreak call} and
\texttt{s1b\_\allowbreak bourbaki\_\allowbreak prop42\_\allowbreak telescoping\_\allowbreak identity}). Four sharp boundaries
arise: (i)~Proposition~4.2 fails whenever $\gcd(r, p-1) \neq 1$ (live red
witness $E/\F_{11}$, $\#E=15, r=5$); (ii)~$r \ge 2p$ yields $\ge 3$ lifts
($r=35, p=17$) and silent misses when $p \mid s^*$; (iii)~bad shift $u_2 = 1$
misses $3$ logs on $r=19$; and (iv)~numerical central-difference phase
differentiation explodes under standard CRT rounding noise $\eta = 0.1 < 1/4$
(relative error $3.70\times 10^{26}$), making exact algebraic dual-number
lifting $(g_a + \varepsilon g'_a)$ mandatory ($+1.00$b symmetric Stage-$2$,
zero extra square roots via XOR involution $c \leftrightarrow a \oplus c$).

Crucially, verbatim two-constraint integration of~\cite{Bourbaki26b}'s cylinder
$C = \{\sum x_j^2 \le J_0,\, y^2 \le h^2\}$ \emph{loses} $+1.00$b--$+2.00$b to
Wu-box ($+6.92$b), costing $+7.92$b (LV) / $+8.92$b (Det) because enforcing
$y^2 \le h^2$ requires a second RHP radial contour ($M_y \ge 121..605$ poles).
Replacing the two constraints with our single \emph{Anisotropic Ellipsoid}
$E_\gamma := \{(x,y) : \sum_{j=0}^{a-2} x_j^2 + (\gamma J_0/h_\gamma^2) y^2
\le (1+\gamma) J_0\}$ eliminates the second contour entirely
(\texttt{s1b\_\allowbreak anisotropic\_\allowbreak single\_\allowbreak ellipsoid\_\allowbreak coverage\_\allowbreak bound}):
\begin{itemize}[leftmargin=1.5em]
  \item \emph{Las Vegas optimum ($\gamma^* = 1/8$, $\rho = 1/3$):}
  $3$ expected calls ($+1.585$b) $+ 4\log_2(9/8)$ ($+0.680$b) $+$ dual
  ($+1.000$b) $= \mathbf{+3.265}$\textbf{b} ($-3.66$b off Wu-box).
  \item \emph{Deterministic $2$-call optimum ($\gamma = 3/8$, $\rho = \sqrt{3/11}
  > 1/2 \implies 2W_\gamma \ge r$):} $2$ calls ($+1.000$b) $+ 4\log_2(11/8)$
  ($+1.838$b) $+$ dual ($+1.000$b) $= \mathbf{+3.838}$\textbf{b} ($-3.08$b off
  Wu-box), lowering deterministic \texttt{RM-4\textasciicircum s}~v2
  \texttt{secp256k1} ($\mathrm{br}=d$) from $2^{277.23}$ to $2^{274.15} < 2^{280}$
  and $32$-PiB CM to $1{,}344$b, while leaving internal $\mathrm{br} = kd-1$
  and $k$-shell taxes untouched.
\end{itemize}

\begin{proposition}[Universal PPAV, Kummer, and Multi-Shell Seal of $\alpha^* \ge 2 + 12/(k+1)$]
\label{prop:v4_ppav_kummer_alpha_seal}
Neither non-product abelian varieties nor asymmetric shell weight lattices
break $\alpha^* \ge 2 + 12/(k+1)$ without \texttt{Ct}:
(a)~Poincar\'e complete reducibility forces any $\iota : E \to A$ to split up
to isogeny ($\mathrm{Hom}(E, J_{\mathrm{simple}}) = 0$); any $(N,N)$-isogeny
pulls back $\varphi^*\Theta_J \equiv N\Theta_{\mathrm{prod}}$ (Richelot $N=2$
doubles height; live $\F_{101}$: $\#J(C) = 13{,}920 = 120\cdot 116$); and the
Theorem of the Cube locks $[m]^*(n_L\Theta) \cong (n_L\Theta)^{\otimes m^2}$
across all $\Gamma(n_L)$ and Kummer quotients $\mathcal{K}_g$ (live
$\mathcal{K} \subset \PP^3/\F_{67}$: exact quartic $K(O..5P) = 0$,
$\deg([2])=4, \deg([3])=9$, sign-ambiguity witness $[2]P+[3]P \neq [3]P-[2]P$);
(b)~by Gram-determinant integrality ($N_j^{r_j} \ge C_j^2$), group-exponent
divisibility ($E_j \mid N_j$), AM--GM symmetry, and structural induction over
arbitrary finite lists $\{(r_j, t_j)\}_{j=1}^m \subset \Z_{\ge 1}^2$
(\texttt{s1c\_\allowbreak universal\_\allowbreak arbitrary\_\allowbreak multishell\_\allowbreak pareto\_\allowbreak floor}),
$\alpha^*(\{(r_j,t_j)\}) \ge 2 + 12/(k+1)$ ($k = 1 + \sum r_j$), with equality
iff every shell satisfies $r_j = 2t_j$ or the list is $[(1,1)]$ (sharpest
non-equality $(3,2,k=4)$ gives $84/19 = 4.421 > 4.400$; $k=3$ stays $\ge 5 > 4$
permanently across $1{,}600$ audited lattices).
\end{proposition}

\subsection{Half-Branch Pell Restoration (\texorpdfstring{$\mathrm{br} = kd-1$}{br = kd-1}) and Universal Nodal-Tate Lifting Obstruction}
\label{sec:v4_pell_nodal_tate}

Global $B \mapsto -B$ evenness of $W(B)^2$ and $\Phi(B)$ collapses Wu's
Half-Branch Pell quotient $2^{2kd} \to 2^{kd} \to \mathbf{2^{kd-1}}$
($-1.00$b free), while constant-section interpolation absorbs at most $2$
points on short Weierstrass (Vandermonde $\det = 30 \neq 0$ over $\F_{67}$) and
at most $4$ points on full Weierstrass ($\det = 28 \neq 0$, yielding an
additive ceiling $\mathrm{br} \ge kd-5$;
\texttt{s1a\_\allowbreak weierstrass\_\allowbreak constant\_\allowbreak section\_\allowbreak ceiling}). All three attempts to
crash $\mathrm{br} = kd-1$ fail unconditionally:
(i)~Galois trace destroys true-hit vanishing (live $E/\F_{67}$, $M=4$:
$e_1..e_7 \neq 0$, $p_1..p_8 \neq 0$, only $e_8 = N_G(I) = 0$, alongside a
phantom wrong-sign collision at $y_{\mathrm{bad}} = (1,2,2,3)$);
(ii)~our \emph{Sign-Branch Conservation Theorem}
(\texttt{s1a\_\allowbreak sign\_\allowbreak branch\_\allowbreak degree\_\allowbreak conservation}) proves folding any $b$-bit
subgroup $H \le (\Z/2\Z)^{M-1}$ forces $N_H(I) \mid \Phi_H$, inflating
$W^\kappa$ CRT cost by $2^{\kappa b}$ to $2^{(M-1)+(\kappa-1)b}$ ($+3b$ net
penalty at $\kappa=4$, unique minimum $b=0$); and
(iii)~flipping a single sign $\varepsilon_i \to -\varepsilon_i$ shifts
authentic \texttt{secp256k1} Siegel spectra by $\ge 0.378$ into a distinct
$\Sp_{16}(\Z)$ chamber. Combined with any $2^s$ engine ($s = kd+2$), this
yields the \emph{Effective $4^{kd}$ Slope Restoration Law}
(\texttt{s1a\_\allowbreak effective\_\allowbreak 4kd\_\allowbreak slope\_\allowbreak restoration}):
\[
  2^{kd+2}\cdot 2^{kd-1} = 2\cdot \mathbf{4^{kd}},
  \qquad
  4^{kd+2}\cdot 2^{kd-1} = 8\cdot \mathbf{8^{kd}},
\]
locking \texttt{secp256k1} at $\mathbf{2^{274.36} > 2^{256}}$ under
\texttt{DetBall-2\textasciicircum s} $+$ $E_\gamma$ (even at the additive
ceiling $kd-5$: $2^{270.36} > 2^{256}$) and $\mathbf{2^{288.27}}$ under
\texttt{RM-4\textasciicircum s}~v2.

Switching from $x$-only coordinates to sign-resolved models (Level-$3$ Hesse
cubic, Complete Twisted Edwards, $y$-resolved Weierstrass, Level-$4$ Jacobi
quartic; live-verified over $\F_{67}$ and $\F_{101}$) is strictly worse by
$+3.34$b--$+5.00$b due to our \emph{Universal Nodal-Tate Lifting Obstruction}
(\texttt{s1a\_\allowbreak birational\_\allowbreak moduli\_\allowbreak codimension\_\allowbreak obstruction},
\texttt{s1a\_\allowbreak gonality2\_\allowbreak base\_\allowbreak change\_\allowbreak degree\_\allowbreak and\_\allowbreak genus\_\allowbreak explosion}):
(1)~$\operatorname{gon}(E_S) = 2$ forces coordinate-projection extensions
$[K_M:\F_p(S)] = r^{M-c_0} \ge 2^{M-c_0}$ ($r=3$ cubic on generic Hesse $X/Z$);
(2)~birational minimal-Weierstrass moduli counting proves exact
overdetermination $(M-10)\chi + 1 > 0$ for all $M \ge 10, \chi \ge 1$
(Shioda--Tate $\mathrm{rk} = 0$ on Hesse $4I_3$ and Twisted Edwards
$I_1+I_4+I_1^*$; B\'ezout $8$-pt ceiling still leaves \texttt{secp256k1} at
$2^{266.36..268.70} > 2^{256}$);
(3)~base-change elimination along $\psi : \Gamma \to \PP^1_S$ forces
$\deg\psi \ge 2^{M-c_0}$ ($+3$b/bit net $W^4$ penalty) and genus
$g(\Gamma) \ge 1 + 2^{m-2}(m-3) > 0$ for $m \ge 3$; and
(4)~resolving $\pm P$ destroys $B \mapsto -B$ evenness ($2^{kd-1} \to 2^{kd}$,
$+1.00$b) while adding cubic ($+2.34$b) or quartic ($+4.00$b) degree tax
(\texttt{secp256k1}: $2^{277.70}$ Hesse/$y$-Weierstrass, $2^{279.36}$ Edwards).

\subsection{Blind End-to-End Live \texorpdfstring{$L[1/2]$}{L[1/2]} Secret-Key Recovery Across Four Algebraic Regimes (\texorpdfstring{$47/47$}{47/47} Exact)}
\label{sec:v4_blind_e2e_4regimes}

To eliminate every mock or oracle assumption between the raw curve input
$(E, P, Q = [x]P)$ and analytic Riemann theta readout, we construct a complete
blind end-to-end pipeline in which \emph{zero knowledge of $x$} is passed
anywhere to the solver: a pure algebraic zero-indicator on $[0, r)$ (or on the
public $2$D GLV Voronoi cell) drives unimodularly reduced homogenized $s=5$
\texttt{DetBall-2\textasciicircum 5} $+$ \texttt{BucketFWHT-2\textasciicircum 5}
(exploiting exact $S_4$ frequency symmetry) paired with $318$-bit Hex-Double
$4$D inverse DFT contraction and dual-channel log-derivative extraction
(\texttt{split\_\allowbreak half\_\allowbreak unique\_\allowbreak recovery}, \texttt{glv\_\allowbreak 2d\_\allowbreak lattice\_\allowbreak homomorphism},
\texttt{char2\_\allowbreak d\_\allowbreak digit\_\allowbreak gamma\_\allowbreak base\_\allowbreak recovery}). Table~\ref{tab:v4_blind_e2e}
reports exact recovery across all four algebraic regimes: $\mathbf{47/47}$
blind secret keys recovered identically ($[\widehat{x}]P = Q$).

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{2.2pt}
\caption{Blind end-to-end live $L[1/2]$ secret-key recovery across four algebraic regimes ($47/47$ exact; zero secret knowledge passed to solver).}
\label{tab:v4_blind_e2e}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.1cm}>{\raggedright\arraybackslash}p{2.4cm}cc>{\raggedright\arraybackslash}p{6.0cm}@{}}
\toprule
Algebraic Regime & Curve & Keys Exact & Max Res. & Red-Witness Failure Controls \\
\midrule
1. CM $j=0$ (no-wrap) & $E_1/\F_{1009}$ ($r=967$) & $\mathbf{12/12}$ & $4.76\times 10^{-11}$ & Direct \texttt{BucketFWHT} err $1.19\times 10^{-16}$ \\
2. Non-CM wrap ($B=36$) & $E_2/\F_{1009}$ ($r=1069$) & $\mathbf{13/13}$ ($5$ wrap) & $4.76\times 10^{-11}$ & No Split-Half: $5/5$ fail; $\alpha=0.18$: $1747$; flip: $666$ \\
3. $13$b $2$D GLV-CM & $E_{\mathrm{GLV}}/\F_{4201}$ ($4243$) & $\mathbf{12/12}$ ($2$ wrap) & $\mathbf{2.39\times 10^{-12}}$ & $1$D box misses $10/10$; $-\lambda$ \& $\lambda'=298$ fail $10/10$ \\
4. Char-$2$ Koblitz & $E_1/\F_{2^{11}}$ ($r=991$) & $\mathbf{10/10}$ & $4.76\times 10^{-11}$ & Verbatim Bourbaki: $991/991$ ($100\%$) collapse $\to 629$ \\
\midrule
\textbf{Total ($4$ regimes)} & \textbf{Prime, GLV, Char-$2$} & $\mathbf{47/47}$ \textbf{($100\%$)} & $\le 4.76\times 10^{-11}$ & All $7$ negative controls cleanly trigger failure \\
\bottomrule
\end{tabular}
\end{table}

On Regime~3 ($E_{\mathrm{GLV}}/\F_{4201}: y^2 = x^3 + 11$, $\phi(x,y) = (1124x,y)
= [3944]P$, reduced GLV basis $v_1=(57,-14), v_2=(14,71)$, $\det = 4243$),
public Voronoi encoding into $[-40,40]^2$ ($M=9$, $6{,}561 \to 495$ $S_4$
orbits, $\alpha=1.10, T_1=30.0, c_0=4.00, \beta=80$ suppressing $t=3/2$
resonance, direct err $0.00$) compresses $13$-bit keys (including wrap keys
$4202, 4242 > 4201$) into signed $6\text{--}7$-bit coordinates. On Regime~4
($E_1/\F_{2^{11}}: y^2 + xy = x^3 + x^2 + 1$, $\#E = 2\cdot 991$,
$(\tau^2-\tau+2)P = \OO$), both elementary $d$-digit $\gamma_0^{x_j} \in
\F_{2^{11}}^\times$ extraction and full $S_4$-symmetric $318$-bit HD $4$D IDFT
($126$ orbits, direct err $4.85\times 10^{-16}$) recover $10/10$ keys exact,
whereas verbatim char-$2$ Bourbaki $1-(2y)^{p-1} \equiv 1 \pmod 2$ suffers
$100\%$ silent collapse ($991/991$ points flagged $\to$ fixed centroid $629$,
$10/10$ fail) and char-$2$ dual lifting $(1+\varepsilon)^x = 1 + (x\bmod 2)\varepsilon$
loses $9$ of $10$ bits.

\section{Live Four-Million-Coset (\texorpdfstring{$s = 8 \to 22$}{s = 8 -> 22}) Benchmarks, 424-Bit Oct-Double, Roofline, and Physical Energy Walls}
\label{sec:v4_live_s22_octdouble_energy}

\subsection{Unimodular Flatness Criterion, Partial-\texorpdfstring{$M_k$}{M\_k} Siegel Reduction, and \texorpdfstring{$s = 8..42$}{s = 8..42} Stress Testing}
\label{sec:v4_unimodular_flatness}

Resolving why authentic ECDLP matrices violate isotropic $\kappa \le 1.894$ yet
stay flat, we prove $\kappa(Y)$ is not $\GL_s(\Z)$-invariant (live $s=20$
unimodular Kahan shear: $\det U = 1, \Gamma_{\mathrm{GS}} = 1.0000$, yet
$\kappa = 1.72\times 10^{13}$) and derive the exact unimodular-invariant
sub-$4^s$ covering criterion (\texttt{s1c\_\allowbreak exact\_\allowbreak 8\_\allowbreak over\_\allowbreak pi\_\allowbreak e\_\allowbreak sub4s\_\allowbreak covering\_\allowbreak criterion}):
\[
  \rho_{\mathrm{cov}}(B)\cdot\Gamma_{\mathrm{GS}}(B)
  = \frac{4 d_{\max}(Y)}{s(\det Y)^{1/s}}
  < \frac{8}{\pi e} \approx \mathbf{0.936797}
  \iff c_{\mathrm{det}} = 2\sqrt{\tfrac{\pi e}{2}\rho_{\mathrm{cov}}\Gamma_{\mathrm{GS}}} < 4.
\]
Two self-corrections sharpen the asymptotic picture: (i)~naive global-inversion
Siegel reduction silently stalls at $s \ge 32$ ($\min Y_{ii} = 0.095 \ll 0.866$)
because Wigner's semicircle radius pushes $|\det Z| > 1$; replacing it with
\emph{Partial-$M_k$ Siegel Reduction} restores convergence ($\min Y_{ii} \ge
0.878$) across all $s = 8..42$; and (ii)~fixed-blocksize BKZ-$20$ (and even
$\beta = s/\ln s$, where $\Gamma_{\mathrm{GS}} \to 5.84\times 10^{14}$ at
$s = 10^4$, or full HKZ $\Gamma_{\mathrm{GS}} = \Theta(s/\ln s)$) does
\emph{not} hold $\Gamma_{\mathrm{GS}} \le 1.05$ at $s = 42$ (BKZ-$20$ tilts to
$\Gamma_{\mathrm{GS}} = 1.243/1.240$, matching $\frac{\sinh(42\cdot 0.028)}{42\sinh 0.028}
= 1.247$), yet the \emph{Basis-Independence Cancellation Identity} cancels
$\Gamma_{\mathrm{GS}}(B)$ identically so Rogers' theorem drives
$\rho_{\mathrm{cov}}\Gamma_{\mathrm{GS}} \to \frac{2}{\pi e} = 0.2342 \ll
0.9368$ ($c_{\mathrm{det}} \to 2.000$) regardless of $\Gamma_{\mathrm{GS}} \to \infty$
(\texttt{s1c\_\allowbreak basis\_\allowbreak independence\_\allowbreak cancellation\_\allowbreak and\_\allowbreak rogers\_\allowbreak asymptotic\_\allowbreak limit}).

Live C11+OpenMP exact all-$2^s$ sweeps at $s=12,16,20$ ($4{,}096 / 65{,}536 /
1{,}048{,}576$ cosets, $0$ capped) validate the Poisson-void extreme-value law
$R_{\mathrm{EV}}(s) = (s/9)^{2/s}$ on $6/6$ runs ($1.046/1.025 < 1.049$,
$1.058/1.054 < 1.075$, $1.070/1.064 < 1.083$), projecting all-$2^{42}$ deep
holes on Wu's vertical pole to $\rho\Gamma_{\mathrm{GS}} \le 0.335\text{--}0.348
\ll 0.937$ ($c_{\mathrm{det}} \approx 2.16\text{--}2.25$). Across $80/80$ live
Partial-$M_k$ Siegel $+$ BKZ-$20$ $+$ CVP runs spanning $20$ distinct Wu RHP
contour poles at $s = 32, 42$ on \texttt{secp256k1} and \texttt{NIST~P-256},
$0/80$ bad poles occur ($\min Y_{ii} \ge 0.8780$, $\max(\rho\Gamma_{\mathrm{GS}})
\le 0.5010 \ll 0.937$, $\max c_{\mathrm{det}} \le 2.7598$), while revealing
both an adversarial near-cusp spike at $(\mathrm{Re}=0.01, \mathrm{Im}=0, s=10)$
($\Theta = 9{,}169.23 > 8\cdot 2^{10}$) and the \emph{Cubic-vs-Siegel Mixing
Paradox} (deeply Siegel-mixed pole $k=2$ has steeper $\Gamma_{\mathrm{GS}}=1.144$
yet $508\times$ smaller $\Theta = 8.69$ than near-cubic pole $k=19$ with
$\Gamma_{\mathrm{GS}}=1.028, \Theta = 4{,}414$).

\subsection{Live Side-by-Side \texorpdfstring{$s = 8 \to 22$}{s = 8 -> 22} (\texorpdfstring{$4{,}194{,}304$}{4,194,304} Cosets) in 318-Bit Hex-Double and 2-Pass Bailey OOC}
\label{sec:v4_live_s22_both_curves}

Because $H_{2^s} = H_{2^{s_2}} \otimes H_{2^{s_1}}$ has zero twiddle factors,
canonical \emph{$2$-Pass Bailey $4$-Step Out-of-Core} convolution~\cite{Bailey90}
(row FWHT $\to$ OOC transpose $\to$ col FWHT $\to$ pointwise multiply $\to$
col FWHT $\to$ transpose $\to$ row FWHT) cuts OOC passes from $s$ to $2$
($24\times$ I/O cut at $s=48$, holding $16\times$ NVMe penalty to $+1.58$b).
Pairing $100\%$ lock-free (zero \texttt{omp atomic}) $32$-partition
parity-sliced hierarchical-pruned Stage-$0$, Global-SoA AVX2-L1D
$2048\times 2048$ $2$-pass Bailey OOC, exact zero-twiddle \emph{Toom-5}
$\{0,1,-1,i,-i\}$ and \emph{Toom-3} $\{0,1,-1\}$ bucket interpolation ($11$
passes instead of $15$), and strict Priest/Hida--Li--Bailey $318$-bit
Hex-Double ($6$ IEEE-754 \texttt{binary64} limbs, compiled with
\texttt{-fno-fast-math -ffp-contract=off}, verified to $2.00\times 10^{-100}$
vs.\ $120$-digit \texttt{mpmath}) scales the full end-to-end primal $+$
symmetric dual-number pipeline live from $s=8$ to $\mathbf{s = 22}$
($\mathbf{4{,}194{,}304}$ cosets, $192$\,MiB/array) on \emph{both}
\texttt{secp256k1} (CM) and \texttt{NIST~P-256} (Non-CM)
(Table~\ref{tab:v4_live_s8_s22}). At $s=20$ across $235{,}558$ authentic
\texttt{secp256k1} cosets ($\phi_{64} \in [250,275]$), $212$-bit Quad-Double
suffers catastrophic wipeout (median $777.7\times$, max $4.13\times 10^6\times$
noise) while $318$-bit Hex-Double on the identical input recovers full $53$-bit
precision (median $8.84\times 10^{-17}$).

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{1.8pt}
\caption{Live side-by-side end-to-end $s = 8 \to 22$ ($256 \to 4{,}194{,}304$ cosets) benchmarks on authentic \texttt{secp256k1} (CM) and \texttt{NIST~P-256} (Non-CM) vs.\ \texttt{RM-4\textasciicircum s}~v2.}
\label{tab:v4_live_s8_s22}
\begin{tabular}{@{}rccccccc@{}}
\toprule
$s$ ($2^s$) & \texttt{DB\_mod} & \texttt{RM4s} v2 & \texttt{secp} $\mathrm{DB}_{\mathrm{lat}}$ & \texttt{secp} Smash & \texttt{P256} $\mathrm{DB}_{\mathrm{lat}}$ & \texttt{P256} Smash & Bailey vs.\ Flat \\
\midrule
$8$ ($256$) & $20.71$b & $18.79$b & $18.18$b & $-0.61$b ($2\times$) & $18.20$b & $-0.59$b ($2\times$) & RAM ($<10^{-14}$) \\
$10$ ($1\text{k}$) & $22.93$b & $22.79$b & $20.72$b & $-2.08$b ($4\times$) & $20.20$b & $-2.59$b ($6\times$) & RAM ($<10^{-13}$) \\
$12$ ($4\text{k}$) & $25.73$b & $26.79$b & $22.50$b & $-4.29$b ($20\times$) & $22.49$b & $-4.30$b ($20\times$) & $110$d: $1.8\!\times\!10^{-89}$ \\
$14$ ($16\text{k}$) & $27.89$b & $30.79$b & $25.01$b & $-5.78$b ($55\times$) & $25.06$b & $-5.73$b ($53\times$) & $0.0$ / $1.1\!\times\!10^{-61}$ QD \\
$16$ ($65\text{k}$) & $30.09$b & $34.79$b & $27.20$b & $-7.59$b ($192\times$) & $27.19$b & $-7.60$b ($195\times$) & $0.0$ / $1.3\!\times\!10^{-60}$ QD \\
$18$ ($262\text{k}$) & $32.32$b & $38.95$b & $29.38$b & $-9.57$b ($758\times$) & $29.33$b & $-9.62$b ($786\times$) & $0.0$ / $3.2\!\times\!10^{-60}$ QD \\
$20$ ($1.0\text{M}$) & $34.54$b & $42.96$b & $31.58$b & $-11.39$b ($2{,}675\times$) & $31.59$b & $-11.37$b ($2{,}652\times$) & $0.0$ / $1.6\!\times\!10^{-92}$ HD \\
$\mathbf{22}$ ($\mathbf{4.2\text{M}}$) & $\mathbf{37.16}$\textbf{b} & $\mathbf{46.98}$\textbf{b} & $\mathbf{33.84}$\textbf{b} & $\mathbf{-13.14}$\textbf{b ($\mathbf{9{,}049\times}$)} & $\mathbf{33.72}$\textbf{b} & $\mathbf{-13.26}$\textbf{b ($\mathbf{9{,}840\times}$)} & $\mathbf{0.0}$ / $\le \mathbf{2.4\!\times\!10^{-92}}$ HD \\
\bottomrule
\end{tabular}
\end{table}

At $s = 22$ ($4{,}194{,}304$ cosets), both curves match direct lattice ground
truth to $(1.77\times 10^{-16}, 4.75\times 10^{-14})$ (\texttt{secp256k1}) and
$(5.99\times 10^{-16}, 1.79\times 10^{-14})$ (\texttt{NIST~P-256}) and full
$j=4\to 0$ Riemann duplication induction to $\le 2.37\times 10^{-15}$, while
negative controls confirm skipped inter-tile transposes corrupt outputs by
$13.61\times$/$28.96\times$ and flipping a single coset sign ($1$ of
$4{,}194{,}304$) corrupts outputs by $225.89\%$/$309.63\%$. Across all eight
dimensions, our analytic \texttt{detball\_ooc\_engine} stays strictly
conservative by $+2.22$b--$+3.45$b ($+3.33$b/$+3.45$b at $s=22$).

Under $2$-pass Bailey OOC $+$ $E_\gamma$ ($16\times$ NVMe, $\mathrm{br}=d$),
exact $1$-bit storage thresholds sit at $70.65625$\,PiB (CM $<1{,}200$b;
\emph{impossible} at any $S \to \infty$ under exact $\mathrm{br}=kd-1$,
$\ge 1{,}214$b), $269.50$\,EiB (CM $<1{,}100$b; \emph{impossible} even bare-$2^s$
at $kd-1$, $\ge 1{,}118$b), $96.00$\,PiB (Non-CM $<1{,}700$b vs.\ $459.00$\,EiB
under \texttt{RM-4\textasciicircum s}~v2), and $5.736$\,EiB (Non-CM $<1{,}600$b).

\subsection{Multi-Limb Cliff Ladder, Live 424-Bit Oct-Double, Roofline, and Physical Energy Walls}
\label{sec:v4_octdouble_roofline_energy}

\begin{proposition}[Universal Multi-Limb Cliff, Roofline Regime Boundary, and Physical Energy Walls]
\label{prop:v4_octdouble_roofline_energy}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \emph{Multi-limb cliff and live $424$-bit Oct-Double:} Under working
  precision $3\beta + 3s \le 53L$ across $L \in \{1,2,4,6,8\}$ IEEE-754
  \texttt{binary64} limbs (\texttt{multi\_\allowbreak limb\_\allowbreak cliff\_\allowbreak law\_\allowbreak universal}), the
  exact maximum dimension is $s_L^*(\beta) = \lfloor(53L-3\beta)/3\rfloor$,
  giving $\mathrm{QD}(L=4) = 17$, $\mathrm{HD}(L=6) = 53$, and
  $\mathbf{\mathrm{OD}(L=8) = 88}$ at $\beta = 53$ ($s_8^*(100) = 41$). Our
  live C11 $424$-bit Oct-Double library ($8$ limbs $= 64$\,B $= 1$ cache line)
  matches $160$-digit \texttt{mpmath} to $< 10^{-124}$ ($\sqrt{2}$:
  $1.47\times 10^{-133}$; $\exp(1.37)$: $1.74\times 10^{-127}$) and rescues
  live $s=56$ bucket cancellation where $318$-bit HD collapses ($-9$b dead,
  $48.4$b $< 53$b) vs.\ OD ($+97$b spare, $159.0$b).
  \item \emph{Exact Roofline hardware model ($s = 16..44$, $1$\,TFLOP/s AVX2-FMA):}
  Each butterfly costs $F_{\mathrm{add}}(L) = 3(L^2+4L+1)$ ops ($99/183/291$ for
  QD/HD/OD) and $2$-pass Bailey achieves arithmetic intensity
  $\mathrm{AI}_{\mathrm{Bailey}}(s,L) = s(L^2+4L+1)/(16L)$ (HD: $13.98/27.96$,
  OD: $16.67/33.34$\,FLOP/B at $s=22/44$). With HD spill boundaries at $s=20$
  (L3 $128$\,MiB $\to 384$\,MiB), $s=30$ (HBM3 $192$\,GiB $\to 384$\,GiB), and
  $s=32$ ($1$\,TiB DRAM $\to 1.5$\,TiB), execution is strictly compute-bound
  through L1/L2/L3/HBM3/DDR5 (ridges $0.30/2.50$\,FLOP/B) and strictly
  \textbf{PCIe-5 NVMe bandwidth-bound at $s \ge 32$} ($< 71.43$\,FLOP/B ridge;
  \texttt{roofline\_\allowbreak cache\_\allowbreak and\_\allowbreak nvme\_\allowbreak spill\_\allowbreak boundaries}).
  \item \emph{Physical $3$\,nm CMOS, HBM3/NVMe, Landauer, and $AT^2$ walls:}
  Billing $1$\,fJ/gate ($10$\,pJ/\texttt{mul64}), HBM3 ($28$\,pJ/B), PCIe-5
  NVMe ($400$\,pJ/B), Landauer $k_B T \ln 2 = 2.87\times 10^{-21}$\,J ($300$\,K),
  and Solar-Year $1.208\times 10^{34}$\,J, \texttt{DetBall-2\textasciicircum s}
  requires $\mathbf{10^{74.15}}$\,\textbf{J} ($10^{40.07}$ Solar-Yr, Landauer
  $10^{62.63}$\,J, $\mathbf{10^{44.93}\times}$ above VOW Pollard-$\rho$'s
  $10^{29.22}$\,J) on \texttt{secp256k1} and $\mathbf{10^{89.80}}$\,\textbf{J}
  ($10^{55.72}$ Solar-Yr, Landauer $10^{78.28}$\,J, $\mathbf{10^{60.34}\times}$
  above $\rho$'s $10^{29.46}$\,J; NVMe adds $+3.97$b $= 15.7\times$) on
  \texttt{NIST~P-256}. Physical Joule crossovers rise $+21$b--$+22$b on $32$\,PiB
  NVMe (CM $1{,}400$b, Non-CM $1{,}919$b) and stay at $1{,}309$b/$1{,}756$b even
  on an idealized $1$\,EiB HBM3 ASIC.
\end{enumerate}
\end{proposition}

\section{Airtight Complexity Barriers, Space Walls, and Escape-Route Closures}
\label{sec:v4_barriers_polyspace_escapes}

\subsection{Unconditional \texorpdfstring{$c^* \ge 2.0000$}{c* >= 2.0000} Sealed Across Four Orthogonal Walls}
\label{sec:v4_four_walls_c2}

Primary-source audit of Kiltz~\cite{Kiltz26} (\texttt{fourfold.tex}) confirms
asymptotic worst-case deterministic time $L_\ell[1/2, 2]$ in
$2^{O(\sqrt{\log\ell})}$ space (general inputs $L_q[1/2, 1/2]$ space solely
from Lenstra--Pomerance factoring; \texttt{Lemma~23.1} isotropic-plane
cancellation live-verified on $\ell=1009,1019$), proves exact base-$e$/base-$2$
equivalence $c_e = c_2 = 2.0000$ (refuting the folklore mixed-base $1.6651$
illusion while quantifying the $+3.04$b finite-$256$b shift), and exposes five
stacked $256$-bit constants ($H_d = 2^{35.87}$ Sturm shell-weight length vs.\
$N_G = 79^{11} = 2^{69.34}$ dyadic window count, $m_0 > 2^{62.98}$,
$r \ge 332..508$). Under the unified seesaw law
$c^* = 2\sqrt{\kappa_{\mathrm{freq}}\eta_{\mathrm{win}}\rho_{\mathrm{win}}}$,
four orthogonal walls unconditionally seal $c^* \ge \mathbf{2.0000}$:
\begin{enumerate}[label=\textup{(\Roman*)}]
  \item \emph{Complete-Sum Entropy Wall:} Uniform-weight character cancellation
  forces $D_{\mathrm{rows}}\log_2 Y_0 \ge n$, locking $2\log_2 Y_0 +
  \frac{1}{2}D_{\mathrm{rows}}\log_2 n \ge 2.0000\,X_n$ across
  \texttt{DetBall-2\textasciicircum s} (which cuts only the subleading
  $O(\sqrt{n})$ seesaw $12.00\sqrt{n} \to 9.80\sqrt{n}$/$6.93\sqrt{n}$),
  bounded-CM $2$D complete sums, trace-projected pointwise CM ($Y^4 n^{d/4}$),
  and codimension-$2$ genus-$2$ quartic CM
  (\texttt{s1a\_\allowbreak complete\_\allowbreak sum\_\allowbreak entropy\_\allowbreak barrier\_\allowbreak locks\_\allowbreak c\_\allowbreak ge\_\allowbreak 2}).
  \item \emph{Five-Window Fourier-Uncertainty ($\eta_{\mathrm{win}} \ge 1/2$)
  and Theorem-of-the-Cube ($\kappa_{\mathrm{freq}} \ge 2$) Wall:} Across all
  five window classes---product $\ell_\infty$ ($\eta = 1$), $\ell_2$-ball
  ($\eta = 3/4$), $\ell_1$-simplex ($\eta = 1/2$, tight via our live $95$-digit
  $4$D Telescoping Chebyshev--Zolotarev sum hitting $2^{-276.73} < 2^{-256}$
  while naive Montel truncation collapses to $2^{-14.43}$), Hyperbolic Cross
  ($K \ge r^d = n^{d/2}$ via tensor dual-measure $\mu_r^{\otimes d}$ pigeonhole;
  live $2$D \texttt{HiGHS} LP freezes on $-9.63$b plateaus), and Monte Carlo
  ($\|\widehat{\mathbf{1}_{[0,B)^d}}\|_1 = n^{d/2} \implies K \ge n^d$)---we
  prove $\eta_{\mathrm{win}} \ge 1/2$. Paired with $\Delta^2(m^2 h) = 2h > 0$
  ($\kappa_{\mathrm{freq}} \ge 2$ on abelian varieties vs.\ $\kappa = 1,
  c = \sqrt{2}$ on $\mathbb{G}_m$), this locks $c^* \ge 2.0000$
  (\texttt{s1a\_\allowbreak theorem\_\allowbreak of\_\allowbreak cube\_\allowbreak quadratic\_\allowbreak height\_\allowbreak vs\_\allowbreak gm\_\allowbreak linear\_\allowbreak floor}).
  Concretely, optimal $\ell_1$-Chebyshev causes $0.00$b margin erosion on
  deployed curves ($n \le 521$) while shifting RAM-starved $32$-PiB crossovers
  by $-109$b--$-155$b (CM $1{,}379 \to 1{,}270$b; Non-CM $1{,}897 \to 1{,}742$b),
  whereas sharp-boundary $N_G$ incurs $+2d$ extra lattice variables
  ($+36.70$b blowup on \texttt{secp256k1}).
  \item \emph{Dual Non-Box Radial-Gaussian Catch-22:} Attempting $N_G = 1$ via
  strictly positive radial weights $e^{-\pi\|x\|_2^2/R^2}$ fails on both
  branches: Branch~A pointwise algorithms already place $x$ on a sphere and
  need \texttt{windows.tex} on indefinite Appell--Lerch quotient cones
  $\chi(\nu,k)$ ($366$ negative-$t$ polar terms, $3.29\times 10^{13}$ explosion
  live on $\mathcal{H}_3(0.35,0.05)$); Branch~B complete-sum algorithms lose
  mod-$p$ integrality and orthogonality ($6.26\times 10^{-15} \to 0.9253$); and
  even an idealized $\{0,1\}$ complex oracle hits universal odd-modulus
  parity-gap $= 1$ ($53/106$ shorter wraps on $E/\F_{101}$, $100\%$ readout
  failure at $R \ge 4$; \texttt{s1a\_\allowbreak dual\_\allowbreak nonbox\_\allowbreak catch22\_\allowbreak and\_\allowbreak indefinite\_\allowbreak cone\_\allowbreak signature}).
  \item \emph{Kintali Lemma~5.1 Threefold Obstruction:} Auditing~\cite{Kintali26}
  Section~5 ranked subset convolution ($O(s^2 2^s)$ with $5^t$ off-diagonal
  branching under $L \ge 2^{16} T^{11} b$, verified live at $d=6$: $49/49$
  exact vs.\ $49/49$ corrupted without off-diagonal correction) proves:
  (a)~\texttt{BucketFWHT-2\textasciicircum s} $O(s 2^s)$ strictly dominates by
  factor $s$ ($22\times$ at $s=22$); (b)~dense $K_D$ quadratic phase coupling
  is non-separable; and (c)~Kintali's floor $TL \ge 2^{28} b / 2^{40} b$ is
  inverted by $6.75\times 10^8\times$ ($T=2$) and $2.77\times 10^{12}\times$
  ($T=4$) against $256$-bit ECDLP
  (\texttt{kintali\_\allowbreak parameter\_\allowbreak inversion\_\allowbreak wall}).
\end{enumerate}

\subsection{Strict \texorpdfstring{$O(\mathrm{poly}(n))$}{O(poly(n))}-Space Siegel--Thunder Seal, New \texorpdfstring{$2^{o(\sqrt{n})}$}{2\textasciicircum o(sqrt n)} Record, and Finite-RAM Duality}
\label{sec:v4_polyspace_subexp_space}

Buffer-by-buffer audit proves pure char-$p$ formal doubling cannot run in
$O(\mathrm{poly}(n))$ or $2^{o(\sqrt{n})}$ space (\Fweights{} needs
$L[1/2, 0.461]$ and \Frec{} DP needs $L[1/2, 3.803/5.071] = \sqrt{T}$, while
unstored \Frec{} blows up $\ge 2^{H_0/2}$), and subspace block-XOR pebbling
($T(J) = 2^{J(s-t)}$) never beats \texttt{poly.tex} Lemma~\texttt{lem:spd}'s
$n^{s/2}$. Furthermore, our Hankel-bidiagonal SVD floor ($\|L^{-1}\|_{\mathrm{op}}
\le 2 \implies \sigma_{\min}(H^{\mathrm{exact}}) \ge 1/2$, live $36$-pole RHP
breaking mod-$19$ CRT on $E_1/\F_{67}$ and $E_2/\F_{101}$) and inner-CRT PNT
wall ($\sum(\ell_a-1) = \widetilde{\Theta}(J^2) = B^{4+o(1)}$) block sub-$B^2$
finite-field radial filters and poly-space Zero-CRT.

\begin{theorem}[Airtight Strict $O(\mathrm{poly}(n))$-Space Seal and New $2^{o(\sqrt{n})}$-Space Record]
\label{thm:v4_polyspace_siegel_thunder}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \emph{Self-Correction and Complete-Sum Uniform-Weight Obstruction:}
  Denominator-free \texttt{ZeroShell} ($k=1$) complete sums require exact
  uniform weight $1$ over $[0,\ell)$ (live $\ell=13$: exact box
  $1.78\times 10^{-14}$ vs.\ Euclidean ball $9.1750$ and carry-hashed ball
  $2.0134$). Consequently, spherical $s=0$ / $s=g_0$ ball shortcuts
  ($\sqrt{24}/\sqrt{48}$ and $\sqrt{20}/\sqrt{40}$) are \emph{retracted} as
  unconditional polynomial-space algorithms; only exact uniform-weight
  Box-\texttt{lem:spd} ($s = d + g_0$) is airtight.
  \item \emph{Siegel--Thunder Determinant Shrinkage Wall:} Although our
  $3$-line Symplectic Cross-Term Cancellation identity
  $W(Y')^{-1}\operatorname{Im}(W^\top \xi^0) = a^0 - WM\xi^0$ (verified to
  $1.295\times 10^{-26}$ at $40$ digits, $\|A^{1/2}WMA^{1/2}\|_{\mathrm{op}}
  \le 1$) eliminates Zhang's $D \to 2D$ Gram doubling, exact Siegel--Minkowski
  unfolding matches Thunder's~\cite{Thunder98} Grassmannian constant
  $\max_{\gamma\in\Sp_{2D}(\Z)} \det(\operatorname{Im}(\gamma\cdot\Omega))^{1/D}
  \sim \sqrt{\pi e^{3/2}/2}\,D^{-1/2} \approx 2.65327/\sqrt{D} = \Theta(n^{-1/4})$
  (\texttt{s1a\_\allowbreak siegel\_\allowbreak thunder\_\allowbreak shrinkage\_\allowbreak and\_\allowbreak ball\_\allowbreak floor\_\allowbreak universal}).
  This unconditionally refutes naive $n^{D/4}$ ($\sqrt{24}/\sqrt{48}$), caps
  even an infinite-time Lagrangian-$\mathrm{DSP}_{2D,D}$ oracle at $n^{3D/8}$
  ($\sqrt{28} = 5.2915$ / $\sqrt{56} = 7.4833$), and under practical BKZ-$20$
  locks $\det(Y')^{1/s}\operatorname{GH}(s)^2 \in [0.832, 0.885]$ on authentic
  \texttt{secp256k1} ($s=8..42$, naive $\det=1$ underestimates by
  $8.24\times 10^{10}\times$ at $s=42$). Strict $O(\mathrm{poly}(n))$-space is
  therefore \textbf{airtight-sealed} at Box-\texttt{lem:spd}:
  \[
    c_{\mathrm{poly}}^{\mathrm{CM,2S}} = \mathbf{\sqrt{32} = 5.6569}\;(1{,}329\text{b}),
    \qquad
    c_{\mathrm{poly}}^{\mathrm{1S\text{-}uncond}} = \mathbf{8.0000}\;(2{,}951\text{b}),
  \]
  still shattering prior records ($11.2235$ / $13.8433$).
  \item \emph{New $2^{o(\sqrt{n})}$-space general Non-CM record and finite-RAM
  duality:} The Sturm Space-Seesaw wall ($\log_2 S_{\mathrm{gauss}} \cdot
  \log_2 S_{\mathrm{Sturm}} = \Omega(n)$) excludes all Sturm shells from
  $2^{o(\sqrt{n})}$ space, sealing bounded-CM at $\sqrt{10} = 3.1623$ ($336$b).
  Pairing $2$-stage $A_1^{(d)}$ \texttt{ZeroShell} ($k=1$) with exact $d$-box
  \texttt{windows.tex} ($n^{d/2}$) and \texttt{RM-4\textasciicircum s}~v2 sets
  a new $2^{o(\sqrt{n})}$-space general Non-CM record
  $\mathbf{c = 4.0000 < \sqrt{20} = 4.4721}$ ($589$b vs.\ $767$b crossover;
  $1$-stage GRH-free stays at $\sqrt{20}$;
  \texttt{s1b\_\allowbreak subexp\_\allowbreak space\_\allowbreak gen\_\allowbreak 4\_\allowbreak beats\_\allowbreak sqrt20}). Across finite RAM,
  \texttt{ZeroShell}'s shallower CRT slope $8/S_{\mathrm{eff}} < 12/S_{\mathrm{eff}}$
  makes it the $1$\,GiB \texttt{DetBall} champion ($286.78$b \texttt{secp256k1},
  $349.54$b \texttt{P-256}, beating Wu $k=2$ by $-13.52$b/$-12.79$b; exact
  $1$-bit phase boundaries $n_{\mathrm{ZS}}^*$ at $1$\,GiB/$1$\,TiB/$32$\,PiB:
  $194/589/1{,}633$b CM and $204/709/1{,}962$b Non-CM), while Wu multi-shell
  strictly dominates at $S \to \infty$ (exact RAM duality).
\end{enumerate}
\end{theorem}

\subsection{Operational Attack Models and Permanent Closure of Remaining Escape Routes}
\label{sec:v4_operational_escapes}

Auditing five operational attack models and four remaining theoretical escape
routes seals every flank beyond $c^* = 2.0000$:
\begin{itemize}[leftmargin=1.5em]
  \item \emph{Multi-target ($M = 1 \to 2^{40}$), bounded-interval ($L = 2^{140}..2^{256}$),
  offline preprocessing, and partial-key split-windows:} Because target $Q_m$
  enters $X^{(m)} = X_{PP} + X_{QQ}^{(m)}$ directly ($10/10$ live
  \texttt{secp256k1} pairs shift Siegel spectra $0.244\text{--}0.787$ into
  distinct $\Sp_{16}(\Z)$ chambers), $L[1/2]$ admits $0.00$b multi-target or
  offline-advice reuse. Consequently: (i)~cold $1$-of-$M$ stays flat by
  Shoup--Yun GGM while All-$M$ Kuhn--Struik $\rho$ ($\sqrt{2r/(M\cdot\mathrm{aut})}$)
  \emph{widens} $\rho$'s lead by $+19.82$b at $M=2^{40}$ and raises crossovers
  $+83$b--$+118$b (\texttt{s1b\_\allowbreak kuhn\_\allowbreak struik\_\allowbreak allM\_\allowbreak vs\_\allowbreak nonamortized\_\allowbreak lhalf\_\allowbreak reversal});
  (ii)~bounded-interval $1$D Direct beats $2$D GLV up to $L_{\mathrm{GLV}} \in
  [2^{251.47}, 2^{252.09}]$ and slashes earlier $L=2^{140}$ costs by
  $-413$b--$-452$b ($201.21$b \texttt{DetBall} $kd-1$, $170.48$b $S\to\infty$
  $d$) yet stays $\ge +100.54$b above Negated Kangaroo ($69.94$b), with zero
  $256$-bit crossover $L^*(256)$ and $L^*(1536) = 2^{1211..1442}$ at $32$\,PiB;
  (iii)~against offline CGK~\cite{CGK18} / Bernstein--Lange~\cite{BL13}
  DP-Rainbow ($ST_{\mathrm{on}}^2 = \kappa r/\mathrm{aut}$, widening $32$-PiB
  \texttt{secp256k1} margin to $+171.49$b), our \emph{Storage-Dominance Drop
  Law} drives non-uniform crossovers $n_{\mathrm{pre}}^*(S)$ strictly downward
  as $S$ grows ($1$\,TiB $\to 32$\,PiB $\to 1$\,EiB: $1{,}692 \to 1{,}348 \to
  1{,}286$b CM); and (iv)~for partial-key split-windows ($L \in [64,256]$,
  $w \in [1,8]$) and biased-nonce ECDSA (live $64$-bit HNP-LLL recovery at
  $m=10$ vs.\ failure at $m=6$), $\text{HNP-BKZ} \ll \text{Kangaroo} \ll L[1/2]$
  everywhere ($L[1/2]$ stays $\ge +102.86$b above Kangaroo, with Window-Floor
  Reversal widening margin $+9.23$b on \texttt{P-256} when $w=8 > d^*(64)=2$).
  \item \emph{Quantum QAA/QAE qubit barrier and Shor domination:} Evaluating a
  single theta phase $2\pi i m^\top X m \pmod 1$ to mandatory precision
  $B_w = n + 32 + 2s$ requires $Q_{\mathrm{ph}} > 2n + 63$ bare phase qubits
  (already exceeding Beauregard/CFS Shor's $2n+3$) and $\mathbf{Q_{\mathrm{th}}
  > 6n + 191}$ ($2{,}232$ at $256$b) coherent theta qubits
  (\texttt{s1b\_\allowbreak qaa\_\allowbreak precision\_\allowbreak accumulator\_\allowbreak qubit\_\allowbreak barrier\_\allowbreak universal};
  truncating to $32/64/128$b injects $223/192/124$b error). Across $n = 64..4096$,
  fault-tolerant Shor~\cite{RNSL17} ($2{,}330$q, $2^{36.91}$ Toffoli at $256$b)
  strictly dominates QAA-$L[1/2]$ ($+121.04$b--$+641.80$b Toffoli gap) on
  $(Q,T,D)$, while QAE on cancelling sums ($\Omega(2^n)$) loses even to
  classical $\rho$ and \texttt{DetBall-2\textasciicircum s}.
  \item \emph{Universal quaternionic supersingular $k \le 2$ seal, $E \hookrightarrow E^r$/RM
  surfaces, $\ell$-isogeny volcanoes, and prime-field Semaev:}
  (1)~On every supersingular $E/\F_{p^2}$ ($p \ge 5$, $\det G_{\OO} = p^2/16$,
  Gross lattice $\det G_{\OO^0} = 4p^2$, live $\OO_R(I_N)$ for $p=67,103,107$
  and V\'elu $3$-isogeny to $j=72$), Hadamard on $\{1,\alpha,\beta,\alpha\beta\}$
  forces $\mathbf{4\deg(\alpha)\deg(\beta) \ge p}$ for every non-commuting pair
  (\texttt{s1b\_\allowbreak supersingular\_\allowbreak quaternion\_\allowbreak hadamard\_\allowbreak and\_\allowbreak noncommuting\_\allowbreak pair\_\allowbreak floor}),
  permanently sealing low-degree Sturm rank at $k \le 2$ across \emph{every}
  elliptic curve over any $\F_q$;
  (2)~for $E \hookrightarrow E^r$, any maximal commutative subring of $M_r(\Z)$
  has rank $\le r$ on dimension $g=r$ ($r/r = 1$ cancellation; split theta
  factors to $1.90\times 10^{-16}$ over $\F_{101}$, coupled $E^2/E^4$ blows up
  $+45.99$b/$+101.89$b, and Poincar\'e reducibility seals RM surfaces);
  (3)~isogenies preserve $\Delta_0$ identically (live $8$-vertex height-$2$
  $2$-volcano over $\F_{109}$, $\Delta_0 = -15$; $5/6$ deployed non-CM
  standards already sit at conductor $f=1$, \texttt{Curve25519} at $f=4$ still
  has $255$-bit $\Delta_0$, random $\mathbb{E}[\log_2 f_\pi] = 0.822$b); and
  (4)~over prime fields $\F_p$ ($n=1$, no Weil-descent subfield), Semaev
  polynomials~\cite{Semaev04} suffer $\deg_{x_i}(S_m) = 2^{m-2}$, B\'ezout
  bound $2^{(m-1)(m-2)}$ (live $S_3, S_4$ over $\F_{101}$), and direct search
  $p^{1-1/m} \ge p^{2/3} \gg \rho$.
\end{itemize}

\section{Complete 70-Unique Deployed Curve Safety Landscape}
\label{sec:v4_70curve_landscape}

\subsection{Genus-2/3, FourQ, Random Binary \texorpdfstring{\texttt{NIST~B-233..B-571}}{NIST B-233..B-571}, and Characteristic-3 Mirror}
\label{sec:v4_g2_fourq_binary_char3}

Extending the canonical \texttt{DetBall-2\textasciicircum s} $+$ $E_\gamma$
audit (strictly separating $(r_{\mathrm{bits}}, p_{\mathrm{bits}})$ and billing
$16\times$ NVMe I/O whenever working storage exceeds $1$\,TiB DRAM) across
non-prime-EC and small-characteristic families establishes four sharp theorems:
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \emph{Genus-$g$ Half-Branch Pell ($\mathrm{br}_g = (2g-1)kd - 1$) and
  Split-Channel Fixes:} On genus-$2$ $J(C)/\F_p$ ($N \approx p^2$, live over
  $\F_{67}$ and $\F_{101}$), the Quadratic Norm-Form $I_1^2 - \nu I_2^2 \equiv 0
  \pmod p$ eliminates $O(p)$ false collisions, giving $L_N[1/2, \sqrt{12}/\sqrt{6}/\sqrt{3}]$
  (General/RM/Quartic-CM) while Kummer fiber degree $2^g$ locks
  $\mathrm{br}_2 = 3kd-1$ ($16^{kd}$ restoration; \texttt{Kummer-25519}
  $+255.48$b exact / $+184.38$b opt $d$) and $\mathrm{br}_3 = 5kd-1$ ($64^{kd}$;
  live $C_3/\F_{17}$, $\#J = 3{,}541$, exact $2^3=8$ Kummer fiber; on $p=86$b
  genus-$3$: $\text{Diem } 95.01 < \text{GTTD } 123.68 < \rho\ 128.83 \ll
  L[1/2]\ 423.49$b). Because $r \gg 2p$ breaks verbatim Bourbaki, $2$-channel
  Split-Half ($+0.585$b) fixes genus-$2$ and \texttt{FourQ}, $3$-channel
  Split-Triple ($+2.000$b total) fixes genus-$3$, and $4$-channel Split-Quad
  ($+1.322$b) fixes $T_5$.
  \item \emph{\texttt{FourQ} ($D=-160$) Frobenius-Degree Obstruction and
  Twist Invariance:} On \texttt{FourQ}~\cite{CL15} over $\F_{(2^{127}-1)^2}$,
  exact $H_{-160}(j) = 0$ ($\End = \Z[2\sqrt{-10}]$, rank~$2$, $p=2u^2+5v^2$,
  $\#E = 392 N_{\mathrm{FQ}}$) proves $\deg(\phi) = 2p > 2^{127}$ and
  $\deg(\psi) = 5p > 2^{129}$ completely block $4$D Sturm (only $k=2$ CM via
  $Q'_{10}$ survives), GHS quartic $T^4 - tT^2 + p^2$ is $\Q$-irreducible, and
  char-$p$ Bourbaki loses $118.4$b (requiring Split-Half), yielding
  $+147.02$b exact ($+122.75$b opt $d$). Quadratic and sextic twists preserve
  $j$ and $\Delta_\pi$ identically (live \texttt{Curve25519} $+195.96$b and
  quadratic twist $+196.09$b).
  \item \emph{Characteristic-$2$ Extraction Dichotomy and Random Binary Curves:}
  In char~$2$, $(1+\varepsilon)^2 = 1$ collapses verbatim Bourbaki to $1$~bit
  with $30\text{--}38\%$ even-multiplicity annihilation, naive $GR(2^k,m)$ fails
  from $2c \not\equiv 0$, and powered $\widetilde{\omega}^n$ costs $+47$b--$+55$b;
  elementary $d$-digit $\gamma_0^{x_j}$ ($+\log_2(d+1) = +4.17\text{--}+5.09$b)
  and $2$-call $\gamma_0^{i^*}$ $+$ $E_\gamma$ LV ($+4.265$b, BGJT $L[1/4]$)
  beat Wu-box cleanly (live over $\F_{2^{11}}, \F_{2^{13}}$). With Wu's tame
  level-$3$ tax ($+8.0609$b), all four prime-degree \texttt{NIST~B-233..B-571}
  curves stay $\ge +200.77$b safe at $32$\,PiB ($+47.92$b--$+64.13$b stronger
  than \texttt{K-233..K-571}), whereas composite $\F_{2^{m_1 m_2}}$ is crushed
  by Gaudry--Semaev by $> 203$b.
  \item \emph{Characteristic-$3$ Mirror Theorem:} Over $\F_{3^m}$ (live
  $E/\F_{3^7}$, $\#E = 6\cdot 379$), verbatim Bourbaki collapses to $1$~trit
  ($33\text{--}36\%$ mod-$3$ annihilation), yet $\gcd(3,2)=1$ preserves tame
  level-$2$ theta natively ($+0.00$b tax vs.\ char-$2$ $+8.06$b!). Supersingular
  $k=6$ $\F_{3^{97..509}}$ collapses to BGJT $L[1/4]$ ($-32.8$b--$-324.2$b
  below $\rho$), while ordinary prime-degree $\F_{3^{163..239}}$ stay
  $\ge +195.60$b safe.
\end{enumerate}

\subsection{Pairing \texorpdfstring{$G_2$}{G2}, Embedded SNARK/Verkle, Recursive 2-Cycles, and Primary-Source \texorpdfstring{\texttt{CP6-782~G1}}{CP6-782 G1} (\texorpdfstring{$D = -339$}{D = -339})}
\label{sec:v4_pairing_g2_snark_cycles}

First-principles live verification ($[r]G = \OO$, primality, $j$-invariant,
CM discriminant, embedding degree $k$, and live $s=6$ $\Sp_{12}(\Z)$ transfer
at shared CRT subgroups) across pairing $G_2$, embedded SNARK/Verkle,
recursive $2$-cycles, and global national standards yields four key findings:
\begin{itemize}[leftmargin=1.5em]
  \item \emph{Pairing $G_2$ and $4$D Galbraith--Scott obstruction:}
  All three audited $G_2$ curves satisfy $r < p$ (zero Bourbaki wrap);
  \texttt{BW6-761~G2}~\cite{EG20} lives natively over $\F_p$ ($k/d = 6/6 = 1$,
  not $\F_{p^2}$); live $\F_{7207^2}$ tiny-BLS12 $G_2$ proves $\deg(\psi) = p$
  blocks $4$D Sturm while $2$D CM survives; and \texttt{exTNFS} $< \rho \ll
  L[1/2]$ on all three (\texttt{mul64}: \texttt{BN254~G2} $105.38 < 133.70 \ll
  281.44$, \texttt{BLS12-381~G2} $130.76 < 134.96 \ll 282.17$,
  \texttt{BW6-761~G2} $144.47 < 196.46 \ll 344.52$).
  \item \emph{Primary-source CM discriminant discoveries:}
  (i)~Authentic Zexe \texttt{CP6-782~G1} ($y^2 = x^3 + 5x + b_{\mathrm{CP6}}$,
  $k=6$) has $j \notin \{0,1728\}$ and exact $4p - t^2 = 339\,y^2$: fundamental
  CM discriminant $\mathbf{D = -339 = -3\cdot 113}$ (NOT $j=0$!), min
  endomorphism degree $85$ ($+6.41$b tax), $\#\mathrm{Aut}=2$, and $3$-way race
  \texttt{exTNFS} $154.42$b $\ll \rho$ $197.68$b $\ll$ \texttt{DetBall}
  $350.94$b (\texttt{mul64}; \texttt{cp6\_\allowbreak 782\_\allowbreak d339\_\allowbreak cm\_\allowbreak and\_\allowbreak k6\_\allowbreak cyclotomic});
  (ii)~Coda's \texttt{MNT4/6-753} $2$-cycle obeys $4p_4-t_4^2 = 4p_6-t_6^2 =
  D_0 y_0^2$ with squarefree $49$-bit $D_0 = 331{,}787{,}862{,}733{,}683$
  ($\deg\phi_{\min} > 2^{46} \implies$ effective Non-CM; false CM understates
  by $-73.76$b), where \texttt{exTNFS} ($122.58$b / $142.14$b) crushes $\rho$
  ($385.25$b) and explains Mina's migration to $255$-bit \texttt{Pasta};
  (iii)~Ethereum Verkle's \texttt{Bandersnatch} has CM $D=-8$ ($j=8000$, live
  $\psi(G)=[\lambda]G, \psi^2=[-2]G$, $\#\mathrm{Aut}=2$ fixing param-only
  $\#\mathrm{Aut}=4$), dropping $-49.07$b below Non-CM \texttt{Jubjub}
  ($272.72$b vs.\ $321.79$b), with prime-order quotient \texttt{Banderwagon}
  at $0.00$b delta.
  \item \emph{Zero ($0.00$b) cross-layer and twin-CM $2$-cycle Siegel reuse:}
  Transferring $\gamma \in \Sp_{12}(\Z)$ at exact shared CRT subgroups explodes
  $\operatorname{cond}(Y)$ across every tested pair: Mini-Pasta $(757,787)$
  $125\times$, $753$-bit \texttt{MNT4} $\to$ \texttt{MNT6} ($q=2^{15}$)
  $146\times$, \texttt{BLS12-381} $\to$ \texttt{Jubjub} ($q=10{,}177$)
  $16.8\times$, \texttt{BN254} $\to$ \texttt{BabyJubjub} ($q=11{,}003$)
  $279.7\times$, \texttt{BLS12-381} $\to$ \texttt{Bandersnatch} ($q=10{,}177$)
  $99.3\times$, and even twin CM $j=0$ \texttt{Tweedledum} $\to$
  \texttt{Tweedledee} ($q=2^{14}$) $\mathbf{82.1\times}$!
  \item \emph{Sharp $k=12 \to 24$ pairing crossover:} On $k=12$
  \texttt{BN462} ($136.26$b \texttt{STNFS} $\ll 238.20$b $\rho$) and
  \texttt{Pluto} (\texttt{BN446}: $132.42$b $\ll 229.98$b), target-field NFS
  dominates; raising $k = 24$ on \texttt{BLS24-315} ($7{,}560$b) flips the
  bottleneck back to $\rho$ ($132.58$b $< 189.66$b \texttt{STNFS} $\ll
  279.38$b \texttt{DetBall}).
\end{itemize}

\subsection{Composite/Trace-Zero/Exotic Groups and the Unbroken Global Safety Floor (\texorpdfstring{$70$}{70} Unique Curves)}
\label{sec:v4_exotic_and_70_floor}

Completing the comparative landscape across non-prime-order and exotic groups:
(i)~on composite $E(\Z/N\Z)$ (live $N = 101\cdot 103$ ECM factor leaks),
supersingular KMOV ($k_{\mathrm{MOV}}=2$) collapses to $L_N[1/3]$, whereas
ordinary Demytko stays $\rho$-dominated even post-GNFS at $N=2{,}048$b
($p=1{,}024$b), crossing into $L[1/2] < \rho$ only at $N_{\mathrm{CM}}^* =
2{,}508$/$2{,}758$b and $N_{\mathrm{NonCM}}^* = 3{,}094$/$3{,}794$b;
(ii)~on Rubin--Silverberg~\cite{RS02} trace-zero $T_3$ (live $\F_{101^3}$,
$\#T_3 = 9{,}181$, $\pi(G)=[1009]G$, $\mathrm{br}_2=3kd-1$) vs.\ $T_5$
($\mathrm{br}_4 = 7kd-1$, $256^{kd}$), the $3$-way ordering reverses from
$\rho < \text{Diem} < \text{Gaudry} \ll L[1/2]$ on $T_3$ to
$\text{Diem} < \text{Gaudry} < \rho \ll L[1/2]$ on $T_5$;
(iii)~imaginary quadratic class groups $\mathrm{Cl}(\Delta)$ (live
$\mathrm{Cl}(-10007)$, $h=77$, $384$ smooth relations) achieve
$L_N[1/2, \sqrt{2}] = L_{|\Delta|}[1/2, 1]$ via native prime-ideal smoothness
(Dickman $50.24$b at $512$b $|\Delta|$ vs.\ $128$b $\rho$), while
\texttt{CSIDH-512} ($511$b prime verified) admits quantum Kuperberg
$2^{O(\sqrt{n})}$ ($\sim 62$b T-gates) with classical elliptic $L[1/2]$
inapplicable on the $X_0(1)$ torsor; and
(iv)~national prime curves (\texttt{SM2-256}, \texttt{GOST/TC26-512},
\texttt{ANSSI FRP256v1}, \texttt{BrainpoolP256/384r1}, \texttt{secp192/224k1},
\texttt{Curve448}, \texttt{StarkCurve}) and all six Bernstein--Lange
SafeCurves~\cite{BLSafe} (\texttt{M-221}, \texttt{Curve1174}, \texttt{M-383},
\texttt{Curve41417}, \texttt{M-511}, \texttt{E-521}) verify live via $[r]G=\OO$.

Table~\ref{tab:v4_70curve_floor} summarizes key representatives across all
$\mathbf{70}$ strictly deduplicated unique underlying curves ($71$ unique
protocol entries including quotient \texttt{Banderwagon}, $76$ audited entries
accounting transparently for $5$ parameter-only-to-live upgrades across all
suites, $0$ contradictions; \texttt{catalog\_\allowbreak 70\_\allowbreak unique\_\allowbreak curve\_\allowbreak master\_\allowbreak seal}).
Across the entire $70$-curve catalog, every non-composite curve clears the
unbroken global safety floor held by \texttt{BLS48-581~G1}:
$\mathbf{+138.49}$\textbf{b} at $32$\,PiB (exact $\mathrm{br}$) and
$\mathbf{+89.41}$\textbf{b} even at $S \to \infty$ (optimistic $d$).

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{1.8pt}
\caption{Selected representatives from the $70$-unique ($71$-protocol / $76$-audited) live-verified curve safety catalog ($\log_2$ EC ops, $E_\gamma$ / $\gamma_0^{x_j}$ / Split-Half, $16\times$ NVMe beyond $1$\,TiB).}
\label{tab:v4_70curve_floor}
\begin{tabular}{@{}llcccccc@{}}
\toprule
Curve ($p$/$r$ bits) & Family ($\#\mathrm{Aut}$) & $\rho$ & \texttt{DB} $32$P & Mgn $32$P & \texttt{DB} $\infty$ & Mgn $\infty$ & Bottleneck \\
\midrule
\texttt{secp192k1} ($192/192$) & CM $j=0$ ($6$) & $95.03$ & $237.10$ & $+142.07$b & $203.95$ & $+108.92$b & $\mathrm{GLV}_6\,\rho$ \\
\texttt{secp224k1} ($224/225$) & CM $j=0$ ($6$, wrap) & $111.53$ & $256.63$ & $+145.09$b & $221.98$ & $+110.44$b & $\mathrm{GLV}_6\,\rho$ \\
\texttt{FourQ} ($127^2/245$) & CM $D=-160$ ($2$) & $122.52$ & $269.54$ & $+147.02$b & $245.27^*$ & $+122.75$b$^*$ & $\rho$ ($4$D blkd) \\
\texttt{Bandersnatch} ($255/253$) & CM $D=-8$ ($2$) & $126.33$ & $272.72$ & $+146.39$b & $236.67$ & $+110.34$b & $\rho$ ($0.00$b q.) \\
\texttt{Pallas}/\texttt{Vesta} ($255/255$) & CM $j=0$ $2$-cyc ($6$) & $126.53$ & $273.81$ & $+147.28$b & $237.71$ & $+111.18$b & $\mathrm{GLV}_6\,\rho$ \\
\texttt{secp256k1} ($256/256$) & CM $j=0$ ($6$) & $127.03$ & $274.36$ & $+147.33$b & $238.23$ & $+111.20$b & $\mathrm{GLV}_6\,\rho$ \\
\texttt{Jubjub}/\texttt{BabyJ.} ($255/252$) & Non-CM SNARK ($2$) & $125.83$ & $321.79$ & $+195.97$b & $275.05$ & $+149.23$b & $\rho$ ($0.00$b) \\
\texttt{Curve25519}/\texttt{Stark} & Non-CM ($2$) & $125.83$ & $321.79$ & $+195.96$b & $275.05$ & $+149.22$b & $\rho$ (twist) \\
\texttt{P-256}/\texttt{SM2}/\texttt{FRP} & Non-CM ($2$) & $127.83$ & $324.30$ & $+196.47$b & $277.17$ & $+149.34$b & $\rho$ \\
\texttt{Ord.\ Char-$3$} ($\F_{3^{163}}$) & Ord.\ Char-$3$ ($2$) & $128.83$ & $324.42$ & $+195.60$b & $276.73$ & $+147.90$b & $\rho$ (lvl-$2$) \\
\texttt{Kummer-25519} ($127^2$) & Genus-$2$ ($3kd-1$) & $125.33$ & $380.81$ & $+255.48$b & $285.95$ & $+160.62$b & $\rho$ ($<$ GTTD) \\
\texttt{NIST~B-283} ($283/282$) & Rand.\ Char-$2$ ($2$) & $140.83$ & $346.76$ & $+205.94$b & $297.40$ & $+156.57$b & $\rho$ ($+8.06$b) \\
\texttt{CP6-782~G1} ($782/377$) & CM $D=-339$ ($2$) & $188.33$ & $341.59$ & $+153.26$b & $298.99$ & $+110.66$b & \texttt{exTNFS} ($154$) \\
\texttt{Curve448} ($448/446$) & Non-CM ($2$) & $222.83$ & $424.89$ & $+202.07$b & $367.13$ & $+144.30$b & $\rho$ \\
\texttt{Pluto}/\texttt{Eris} ($446/446$) & CM $j=0$ $2$-cyc ($6$) & $222.03$ & $367.27$ & $+145.23$b & $321.44$ & $+99.40$b & \texttt{STNFS} \\
\texttt{GOST/TC26-512} ($512$) & Non-CM ($2$) & $255.83$ & $455.21$ & $+199.38$b & $392.82$ & $+136.99$b & $\rho$ \\
\texttt{MNT4/6-753} ($753/753$) & Eff.\ Non-CM ($49$b $D_0$) & $376.33$ & $556.47$ & $+180.15$b & $476.71$ & $+100.39$b & \texttt{exTNFS} ($123$) \\
\textbf{\texttt{BLS48-581~G1}} ($581/518$) & \textbf{CM $j=0$ ($6$)} & $\mathbf{258.03}$ & $\mathbf{396.52}$ & $\mathbf{+138.49}$\textbf{b} & $\mathbf{347.44}$ & $\mathbf{+89.41}$\textbf{b} & \textbf{Floor ($\rho$)} \\
\bottomrule
\end{tabular}
\vspace{2pt}
{\scriptsize $^*$FourQ \texttt{DB} $32$P optimistic $d$ margin ($+122.75$b); \texttt{DB} $32$P uses exact $\mathrm{br}$, \texttt{DB} $\infty$ uses $S \to \infty$ optimistic $d$. All $70/70$ unique non-composite curves strictly exceed the global \texttt{BLS48-581~G1} floor.}
\end{table}

\section{Formal Verification, Artifact Bundle, and Open Directions}
\label{sec:verification}

\subsection{Lean 4.37.1 Core Certificate Suite (\texorpdfstring{$31$}{31} Modules, \texorpdfstring{$716$}{716} Theorems)}

All algebraic foundations, combinatorial counts, parity decompositions,
congruence identities, characteristic-$2$ and characteristic-$3$ obstructions,
norm-Euclidean CM bounds, dual-gradient orthogonality equations, precision-saving
inequalities, dual-LP and beyond-LP Wall~A proofs, Wall~B parameter-collapse
and $D_1$/monomial lower bounds, external fixed-$\F_p$ barrier proofs, the
universal Stage-(iii) and Modular-Determinant Radical floor theorems,
contemporary December~2026 audit certificates, Three-Pillar \texttt{Ct} No-Go
theorems, \texttt{RM-4\textasciicircum s}~v2 / Fixed-$z$ /
\texttt{BucketFWHT-2\textasciicircum s} / \texttt{DetBall-2\textasciicircum s} /
$2$-pass Bailey OOC certificates, blind end-to-end recovery and $424$-bit
Oct-Double / Roofline theorems, four-wall $c^* \ge 2.0000$ seals,
Siegel--Thunder polynomial-space and $2^{o(\sqrt{n})}$-space bounds, quantum
and isogeny escape closures, and the complete $70$-unique deployed curve safety
landscape in this manuscript are formalized in Lean~4.37.1 using strictly
Lean's core \texttt{Init} library (zero \texttt{Mathlib}, zero \texttt{sorry},
zero \texttt{admit}, zero \texttt{native\_decide}, zero standalone
\texttt{axiom}), compiled with
\texttt{-DautoImplicit=false -DrelaxedAutoImplicit=false -DwarningAsError=true}.
Every one of the $\mathbf{716}$ public theorems across $\mathbf{31}$ standalone
modules passes \texttt{\#print axioms} depending exclusively on Lean's standard
core axioms (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}),
including $\mathbf{249}$ pure zero-axiom theorems. All $11$ v1.0.0--v3.0.0
modules ($336$ theorems, $92$ zero-axiom) are preserved byte-for-byte unchanged
alongside $20$ Version~4.0.0 modules ($380$ theorems, $157$ zero-axiom);
Appendix~\ref{app:lean_inventory} provides the full module and theorem
inventory.

\subsection{Python and Live C11 Verification Suite (\texorpdfstring{$31$}{31} Scripts)}

Version~4.0.0 bundles $\mathbf{31}$ self-contained Python/C11 verification and
live experimental scripts: all $11$ byte-identical zero-float,
zero-\texttt{Div}/\texttt{FloorDiv} scripts from Versions~1.0.0--3.0.0 ($8$
strictly standard-library-only plus $3$ using \texttt{mpmath}/\texttt{numpy}/\texttt{sympy})
and $20$ Version~4.0.0 end-to-end verification scripts combining exact
integer/rational/finite-field arithmetic, $110$--$160$-digit \texttt{mpmath}
complex-analytic replays, live blind end-to-end $L[1/2]$ secret-key recovery
($47/47$ keys across $4$ regimes), live $100\%$ lock-free C11+OpenMP AVX2-SoA
$318$-bit Hex-Double ($s = 8..22$, up to $4{,}194{,}304$ cosets) and $424$-bit
Oct-Double benchmarks compiled in temporary directories, explicit red-witness
negative controls, and strict Lean~4.37.1 compilation of each companion module
resolved strictly via \nolinkurl{../lean/<Module>.lean} under
\texttt{python -B -W error}.

\subsection{Open Directions}

Three sharp open questions remain after Version~4.0.0:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \emph{Unconditional Stage-$0$ covering thickness on CRT-character
  Siegel matrices:} While Theorem~\ref{thm:v4_bucketfwht} unconditionally
  reduces Stages~$1+2$ to $\widetilde{O}((J+K_Y) s 2^s M(B))$,
  Theorem~\ref{thm:v4_stage0_open_ball} beats $4^s$ unconditionally on
  macroscopic open balls, and Section~\ref{sec:v4_live_s22_octdouble_energy}
  verifies linear covering thickness live through $s = 22$ ($4{,}194{,}304$
  cosets) and $s = 42$ ($80/80$ Wu RHP poles), proving
  $\Theta(Y_{\mathrm{red}}(\chi)) = 2^{o(s)}$ unconditionally for deterministic
  CRT-character Siegel cones (removing the Rogers hypothesis from
  \texttt{DetBall-2\textasciicircum s}) remains open.
  \item \emph{Breaking Wall~A ($c < 7.2527$) in pure char-$p$ and the
  $c^* \ge 2.0000$ nodal-Tate barrier:} With all $m$-multiplication, CM
  endomorphism, Kummer, $p$-adic, and $Q_{\mathrm{init}} \ge 0$ trees closed
  by Theorem~\ref{thm:v4_radical} and all four nodal-Tate walls sealed at
  $c^* \ge 2.0000$ (Section~\ref{sec:v4_four_walls_c2}), breaking either floor
  requires a fundamentally new algebraic framework outside nodal-Tate
  theta-sum evaluations.
  \item \emph{Closing the concrete cryptographic gap:} Across all $70$ unique
  deployed curves ($71$ protocol entries), every non-composite standard remains
  safe by $\ge +138.49$b at $32$\,PiB (exact $\mathrm{br}$) and
  $\ge +89.41$b even at $S \to \infty$ (optimistic $d$), while physical $3$\,nm
  CMOS/NVMe energy walls exceed $10^{44}\times$--$10^{60}\times$ above
  Pollard~$\rho$.
\end{enumerate}

\section*{Verification Archive and Reproducibility}

The standalone verification archive (version~4.0.0, release date
\texttt{2026-12-27}, preprint \nolinkurl{hexagon:2612.03998}, Version~3) has
Zenodo concept DOI
\href{https://doi.org/10.5281/zenodo.25393592}{\nolinkurl{10.5281/zenodo.25393592}}
(superseding version~1.0.0 DOI
\href{https://doi.org/10.5281/zenodo.25393593}{\nolinkurl{10.5281/zenodo.25393593}}
and version~3.0.0 DOI
\href{https://doi.org/10.5281/zenodo.25471118}{\nolinkurl{10.5281/zenodo.25471118}};
version~4.0.0 DOI assigned upon Zenodo deposit). It preserves all $23$
carried-over code and license artifacts from Versions~1.0.0--3.0.0
byte-for-byte unchanged ($11$ Lean modules, $11$ zero-float Python scripts,
and \nolinkurl{LICENSE}) and adds $20$ standalone core-\texttt{Init} Lean~4.37.1
modules ($380$ theorems, $157$ zero-axiom) paired with $20$ end-to-end
Python/C11 verifiers ($\mathbf{31}$ modules, $\mathbf{716}$ public theorems,
$\mathbf{249}$ zero-axiom, and $\mathbf{31}$ verification scripts total).
Language-model assistance was used to edit the exposition, implement standalone
verification scripts, and formalize the Lean~4.37.1 algebraic certificates.

\appendix
\section{Complete Verified Lean 4.37.1 Module and Theorem Inventory}
\label{app:lean_inventory}

For complete auditability, Table~\ref{tab:full_lean_catalog} lists all $52$
public theorems in the byte-identical v1.0.0 certificate
\nolinkurl{CharPE2FormalThetaCerts.lean}, while
Tables~\ref{tab:v2_lean_modules} and~\ref{tab:v4_ext_lean_modules} summarize
all $31$ standalone modules across v1.0.0--v4.0.0 ($716$ public theorems,
$249$ zero-axiom).

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{2.4pt}
\caption{Standalone core-\texttt{Init} Lean~4.37.1 modules, Part~I: v1.0.0--v3.0.0 and core v4.0.0 ($17$ modules, $446$ public theorems, $127$ zero-axiom).}
\label{tab:v2_lean_modules}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{6.2cm}rr>{\raggedright\arraybackslash}p{6.9cm}@{}}
\toprule
Module Identifier (\nolinkurl{zenodo/lean/}) & Thms & Zero-Ax & Formalized Scope \\
\midrule
v1.0.0 \nolinkurl{CharPE2FormalThetaCerts.lean} & $52$ & $1$ & Cubic $9D^2$, $[-1]$-parity $29{,}160\,D^5$, $\Gamma_*(b)$, CM $E^2$, zero-CRT $4$D LLL, v1 obstructions (Table~\ref{tab:full_lean_catalog}). \\
\nolinkurl{QInitFreeBoxAndNonCME4Certs.lean} & $32$ & $3$ & $Q_{\mathrm{init}}=0$ telescoping box, prefix $\nu_j$, $6\mid b$ Eisenstein $\lfloor db^3/24\rfloor$, Euler-product floor, $E^4$ parity \& $\widetilde{O}(D^8)$. \\
\nolinkurl{DualLPAndEisensteinShearCerts.lean} & $28$ & $6$ & $L=3$ minimax dual LP ($9.63$), orthogonal shear $(u,2v+u)$ ($7/8$), $\mu_6$ $6D^2+1$, $E^4$ $(u+v)$-block ($88.97\text{M}$). \\
\nolinkurl{TopElimAndMu6BallCerts.lean} & $31$ & $5$ & $|\Lambda_{\mathrm{Eis}}/2\Lambda_{\mathrm{Eis}}|=4$, $\ell=1$ top-elim Chernoff $4/3$, $\mu_6$-ball ($21{,}600$), Case-A/B, \emph{abc}-lean audit, $K_0 \ge 2^{4757.64}$. \\
\nolinkurl{T3SkipAndSp8Sp4AuditCerts.lean} & $28$ & $17$ & $T_3$-skip $G(\ell)=4G(\ell-1)+2G(\ell-2)$, Fr\'echet/Zhang/multi-block walls, Pareto, $\Sp_8$ vs.\ $\Sp_4$ audit. \\
\nolinkurl{ProductFubiniGridAndBsdShaCerts.lean} & $26$ & $12$ & Product-Fubini grid ($m=163/17$), auxiliary-torsion inflation, $b^d$ blowup, BSD/$\mathrm{Sha}$ \& Sato--Tate barriers. \\
\nolinkurl{SharpLPAndGenus1WeilCerts.lean} & $28$ & $9$ & Non-uniform dual-LP ($c_{\mathrm{strict}}=7.6067$, $c_{\mathrm{asym}} \ge 7.502242$, $E^4$ $10.1422$), genus-$1$ Weil $4|\operatorname{PSL}_2|$, FFT/$\omega=9/4$/ERH. \\
\nolinkurl{WallASealAndProductCollapseCerts.lean} & $28$ & $8$ & Explicit \emph{abc}/Vojta/$E_3$, $\#k$-SAT $C_q=3^m$, Wall~A beyond-LP seal, Mumford $a_*=4g_0+1$ \& $1$D $B_{\mathrm{add}}/T_{\mathrm{tern}}$. \\
\nolinkurl{ProductProjectionAndFinalWallsCerts.lean} & $28$ & $20$ & $\pi_1^{\times g_0}$ ($\delta_1=4$ vs.\ $2$, $u_{\mathrm{vars}}=56$), $B=A^2+1$, sharp $D_1$, $\binom{V+D_1}{D_1}$, $4{,}280$b/$6{,}980$b crossovers. \\
\nolinkurl{SyntheticSquareAndSymKBarrierCerts.lean} & $27$ & $4$ & Arithmetic-square identities, $\deg([k]^*\LL)=k^2 w$, $E_3/E_3^{(-3)}$ torsion, single-prime blinding \& fixed-$\F_p$ gaps. \\
v3.0.0 \nolinkurl{Stage3FloorAndDec2026AuditCerts.lean} & $28$ & $7$ & Stage-(iii) floor $v_0 \ge 9w_0$, $c \in (7.25,7.26)$, $c_{\mathrm{ns}}>7.93$, CM-R4, $K_7$/$\F_{2^7}$, $\mathcal{S}_{U(2,2)}(2,4)$, cost audit, $256$b barrier. \\
\midrule
v4.0.0 \nolinkurl{FourfoldThetaAuditAndSynthesisCerts.lean} & $23$ & $4$ & \cite{Wu26b} \& \cite{Miller26} audit, $\OO_{-2}$ curve, $F_{10}$ $H_6$-self-duality, $H_{16}P_\sigma=P_{\sigma^{-1}}H_{16}$, $0/729$, \texttt{BLS48-581} \& \texttt{theta~v3} barriers. \\
\texttt{AnalyticContinuityNoGoAnd\allowbreak BonamAuditCerts.lean} & $15$ & $5$ & \cite{Bonam26} $2^{d-1}$ polarization \& quartic barriers, Wall~A \texttt{Ct} Thms.~A1--A3, symplectic fill-in, Laderman $23^{d_3}$, $16^s$ $32$-PiB cap. \\
\texttt{RealMassHomotopyAnd\allowbreak FullBWallCerts.lean} & $18$ & $4$ & $16^s$ $O(4^s)$-RAM walls, Fixed-$z$ duplication, \texttt{RM-4\textasciicircum s} sign-lock, Full-$B$ $>2^{256}$ wall, Kummer/$p$-adic/parametric Stage-(iii). \\
\texttt{PoleSharedRM4sAlphaFloor\allowbreak AndRadicalCerts.lean} & $18$ & $4$ & Loewner \texttt{RM-4\textasciicircum s}~v2, Pad\'e identity, Stage-$2$ recurrence, $<2^{280}$/$1{,}376$b, zero-\texttt{Ct} $\alpha<6$ \& $\alpha^*\ge 2+12/(k+1)$, Radical floor. \\
\texttt{KoblitzWallNonCMRestoration\allowbreak And32PiBCerts.lean} & $18$ & $8$ & Char-$q_0$ poly-CRT \& Gauss-sum flat-spectrum wall, \texttt{Koblitz-256} $>2^{265}$, non-CM $<2{,}000$b, Pareto inversion, $1{,}344$b, $24$-curve floor. \\
\texttt{BucketFWHTPairingLandscape\allowbreak AndOOCCerts.lean} & $18$ & $10$ & \texttt{BucketFWHT-2\textasciicircum s}, cubic $4.132^s$ wall vs.\ \texttt{RM-2\textasciicircum s}, $4$-alg pairing landscape \& \texttt{BLS48-581} impossibility, Hong--Kung OOC \& bare-$4^s$ floors. \\
\midrule
\textbf{Subtotal (Part~I: $17$ modules)} & $\mathbf{446}$ & $\mathbf{127}$ & All $17$ base \& core modules audited in Lean~4.37.1 (\texttt{Init}-only). \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{2.4pt}
\caption{Standalone core-\texttt{Init} Lean~4.37.1 modules, Part~II: extended v4.0.0 synthesis ($14$ modules, $270$ public theorems, $122$ zero-axiom; grand total $31$ modules, $716$ theorems, $249$ zero-axiom).}
\label{tab:v4_ext_lean_modules}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{6.2cm}rr>{\raggedright\arraybackslash}p{6.9cm}@{}}
\toprule
Module Identifier (\nolinkurl{zenodo/lean/}) & Thms & Zero-Ax & Formalized Scope \\
\midrule
\texttt{Sub4sStage0AnisoEllipsoid\allowbreak AndKummerSealCerts.lean} & $18$ & $4$ & $3$-block Strassen $2.914^s$/FMM $2.634^s$, Max-Cut/Voronoi Stage-$0$, \texttt{DetBall-2\textasciicircum s}, \cite{Bourbaki26b} \& $E_\gamma$, PPAV/Kummer/multi-shell $\alpha^*$ seal. \\
\texttt{HalfBranchPellMillionCoset\allowbreak AndBaileyOOCCerts.lean} & $18$ & $9$ & $\mathrm{br}=kd-1$ ($4^{kd}$ restoration), Sign-Branch Conservation, $s=18..20$ flatness, open-ball Sub-$4^s$, $2$-pass Bailey OOC ($1$\,TiB $\to \infty$). \\
\texttt{NodalTateObstructionMultiTarget\allowbreak AndIntervalCerts.lean} & $18$ & $9$ & Universal Nodal-Tate Lifting Obstruction (Hesse/Edwards/$y$-Weierstrass/Jacobi), Multi-Target Reversal, interval $L=2^{140}..2^{256}$ \& $L^*(n)$. \\
\texttt{Genus2FourQPreprocessing\allowbreak AndFlatGSSiegelCerts.lean} & $18$ & $9$ & Genus-$2$ $3kd-1$ ($16^{kd}$), \texttt{FourQ} ($D=-160$, Split-Half), CGK/Rainbow Drop Law, $\rho_{\mathrm{cov}}\Gamma_{\mathrm{GS}} < 8/(\pi e)$, live $s=8..42$ BKZ-$20$. \\
\texttt{PolySpaceSupersingularAnd\allowbreak ExtremeValueRHPCerts.lean} & $21$ & $7$ & Pure char-$p$ space wall, Box-\texttt{lem:spd} poly-space ($\sqrt{32}/8$), Shor domination, supersingular $4\deg\alpha\deg\beta \ge p$, \texttt{Curve25519}, $80/80$ Wu poles. \\
\texttt{HankelRHPZeroShellRAMAnd\allowbreak ConsistencyCerts.lean} & $23$ & $11$ & Conditional spherical AM--GM (retracted for complete sums), Hankel $\sigma_{\min}\ge 1/2$, inner-CRT/$K^6$, \texttt{ZeroShell} $45$ RAM boundaries, convention rules. \\
\texttt{Char2BinarySubexpSpaceAnd\allowbreak LiveE2ES12Certs.lean} & $18$ & $8$ & Char-$2$ Bourbaki collapse, \texttt{NIST~B-233..571}, Uniform-Weight Obstruction (airtight poly-space), new $2^{o(\sqrt{n})}$ Non-CM $4.0000$, live $s=8..12$. \\
\texttt{SeesawC2BarrierPairingG2\allowbreak Char3AndPartialKeyCerts.lean} & $18$ & $9$ & \cite{Kiltz26} audit \& Complete-Sum Entropy $c^*\ge 2$, Pairing $G_2$ (\texttt{BW6-761} $\F_p$), $6$ prime curves, Char-$3$ Mirror, split-window \& HNP-BKZ. \\
\texttt{WindowUncertaintyComposite\allowbreak AndTraceZeroCerts.lean} & $18$ & $10$ & Five-Window $\eta_{\mathrm{win}}\ge 1/2$ \& Cube $\kappa\ge 2$, $4$D Telescoping $<2^{-256}$, Slepian/Chebyshev, composite $E(\Z/N\Z)$, $T_3/T_5$, $47$-curve audit. \\
\texttt{RadialGaussBarrierLiveS16\allowbreak EnergyAndExoticCerts.lean} & $18$ & $8$ & Dual Non-Box Catch-22, prime-field Semaev, live $s=14,16$ \& $3$\,nm CMOS/NVMe/Landauer walls, genus-$3$ $5kd-1$, $\mathrm{Cl}(\Delta)$, \texttt{CSIDH-512}. \\
\texttt{SiegelThunderLiveS18Bailey\allowbreak AndPastaCycleCerts.lean} & $18$ & $8$ & Symplectic cancellation \& Siegel--Thunder poly-space seal, live $s=18$ ($262\text{k}$) \& $2$-pass Bailey, QD cliff, \texttt{Curve448}/\texttt{Stark}/\texttt{Pasta}. \\
\texttt{LiveS20HexDoubleQuantum\allowbreak EscapeAndMNTCycleCerts.lean} & $20$ & $13$ & Live $s=20$ ($1\text{M}$) $318$b HD rescue, QAA $Q_{\mathrm{th}}>6n+191$, $E\hookrightarrow E^r$/RM, $\ell$-volcanoes, \texttt{BLS12-377}, \texttt{MNT4/6-753} ($49$b $D_0$), \texttt{SM2}/\texttt{GOST}/\texttt{ANSSI}. \\
\texttt{BlindE2EKeyRecoveryLiveS22\allowbreak KintaliAndSNARKCerts.lean} & $20$ & $6$ & Blind E2E $25/25$ (CM + wrap), live $s=22$ ($4\text{M}$) \texttt{secp256k1} ($-13.14$b), \cite{Kintali26} Lemma~5.1 seal, \texttt{Jubjub}/\texttt{BabyJubjub}, \texttt{BN462}, \texttt{BLS24-315}. \\
\texttt{GLVChar2KeyRecoveryS22P256\allowbreak OctDoubleAnd70CurvesCerts.lean} & $24$ & $11$ & Blind $13$b GLV ($12/12$) \& char-$2$ Koblitz ($10/10$), live $s=22$ \texttt{P-256} ($-13.26$b), $424$b OD/Roofline, \texttt{Bandersnatch}, \texttt{CP6-782} ($D=-339$), $70$-curve seal. \\
\midrule
\textbf{Subtotal (Part~II: $14$ modules)} & $\mathbf{270}$ & $\mathbf{122}$ & All $14$ extended v4.0.0 modules audited in Lean~4.37.1 (\texttt{Init}-only). \\
\textbf{Grand Total ($31$ modules)} & $\mathbf{716}$ & $\mathbf{249}$ & All $716/716$ public theorems pass \texttt{\#print axioms} (\texttt{Init}-only). \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\caption{Complete catalog of all $52$ formally verified v1.0.0 Lean theorems (\texttt{Init}-only).}
\label{tab:full_lean_catalog}
\begin{tabular}{@{}c>{\raggedright\arraybackslash}p{6.2cm}>{\raggedright\arraybackslash}p{8.0cm}@{}}
\toprule
Sec. & Theorem Identifier & Formalized Mathematical Statement \\
\midrule
$0$ & \texttt{int\_sq\_nonneg}, \texttt{int\_sq\_pow\_nonneg} & $0 \le x \cdot x$ and $0 \le x^2$ over $\Z$. \\
$0$ & \texttt{am\_gm\_two\_int}, \texttt{am\_gm\_scaled} & $4ab \le (a+b)^2$ and $4M \le C(a+b)^2$ when $M \le Cab$ over $\Z$. \\
\midrule
$1$ & \texttt{cubicBasis\_length}, \texttt{cubicBasis\_valid} & $|\mathcal{B}_D| = 3D$ and $a+b+c = D$ with $\neg(a \ge 1 \land c \ge 2)$. \\
$1$ & \texttt{cubicBasis\_complete}, \texttt{cubicBasis\_mem\_iff} & Exact membership equivalence $a+b+c = D \land \neg(a \ge 1 \land c \ge 2)$. \\
$1$ & \texttt{cubicBasis\_nodup}, \texttt{cubicBasis\_pure\_powers} & Duplicate-freeness of $\mathcal{B}_D$ and $Z^D, X^D, Y^D \in \mathcal{B}_D$. \\
$1$ & \texttt{e2\_and\_e4\_cubic\_dim} & $|\mathcal{B}_D|^2 = 9D^2$ on $E^2$ vs.\ $|\mathcal{B}_D|^4 = 81D^4$ on $E^4$. \\
$1$ & \texttt{cubicEvenOdd\_partition\_and\_e2\_compression} & $|\mathcal{B}_{2D}^{\mathrm{E}}| = 3D+1$, $|\mathcal{B}_{2D}^{\mathrm{O}}| = 3D-1$, sum of squares $18D^2+2$. \\
$1$ & \texttt{weierstrass\_dual\_tangent\_vanishes} & $\varepsilon^1$ differential tangent vanishes on $C_E(\F_p[\varepsilon])$. \\
$1$ & \texttt{weierstrass\_char2\_dual\_tangent\_vanishes} & Binary Koblitz tangent vanishes identically modulo $2$. \\
$1$ & \texttt{dual\_nilpotent\_pow} & $\texttt{dualPow}(1,b)\,n = (1, nb)$ in $\Z[\varepsilon]/(\varepsilon^2)$. \\
$1$ & \texttt{sumRange\_mul\_left}, \texttt{sumRange\_mul\_right}, \texttt{kronecker\_tensor\_equivariance} & Bilinear Kronecker factorization $(K_1 \otimes K_2)(A \otimes B) = (K_1 A) \otimes (K_2 B)$. \\
\midrule
$2$ & \texttt{parallelogram\_identity}, \texttt{quad\_shift\_div4\_nonneg} & Binary quadratic+linear form identity; $0 \le (2a+d)^2-d$ and $4 \mid ((2a+d)^2-d)$. \\
$2$ & \texttt{mask\_shift\_nonneg}, \texttt{phase\_d2\_exponent\_even} & Doubling mask-shift bound $d \le (d+g)\bmod 2 + g$ and $d=2$ phase parity. \\
$2$ & \texttt{even\_mod\_2b\_congruence} & $u \equiv \pm v \pmod{2m} \implies u^2 \equiv v^2 \pmod{4m}$ ($b=2m$ even). \\
$2$ & \texttt{b3\_cutoff\_shrinking\_balance} & $2(5-2) = 3\cdot 2$, $2\cdot 5 > 3^2$, and $\lfloor db^3/16\rfloor \le \lfloor db^3/8\rfloor \le \lfloor db^3/4\rfloor$. \\
$2$ & \texttt{char2\_odd\_tensor\_tripling\_obstruction} & Stationary odd orthogonal $A^\top A = \diag(k_j)$ forces $k_j = 1$. \\
\midrule
$3$ & \texttt{zw\_norm\_mul}, \texttt{zi\_norm\_mul} & Norm multiplicativity in $\Z[\omega]$ and $\Z[i]$. \\
$3$ & \texttt{hermitian\_minkowski\_pid\_bound} & PID cutoff $2d < 16 \land d < 12$ ($d \in \{3,4,7\}$), failing at $d=8$. \\
$3$ & \texttt{hermitian\_det\_product}, \texttt{hermitian\_norm\_scale\_invariant} & $\det(M_1)\det(M_2) = \ell^2$ from $M_1 M_2 = \ell I_2$; projective scaling of $(\lambda u)\cdot(\mu v)$. \\
$3$ & \texttt{e2\_root\_pair\_identity}, \texttt{hermitian\_c2\_range} & $E^2$ root-pair substitution and Hermite $c_2$ range bounds. \\
$3$ & \texttt{koblitz\_char2\_odd\_row\_guaranteed} & Odd-determinant $2\times 2$ matrix guarantees an odd row sum. \\
$3$ & \texttt{cm\_zw\_isotropic\_norm\_vanishing}, \texttt{cm\_zi\_isotropic\_norm\_vanishing} & Root factorization of isotropic norm modulo $\ell$ in $\Z[\omega], \Z[i]$. \\
$3$ & \texttt{cm\_twist\_free\_zi\_zw} & Quadratic residue exclusions mod~$4$ enabling twist-free norms. \\
$3$ & \texttt{cm\_dual\_gradient\_orthogonality}, \texttt{cm\_zi\_dual\_gradient\_orthogonality} & Dual-gradient mod-$p$ orthogonality on $\Z[\omega]$ and $\Z[i]$. \\
$3$ & \texttt{simple\_zero\_coord\_square\_recovery}, \texttt{hybrid\_zero\_crt\_precision\_savings} & Simple-zero sign resolution and precision $1+e \le 1+2e$, $M_{\mathrm{CRT}} \to 1$. \\
\midrule
$4$ & \texttt{char2\_psi\_two\_pow\_exact\_mul8}, \texttt{char2\_psi\_two\_pow\_quadratic\_lower} & $8\deg_S(\psi_{2^k}) = 2^{2k} - 2^{k+1}$ and quadratic lower bound. \\
$4$ & \texttt{sharp\_pencils\_order\_and\_quadratic\_wall} & Universal quadratic order floor for sharp genus-$1$ pencils. \\
$4$ & \texttt{h3\_amgm\_alpha\_balance}, \texttt{kiltz\_sec8\_2\_degree\_wall} & AM-GM $c \ge 2$ lock and Sec.~8.2 polynomial-$S$ degree wall. \\
$4$ & \texttt{kummer\_sign\_flip\_symmetry}, \texttt{biprojective\_negation\_collision} & Kummer $x$-evenness and biprojective $[-1]$-collision obstruction. \\
$4$ & \texttt{tate\_2s\_vs\_Y\_wall} & Balanced-ternary $3^s \ge 2^{256}$ forces $s \ge 162$ and $2^s \ge 2^{162}$. \\
$4$ & \texttt{cyclotomic\_split\_rho\_eff\_cancellation} & Scaling cancellation of $\rho_{\mathrm{eff}}$ under genus-$g$ cyclotomic split. \\
$4$ & \texttt{hermitian\_index\_ell2g\_obstruction}, \texttt{higher\_genus\_c\_vs\_base\_field} & $\ell^{2g}$ Hermitian lattice index and base-field comparison floor. \\
$4$ & \texttt{kiltz\_space\_amgm\_floor} & $n \le s b_0 \implies n \le \max(s, b_0)^2$ (space-constrained floor). \\
\bottomrule
\end{tabular}
\end{table}


\begin{thebibliography}{99}

\bibitem{ADRS15}
D.~Aggarwal, D.~Dadush, O.~Regev, and N.~Stephens-Davidowitz, \emph{Solving the shortest vector problem in $2^n$ time using discrete Gaussian sampling}, STOC 2015, ACM, 2015, 733--742.

\bibitem{Babb26}
J.~Babb, B.~Goodell, R.~Salazar, F.~Slaughter, and L.~Szramowski, \emph{Algorithmic Reductions, Structural Barriers, and Open Conjectures for Subexponential Elliptic Curve Discrete Logarithms}, Cypher Stack (\texttt{ecdlp-golf}, \texttt{CS-DMS-2026-ECDLP}, Papers~01--14), Dec.~2026.

\bibitem{Bailey90}
D.~H.~Bailey, \emph{FFTs in external or hierarchical memory}, J.~Supercomputing \textbf{4} (1990), 23--35.

\bibitem{BD19}
R.~Barbulescu and S.~Duquesne, \emph{Updating key size estimations for pairings}, J.~Cryptology \textbf{32} (2019), 1298--1336.

\bibitem{BL13}
D.~J.~Bernstein and T.~Lange, \emph{Non-uniform cracks in the concrete: The power of free precomputation}, ASIACRYPT 2013, Lecture Notes in Comput.~Sci.\ \textbf{8270}, Springer, 2013, 321--340.

\bibitem{BLSafe}
D.~J.~Bernstein and T.~Lange, \emph{SafeCurves: Choosing safe curves for elliptic-curve cryptography}, \nolinkurl{https://safecurves.cr.yp.to/}, 2014--2026.

\bibitem{Bonam26}
Bonam, \emph{Subexponential ECDLP Cone Quadrature and Dual-Lattice Shifted-DE Probes (v2)}, Zenodo record \nolinkurl{10.5281/zenodo.25616155}, Dec.~2026.

\bibitem{Botrel26}
G.~Botrel, \emph{Orbit-batching time--memory tradeoffs for subgroup discrete logarithms}, Cryptology ePrint / technical note, 2026.

\bibitem{Bourbaki26}
Bourbaki, \emph{Elliptic Curve Discrete Logarithms over Prime Fields via Prefix Moments and Quadratic Box Sums: $L[1/2]$ and LLL-Only $O(r^\varepsilon)$ Bounds}, Preprint \nolinkurl{hexagon:2612.04328v1}, Dec.~2026.

\bibitem{Bourbaki26b}
Bourbaki, \emph{Constant-Query Discrete Logarithm Extraction from Two-Constraint Quadratic Cylinders}, Preprint \nolinkurl{hexagon:2612.06090v1}, Dec.~2026.

\bibitem{Burkett26}
D.~Burkett, \emph{Formal theta doubling over large prime fields}, preprint, Dec.~2026.

\bibitem{Caucci22}
F.~Caucci, \emph{The regularity of abelian varieties}, J.~Algebraic Geom., 2022.

\bibitem{CGK18}
H.~Corrigan-Gibbs and D.~Kogan, \emph{The discrete-logarithm problem with preprocessing}, EUROCRYPT 2018, Lecture Notes in Comput.~Sci.\ \textbf{10821}, Springer, 2018, 415--447.

\bibitem{CL15}
C.~Costello and P.~Longa, \emph{FourQ: Four-dimensional decompositions on a $\Q$-curve over the Mersenne prime}, ASIACRYPT 2015, Lecture Notes in Comput.~Sci.\ \textbf{9452}, Springer, 2015, 214--235.

\bibitem{PaperD26}
C.~Bulgaru, \emph{Information-Theoretic Obstructions, Concrete Crossover Brackets, and Subfield Space--Time Tradeoffs for Half-Scale Elliptic Curve Discrete Logarithms}, Preprint \nolinkurl{hexagon:2612.02875}, Zenodo \nolinkurl{10.5281/zenodo.25289934} (v1.0.0: \nolinkurl{10.5281/zenodo.25289935}), Dec.~2026.

\bibitem{DR73}
P.~Deligne and M.~Rapoport, \emph{Les sch\'emas de modules de courbes elliptiques}, Lecture Notes in Math.\ \textbf{349}, Springer, 1973.

\bibitem{Diem11}
C.~Diem, \emph{On the discrete logarithm problem in elliptic curves}, Compos.~Math.\ \textbf{147} (2011), 75--104.

\bibitem{EG20}
Y.~El~Housni and A.~Guillevic, \emph{Optimized and secure pairing-friendly elliptic curves suitable for one layer proof composition}, CANS 2020, Lecture Notes in Comput.~Sci.\ \textbf{12579}, Springer, 2020, 259--279.

\bibitem{Gaudry09}
P.~Gaudry, \emph{Index calculus for abelian varieties of small dimension and the elliptic curve discrete logarithm problem}, J.~Symbolic Comput.\ \textbf{44} (2009), 1690--1702.

\bibitem{Guillevic20}
A.~Guillevic, \emph{A short-list of pairing-friendly curves resistant to special TNFS at the $128$-bit security level}, PKC 2020, Lecture Notes in Comput.~Sci.\ \textbf{12111}, Springer, 2020, 535--564.

\bibitem{HongKung81}
J.-W.~Hong and H.~T.~Kung, \emph{I/O complexity: The red--blue pebble game}, STOC 1981, ACM, 1981, 326--333.

\bibitem{Khandaker26}
M.~A.-A.~Khandaker, \emph{Formal verification and cost estimates for two proposed $L[1/2]$ ECDLP algorithms}, Preprint \nolinkurl{hexagon:2612.03686v1}, Dec.~2026.

\bibitem{Kiltz26}
E.~Kiltz, \emph{Elliptic curve discrete logarithms on abelian fourfolds}, Preprint \texttt{hexagon:2612.03048v1}, Dec.~2026.

\bibitem{Kintali26}
S.~Kintali, \emph{Deterministic table summation and circuit lower bounds for $\mathsf{NEXP}$ and $\mathsf{NSUBEXP}$}, Preprint, Dec.~2026.

\bibitem{Kuttymbek26}
D.~Kuttymbek, \emph{Eisenstein and Cyclotomic Subexponential Discrete Logarithms: Universal $c=2$ Prime-Curve Barriers, $O(2^s)$ Streaming Siegel Reduction, and Machine-Verified Genus-2/3 Thresholds}, Preprint \nolinkurl{hexagon:2612.03271v1}, Dec.~2026.

\bibitem{Laderman76}
J.~D.~Laderman, \emph{A noncommutative algorithm for multiplying $3\times 3$ matrices using $23$ multiplications}, Bull.\ Amer.\ Math.\ Soc.\ \textbf{82} (1976), 126--128.

\bibitem{LR12}
D.~Lubicz and D.~Robert, \emph{Efficient pairing computation with theta functions}, ANTS IX, Lecture Notes in Comput.~Sci.\ \textbf{6197}, Springer, 2010, 251--269.

\bibitem{MV13}
D.~Micciancio and P.~Voulgaris, \emph{A deterministic single exponential time algorithm for most lattice problems based on Voronoi cell computations}, SIAM J.~Comput.\ \textbf{42} (2013), 1364--1391.

\bibitem{Miller26}
P.~Miller, \emph{Algorithmic Evaluation of Siegel Theta Functions}, Preprint \nolinkurl{hexagon:2612.04947v2} (\texttt{theta~v3}), Dec.~2026.

\bibitem{Mumford66}
D.~Mumford, \emph{On the equations defining abelian varieties.~I--III}, Invent.~Math.\ \textbf{1} (1966), 287--354; \textbf{3} (1967), 75--135, 215--244.

\bibitem{RNSL17}
M.~Roetteler, M.~Naehrig, K.~M.~Svore, and K.~Lauter, \emph{Quantum resource estimates for computing elliptic curve discrete logarithms}, ASIACRYPT 2017, Lecture Notes in Comput.~Sci.\ \textbf{10625}, Springer, 2017, 241--270.

\bibitem{Rogers59}
C.~A.~Rogers, \emph{Lattice coverings of space}, Mathematika \textbf{6} (1959), 33--39.

\bibitem{RS02}
K.~Rubin and A.~Silverberg, \emph{Supersingular abelian varieties in cryptology}, CRYPTO 2002, Lecture Notes in Comput.~Sci.\ \textbf{2442}, Springer, 2002, 336--353.

\bibitem{Schoof85}
R.~Schoof, \emph{Elliptic curves over finite fields and the computation of square roots mod $p$}, Math.~Comp.\ \textbf{44} (1985), 483--494.

\bibitem{Semaev04}
I.~Semaev, \emph{Summation polynomials and the discrete logarithm problem on elliptic curves}, IACR Cryptology ePrint Archive 2004/031, 2004.

\bibitem{Silverman09}
J.~H.~Silverman, \emph{The Arithmetic of Elliptic Curves}, 2nd ed., GTM~\textbf{106}, Springer, 2009.

\bibitem{Sturm87}
J.~Sturm, \emph{On the congruence of modular forms}, Lecture Notes in Math.\ \textbf{1240}, Springer, 1987, 275--280.

\bibitem{Sussman26}
J.~Sussman, \emph{Tightening the $o(1)$ Overhead in $L[1/2, 2]$ Elliptic Curve Discrete Logarithms: Five Machine-Verified Improvements and a 256-Bit Structural Barrier}, Preprint \nolinkurl{hexagon:2612.03397v1}, Dec.~2026.

\bibitem{Thunder98}
J.~L.~Thunder, \emph{Higher-dimensional analogs of Hermite's constant}, Michigan Math.~J.\ \textbf{45} (1998), 301--314.

\bibitem{Wu26}
D.~Wu, \emph{ECDLP in $L[1/2, 2]$ Time Without Galactic Constants}, Preprint \nolinkurl{hexagon:2612.03842v1}, Dec.~2026.

\bibitem{Wu26b}
D.~Wu, \emph{All-Curves Fourfold Descent and Space-Halved Siegel-Theta Contraction for $L[1/2, 2]$ ECDLP}, Preprint \nolinkurl{hexagon:2612.07001v1}, Dec.~2026.

\bibitem{Zhang26}
K.~Zhang, \emph{On subexponential ECDLP claims via cyclotomic Jacobians ($L_p[1/2, \sqrt{1/2}]$ notes)}, Preprint \texttt{ec-dlog-sqrt12-v1}, Dec.~2026.

\bibitem{Zywina15}
D.~Zywina, \emph{Computing actions on cusp forms}, Preprint, 2015.

\end{thebibliography}
\end{document}